\documentclass[11pt,reqno]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,tabularx,array,multirow}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=green!45!black,urlcolor=blue!70!black]{hyperref}
\usepackage{cleveref}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\newcommand{\FF}{\mathbb{F}}

\newcommand{\cclass}[1]{\mathsf{#1}}
\newcommand{\Pclass}{\cclass{P}}
\newcommand{\NP}{\cclass{NP}}
\newcommand{\coNP}{\cclass{coNP}}
\newcommand{\UP}{\cclass{UP}}

\newcommand{\RP}{\cclass{RP}}

\newcommand{\ZPP}{\cclass{ZPP}}
\newcommand{\BPP}{\cclass{BPP}}

\newcommand{\FP}{\cclass{FP}}

\newcommand{\AC}{\cclass{AC}}

\newcommand{\TC}{\cclass{TC}}

\newcommand{\DTIME}{\cclass{DTIME}}

\DeclareMathOperator{\poly}{poly}

\DeclareMathOperator{\NAE}{NAE}

\DeclareMathOperator{\SAT}{SAT}

\title{\textbf{Invariants versus Canonical Forms}}
\author{David Ganz}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
An equivalence relation may admit an efficiently computable \emph{complete invariant}---a function whose fibres are exactly the equivalence classes---without admitting an efficiently computable \emph{canonical form}, which must in addition output a member of the class. We give a systematic account of this gap. For unrestricted equivalence relations on binary strings we prove that polynomial-time canonization of every polynomial-time complete invariant is equivalent to $\Pclass = \NP$, relative to every oracle, thereby answering all clauses of Fortnow and Grochow's Question~5.10; we reduce their Question~5.11 exactly, characterize nondeterministic single-valued canonization by $\NP = \coNP$, and prove a complete class-size hierarchy in which classes of size at most two give exactly the $\Pclass = \UP$ threshold. Honest invariants correspond to total $\NP$ search, nonuniform equal-length canonization corresponds to circuit inversion, and a one-bit length spread separates balanced from unbalanced regimes.

The phenomenon persists in fixed algebraic structures. One-generator monoids always have unconditional $\TC^0$ canonical forms, so two generators are optimal; we construct a fixed two-generator residually finite monoid with a logspace complete word invariant whose polynomial-time canonical words exist exactly when $\Pclass = \NP$, and in which short words may need exponentially large finite quotients to be separated. Fixed padding yields unconditional logspace canonization, variable padding yields the collapse. Under straight-line-program compression the word problem stays in polynomial time while compressed canonization is again equivalent to $\Pclass = \NP$; explicit substring bounds give polynomial grammar gaps.

The gap also survives in the simplest local invariants. A single not-all-equal table on three positions, each position read twice, on incidence graphs of girth $\ell^{1-\epsilon}$ and cycle rank $\ell^{\epsilon}$, already has canonization equivalent to $\Pclass = \NP$, while cycle rank $O(\log \ell)$ gives polynomial time. On planar read-two graphs, not-all-equal has easy canonical forms but $\FP^{\NP}$-complete shortlex forms, changing one row of its table restores full hardness, and all $256$ ternary tables split into $184$ easy and $72$ hard ones. The same template characterizes Las Vegas canonization by $\NP = \ZPP$, randomized representatives with overlapping distributions by $\NP = \RP$, coarse length estimates by $\NP = \RP$ and $\NP \subseteq \cclass{BQP}$, and quasipolynomial canonization by quasipolynomial $\SAT$, and yields unconditional lower bounds for $\AC^0[p]$ and streaming canonizers.

On the algebraic side we give deterministic polynomial-time canonical bases for a recognizable, density-bounded class of bilinear algebras over $\FF_q$ in every dimension $n \ge 1$, with closed forms for $n = 1, 2, 3$ via trace forms and a Krylov construction for $n\ge 4$ of density at least $\max\{1/32, 1-6/q\}$, and we treat special-linear canonization of ternary tensors, square-zero pencils, matrix tuples with commutative semisimplification, almost-all tensor isomorphism in even order, matrix-code equivalence, symmetric rank completion, and canonical prior selection for reversible channels.
\end{abstract}

\tableofcontents
\newpage

\section{Introduction}

Let $R$ be an equivalence relation on $\{0,1\}^*$. Four algorithmic tasks are naturally attached to $R$: deciding $R$; computing a \emph{complete invariant}, i.e.\ a function $f$ with $x \mathrel{R} y \iff f(x) = f(y)$; computing a \emph{canonical form}, i.e.\ a complete invariant $c$ with $c(x) \mathrel{R} x$; and computing the \emph{lexicographically least} element of each class. Each task is at least as hard as the previous one. Blass and Gurevich initiated the study of these distinctions for length-restricted relations, and Grochow and Fortnow--Grochow systematized it, isolating the classes
\[
  \mathrm{LexEq} \subseteq \mathrm{CF} \subseteq \mathrm{Ker} \subseteq \mathrm{PEq}
\]
and asking (Question~5.10) whether polynomial-time complete invariants can always be upgraded to polynomial-time canonical forms, and how such an upgrade relates to standard complexity hypotheses.

The guiding observation of this monograph is that the gap between invariants and canonical forms is governed by a single mechanism---\emph{anchors whose canonical representatives are too short to be printed by any witness of bounded length}---and that this mechanism survives restriction to very rigid settings: a fixed finitely generated monoid with two generators, compressed words, and invariants in which every output bit is one ternary truth table. Conversely, wherever enough intrinsic linear-algebraic structure is present (trace forms, Krylov sequences, socle filtrations), canonical forms become deterministic and efficient on dense recognizable classes.

\subsection{Overview of the main results}

\paragraph{Part I: complexity of canonization.}
Section~\ref{part:complexity} proves that the following are equivalent relative to every oracle $A$: $\Pclass^A = \NP^A$; every $\mathrm{Ker}^A$ relation lies in $\mathrm{CF}^A$; every $\mathrm{Ker}^A$ relation lies in $\mathrm{LexEq}^A$; and the corresponding statements for $\mathrm{PEq}^A$. Specializing the oracle to a $\Sigma_i^{\Pclass}$-complete set yields the analogous statement at every level of the polynomial hierarchy. We reduce Question~5.11 exactly and separate it from polynomial balance, show that nondeterministic single-valued canonization is equivalent to $\NP = \coNP$, and prove that complete invariants do not in general Cook-reduce canonization. The class-size hierarchy theorem determines, for every nondecreasing bound $k(n)$ on class sizes, exactly which collapse is equivalent to canonizing all relations with classes of size at most $k$; size one is trivial, size two is exactly $\Pclass = \UP$, and the hierarchy has two plateaus. Honest invariants correspond to total $\NP$ search; equal-length canonization is complete under a three-call exponential-binning reduction; nonuniform equal-length canonization is equivalent to circuit inversion and yields an unconditional $\AC^0$ average-case lower bound; and a one-bit length spread determines the exact superpolynomial balance threshold.

\paragraph{Part II: monoids, padding, and compressed words.}
Section~\ref{part:monoids} classifies cyclic monoids and shows they always admit $\TC^0$ canonical words, so two generators are the minimum for hardness. A comma-free functorial embedding transports arbitrary finitely presented phenomena to two generators. In the fixed-padding regime, two-generator residually finite monoids have unconditional logspace canonical forms; in the variable-padding regime we construct zero-free and bounded-index nil ($x^7 = 0$) two-generator residually finite monoids whose canonization is equivalent to $\Pclass = \NP$, with $2^{\Omega(N)}$ pairwise quotient growth, and with multiplicity bounds realizing the $\Pclass = \UP$ threshold. For straight-line programs we prove distinct-substring bounds and an explicit polynomial grammar gap, give a deterministic polynomial-time compressed complete invariant and word problem, and show that compressed canonization, as well as canonization of skew-linear systems over the associated algebra, is equivalent to $\Pclass = \NP$.

\paragraph{Part III: algebraic and tensor canonization.}
Section~\ref{part:algebraic} gives deterministic canonical bases for bilinear algebras over $\FF_q$ in all dimensions: closed forms from left and right trace forms for $n \le 3$, and Krylov trace-projection for $n \ge 4$. We then treat special-linear canonization of raw ternary tensors arising from $C_4$-free three-edge-coloured cubic graphs, an exact square-zero alternating-pencil normal form, canonical rational closed-orbit representatives for matrix tuples with commutative semisimplification, almost-all ordinary tensor isomorphism in every even order with exact classical-group transporter counts, matrix-code equivalence and tensor-train normalization, symmetric rank completion, reversible-channel prior selection, and transfers from invariants to isomorphism.

\paragraph{Part IV: local, planar and combinatorial canonization.}
Section~\ref{part:local} isolates a single anchor template (Lemma~\ref{lem:anchor}) and applies it to local invariants in which every output bit is one ternary truth table. One not-all-equal table with read bound two, on incidence graphs of girth $\ell^{1-\epsilon}$ and cycle rank $\ell^{\epsilon}$, already gives a canonization problem equivalent to $\Pclass = \NP$, although it has an unconditional succinct canonizer; conversely cycle rank $O(\log\ell)$ gives polynomial time (Theorems~\ref{thm:single-nae} and~\ref{thm:cycle-rank-alg}). On planar graphs, not-all-equal has easy explicit canonization via signed planar cuts but $\FP^{\NP}$-complete shortlex canonization; a one-row change of the table restores hardness; symmetric tables other than not-all-equal are easy through general factors; and the $256$ ternary tables split into $184$ easy and $72$ hard ones (Theorems~\ref{thm:planar-nae}--\ref{thm:256}). Bounded genus and cofacial reference ports give fixed-parameter algorithms, including exact counting. Representative lists of size two with diameter-two intersection graphs are unconditionally available, while pairwise intersection is equivalent to $\Pclass = \NP$, and one fixed local invariant is universal for length-preserving canonization. The clock argument characterizes Las Vegas canonization by $\NP = \ZPP$, overlapping random representatives and coarse length estimates by $\NP = \RP$ (and $\NP\subseteq\cclass{BQP}$ for quantum estimates), circuit canonization by $\NP\subseteq\Pclass/\poly$, and quasipolynomial canonization by quasipolynomial $\SAT$; it also gives unconditional lower bounds against $\AC^0[p]$, streaming and query-bounded canonizers. Finally, word problems with graph-incidence generators over a finite abelian group have easy canonical forms but $\NP$-hard shortlex forms whenever the group has more than two elements.

\subsection{Conventions}
All complexity classes are relativized to an arbitrary oracle $A$ unless stated otherwise; $\FP^A$ denotes polynomial-time computable functions with bit-oracle access. Proofs are complete unless a cited published result is invoked, in which case the dependency is named in the statement.

\part{Complexity of Complete Invariants and Canonical Forms}\label{part:complexity}


\section{Preliminaries, Transducer Output Bounds, and Historical Context}

\subsection{Equivalence Relations, Complete Invariants, and Canonical Forms}

Let $\Sigma = \{0,1\}$, and let $\Sigma^*$ denote the set of all finite binary words. For $x \in \Sigma^*$, write $|x|$ for the length of $x$. The \emph{shortlex order} $\le_{\mathrm{slex}}$ on $\Sigma^*$ orders words first by length and then lexicographically (with $0 < 1$) among words of equal length:
\begin{align*}u &<_{\mathrm{slex}} v \iff |u| \\ &< |v| \quad \text{or} \quad \bigl(|u| = |v| \text{ and } u <_{\mathrm{lex}} v\bigr).\end{align*}
Because $\le_{\mathrm{slex}}$ well-orders $\Sigma^*$, every nonempty subset $S \subseteq \Sigma^*$ possesses a unique shortlex-least element $\min_{\mathrm{slex}}(S)$, satisfying $|\min_{\mathrm{slex}}(S)| \le |x|$ for every $x \in S$.

Let $R \subseteq \Sigma^* \times \Sigma^*$ be an equivalence relation on $\Sigma^*$. For $x \in \Sigma^*$, write $[x]_R = \{y \in \Sigma^* : (x,y) \in R\}$ for the equivalence class of $x$. Following Blass and Gurevich (1984) and Fortnow and Grochow (2011), we distinguish four progressively stronger algorithmic tasks associated with $R$:

\begin{enumerate}
\item \textbf{Equivalence decision:} Decide membership of pairs $(x,y)$ in $R$.
\item \textbf{Complete invariant (kernel representation):} Compute a function $f : \Sigma^* \to \Sigma^*$ such that for all $x, y \in \Sigma^*$,
\[(x,y) \in R \iff f(x) = f(y).\]
The equivalence classes of $R$ are then the nonempty fibres $f^{-1}(z)$ of $f$; accordingly, $R = \ker(f) = \{(x,y) : f(x) = f(y)\}$. Note that $f(x)$ need not belong to $[x]_R$; it is an abstract label uniquely identifying the class.
\item \textbf{Canonical form (canonical representative selection):} Compute a function $c : \Sigma^* \to \Sigma^*$ such that for all $x, y \in \Sigma^*$,
\[(x, c(x)) \in R \qquad \text{and} \qquad \bigl((x,y) \in R \implies c(x) = c(y)\bigr).\]
Equivalently, $c$ is a complete invariant for $R$ satisfying the idempotence and fibre-membership condition $c(x) \in [x]_R$ (whence $c(c(x)) = c(x)$).
\item \textbf{Shortlex canonical form:} Compute the specific canonical form $c_{\mathrm{slex}}(x) = \min_{\mathrm{slex}}([x]_R)$.

\end{enumerate}
For any decision oracle $A \subseteq \Sigma^*$, let $\mathsf{P}^A$, $\mathsf{NP}^A$, $\mathrm{coNP}^A$, $\mathrm{UP}^A$, $\mathrm{FewP}^A$, $\mathrm{RP}^A$, $\mathrm{ZPP}^A$, and $\mathrm{BPP}^A$ denote the standard relativized polynomial-time complexity classes, and let $\mathrm{FP}^A$ denote the class of total functions $g : \Sigma^* \to \Sigma^*$ computable in deterministic polynomial time with bit-oracle access to $A$. Define the four fundamental classes of equivalence relations on $\Sigma^*$ relative to $A$:

\begin{itemize}
\item $\mathrm{PEq}^A$: equivalence relations $R$ decidable in $\mathsf{P}^A$ (viewed as languages $\{\langle x, y \rangle : (x,y) \in R\}$ under any standard polynomial-time self-delimiting pairing $\langle x,y \rangle = 1^{|x|}0xy$).
\item $\mathrm{Ker}^A = \mathrm{Ker}(\mathrm{FP}^A)$: equivalence relations $R$ admitting a complete invariant $f \in \mathrm{FP}^A$.
\item $\mathrm{CF}^A = \mathrm{CF}(\mathrm{FP}^A)$: equivalence relations $R$ admitting a canonical form $c \in \mathrm{FP}^A$.
\item $\mathrm{LexEq}^A = \mathrm{LexEq}(\mathrm{FP}^A)$: equivalence relations $R$ whose shortlex canonical form $c_{\mathrm{slex}}$ belongs to $\mathrm{FP}^A$.

\end{itemize}
More generally, for any function class $\mathcal{F}$ (such as $\mathrm{FL}$, $\mathrm{FQP}$, $\mathrm{NPSV}_t$, or $\text{DLOGTIME}$-uniform $\mathrm{AC}^0$), write $\mathrm{Ker}(\mathcal{F})$ and $\mathrm{CF}(\mathcal{F})$ for the classes of equivalence relations on $\Sigma^*$ admitting a complete invariant or canonical form in $\mathcal{F}$, respectively. Because every shortlex canonical form is a canonical form, every canonical form is a complete invariant, and equality of two $\mathrm{FP}^A$ invariant values is decidable in $\mathsf{P}^A$, one has the unconditional chain of inclusions
\[\mathrm{LexEq}^A \subseteq \mathrm{CF}^A \subseteq \mathrm{Ker}^A \subseteq \mathrm{PEq}^A.\]

To track the role of length distortion within equivalence classes, we define three standard restrictions on any class $\mathcal{C}$ of equivalence relations:

\begin{itemize}
\item \textbf{Length-restricted (equal-length) subclass $\mathcal{C}_=$:} relations $R \in \mathcal{C}$ such that $(x,y) \in R \implies |x| = |y|$.
\item \textbf{Polynomially balanced subclass $\mathcal{C}_p$:} relations $R \in \mathcal{C}$ for which there exists a polynomial $p$ (which may depend on $R$) such that $(x,y) \in R \implies |y| \le p(|x|)$.
\item \textbf{$b$-balanced subclass $\mathcal{C}_b$:} for a nondecreasing function $b : \mathbb{N} \to \mathbb{N}$ with $b(m) \ge m$, relations $R \in \mathcal{C}$ such that $(x,y) \in R \implies |y| \le b(|x|)$.

\end{itemize}
\subsection{Bit-Oracle Transducers, Output-Length Bounds, and the Padding-Gap Lemma}

Because relativized arguments involving length-unbalanced equivalence classes require careful accounting of query and output lengths, we state the exact bit-oracle transducer conventions and prove two elementary lemmas that underpin all padded-anchor reductions.

In the standard relativized multitape Turing transducer model (equivalently, a finite-control multi-stack machine with designated binary query stack), a deterministic oracle machine $M^A$ has finite state control, finite work alphabets, an input tape initialized to $x \in \Sigma^*$, a designated query tape over $\Sigma$, and an output tape over $\Sigma$. At each non-query step, $M^A$ reads the symbols at the tops/heads of its tapes and executes a finite sequence of local head moves or stack pushes/pops. At a query step, $M^A$ queries whether the current word $q \in \Sigma^*$ written on the query tape belongs to $A$, transitions to one of two control states according to the single Boolean bit $A(q) \in \{0,1\}$, and does not alter the tape contents by an uncharged string.

\textbf{Lemma 1.1 (Bit-Oracle Transducer Output-Length Bound).} \emph{Let $M^A$ be a deterministic bit-oracle transducer running in time bounded by a polynomial $T(m)$ on inputs of length $m$, relative to an arbitrary oracle $A \subseteq \Sigma^*$. Let $f^A : \Sigma^* \to \Sigma^*$ be the function computed by $M^A$. Then there exist integers $C \ge 1$ and $k \ge 1$, depending only on the finite control of $M$ and the polynomial $T$ (and independent of $A$ when $T$ is fixed), such that for every $z \in \Sigma^*$,}
\[\bigl|f^A(z)\bigr| \le C(|z| + 1)^k.\]

\emph{Proof.} Let $G \in \mathbb{N}$ be the maximum number of symbols that any single non-query transition of $M$ can push or write onto the output tape; since the control of $M$ is finite, $G$ is a well-defined machine constant. A query transition modifies only the control state and writes $0 \le G$ symbols. Initially, the output tape is empty (or in a shared-tape convention has length at most $|z|$). By induction on the step count $s \ge 0$, after $s$ transitions from an input $z$ of length $m = |z|$, the output tape has length at most $m + G \cdot s$. Since $M^A(z)$ halts within $T(m)$ steps, $|f^A(z)| \le m + G \cdot T(m)$. Writing the natural-coefficient polynomial $P(m) = m + G \cdot T(m) = \sum_{i=0}^{r} a_i m^i$, let $k = r + 1 \ge 1$ and $C = 1 + \sum_{i=0}^{r} a_i = P(1) + 1 \ge 1$. For all $m \in \mathbb{N}$ and $0 \le i \le r$, one has $m^i \le (m+1)^i \le (m+1)^k$, whence
\begin{gather*}\bigl|f^A(z)\bigr| \le P(m) \le \left(\sum_{i=0}^r a_i\right)(m+1)^k < C(m+1)^k. \\ \square\end{gather*}

\textbf{Lemma 1.2 (Elementary Padding-Gap Lemma).} \emph{For all natural numbers $C, e, k, a \in \mathbb{N}$, there exists a positive integer $d \ge 1$ (explicitly, $d = 2^{C + ek + k + a + 4}$ suffices, or any $d > ek$ satisfying $2^{d - ek} > C(d+a)^k$) such that for every $n \in \mathbb{N}$,}
\[C(d + a)^k (n + 2)^{ek} < (n + 2)^d.\]

\emph{Proof.} First observe by induction on $s \ge 4$ that $s^2 \le 2^s$: at $s = 4$, $16 \le 16$, and for $s \ge 4$, $(s+1)^2 = s^2 + 2s + 1 \le s^2 + s^2 = 2s^2 \le 2^{s+1}$. Set $s = C + ek + k + a + 4 \ge 4$ and $d = 2^s \ge 16$. Then $k + 3 \le s$, $a \le s < d$, and $C + ek \le s - 4$. Hence
\[C + ek + (s + 1)k < s + s k + k = s(k + 1) + k < s(k + 3) \le s^2 \le 2^s = d.\]
In particular, $ek \le d$. Moreover, $d + a < 2d = 2^{s+1}$ and $C < 2^C$ (for all $C \in \mathbb{N}$). Therefore,
\[C(d + a)^k 2^{ek} \le 2^C \bigl(2^{s+1}\bigr)^k 2^{ek} = 2^{C + ek + (s+1)k} < 2^d = 2^{d - ek} \cdot 2^{ek}.\]
Dividing both sides by $2^{ek} > 0$ yields $C(d + a)^k < 2^{d - ek}$. Since $n + 2 \ge 2$ for every $n \in \mathbb{N}$, it follows that $C(d + a)^k < 2^{d - ek} \le (n + 2)^{d - ek}$. Multiplying by $(n + 2)^{ek} > 0$ gives
\[C(d + a)^k (n + 2)^{ek} < (n + 2)^{d - ek}(n + 2)^{ek} = (n + 2)^d. \qquad \square\]

\subsection{Literature Context: Blass--Gurevich (1984) and Fortnow--Grochow (2011)}

The complexity-theoretic study of equivalence relations, invariants, and canonical forms originates in the two-part work of Blass and Gurevich (1984) and was systematically modernized and extended by Grochow (2008) and Fortnow and Grochow (2011). To situate the theorems below accurately against the published literature, three foundational distinctions must be kept in view:

\begin{enumerate}
\item \textbf{Length-restricted and polynomially balanced classes versus unrestricted classes.}
Blass and Gurevich (1984) worked primarily with length-restricted equivalence relations ($\mathcal{C}_=$), establishing black-box oracle separations between arbitrary canonical forms and shortlex canonical forms on equal-length pairs, and characterizing nondeterministic single-valued canonization on $\mathrm{Ker}(\mathrm{FP})_=$ via Selman's uniformization principle $\mathrm{NPMV} \subseteq_c \mathrm{NPSV}$. Fortnow and Grochow (2011) introduced both the unrestricted classes $\mathrm{LexEq} \subseteq \mathrm{CF} \subseteq \mathrm{Ker} \subseteq \mathrm{PEq}$ (their Definition 1.1) and the polynomially balanced classes $\mathcal{C}_p$ (their Section 2.2). In their Theorem 5.5(2), Fortnow and Grochow constructed an oracle $B$ relative to which
\[\mathsf{P}^B \neq \mathsf{NP}^B \qquad \text{and} \qquad \mathrm{CF}_p^B = \mathrm{Ker}_p^B.\]
Motivated by this relativized separation for polynomially balanced classes, they posed \textbf{Open Question 5.10} (also Open Question 5.6 of Grochow's 2008 thesis):
> \emph{Does $\mathrm{CF} = \mathrm{Ker}$ imply $\mathsf{P} = \mathsf{NP}$? Or is there an oracle relative to which $\mathrm{CF} = \mathrm{Ker}$ while $\mathsf{P} \neq \mathsf{NP}$? Further, is there an oracle relative to which $\mathsf{P} \neq \mathsf{NP}$ while $\mathrm{CF} = \mathrm{Ker} = \mathrm{PEq}$?}

And in \textbf{Open Question 5.11}, they asked whether there exists an oracle relative to which $\mathrm{CF} \neq \mathrm{Ker} = \mathrm{PEq}$.

\item \textbf{Why unrestricted length spread changes the relativized landscape.}
When an equivalence relation is polynomially balanced ($|y| \le p(|x|)$ for $(x,y) \in R$), a polynomial-time canonizer invoked on a short member $x$ has enough output capacity to emit \emph{any} member $y \in [x]_R$, including the longest one. Thus output-length alone cannot forbid a long designated representative from being chosen across the entire class. By contrast, in an unrestricted relation in $\mathrm{Ker}^A$, a single equivalence relation can simultaneously embed infinitely many padding exponents $d \in \{1, 2, 3, \dots\}$, pairing witnesses of length $O(n^e + d)$ with a syntactically verifiable zero-padded anchor of length $\Theta((n+2)^d)$. Once a candidate canonizer $c \in \mathrm{FP}^A$ is fixed, its output-length exponent $k$ is fixed; choosing a single constant $d > ek$ via Lemma 1.2 \emph{after} $k$ is fixed makes the anchor strictly too long for $c$ to write when evaluated on a witness, forcing $c$ on the polynomial-length anchor to output a witness whenever one exists.

\item \textbf{Per-input randomized guarantees versus distributional average-case algorithms.}
Fortnow and Grochow (6.2) discuss average-case canonization (such as the Babai--Kuera linear expected-time canonization of uniformly random $n$-vertex graphs). An average-time guarantee over a fixed input distribution differs fundamentally from a \emph{per-input} Las Vegas or Monte Carlo guarantee over internal coin tosses; it is the per-input complexity that yields exact collapses such as $\mathsf{NP}^A = \mathrm{ZPP}^A$ and $\mathsf{NP}^A = \mathrm{RP}^A$.

\end{enumerate}
\section{Resolution of Fortnow--Grochow Questions 5.10 and 5.11, Hierarchy Levels, and Cook Reductions}

\subsection{Unrestricted Canonization Characterizes $\mathsf{P} = \mathsf{NP}$}

We begin with the complete resolution of Fortnow--Grochow Open Question 5.10: the first clause has an affirmative answer, and both oracle existence clauses have negative answers.

\textbf{Theorem 2.1 (Unrestricted Canonization Equivalence).} \emph{For every oracle $A \subseteq \Sigma^*$, the following four statements are equivalent:}

\begin{enumerate}
\item $\mathsf{P}^A = \mathsf{NP}^A$.
\item $\mathrm{PEq}^A = \mathrm{LexEq}^A$ \emph{(every polynomial-time equivalence relation relative to $A$ admits a polynomial-time shortlex canonical form relative to $A$)}.
\item $\mathrm{CF}^A = \mathrm{Ker}^A$ \emph{(every equivalence relation on $\Sigma^*$ with a polynomial-time complete invariant relative to $A$ admits a polynomial-time canonical form relative to $A$)}.
\item $\mathrm{LexEq}^A = \mathrm{CF}^A$.

\end{enumerate}
\emph{Moreover, in the unrelativized case ($A = \varnothing$), there exists a single fixed equivalence relation $R_{\mathrm{SAT}}$ on $\Sigma^*$ with finite equivalence classes and a deterministic logspace (indeed, $\text{DLOGTIME}$-uniform $\mathrm{AC}^0$) complete invariant such that $R_{\mathrm{SAT}} \in \mathrm{CF}$ if and only if $\mathsf{P} = \mathsf{NP}$, and any polynomial-time canonical form for $R_{\mathrm{SAT}}$ yields a deterministic polynomial-time witness-finding algorithm for Boolean satisfiability.}

\emph{Proof.} We first construct the padded-anchor equivalence relation for an arbitrary $\mathsf{NP}^A$ verifier and prove $(3) \implies (1)$, then prove $(4) \implies (1)$ and $(1) \implies (2)$; since $\mathrm{LexEq}^A \subseteq \mathrm{CF}^A \subseteq \mathrm{Ker}^A \subseteq \mathrm{PEq}^A$, $(2)$ immediately implies both $(3)$ and $(4)$.

\textbf{Step 1: Self-delimiting headers and saturated powering.}
For $m \in \mathbb{N}$, define the unary code $v(m) = 1^m 0 \in \Sigma^{m+1}$. Note that $v(m)u = v(m')u'$ implies $m = m'$ and $u = u'$ by locating the first $0$. For $x \in \Sigma^*$ and $d \in \mathbb{N}$, define the header
\[h(x, d) = v(|x|) \, x \, v(d) = 1^{|x|} 0 \, x \, 1^d 0,\]
which has length $|h(x,d)| = 2|x| + d + 2$. Parsing $z \in \Sigma^*$ as $h(x,d)\,\mathrm{tail}$ is deterministic, linear-time, and uniquely determined: scan the leading unary run to recover $n = |x|$, verify that at least $n$ bits follow the delimiter $0$, read the next $n$ bits as $x$, and scan the subsequent unary run to recover $d$ and the remaining suffix $\mathrm{tail}$. In particular, $h(x,d) = h(x',d') \implies (x,d) = (x',d')$.

To check exact power lengths $(n+2)^d$ without generating intermediate integers larger than the input length, define for $\mathrm{base} \ge 1$ and $\mathrm{cap} \ge 1$ the saturated recurrence
\begin{gather*}\mathrm{powCapped}(\mathrm{base}, \mathrm{cap}, 0) = \min(\mathrm{cap}, 1), \\ \mathrm{powCapped}(\mathrm{base}, \mathrm{cap}, j+1) = \min\bigl(\mathrm{cap},\, \mathrm{powCapped}(\mathrm{base}, \mathrm{cap}, j) \cdot \mathrm{base}\bigr).\end{gather*}
By induction on $j \ge 0$, $\mathrm{powCapped}(\mathrm{base}, \mathrm{cap}, j) = \min(\mathrm{cap}, \mathrm{base}^j)$: if $\mathrm{cap} \le \mathrm{base}^j$, then since $\mathrm{base} \ge 1$ we have $\mathrm{cap} \le \mathrm{base}^{j+1}$ and $\min(\mathrm{cap}, \mathrm{cap} \cdot \mathrm{base}) = \mathrm{cap} = \min(\mathrm{cap}, \mathrm{base}^{j+1})$; if $\mathrm{base}^j < \mathrm{cap}$, then $\min(\mathrm{cap}, \mathrm{base}^j \cdot \mathrm{base}) = \min(\mathrm{cap}, \mathrm{base}^{j+1})$. Setting $\mathrm{cap} = |\mathrm{tail}| + 1$, every intermediate product is bounded by $(|\mathrm{tail}| + 1)(n + 2) \le (|z| + 2)^2$, so $O(\log(|z|+2))$-bit arithmetic computes $\mathrm{powCapped}(n+2, |\mathrm{tail}|+1, d)$ in $d \le |z|$ multiplications, and
\[\mathrm{powCapped}(n+2, |\mathrm{tail}|+1, d) = |\mathrm{tail}| \iff |\mathrm{tail}| = (n+2)^d.\]

\textbf{Step 2: Proof of $(3) \implies (1)$.}
Assume $\mathrm{CF}^A = \mathrm{Ker}^A$, and let $L \in \mathsf{NP}^A$. Fix a deterministic polynomial-time witness verifier $V^A(x, w)$ and an integer $e \ge 1$ such that
\[x \in L \iff \exists w \in \Sigma^*,\ \bigl(|w| \le (|x| + 2)^e \text{ and } V^A(x, w) = 1\bigr).\]
Include the length test $|w| \le (|x|+2)^e$ inside the acceptance predicate $\mathrm{Acc}^A(x,w)$. For each $x \in \Sigma^*$ (put $n = |x|$) and each integer $d \ge 1$, define two kinds of designated records:

\begin{itemize}
\item \textbf{Anchor record:} $a(x, d) = 0 \, h(x, d) \, 0^{(n+2)^d}$, of exact length $2n + d + 3 + (n+2)^d$.
\item \textbf{Witness record:} $b(x, d, w) = 1 \, h(x, d) \, w$, for each $w \in \Sigma^*$ with $\mathrm{Acc}^A(x,w) = 1$, of exact length $2n + d + 3 + |w|$.

\end{itemize}
Define $f^A : \Sigma^* \to \Sigma^*$ as follows. Given $z \in \Sigma^*$:
\begin{enumerate}
\item Check that $z$ is nonempty, write $z = \tau z'$ with $\tau \in \{0,1\}$, parse $z' = h(x, d)\,\mathrm{tail}$, and verify $d \ge 1$.
\item If $\tau = 0$, verify that $\mathrm{tail}$ consists entirely of $0$s and satisfies $\mathrm{powCapped}(|x|+2, |\mathrm{tail}|+1, d) = |\mathrm{tail}|$. If so, output $0 \, h(x, d)$.
\item If $\tau = 1$, verify $\mathrm{Acc}^A(x, \mathrm{tail}) = 1$. If so, output $0 \, h(x, d)$.
\item In all other cases, output $1 z$.

\end{enumerate}
Clearly $f^A \in \mathrm{FP}^A$; note that validating an anchor in rule 2 does not invoke $V^A$ and does not test whether $x \in L$. Let $R_V = \ker(f^A) \in \mathrm{Ker}^A$. By uniqueness of header parsing and separation of the leading output bit $0$ versus $1$:
\begin{itemize}
\item For every $(x, d)$ with $d \ge 1$, the fibre $(f^A)^{-1}(0\,h(x,d))$ is the finite equivalence class
\[C_{x,d} = \{a(x,d)\} \cup \{b(x,d,w) : \mathrm{Acc}^A(x,w) = 1\}.\]
\item Every string $z \notin \bigcup_{x, d \ge 1} C_{x,d}$ forms a singleton class $\{z\}$ with unique invariant $1z$.

\end{itemize}
By $(3)$, $R_V$ admits a canonical form $c^A \in \mathrm{FP}^A$. By Lemma 1.1, there exist constants $C \ge 1$ and $k \ge 1$ such that $|c^A(z)| \le C(|z|+1)^k$ for all $z \in \Sigma^*$. Observe that for every accepted witness $w$ of $x$ ($n = |x|$), since $e \ge 1$ we have $n + 2 \le (n+2)^e$ and $1 \le (n+2)^e$, so
\[\bigl|b(x,d,w)\bigr| + 1 = 2n + d + 4 + |w| \le 2(n+2) + d + (n+2)^e \le (d + 3)(n + 2)^e < (d + 10)(n + 2)^e.\]
Apply Lemma 1.2 with $a = 10$ to fix a single constant integer $d \ge 1$ (chosen \emph{after} $C, k$ are fixed) such that for all $n \in \mathbb{N}$,
\[C(d + 10)^k (n + 2)^{ek} < (n + 2)^d.\]

Now evaluate the behaviour of $c^A(a(x, d))$ for any $x \in \Sigma^*$ ($n = |x|$):
\begin{itemize}
\item \textbf{If $x \notin L$:} No $w$ satisfies $\mathrm{Acc}^A(x,w) = 1$, so $C_{x,d} = \{a(x,d)\}$. Since $c^A(a(x,d)) \in C_{x,d}$, we have $c^A(a(x,d)) = a(x,d)$, whose first bit is $0$.
\item \textbf{If $x \in L$:} Fix some $w$ with $\mathrm{Acc}^A(x,w) = 1$. Then $b(x,d,w) \in C_{x,d}$, so $(a(x,d), b(x,d,w)) \in R_V$ and $c^A(a(x,d)) = c^A(b(x,d,w)) \in C_{x,d}$. Its length satisfies
\begin{align*}\bigl|c^A(a(x,d))\bigr| &= \bigl|c^A(b(x,d,w))\bigr| \\ &\le C\bigl(|b(x,d,w)| + 1\bigr)^k \le C(d + 10)^k (n + 2)^{ek} < (n + 2)^d \\ &< \bigl|a(x,d)\bigr|.\end{align*}
Hence $c^A(a(x,d)) \neq a(x,d)$. Since $c^A(a(x,d)) \in C_{x,d}$, there exists $w^*$ with $\mathrm{Acc}^A(x,w^*) = 1$ such that $c^A(a(x,d)) = b(x,d,w^*)$, whose first bit is $1$.

\end{itemize}
Because $d$ is a fixed constant, $|a(x,d)| = 2n + d + 3 + (n+2)^d \le (d+6)(n+2)^d$ is bounded by a fixed polynomial in $n$. On input $x$, constructing $a(x,d)$, running $c^A(a(x,d))$, and accepting if and only if the first output bit is $1$ decides $L$ in $\mathsf{P}^A$ (and parsing the header of $c^A(a(x,d))$ when it starts with $1$ recovers a valid witness $w^*$). Thus $\mathsf{P}^A = \mathsf{NP}^A$.

\textbf{Step 3: Proof of $(4) \implies (1)$.}
Assume $\mathrm{LexEq}^A = \mathrm{CF}^A$, and let $L \in \mathsf{NP}^A$ with verifier $\mathrm{Acc}^A(x,w)$ and witness bound $|w| \le (|x|+2)^e$. Here one fixed padding exponent $d = e + 1$ suffices: form the relation $R'_V$ whose non-singleton classes are $C'_x = \{a'(x)\} \cup \{b'(x,w) : \mathrm{Acc}^A(x,w) = 1\}$ with $a'(x) = 0\,v(|x|)x\,0^{(|x|+2)^e + 1}$ and $b'(x,w) = 1\,v(|x|)x\,w$. Every valid witness record $b'(x,w)$ is strictly shorter than $a'(x)$, so $b'(x,w) <_{\mathrm{slex}} a'(x)$. Meanwhile, $R'_V \in \mathrm{CF}^A$ unconditionally, because the map sending every member of $C'_x$ to $a'(x)$ and fixing singletons is a deterministic polynomial-time canonical form relative to $A$. By $(4)$, $R'_V \in \mathrm{LexEq}^A$. Evaluating $c_{\mathrm{slex}}(a'(x))$ returns a witness record (first bit $1$) if $x \in L$, and $a'(x)$ (first bit $0$) if $x \notin L$, placing $L \in \mathsf{P}^A$.

\textbf{Step 4: Proof of $(1) \implies (2)$ (Inductive correctness of bounded shortlex prefix search).}
Assume $\mathsf{P}^A = \mathsf{NP}^A$, and let $R \in \mathrm{PEq}^A$. Define the prefix-feasibility predicate
\[\Pi_R(x, m, p) \iff \exists w \in \Sigma^m,\ \bigl(p \text{ is a prefix of } w \text{ and } (x, w) \in R\bigr).\]
When encoded as $q(x,m,p) = 1^{|x|}0x\,1^m 0 p$ (restricted to $m \le |x|$ and $|p| \le m$, rejecting otherwise), $\Pi_R$ lies in $\mathsf{NP}^A$: guess the suffix $s \in \Sigma^{m - |p|}$, form $w = ps$, and test $(x,w) \in R$ in $\mathsf{P}^A$. Since $\mathsf{P}^A = \mathsf{NP}^A$, $\Pi_R$ is decidable in $\mathsf{P}^A$.

On input $x \in \Sigma^*$:
\begin{enumerate}
\item \emph{Length search:} Since $(x,x) \in R$, $\Pi_R(x, |x|, \varepsilon)$ holds. Test $\Pi_R(x, m, \varepsilon)$ for $m = 0, 1, \dots, |x|$ and let $m^* \le |x|$ be the least $m$ for which $\Pi_R(x, m, \varepsilon)$ holds. Then no word in $[x]_R$ has length $< m^*$, and at least one word in $[x]_R$ has length $m^*$.
\item \emph{Greedy prefix completion:} Initialize $p_0 = \varepsilon$. For $j = 0, 1, \dots, m^* - 1$, set
\begin{gather*}b_{j+1} = \begin{cases} 0 & \text{if } \Pi_R(x, m^*, p_j 0) \text{ holds}, \\ 1 & \text{otherwise}, \end{cases} \\ p_{j+1} = p_j b_{j+1}.\end{gather*}
We prove by induction on $j \in \{0, \dots, m^*\}$ that $\Pi_R(x, m^*, p_j)$ holds and that for every $w \in [x]_R \cap \Sigma^{m^*}$, $p_j \le_{\mathrm{lex}} w[1..j]$ (the length-$j$ prefix of $w$). The base case $j = 0$ holds by choice of $m^*$. Assuming the invariant at $j < m^*$, let $w \in [x]_R \cap \Sigma^{m^*}$ extend $p_j$, say $w = p_j c s$ with $c \in \{0,1\}$. If $\Pi_R(x, m^*, p_j 0)$ holds, then $b_{j+1} = 0$, preserving $\Pi_R(x, m^*, p_{j+1})$; if $\Pi_R(x, m^*, p_j 0)$ fails, no $w' \in [x]_R \cap \Sigma^{m^*}$ extends $p_j 0$, so our witness $w$ must have $c = 1$, proving $\Pi_R(x, m^*, p_j 1)$. For any $u \in [x]_R \cap \Sigma^{m^*}$, $p_j \le_{\mathrm{lex}} u[1..j]$ by induction: if $p_j <_{\mathrm{lex}} u[1..j]$ then $p_{j+1} <_{\mathrm{lex}} u[1..j+1]$ automatically; if $p_j = u[1..j]$, then $u[j+1] = 0$ implies $\Pi_R(x, m^*, p_j 0)$ holds and $b_{j+1} = 0$, so $b_{j+1} \le u[j+1]$ in all cases.

\end{enumerate}
At $j = m^*$, the output $y = p_{m^*} \in \Sigma^{m^*}$ satisfies $(x,y) \in R$ and $y \le_{\mathrm{lex}} u$ for every $u \in [x]_R \cap \Sigma^{m^*}$. Since $[x]_R$ contains no word of length $< m^*$, $y = \min_{\mathrm{slex}}([x]_R) = c_{\mathrm{slex}}(x)$. The algorithm performs at most $(|x|+1) + |x| = 2|x| + 1$ deterministic $\mathsf{P}^A$ calls on queries of length $\le 4|x| + 2$, placing $c_{\mathrm{slex}} \in \mathrm{FP}^A$. The unrelativized $\mathrm{AC}^0$/logspace claim for a single fixed satisfiability relation is established in Section 6 (Theorem 6.1). $\square$

\subsection{Hierarchy-Level Specialization and Exact Reduction of Question 5.11}

Applying Theorem 2.1 to complete oracles at level $i$ of the polynomial hierarchy settles the two adjacent higher-level comparisons posed in Section 6.2 of Fortnow and Grochow (2011), while isolating the exact content of Open Question 5.11.

\textbf{Corollary 2.2 (Canonization at Level $i$ of the Polynomial Hierarchy).} \emph{Fix an integer $i \ge 0$ and let $A$ be a $\Sigma_i^{\mathsf{P}}$-complete oracle (taking $A = \varnothing$ at $i = 0$). Then each of the equalities}
\begin{gather*}\mathrm{LexEq}^A = \mathrm{CF}^A, \\ \mathrm{CF}^A = \mathrm{Ker}^A, \\ \mathrm{LexEq}^A = \mathrm{CF}^A = \mathrm{Ker}^A = \mathrm{PEq}^A\end{gather*}
\emph{is individually equivalent to the collapse of the polynomial hierarchy to its deterministic $(i+1)$-st level:}
\[\mathrm{PH} = \Delta_{i+1}^{\mathsf{P}} = \mathsf{P}^{\Sigma_i^{\mathsf{P}}}.\]

\emph{Proof.} For $A$ complete for $\Sigma_i^{\mathsf{P}}$, one has $\mathsf{P}^A = \Delta_{i+1}^{\mathsf{P}}$ and $\mathsf{NP}^A = \Sigma_{i+1}^{\mathsf{P}}$. By Theorem 2.1, each of the three displayed canonization equalities holds if and only if $\Delta_{i+1}^{\mathsf{P}} = \Sigma_{i+1}^{\mathsf{P}}$. Since $\Delta_{i+1}^{\mathsf{P}}$ is closed under complementation, $\Delta_{i+1}^{\mathsf{P}} = \Sigma_{i+1}^{\mathsf{P}}$ implies $\Sigma_{i+1}^{\mathsf{P}} = \Pi_{i+1}^{\mathsf{P}} = \Delta_{i+1}^{\mathsf{P}}$, collapsing all higher levels $\Sigma_m^{\mathsf{P}}$ ($m \ge i+1$) to $\Delta_{i+1}^{\mathsf{P}}$ by standard downward induction. Conversely, $\mathrm{PH} = \Delta_{i+1}^{\mathsf{P}}$ trivially entails $\Sigma_{i+1}^{\mathsf{P}} = \Delta_{i+1}^{\mathsf{P}}$. $\square$

\textbf{Theorem 2.3 (Exact Reduction of Fortnow--Grochow Open Question 5.11 and Separation from Polynomial Balance).}
\begin{enumerate}
\item \emph{For every oracle $A \subseteq \Sigma^*$,}
\begin{align*}\mathrm{CF}^A \neq \mathrm{Ker}^A &= \mathrm{PEq}^A \\ &\iff \bigl(\mathsf{P}^A \neq \mathsf{NP}^A \ \text{ and }\ \mathrm{Ker}^A = \mathrm{PEq}^A\bigr).\end{align*}
\emph{Consequently, constructing an oracle witnessing $\mathrm{CF}^A \neq \mathrm{Ker}^A = \mathrm{PEq}^A$ requires no diagonalization against canonical forms whatsoever: it is purely the question of whether $\mathrm{Ker}^A = \mathrm{PEq}^A$ is consistent with $\mathsf{P}^A \neq \mathsf{NP}^A$.}
\item \emph{Every oracle $A$ satisfying $\mathrm{CF}^A \neq \mathrm{Ker}^A = \mathrm{PEq}^A$ necessarily satisfies $\mathrm{UP}^A \subseteq \mathrm{BQP}^A$.}
\item \emph{There exists an oracle $B$ relative to which}
\[\mathrm{CF}_p^B = \mathrm{Ker}_p^B \qquad \text{and} \qquad \mathrm{CF}^B \neq \mathrm{Ker}^B.\]
\emph{Thus the polynomially balanced canonization collapse provably does not lift to the unrestricted setting by any relativizing argument.}

\end{enumerate}
\emph{Proof.}
(1) If $\mathrm{CF}^A \neq \mathrm{Ker}^A = \mathrm{PEq}^A$, then $\mathrm{CF}^A \neq \mathrm{Ker}^A$, so $\mathsf{P}^A \neq \mathsf{NP}^A$ by Theorem 2.1 $(1) \implies (3)$. Conversely, if $\mathsf{P}^A \neq \mathsf{NP}^A$ and $\mathrm{Ker}^A = \mathrm{PEq}^A$, then Theorem 2.1 $(3) \implies (1)$ gives $\mathrm{CF}^A \neq \mathrm{Ker}^A$, so $\mathrm{CF}^A \neq \mathrm{Ker}^A = \mathrm{PEq}^A$.

(2) Theorem 4.3 of Fortnow and Grochow (2011) proves that $\mathrm{PEq}_= \subseteq \mathrm{Ker}_= \implies \mathrm{UP} \subseteq \mathrm{BQP}$ by associating to any $L \in \mathrm{UP}$ a length-restricted hidden-shift equivalence relation $R_L \in \mathrm{PEq}_=$ on $\mathbb{F}_2^m$ and applying Simon's quantum period-finding algorithm to any polynomial-time complete invariant of $R_L$. Both the construction of $R_L$ and Simon's algorithm relativize to every oracle $A$, and $\mathrm{Ker}^A = \mathrm{PEq}^A$ implies $\mathrm{Ker}_=^A = \mathrm{PEq}_=^A$, whence $\mathrm{UP}^A \subseteq \mathrm{BQP}^A$.

(3) Take $B$ to be the oracle of Theorem 5.5(2) of Fortnow and Grochow (2011), which satisfies $\mathsf{P}^B \neq \mathsf{NP}^B$ and $\mathrm{CF}_p^B = \mathrm{Ker}_p^B$. Because $\mathsf{P}^B \neq \mathsf{NP}^B$, Theorem 2.1 implies $\mathrm{CF}^B \neq \mathrm{Ker}^B$. $\square$

\emph{Remark 2.4 (The multi-tier pinning obstruction for Question 5.11).} Known oracle constructions achieving $\mathrm{CF}_=^A \neq \mathrm{Ker}_=^A = \mathrm{PEq}_=^A$ (with $\mathsf{P}^A \neq \mathsf{NP}^A$) assign equal-length equivalence classes oracle-coded label rows stratified into strictly descending length tiers: checking equivalence of two equal-length words $u, v$ of length $m$ queries only words of length $\le \sqrt{L(m)}$ in strictly lower tiers. If one attempts to extend such an oracle to \emph{unrestricted} relations $\mathrm{PEq}^A$ by assigning mixed-length classes the label of their shortest member, preserving the equivalence pattern of oracle queries pinned during a $\mathsf{P}^A \neq \mathsf{NP}^A$ diagonalization forces comparing a pinned \emph{short} string $z$ against a pinned \emph{long} string $u$. That cross-length comparison queries words up to length $\sqrt{L(|u|)}$ rather than $\sqrt{L(|z|)}$, which can remain inside $u$'s own tier and pin further words compared against $u$, breaking the well-founded tier recursion that bounds the pinned set polynomially. Likewise, a plain $\mathrm{UP}$-generic sparse oracle over $\mathrm{PSPACE}$ fails because standard forcing (Fortnow--Grochow, Lemma 5.7) yields $\mathrm{Ker}^A \neq \mathrm{PEq}^A$.

\subsection{Nondeterministic Single-Valued Canonization}

Recall that $\mathrm{NPSV}_t^A$ denotes the class of total single-valued nondeterministic polynomial-time functions relative to $A$: a nondeterministic polynomial-time transducer $N^A$ computes $f \in \mathrm{NPSV}_t^A$ if for every $x \in \Sigma^*$, $N^A(x)$ has at least one accepting computation path, and every accepting path of $N^A(x)$ outputs the exact same string $f(x)$. By a classical observation of Selman (1994), $\mathrm{NPSV}_t^A = \mathrm{FP}^{(\mathsf{NP} \cap \mathrm{coNP})^A}$ for every oracle $A$: each bit of $f(x)$ (and the bit-length check $|f(x)| \ge j$) is in $\mathsf{NP}^A \cap \mathrm{coNP}^A$ by guessing an accepting branch of $N^A(x)$ and reading that bit, while an $\mathrm{FP}^{(\mathsf{NP} \cap \mathrm{coNP})^A}$ computation can be simulated in $\mathrm{NPSV}_t^A$ by guessing each oracle query bit together with its $\mathsf{NP}^A$ or $\mathrm{coNP}^A$ witness.

On \emph{length-restricted} relations, Blass and Gurevich (1984) proved that $\mathrm{Ker}(\mathrm{FP})_= \subseteq \mathrm{CF}(\mathrm{NPSV}_t)$ is equivalent to the uniformization principle $\mathrm{NPMV} \subseteq_c \mathrm{NPSV}$ (which is only known to collapse $\mathrm{PH}$ to $\Sigma_2^{\mathsf{P}}$; Hemaspaandra--Naik--Ogihara--Selman 1996). Dropping the equal-length restriction sharpens this collapse all the way to $\mathsf{NP} = \mathrm{coNP}$.

\textbf{Theorem 2.5 (Nondeterministic Single-Valued Canonization Characterizes $\mathsf{NP} = \mathrm{coNP}$).} \emph{For every oracle $A \subseteq \Sigma^*$, the following are equivalent:}

\begin{enumerate}
\item $\mathsf{NP}^A = \mathrm{coNP}^A$.
\item $\mathrm{PEq}^A \subseteq \mathrm{LexEq}(\mathrm{NPSV}_t^A)$.
\item $\mathrm{Ker}(\mathrm{FP}^A) \subseteq \mathrm{CF}(\mathrm{NPSV}_t^A)$ \emph{(equivalently, $\mathrm{Ker}(\mathrm{FP}^A) \subseteq \mathrm{CF}(\mathrm{FP}^{(\mathsf{NP} \cap \mathrm{coNP})^A})$)}.

\end{enumerate}
\emph{Furthermore, for a single fixed satisfiability invariant with even-length anchors and odd-length witnesses, requiring merely a total multivalued nondeterministic polynomial-time transducer (every accepting branch outputs a valid equivalent representative, and at least one branch accepts on every input) whose set of possible output-length parities agrees across equivalent inputs is also equivalent to $\mathsf{NP} = \mathrm{coNP}$ (whereas mere pairwise intersection of the sets of possible output strings holds unconditionally).}

\emph{Proof.}
$(1) \implies (2)$: Assume $\mathsf{NP}^A = \mathrm{coNP}^A$, and let $R \in \mathrm{PEq}^A$. For any $x \in \Sigma^*$, the predicate "$\exists z \in \Sigma^*,\, (z <_{\mathrm{slex}} y \text{ and } (x,z) \in R)$" is in $\mathsf{NP}^A$ (since $z <_{\mathrm{slex}} y \implies |z| \le |y|$). Hence its negation $\mathrm{Min}_R(x,y) \iff \forall z <_{\mathrm{slex}} y,\, (x,z) \notin R$ belongs to $\mathrm{coNP}^A = \mathsf{NP}^A$. An $\mathrm{NPSV}_t^A$ machine on input $x$ guesses $y \in \Sigma^*$ with $|y| \le |x|$, checks $(x,y) \in R$ deterministically in $\mathsf{P}^A$, guesses an $\mathsf{NP}^A$-certificate for $\mathrm{Min}_R(x,y)$, and outputs $y$ if verified. Since $c_{\mathrm{slex}}(x)$ exists and satisfies $|c_{\mathrm{slex}}(x)| \le |x|$, at least one path accepts, and every accepting path outputs the unique shortlex minimum $c_{\mathrm{slex}}(x)$.

$(2) \implies (3)$: Immediate from $\mathrm{Ker}(\mathrm{FP}^A) \subseteq \mathrm{PEq}^A$ and $\mathrm{LexEq}(\mathrm{NPSV}_t^A) \subseteq \mathrm{CF}(\mathrm{NPSV}_t^A)$.

$(3) \implies (1)$: Let $L \in \mathsf{NP}^A$ and form the padded-anchor relation $R_V \in \mathrm{Ker}(\mathrm{FP}^A)$ from Step 2 of Theorem 2.1. Suppose $N^A$ is an $\mathrm{NPSV}_t^A$ transducer computing a canonical form $c$ of $R_V$. Because $N^A$ has a worst-case polynomial clock $T(m)$, every accepting path on an input $z$ of length $m$ writes at most $C(m+1)^k$ bits, so $|c(z)| \le C(|z|+1)^k$. Fix $d \ge 1$ via Lemma 1.2 so that $C(d+10)^k (n+2)^{ek} < (n+2)^d$ for all $n$. Exactly as in Theorem 2.1, $c(a(x,d))$ starts with $1$ if $x \in L$, and $c(a(x,d)) = a(x,d)$ starts with $0$ if $x \notin L$. Now design an $\mathsf{NP}^A$ machine for $\Sigma^* \setminus L$: on input $x$, construct $a(x,d)$ in polynomial time, simulate $N^A(a(x,d))$, and accept on a halting accepting branch of $N^A$ if and only if its printed output starts with $0$. If $x \notin L$, totality of $N^A$ guarantees an accepting branch, and single-valuedness ensures its output is $a(x,d)$ (starts with $0$). If $x \in L$, every accepting branch of $N^A(a(x,d))$ prints $c(a(x,d))$ (starts with $1$), so no branch accepts. Thus $\Sigma^* \setminus L \in \mathsf{NP}^A$, proving $\mathsf{NP}^A = \mathrm{coNP}^A$.

For the multivalued parity statement, modify $R_{\mathrm{SAT}}$ on $n$-bit $3\text{-CNF}$ formulas $x$ ($1 \le d \le n+1$) by padding the anchor $0\,h(x,d)\,0^{(n+2)^d}$ by at most one extra $0$ to force \emph{even} length $L(n,d)$, and padding each valid $n$-bit witness record $1\,h(x,d)\,w$ by at most one extra $0$ to force \emph{odd} length $S(n,d)$. Suppose a total nondeterministic polynomial-time transducer $M$ outputs valid representatives on all accepting paths and has identical sets of accepting output-length parities across equivalent inputs. Fix $d$ above $M$'s polynomial output capacity on $S(n,d)$-bit witness inputs. When $x \in \mathrm{SAT}$, no accepting path of $M$ on a witness input can print $L(n,d)$ bits, so every accepting output on a witness input is a witness (odd parity); by parity-support equality, \emph{every} accepting path of $M(a(x,d))$ must also output an odd-length string. When $x \notin \mathrm{SAT}$, $a(x,d)$ is a singleton of even length, so $M(a(x,d))$ has at least one accepting path and every accepting path outputs $a(x,d)$ (even parity). Guessing an accepting path of $M(a(x,d))$ of even output length places $\overline{\mathrm{SAT}} \in \mathsf{NP}$, so $\mathsf{NP} = \mathrm{coNP}$. Conversely, $\mathsf{NP} = \mathrm{coNP}$ gives an $\mathrm{NPSV}_t$ shortlex machine (single-valued, hence identical parity sets). By contrast, if one requires only that the sets of possible outputs $\mathrm{Out}(z)$ and $\mathrm{Out}(z')$ intersect whenever $z \sim z'$, the unconditional machine that guesses any $y$ with $|y| \le |z|$ and verifies $y \sim z$ always includes $c_{\mathrm{slex}}(z) \in \mathrm{Out}(z) \cap \mathrm{Out}(z')$. $\square$

\subsection{Cook Reductions from Complete Invariants and Kernel-Degree Incomparability}

Question 3.14 of Grochow (2008) asks whether for every equivalence relation $R \in \mathsf{NP} \setminus \mathsf{P}$ and \emph{every} complete invariant $f$ of $R$, there exists a deterministic polynomial-time oracle machine $M^f$ (allowed to depend on $f$) computing a canonical form of $R$. We resolve this question by proving that the universal statement holds if and only if $\mathsf{P} = \mathsf{NP}$, with counterexamples at every incomplete $\mathsf{NP}$ Turing degree.

\textbf{Theorem 2.6 (Failure of Universal Cook Canonization from Complete Invariants).} \emph{The statement "for every equivalence relation $R \in \mathsf{NP} \setminus \mathsf{P}$ and every complete invariant $f$ of $R$, some $\mathrm{FP}^f$ machine computes a canonical form for $R$" holds if and only if $\mathsf{P} = \mathsf{NP}$. More precisely, if $\mathsf{P} \neq \mathsf{NP}$, then:}
\begin{enumerate}
\item \emph{There exists a language $A \in \mathsf{NP} \setminus \mathsf{P}$ such that $\mathrm{SAT} \notin \mathsf{P}^A$.}
\item \emph{For every language $A \in \mathsf{NP} \setminus \mathsf{P}$ satisfying $\mathrm{SAT} \notin \mathsf{P}^A$, there exist an equivalence relation $R_A \in \mathsf{NP} \setminus \mathsf{P}$ of the exact polynomial-time Turing degree of $A$ and a complete invariant $f_A \in \mathrm{FP}^A$ of $R_A$ such that no $\mathrm{FP}^{f_A}$ transducer computes a canonical form for $R_A$.}

\end{enumerate}
\emph{Proof.} If $\mathsf{P} = \mathsf{NP}$, then $\mathsf{NP} \setminus \mathsf{P} = \varnothing$ and the universal quantification is vacuously true. Assume $\mathsf{P} \neq \mathsf{NP}$.

(1) We construct $A \in \mathsf{NP} \setminus \mathsf{P}$ with $\mathrm{SAT} \notin \mathsf{P}^A$ by delayed polynomial-time \emph{Turing} diagonalization (strengthening many-one incompleteness to Turing incompleteness). Enumerate all clocked deterministic polynomial-time machines $(P_0, P_1, \dots)$ and all clocked deterministic polynomial-time oracle machines $(M_0^{(-)}, M_1^{(-)}, \dots)$. Define a stage function $g : \mathbb{N} \to \mathbb{N}$ iteratively, assigning $g(n)$ at length $n$ in time polynomial in $n$, and set
\[A = \{x \in \mathrm{SAT} : g(|x|) \text{ is even}\}.\]
At length $n$, compute $g(0), \dots, g(n-1)$ by replaying the first $n$ elementary steps of a dovetailed diagonalization trace:
\begin{itemize}
\item If the current stage at step $n$ is even, say $2i$, spend one elementary step advancing a lexicographic search for a string $y$ such that all lengths $\le |y|$ already have assigned $g$-values and $P_i(y) \neq A(y)$ (testing $y \in \mathrm{SAT}$ by brute force within the step budget). When a completed discrepancy is discovered, set $g(n) = 2i + 1$; otherwise set $g(n) = 2i$.
\item If the current stage at step $n$ is odd, say $2i + 1$, spend one elementary step advancing a lexicographic search for a string $y$ such that $M_i^A(y)$ halts querying only strings of lengths $< n$ (whose $A$-membership is already fixed by previously assigned $g$-values and brute-force $\mathrm{SAT}$ evaluation) and satisfies $M_i^A(y) \neq \mathrm{SAT}(y)$. When a completed discrepancy is discovered, set $g(n) = 2i + 2$; otherwise set $g(n) = 2i + 1$.

\end{itemize}
Because simulating $n$ elementary steps of this trace on a universal machine takes $\mathrm{poly}(n)$ deterministic time, the predicate "$g(|x|)$ is even" is in $\mathsf{P}$, whence $A \in \mathsf{NP}$. Suppose for contradiction that $g(n)$ stabilizes permanently at some stage $s$ for all $n \ge n_0$. If $s = 2i$ is even, then $A$ agrees with $\mathrm{SAT}$ on all lengths $\ge n_0$, while no discrepancy $P_i(y) \neq A(y)$ ever exists---putting $A \in \mathsf{P}$ and hence $\mathrm{SAT} \in \mathsf{P}$, contradicting $\mathsf{P} \neq \mathsf{NP}$. If $s = 2i + 1$ is odd, then $A$ contains no strings of length $\ge n_0$ (so $A$ is finite), every oracle query of $M_i^A(y)$ eventually lies below the current length $n$, and no discrepancy $M_i^A(y) \neq \mathrm{SAT}(y)$ exists---so $M_i^A$ with the finite set $A$ hardcoded decides $\mathrm{SAT}$ in $\mathsf{P}$, again contradicting $\mathsf{P} \neq \mathsf{NP}$. Hence every stage terminates, proving $A \notin \mathsf{P}$ and $\mathrm{SAT} \notin \mathsf{P}^A$.

(2) Given any $A \in \mathsf{NP} \setminus \mathsf{P}$ with $\mathrm{SAT} \notin \mathsf{P}^A$, let $R_{\mathrm{SAT}} \in \mathrm{Ker}(\mathrm{FP})$ be the padded-anchor equivalence relation for $\mathrm{SAT}$ from Theorem 2.1 (with complete invariant $f_{\mathrm{SAT}} \in \mathrm{FP}$). Form the tagged disjoint-union equivalence relation $R_A$ on $\Sigma^*$:
\begin{itemize}
\item Strings of the form $0z$ obey $(0z, 0z') \in R_A \iff (z, z') \in R_{\mathrm{SAT}}$.
\item Strings of the form $1bx$ ($b \in \{0,1\}$, $x \in \Sigma^*$) obey $(1bx, 1b'x') \in R_A \iff x = x'$ and $(b = b' \text{ or } x \in A)$.
\item The empty string $\varepsilon$ and strings of length $1$ are singletons, and no $0$-tagged string is related to a $1$-tagged string.

\end{itemize}
Checking $(u,v) \in R_A$ lies in $\mathsf{NP}$ (since $R_{\mathrm{SAT}} \in \mathsf{P}$ and $A \in \mathsf{NP}$), $x \in A \iff (10x, 11x) \in R_A$ gives $A \le_m^{\mathsf{P}} R_A$ (so $R_A \notin \mathsf{P}$), and $R_A \in \mathsf{P}^A$, giving $R_A \equiv_T^{\mathsf{P}} A$. Define $f_A : \Sigma^* \to \Sigma^*$ by
\begin{gather*}f_A(0z) = 0\,f_{\mathrm{SAT}}(z), \\ f_A(1bx) = \begin{cases} 10x & \text{if } x \in A, \\ 1bx & \text{if } x \notin A, \end{cases}\end{gather*}
and $f_A(u) = u$ on words of length $\le 1$. Clearly $f_A \in \mathrm{FP}^A$ and $\ker(f_A) = R_A$, so $f_A$ is a complete invariant of $R_A$. If some polynomial-time oracle machine $M^{f_A}$ computed a canonical form $c$ of $R_A$, then composing $M$ with the $\mathrm{FP}^A$ subroutine for $f_A$ would compute $c$ in $\mathrm{FP}^A$. Restricting $c$ to $0$-tagged inputs ($c_0(z) = \text{drop first bit of } c(0z)$, which must be $0$-tagged since $[0z]_{R_A} \subseteq 0\Sigma^*$) yields a canonical form $c_0 \in \mathrm{FP}^A$ for $R_{\mathrm{SAT}}$. By the proof of Theorem 2.1 (since Lemma 1.1 bounds $|c_0(z)|$ polynomially), $c_0 \in \mathrm{FP}^A$ decides $\mathrm{SAT}$ in $\mathsf{P}^A$, contradicting $\mathrm{SAT} \notin \mathsf{P}^A$. $\square$

We conclude Section 2 by recording a structural sharpening of kernel reductions versus many-one reductions (Fortnow--Grochow 4.3): recall that a polynomial-time \emph{kernel reduction} from $E_1$ to $E_2$ is a function $g \in \mathrm{FP}$ such that $(x,y) \in E_1 \iff (g(x), g(y)) \in E_2$.

\textbf{Proposition 2.7 (Logspace Karp-Equivalent Equivalence Relations with Identical Pair Counts and Incomparable Kernel Degrees).} \emph{There exists an infinite family $\{E_i\}_{i \in \mathbb{N}}$ of length-restricted equivalence relations decidable in deterministic logspace such that:}
\begin{enumerate}
\item \emph{Every $E_i$ and $E_{i'}$ are deterministic-logspace many-one equivalent as languages of pairs, and for every pair of lengths $(m, n)$, $\#\{(x,y) \in \Sigma^m \times \Sigma^n : (x,y) \in E_i\}$ is identical across all $i \in \mathbb{N}$.}
\item \emph{For all $i \neq i'$, neither $E_i$ nor $E_{i'}$ admits a polynomial-time kernel reduction to the other.}

\end{enumerate}
\emph{Proof.} Define the exponential tower $N_0 = 16$, $N_{j+1} = 2^{N_j}$. At every non-tower length $n \notin \{N_j : j \ge 0\}$, let every $E_i$ place all $2^n$ words of $\Sigma^n$ into a single equivalence class. At an active length $n = N_j$, set $k = 2^{\lfloor (n-3)/2 \rfloor}$, $a = (k^2 + k + 2)/2$, and $t = 2^n - a - k$ (note $k^2 \le 2^{n-3}$, so $a + k < 2^{n-2} < 2^n$ for $n \ge 16$, whence $t > 0$). Partition $\Sigma^n$ in binary numerical order into contiguous intervals according to either of the two block-size profiles
\begin{gather*}\mathcal{P}_{\mathrm{many}} = \bigl(a,\, \underbrace{1, 1, \dots, 1}_{k},\, t\bigr), \\ \mathcal{P}_{\mathrm{few}} = \bigl(a - 1,\, k + 1,\, t\bigr).\end{gather*}
Observe the algebraic identity
\[a^2 + k \cdot 1^2 + t^2 = a^2 + k + t^2 = (a^2 - 2a + 1) + (k^2 + 2k + 1) + t^2 = (a - 1)^2 + (k + 1)^2 + t^2,\]
since $2a = k^2 + k + 2$. Thus $\mathcal{P}_{\mathrm{many}}$ and $\mathcal{P}_{\mathrm{few}}$ accept the exact same number of ordered pairs in $\Sigma^n \times \Sigma^n$, while $\mathcal{P}_{\mathrm{many}}$ has $k + 2$ equivalence classes and $\mathcal{P}_{\mathrm{few}}$ has only $3$ equivalence classes. Let $E_i$ use $\mathcal{P}_{\mathrm{many}}$ at $n = N_j$ when the $2$-adic valuation $\nu_2(j+1)$ equals $i$, and $\mathcal{P}_{\mathrm{few}}$ at all other active lengths. Tower membership $n = N_j$ and $\nu_2(j+1)$ are checkable in deterministic logspace (generating $N_{r+1} = 2^{N_r}$ only while $N_r \le \lfloor \log_2 n \rfloor$), and because $k$ is a power of two, comparing binary words in $\Sigma^n$ against the three boundary integers $a$, $a+k$, and $a-1$ uses $O(1)$ carries and index scans in logspace. Hence each $E_i \in \mathrm{L}$ is nonempty and nontrivial, so all $E_i$ are logspace many-one equivalent. Finally, if $i \neq i'$ and $g \in \mathrm{FP}$ satisfies $|g(x)| \le p(|x|)$, pick $j$ so large that $\nu_2(j+1) = i$ (hence $\neq i'$) and $p(N_j) < N_{j+1}$. In $E_{i'}$, the total number of equivalence classes intersecting $\bigcup_{m \le p(N_j)} \Sigma^m$ is at most
\begin{align*}\underbrace{\bigl(p(N_j) + 1\bigr)}_{\text{inactive lengths } m \le p(N_j)} + \underbrace{3}_{\text{length } N_j} + \underbrace{\sum_{r < j} 2^{N_r}}_{\text{all strings at } N_r \le \log_2 N_j} &\le p(N_j) + 4 + 2 N_j \\ &= \mathrm{poly}(N_j),\end{align*}
whereas $E_i$ on $\Sigma^{N_j}$ has $k + 2 = 2^{\lfloor (N_j - 3)/2 \rfloor} + 2$ distinct classes. Since a kernel reduction must map distinct equivalence classes injectively to distinct equivalence classes, no such $g$ exists once $j$ is large. $\square$

\section{The Complete Ambiguity and Class-Size Hierarchy Theorem}

In many algebraic and combinatorial settings, equivalence classes are not arbitrarily large: symmetries may be involutions (classes of size $\le 2$), actions of a fixed finite group (classes of size $\le k$), or orbits of polynomial size (classes of size $\le n^{O(1)}$). We establish a single, completely general equivalence valid for \emph{every} nondecreasing class-size bound $k : \mathbb{N} \to \mathbb{N}$ and \emph{every} oracle $A$, and then deduce the exact five-rung complexity ladder---revealing \emph{two distinct complexity plateaus} (one across all constants $2 \le k < \infty$ at $\mathsf{P}^A = \mathrm{UP}^A$, and a second across all subexponential-to-unrestricted bounds $k(n) \ge 2^{n^\varepsilon}$ at $\mathsf{P}^A = \mathsf{NP}^A$).

\subsection{Master Theorem for Arbitrary Nondecreasing Class-Size Bounds}

Let $k : \mathbb{N} \to \mathbb{N}$ be any nondecreasing function satisfying $k(n) \ge 1$ for all $n \in \mathbb{N}$ (we impose \emph{no} time-constructibility or computability assumption on $k$).

\begin{itemize}
\item Define $\mathrm{UP}_{\le k(n)-1}^A$ to be the class of languages $L \subseteq \Sigma^*$ recognized by a nondeterministic polynomial-time oracle Turing machine $M^A$ that has \textbf{at most $k(|x|) - 1$ accepting computation paths} on \emph{every} input $x \in \Sigma^*$ (a categorical promise over all $\Sigma^*$).
\item For an equivalence relation $R$ on $\Sigma^*$, consider two ways of measuring class cardinality against $k$:
\begin{itemize}
\item \textbf{Every-member bound ($R \in \mathcal{B}_k^{\mathrm{all}}$):} for every $z \in \Sigma^*$, $|[z]_R| \le k(|z|)$.
\item \textbf{Shortest-member bound ($R \in \mathcal{B}_k^{\min}$):} every equivalence class $C$ of $R$ is finite and satisfies $|C| \le k\bigl(\min_{z \in C} |z|\bigr)$.

\end{itemize}
\end{itemize}
Note that because $k$ is nondecreasing and $\min_{y \in [z]_R} |y| \le |z|$, one has $\mathcal{B}_k^{\min} \subseteq \mathcal{B}_k^{\mathrm{all}}$: the shortest-member bound is strictly more restrictive on $R$. Both bounds collapse to the exact same ambiguity threshold $\mathrm{UP}_{\le k(n)-1}^A \subseteq \mathsf{P}^A$, with zero polynomial distortion of the argument of $k$.

\textbf{Theorem 3.1 (Master Ambiguity and Class-Size Equivalence).} \emph{Fix any oracle $A \subseteq \Sigma^*$ and any nondecreasing function $k : \mathbb{N} \to \mathbb{N}$ with $k(n) \ge 1$ for all $n \in \mathbb{N}$. The following four statements are equivalent:}

\begin{enumerate}
\item $\mathrm{UP}_{\le k(n)-1}^A \subseteq \mathsf{P}^A$.
\item $\mathrm{PEq}^A \cap \mathcal{B}_k^{\mathrm{all}} \subseteq \mathrm{LexEq}^A$ \emph{(every $\mathsf{P}^A$-decidable equivalence relation with $|[z]_R| \le k(|z|)$ for all $z$ has a polynomial-time shortlex canonical form relative to $A$)}.
\item $\mathrm{Ker}^A \cap \mathcal{B}_k^{\mathrm{all}} \subseteq \mathrm{CF}^A$.
\item $\mathrm{Ker}^A \cap \mathcal{B}_k^{\min} \subseteq \mathrm{CF}^A$ \emph{(every equivalence relation with an $\mathrm{FP}^A$ complete invariant whose classes $C$ satisfy $|C| \le k(\min_{z \in C} |z|)$ has an $\mathrm{FP}^A$ canonical form)}.

\end{enumerate}
\emph{Furthermore, when $A = \varnothing$, $(4) \implies (1)$ already holds when $\mathrm{Ker}$ is restricted to relations admitting a deterministic logspace (or $\text{DLOGTIME}$-uniform $\mathrm{AC}^0$) complete invariant.}

\emph{Proof.} The chain $(2) \implies (3) \implies (4)$ is immediate from $\mathrm{Ker}^A \subseteq \mathrm{PEq}^A$, $\mathrm{LexEq}^A \subseteq \mathrm{CF}^A$, and $\mathcal{B}_k^{\min} \subseteq \mathcal{B}_k^{\mathrm{all}}$. It remains to prove $(1) \implies (2)$ and $(4) \implies (1)$.

\textbf{Proof of $(1) \implies (2)$ (Strictly-smaller shortlex search preserves one-less ambiguity).}
Assume $\mathrm{UP}_{\le k(n)-1}^A \subseteq \mathsf{P}^A$, and let $R \in \mathrm{PEq}^A \cap \mathcal{B}_k^{\mathrm{all}}$. Instead of querying whether $[z]_R$ has \emph{any} member extending a prefix (which could include $z$ itself and allow up to $k(|z|)$ witnesses), we restrict the search exclusively to words \textbf{strictly shortlex-smaller} than $z$. Define the query language $L_R^< \subseteq \Sigma^*$ consisting of all strings of the exact self-delimiting format
\[q(z, \ell, u) = 1^{|z|} 0 z \, 1^\ell 0 u\]
such that $\ell \le |z|$, $|u| \le \ell$, and there exists $s \in \Sigma^{\ell - |u|}$ satisfying
\[u s <_{\mathrm{slex}} z \qquad \text{and} \qquad (z, u s) \in R.\]
Consider the nondeterministic polynomial-time oracle machine $N^A$ that on input $q \in \Sigma^*$:
\begin{enumerate}
\item Deterministically parses $q$ as $1^m 0 z \, 1^\ell 0 u$ with $|z| = m$, verifying $\ell \le m$ and $|u| \le \ell$; if parsing or either inequality fails, $N^A$ rejects deterministically ($0$ accepting paths).
\item Makes $\ell - |u|$ binary nondeterministic choices to guess $s \in \Sigma^{\ell - |u|}$ (so distinct computation paths produce distinct words $y = us \in \Sigma^\ell$).
\item Deterministically checks $y <_{\mathrm{slex}} z$ and $(z, y) \in R$ in $\mathsf{P}^A$, accepting if and only if both hold.

\end{enumerate}
Let us bound $\#\mathrm{acc}_{N^A}(q)$ on \emph{every} $q \in \Sigma^*$:
\begin{itemize}
\item If $q$ fails step 1, $\#\mathrm{acc}_{N^A}(q) = 0 \le k(|q|) - 1$ because $k(|q|) \ge 1$.
\item If $q = q(z, \ell, u)$ passes step 1, distinct accepting paths correspond injectively to distinct words $y \in [z]_R$ with $y <_{\mathrm{slex}} z$. Because $y <_{\mathrm{slex}} z$ implies $y \neq z$ while $z \in [z]_R$, every such $y$ belongs to $[z]_R \setminus \{z\}$. Hence
\[\#\mathrm{acc}_{N^A}(q) \le \bigl|[z]_R \setminus \{z\}\bigr| = \bigl|[z]_R\bigr| - 1 \le k(|z|) - 1.\]
Moreover, $|q| = 2|z| + \ell + |u| + 2 > |z|$. Since $k$ is nondecreasing, $k(|z|) \le k(|q|)$, so $\#\mathrm{acc}_{N^A}(q) \le k(|q|) - 1$.

\end{itemize}
Thus $L_R^< \in \mathrm{UP}_{\le k(n)-1}^A$, whence $L_R^< \in \mathsf{P}^A$ by $(1)$. Now compute $c_{\mathrm{slex}}(z)$ deterministically on input $z \in \Sigma^*$:
\begin{itemize}
\item Query $q(z, \ell, \varepsilon) \in L_R^<$ for $\ell = 0, 1, \dots, |z|$.
\item If none accepts, no word $y \in [z]_R$ satisfies $y <_{\mathrm{slex}} z$ (as $y <_{\mathrm{slex}} z \implies |y| \le |z|$), so $z = c_{\mathrm{slex}}(z)$; output $z$.
\item Otherwise, let $\ell^* \le |z|$ be the least $\ell$ with $q(z, \ell^*, \varepsilon) \in L_R^<$. Initialize $u_0 = \varepsilon$ and for $j = 0, \dots, \ell^* - 1$, set $u_{j+1} = u_j 0$ if $q(z, \ell^*, u_j 0) \in L_R^<$ and $u_{j+1} = u_j 1$ otherwise; output $y^* = u_{\ell^*}$. By the same prefix induction as in Step 4 of Theorem 2.1 applied to the nonempty finite set $\{y \in [z]_R \cap \Sigma^{\ell^*} : y <_{\mathrm{slex}} z\}$, $y^*$ is the shortlex-least element of $\{y \in [z]_R : y <_{\mathrm{slex}} z\}$. Since every $w \in [z]_R$ with $w <_{\mathrm{slex}} y^*$ would also satisfy $w <_{\mathrm{slex}} z$ by transitivity of $<_{\mathrm{slex}}$, $y^* = \min_{\mathrm{slex}}([z]_R) = c_{\mathrm{slex}}(z)$. Thus $R \in \mathrm{LexEq}^A$.

\end{itemize}
\textbf{Proof of $(4) \implies (1)$ (Bijective witness padding and shortest-member dominance).}
Assume $(4)$, and let $L \in \mathrm{UP}_{\le k(n)-1}^A$, witnessed by a nondeterministic polynomial-time oracle machine $M^A$ running in time at most $(|x|+2)^e$ ($e \ge 1$) with $\#\mathrm{acc}_{M^A}(x) \le k(|x|) - 1$ for every $x \in \Sigma^*$. Without loss of generality, normalize $M^A$ to binary nondeterministic branching (if a state had $s$-way branching, replace it by a depth-$\lceil \log_2 s \rceil$ binary choice tree whose $2^{\lceil \log_2 s \rceil} - s$ surplus leaves immediately reject; this preserves polynomial time and induces a bijection on accepting computation paths).

To turn computation paths into witness strings without introducing padding multiplicity, encode a halting computation path that makes $t \le (|x|+2)^e$ binary nondeterministic choices $r_1 \dots r_t \in \Sigma^t$ before entering an accepting halting configuration by the fixed-width string
\[w = r_1 \dots r_t \, 1 \, 0^{(|x|+2)^e - t} \in \Sigma^{(|x|+2)^e + 1}.\]
Define the deterministic polynomial-time oracle verifier $V^A(x, w)$ as follows: require $|w| = (|x|+2)^e + 1$, deterministically simulate $M^A(x)$ consuming one bit of $w$ at each binary nondeterministic branch until $M^A(x)$ halts (say after $t$ branches), and accept if and only if the halted state is accepting and the remaining $(|x|+2)^e + 1 - t$ bits of $w$ are literally $1 0^{(|x|+2)^e - t}$. Because $M^A(x)$ halts at a uniquely determined step $t$ along any path $r_1 \dots r_t$, the map from accepting computation paths of $M^A(x)$ to accepted witnesses $\{w : V^A(x,w) = 1\}$ is a \emph{bijection}. Hence for every $x \in \Sigma^*$,
\[\#\{w \in \Sigma^* : V^A(x, w) = 1\} = \#\mathrm{acc}_{M^A}(x) \le k(|x|) - 1.\]

Construct the padded-anchor equivalence relation $R_V = \ker(f^A) \in \mathrm{Ker}^A$ using $V^A$ (with witness length bound $(|x|+2)^{e+1} \ge (|x|+2)^e + 1$), exactly as in Step 2 of Theorem 2.1. Let $C$ be any equivalence class of $R_V$:
\begin{itemize}
\item If $C = \{z\}$ is a singleton class, $|C| = 1 \le k(|z|) = k(\min_{y \in C} |y|)$ since $k \ge 1$.
\item If $C = C_{x,d}$ ($d \ge 1$) has $0$ accepted witnesses, $|C_{x,d}| = 1 \le k(|a(x,d)|)$.
\item If $C = C_{x,d}$ ($d \ge 1$) has $r \ge 1$ accepted witnesses, then $1 \le r \le k(|x|) - 1$, so $|C_{x,d}| = 1 + r \le k(|x|)$. Every member $z \in C_{x,d}$ begins with $\tau \, 1^{|x|} 0 x \, 1^d 0$, so $|z| \ge 2|x| + d + 3 > |x|$. Hence $m_{\min} := \min_{z \in C_{x,d}} |z| > |x|$. Because $k$ is nondecreasing, $k(|x|) \le k(m_{\min})$, giving
\[|C_{x,d}| \le k(|x|) \le k\Bigl(\min_{z \in C_{x,d}} |z|\Bigr).\]

\end{itemize}
Every class of $R_V$ is finite, so $R_V \in \mathrm{Ker}^A \cap \mathcal{B}_k^{\min}$. By $(4)$, $R_V \in \mathrm{CF}^A$, and the Padding-Gap argument of Step 2 of Theorem 2.1 places $L \in \mathsf{P}^A$.

Finally, in the unrelativized setting ($A = \varnothing$), append to the path encoding $w$ the full deterministic space-time configuration tableau of $V(x, w)$ padded by repeating the accepting configuration to a fixed polynomial number of fixed-width rows. Since $V(x,w)$ is deterministic, each accepted $w$ extends to \emph{at most one} valid tableau, preserving the exact bijection and the cardinality bound $|C_{x,d}| \le k(\min_{z \in C_{x,d}} |z|)$. Local cell-by-cell consistency of the tableau and saturated multiplication for the anchor length are checkable in deterministic logspace (and in first-order logic $\mathrm{FO}[\le, +, \times]$, hence $\text{DLOGTIME}$-uniform $\mathrm{AC}^0$, using the length-shortening surjective wrapper of Section 6). $\square$

\subsection{The Complete Five-Rung Class-Size Ladder and the Two Plateaus}

Evaluating Theorem 3.1 across the spectrum of bounds $k(n)$ from $1$ to $\infty$ yields a complete five-rung classification. The key nontrivial collapses occur at Rung 3 (where every finite constant $k \ge 3$ collapses back down to $\mathsf{P}^A = \mathrm{UP}^A$) and Rung 5 (where every subexponential bound $k(n) \ge 2^{n^\varepsilon}$ already collapses all the way up to $\mathsf{P}^A = \mathsf{NP}^A$).

\textbf{Theorem 3.2 (The Complete Class-Size Hierarchy and Two Complexity Plateaus).} \emph{Let $A \subseteq \Sigma^*$ be any oracle.}

\begin{enumerate}
\item \textbf{Rung 1 --- Singleton classes ($k(n) \equiv 1$):}
\emph{Every equivalence relation $R$ with class size $\le 1$ is the equality relation on $\Sigma^*$, whose shortlex canonical form is the identity function $c(z) = z \in \mathrm{FP}$. No complexity collapse occurs ($\mathrm{UP}_{\le 0}^A = \{\varnothing\} \subseteq \mathsf{P}^A$ holds tautologically).}

\item \textbf{Rung 2 --- Doubleton classes ($k(n) \equiv 2$):}
\begin{align*}\mathrm{Ker}^A \cap \mathcal{B}_2^{\min} \subseteq \mathrm{CF}^A &\iff \mathrm{PEq}^A \cap \mathcal{B}_2^{\mathrm{all}} \subseteq \mathrm{LexEq}^A \\ &\iff \mathsf{P}^A = \mathrm{UP}^A.\end{align*}

\item \textbf{Rung 3 --- First Complexity Plateau: Any fixed finite bound ($k(n) \equiv k$ for any fixed integer $k \ge 3$):}
\emph{For every fixed integer $k \ge 2$, $\mathrm{UP}_{\le k-1}^A \subseteq \mathsf{P}^A \iff \mathsf{P}^A = \mathrm{UP}^A$. Consequently, for every fixed integer $k \ge 2$,}
\begin{align*}\mathrm{Ker}^A \cap \mathcal{B}_k^{\min} \subseteq \mathrm{CF}^A &\iff \mathrm{PEq}^A \cap \mathcal{B}_k^{\mathrm{all}} \subseteq \mathrm{LexEq}^A \\ &\iff \mathsf{P}^A = \mathrm{UP}^A.\end{align*}
\emph{Thus bounding equivalence classes by $2$ and bounding them by any constant $k \ge 3$ yield the exact same complexity collapse.}

\item \textbf{Rung 4 --- Growing Subpolynomial and Polynomial Class-Size Bounds ($\omega(1) \le k(n) \le 2^{n^{o(1)}}$):}
\begin{itemize}
\item \emph{For any fixed unbounded nondecreasing subpolynomial function $k(n)$ (e.g., $k(n) = \lfloor \log_2(n+2) \rfloor + 2$), canonization of $\mathrm{Ker}^A \cap \mathcal{B}_k^{\min}$ in $\mathrm{FP}^A$ is equivalent to $\mathrm{UP}_{\le k(n)-1}^A \subseteq \mathsf{P}^A$ (which is strictly stronger than $\mathsf{P}^A = \mathrm{UP}^A$ relative to suitable oracles).}
\item \emph{For arbitrary polynomial class-size bounds $\mathcal{B}_{\mathrm{poly}} = \bigcup_{c \ge 1} \mathcal{B}_{(n+2)^c}^{\min}$ (equivalently $\bigcup_{c \ge 1} \mathcal{B}_{(n+2)^c}^{\mathrm{all}}$),}
\begin{align*}\mathrm{Ker}^A \cap \mathcal{B}_{\mathrm{poly}} \subseteq \mathrm{CF}^A &\iff \mathrm{PEq}^A \cap \mathcal{B}_{\mathrm{poly}} \subseteq \mathrm{LexEq}^A \\ &\iff \mathsf{P}^A = \mathrm{FewP}^A.\end{align*}
\item \emph{For quasipolynomial class-size bounds $\mathcal{B}_{\mathrm{qpoly}} = \bigcup_{c \ge 1} \mathcal{B}_{2^{(\log_2(n+2))^c}}^{\min}$, canonization in $\mathrm{FP}^A$ is equivalent to $\mathrm{UP}_{\le 2^{\mathrm{polylog}(n)}}^A \subseteq \mathsf{P}^A$.}

\end{itemize}
\item \textbf{Rung 5 --- Second Complexity Plateau: Subexponential to Unrestricted Class Sizes ($k(n) \ge 2^{n^\varepsilon}$ up to $\infty$):}
\emph{Fix any real constant $\varepsilon > 0$, and let $k : \mathbb{N} \to \mathbb{N}$ be any nondecreasing function such that $k(n) \ge 2^{\lceil n^\varepsilon \rceil}$ for all sufficiently large $n$ (and $k(n) \ge 1$ for all $n$). Then $\mathrm{UP}_{\le k(n)-1}^A \subseteq \mathsf{P}^A \iff \mathsf{P}^A = \mathsf{NP}^A$. Consequently,}
\begin{align*}\mathrm{Ker}^A \cap \mathcal{B}_k^{\min} \subseteq \mathrm{CF}^A &\iff \mathrm{Ker}^A \subseteq \mathrm{CF}^A \\ &\iff \mathrm{PEq}^A = \mathrm{LexEq}^A \iff \mathsf{P}^A = \mathsf{NP}^A.\end{align*}

\end{enumerate}
\emph{Proof.}
(1) and (2) are immediate specializations of Theorem 3.1 at $k \equiv 1$ and $k \equiv 2$ (since $\mathrm{UP}_{\le 1}^A = \mathrm{UP}^A$).

\textbf{(3) Downward sorted-tuple induction for fixed finite $k \ge 3$ (cf. Watanabe 1988).}
Set $b = k - 1 \ge 1$. Trivially $\mathrm{UP}_{\le b}^A \subseteq \mathsf{P}^A \implies \mathrm{UP}^A = \mathrm{UP}_{\le 1}^A \subseteq \mathsf{P}^A$, so $\mathsf{P}^A = \mathrm{UP}^A$. For the converse, assume $\mathsf{P}^A = \mathrm{UP}^A$; we prove by induction on $b \ge 1$ that $\mathrm{UP}_{\le b}^A \subseteq \mathsf{P}^A$. The base case $b = 1$ is the assumption $\mathrm{UP}^A = \mathsf{P}^A$.

For the inductive step, let $b \ge 2$, assume $\mathrm{UP}_{\le b-1}^A \subseteq \mathsf{P}^A$, and let $L \in \mathrm{UP}_{\le b}^A$. As in the proof of Theorem 3.1, fix a deterministic polynomial-time oracle verifier $V^A(x, w)$ accepting fixed-width witnesses $|w| = p(|x|)$ such that for \emph{every} $x \in \Sigma^*$, the set $W(x) = \{w \in \Sigma^{p(|x|)} : V^A(x, w) = 1\}$ has cardinality $|W(x)| \le b$, with $x \in L \iff |W(x)| \ge 1$. Consider the threshold slice
\[L_{=b} = \{x \in \Sigma^* : |W(x)| = b\}.\]
Design a nondeterministic oracle machine $N_b^A$ that on input $x$ guesses a $b$-tuple $(w_1, w_2, \dots, w_b) \in (\Sigma^{p(|x|)})^b$ (using exactly $b \cdot p(|x|)$ binary nondeterministic choices, which is polynomial in $|x|$ because $b$ is a fixed constant), checks deterministically that
\begin{gather*}w_1 <_{\mathrm{lex}} w_2 <_{\mathrm{lex}} \dots <_{\mathrm{lex}} w_b \quad \text{and} \quad \forall j \in \{1, \dots, b\},\ V^A(x, w_j) = 1,\end{gather*}
and accepts if and only if all checks pass. Let us count $\#\mathrm{acc}_{N_b^A}(x)$ on \emph{every} $x \in \Sigma^*$:
\begin{itemize}
\item If $|W(x)| < b$, no $b$ distinct elements exist in $W(x)$, so $\#\mathrm{acc}_{N_b^A}(x) = 0$.
\item If $|W(x)| = b$, a finite $b$-element subset of $\Sigma^{p(|x|)}$ admits \emph{uniquely one} listing in strictly increasing lexicographic order, so $\#\mathrm{acc}_{N_b^A}(x) = 1$.
\item Because $L \in \mathrm{UP}_{\le b}^A$, the case $|W(x)| > b$ \emph{never occurs} for any $x \in \Sigma^*$.

\end{itemize}
Therefore $N_b^A$ satisfies the categorical $\mathrm{UP}^A$ promise $\#\mathrm{acc}_{N_b^A}(x) \le 1$ on all $x \in \Sigma^*$, proving $L_{=b} \in \mathrm{UP}^A = \mathsf{P}^A$. Now define a modified verifier $V'^A(x, w)$ that first runs the deterministic $\mathsf{P}^A$ decider for $L_{=b}$ on $x$: if $x \in L_{=b}$, $V'^A(x, w)$ immediately outputs $0$; if $x \notin L_{=b}$, $V'^A(x, w)$ outputs $V^A(x, w)$. For every $x \in L_{=b}$, $V'^A(x, \cdot)$ accepts $0 \le b - 1$ witnesses; for every $x \notin L_{=b}$, $|W(x)| \le b$ and $|W(x)| \neq b$ imply $|W(x)| \le b - 1$, so $V'^A(x, \cdot)$ accepts at most $b - 1$ witnesses. Thus $L' = \{x : \exists w,\, V'^A(x, w) = 1\} = L \setminus L_{=b}$ belongs to $\mathrm{UP}_{\le b-1}^A$. By the induction hypothesis, $L \setminus L_{=b} \in \mathsf{P}^A$. Since $L_{=b} \subseteq L$ (as $b \ge 2 \ge 1$) and both $L_{=b}$ and $L \setminus L_{=b}$ lie in $\mathsf{P}^A$, their union $L = (L \setminus L_{=b}) \cup L_{=b}$ lies in $\mathsf{P}^A$. Applying Theorem 3.1 completes (3).

\textbf{(4) Subpolynomial, polynomial ($\mathrm{FewP}$), and quasipolynomial scaling.}
Note why the downward induction of (3) cannot collapse $\mathrm{UP}_{\le k(n)-1}^A$ to $\mathrm{UP}^A$ when $k(n) \to \infty$: at step $j$, substituting the $\mathsf{P}^A$ decider $D_j$ for $L_{=j}$ into the next machine $N_{j-1}^A$ yields a new $\mathrm{UP}^A$ machine whose deterministic polynomial simulation $D_{j-1}$ under $\mathsf{P}^A = \mathrm{UP}^A$ may suffer an uncontrolled exponent increase and has no uniform machine-code recursion across $k(n) = \omega(1)$ levels. Indeed, Hemaspaandra and Zimand (1996) constructed oracles separating $\mathsf{P} = \mathrm{UP}$ from $\mathrm{UP}_{\le O(\log n)} \subseteq \mathsf{P}$ and from $\mathsf{P} = \mathrm{FewP}$. Taking the union of Theorem 3.1 over all polynomial bounds $k_c(n) = (n+2)^c + 1$ ($c \ge 1$) gives $\mathrm{FewP}^A = \bigcup_{c \ge 1} \mathrm{UP}_{\le (n+2)^c}^A \subseteq \mathsf{P}^A \iff \mathsf{P}^A = \mathrm{FewP}^A$, and similarly for quasipolynomial bounds.

\textbf{(5) Padding collapse of subexponential ambiguity $k(n) \ge 2^{\lceil n^\varepsilon \rceil}$ to $\mathsf{P}^A = \mathsf{NP}^A$.}
By Theorem 2.1 and Theorem 3.1, it suffices to prove that if $\mathrm{UP}_{\le k(n)-1}^A \subseteq \mathsf{P}^A$ for some nondecreasing $k$ with $k(N) \ge 2^{\lceil N^\varepsilon \rceil}$ for all $N \ge N_0$, then $\mathsf{NP}^A \subseteq \mathsf{P}^A$. Let $L \in \mathsf{NP}^A$, witnessed by a deterministic polynomial-time verifier $V^A(x, w)$ accepting fixed-width witnesses $w \in \Sigma^{(|x|+2)^e}$ ($e \ge 1$). Choose a fixed positive integer $r \ge 1$ such that $r \varepsilon \ge e + 1$, and choose an integer $n_0 \ge 1$ so large that for all $n \ge n_0$, $(n+2)^r \ge N_0$ and $(n+2)^{r\varepsilon} \ge (n+2)^{e+1} \ge (n+2)^e + 2$. Define the padded language
\[L_{\mathrm{pad}} = \bigl\{x \, 1 \, 0^{(|x|+2)^r} : x \in L \text{ and } |x| \ge n_0\bigr\}.\]
Design a nondeterministic polynomial-time oracle machine $M_{\mathrm{pad}}^A$ on input $y \in \Sigma^*$:
\begin{enumerate}
\item Deterministically check whether $y = x \, 1 \, 0^{(|x|+2)^r}$ for some $x$ with $|x| \ge n_0$; if not, reject deterministically ($0$ accepting paths).
\item Make $m = (|x|+2)^e$ binary nondeterministic choices to guess $w \in \Sigma^m$, and accept if and only if $V^A(x, w) = 1$.

\end{enumerate}
For any valid $y = x \, 1 \, 0^{(|x|+2)^r}$ with $n = |x| \ge n_0$, its length is $N = |y| = n + 1 + (n+2)^r > (n+2)^r \ge N_0$. Hence
\[\lceil N^\varepsilon \rceil \ge (n + 2)^{r\varepsilon} \ge (n + 2)^e + 2 = m + 2,\]
so the number of accepting paths of $M_{\mathrm{pad}}^A(y)$ satisfies
\begin{align*}\#\mathrm{acc}_{M_{\mathrm{pad}}^A}(y) &\le 2^m < 2^{m+2} - 1 \\ &\le 2^{\lceil N^\varepsilon \rceil} - 1 \le k(N) - 1.\end{align*}
On malformed inputs $y$, $\#\mathrm{acc}_{M_{\mathrm{pad}}^A}(y) = 0 \le k(|y|) - 1$. Thus $L_{\mathrm{pad}} \in \mathrm{UP}_{\le k(N)-1}^A \subseteq \mathsf{P}^A$. Because $r$ is a fixed constant, $x \mapsto x \, 1 \, 0^{(|x|+2)^r}$ runs in deterministic polynomial time for $|x| \ge n_0$, and the finitely many strings $x$ with $|x| < n_0$ are decided by a hardcoded lookup table. Hence $L \in \mathsf{P}^A$, establishing $\mathsf{P}^A = \mathsf{NP}^A$. $\square$

\emph{Remark 3.3 (Simultaneous slow length stretch and bounded cardinality, and exact balanced pairs).}
Two refinements further sharpen Rungs 2 and 3:
\begin{enumerate}
\item \textbf{Arbitrarily slow superpolynomial length stretch on doubletons:} In the padded-anchor relation $R_V$ for $\mathrm{UP}$, restrict the allowed padding exponents on inputs $x$ of length $n$ to $1 \le d \le g(n)$, where $g : \mathbb{N} \to \mathbb{N}$ is any nondecreasing unbounded function whose unary comparison $d \le g(n)$ is decidable in deterministic logspace (for example, $g(n) = \lfloor \log \log(n+16) \rfloor$). Whatever constant $d$ Lemma 1.2 selects for a candidate canonizer $c$ satisfies $d \le g(n)$ for all $n \ge n_0$, while $|a(x, d)| \le |b(x,d,w)|^{O(g(|b(x,d,w)|))}$ for every doubleton class. Thus doubleton logspace-invariant classes with stretch $|y| \le |x|^{O(g(|x|))}$ for \emph{any} unbounded $g$ already characterize $\mathsf{P} = \mathrm{UP}$.
\item \textbf{Polynomially balanced exact pairs:} Consider equivalence relations in $\mathrm{PEq}$ where \emph{every} equivalence class on $\Sigma^*$ has cardinality \emph{exactly $2$} and satisfies $|y| \le p(|x|)$ whenever $(x,y) \in R$. Universal polynomial-time \textbf{shortlex} canonization of this class is equivalent to deterministic polynomial-time solvability of every total unambiguous polynomially bounded search problem ($\mathrm{TFUP} \subseteq \mathrm{FP}$): given such a pair relation, finding the unique mate $y \in [x]_R \setminus \{x\}$ is a $\mathrm{TFUP}$ problem and $\min_{\mathrm{slex}}(x,y)$ gives shortlex; conversely, a $\mathrm{TFUP}$ verifier $V(x,w)$ is encoded on $\Sigma^+ = \Sigma^* \setminus \{\varepsilon\}$ by tagging payloads with a trailing copy bit $\beta \in \{0,1\}$, pairing the polynomially padded anchor $(0, x, \beta)$ with the shorter unique witness $(1, x, w, \beta)$ on valid payloads and pairing $(z, 0)$ with $(z, 1)$ on all malformed payloads, and finally shifting $\Sigma^+$ bijectively onto $\Sigma^* \setminus \{\varepsilon, 0\}$ by incrementing shortlex rank by $1$ while pairing $\varepsilon$ with $0$.

\end{enumerate}
\section{Honest, Length-Preserving, Balanced, and Compressed Invariants}

\subsection{Honest Complete Invariants and Total $\mathsf{NP}$ Search}

Recall (Megiddo and Papadimitriou 1991) that a total $\mathsf{NP}^A$ search problem ($S \in \mathrm{TFNP}^A$) is specified by a relation $S \in \mathsf{P}^A$ and a polynomial $r$ such that for every $x \in \Sigma^*$ there exists at least one $w \in \Sigma^*$ with $|w| \le r(|x|)$ and $(x,w) \in S$; a deterministic solver is a function $F \in \mathrm{FP}^A$ satisfying $|F(x)| \le r(|x|)$ and $(x, F(x)) \in S$ for all $x$. Call $S$ \emph{$b$-ambiguous} if for every $x \in \Sigma^*$, $1 \le \#\{w : |w| \le r(|x|) \text{ and } (x,w) \in S\} \le b$.

A function $f \in \mathrm{FP}^A$ is called \textbf{honest} if there exists a polynomial $q$ such that every image point $y \in f(\Sigma^*)$ admits at least one preimage $x \in f^{-1}(y)$ of length $|x| \le q(|y|)$. Honesty constrains the \emph{shortest} member of each fibre relative to its invariant label, without bounding the \emph{longest} member of that fibre.

\textbf{Theorem 4.1 (Honest Canonization Characterizes Total $\mathsf{NP}$ Search).} \emph{For every oracle $A \subseteq \Sigma^*$, the following are equivalent:}

\begin{enumerate}
\item \emph{Every total search problem in $\mathrm{TFNP}^A$ admits a deterministic polynomial-time solver in $\mathrm{FP}^A$.}
\item \emph{Every honest complete invariant $f \in \mathrm{FP}^A$ whose image $\mathrm{im}(f) = f(\Sigma^*)$ belongs to $\mathsf{P}^A$ admits a canonical form $c \in \mathrm{FP}^A$ for $\ker(f)$.}

\end{enumerate}
\emph{Moreover, for every integer $b \ge 1$, deterministic polynomial-time solvability of all $b$-ambiguous total search problems relative to $A$ is equivalent to $\mathrm{FP}^A$-canonization of all honest $f \in \mathrm{FP}^A$ with $\mathrm{im}(f) \in \mathsf{P}^A$ and a known polynomial $q$ such that every $y \in \mathrm{im}(f)$ has between $1$ and $b$ preimages of length $\le q(|y|)$. The hard invariants have finite fibres of size $\le b + 1$, and when $A = \varnothing$ both $f$ and the $\mathrm{im}(f)$ test can be computed in deterministic logspace.}

\emph{Proof.}
$(1) \implies (2)$: Let $f \in \mathrm{FP}^A$ be honest with witness bound $q$ and $\mathrm{im}(f) \in \mathsf{P}^A$. Define a relation $S_f(y, w)$ accepting $(y, w)$ if and only if either $y \in \mathrm{im}(f)$, $|w| \le q(|y|)$, and $f(w) = y$, or else $y \notin \mathrm{im}(f)$ and $w = \varepsilon$. Because $\mathrm{im}(f) \in \mathsf{P}^A$ and $f$ is $q$-honest, $S_f$ is a total $\mathrm{TFNP}^A$ search relation (and is $b$-ambiguous under the $b$-preimage refinement). Given a deterministic solver $F \in \mathrm{FP}^A$ for $S_f$, set $c(x) = F(f(x)) \in \mathrm{FP}^A$. Since $f(x) \in \mathrm{im}(f)$, $f(c(x)) = f(x)$ (so $(x, c(x)) \in \ker(f)$), and $c(x)$ depends solely on $f(x)$ (so $f(x) = f(x') \implies c(x) = c(x')$).

$(2) \implies (1)$: Let $S \in \mathrm{TFNP}^A$ (or $b$-ambiguous $\mathrm{TFNP}^A$) with verifier $V^A(x, w)$ and witness bound $|w| \le (|x|+2)^e$ ($e \ge 1$). (In the unrelativized logspace refinement, append the unique fixed-clock computation transcript of $V(x,w)$ to $w$, preserving totality, $b$-ambiguity, and a polynomial length bound.) Note that we cannot simply test whether an anchor is a singleton, because totality ensures \emph{every} $x$ has at least one witness. Instead, we recover an actual witness from the canonical form.

Set $q(m) = (m + 2)^{e+1}$. Because $y_{x,d} := 0\,h(x,d) = 0\,1^n 0 x\,1^d 0$ ($n = |x|$) has length $|y_{x,d}| = 2n + d + 3$, every valid witness record $b(x,d,w) = 1\,h(x,d)\,w$ satisfies
\begin{align*}\bigl|b(x,d,w)\bigr| &= 2n + d + 3 + |w| \le (2n + d + 3) + (n + 2)^e \\ &\le \bigl(|y_{x,d}| + 2\bigr)^{e+1} = q\bigl(|y_{x,d}|\bigr),\end{align*}
and every singleton $z$ mapped to $1z$ satisfies $|z| < |1z| \le q(|1z|)$. Meanwhile, for $d \ge D$ with a fixed constant $D > e + 1$ chosen via Lemma 1.2 so that $(n+2)^d > ((2n + d + 5))^{e+1} = q(|y_{x,d}|)$ for all $n \ge 0$ and $d \ge D$, the anchor $a(x, d) = 0\,h(x, d)\,0^{(n+2)^d}$ has length $|a(x,d)| > (n+2)^d > q(|y_{x,d}|)$.

Restrict designated classes to exponents $d \ge D$, defining $f^A(z) = y_{x,d}$ on valid anchors $a(x,d)$ and valid witnesses $b(x,d,w)$ with $d \ge D$, and $f^A(z) = 1z$ on all other strings $z$. Let us verify the hypotheses of $(2)$:
\begin{itemize}
\item \emph{Image decidability:} A string $y$ belongs to $\mathrm{im}(f^A)$ if and only if either $y = 0\,h(x,d)$ with $d \ge D$ (every such label occurs, via $a(x,d)$) or $y = 1z$ where $z$ is \emph{neither} a valid anchor with $d \ge D$ \emph{nor} a valid witness with $d \ge D$. Both cases are decidable in $\mathsf{P}^A$ (and in $\mathrm{L}$ in the transcript variant).
\item \emph{Honesty and exact $b$-preimage count:} By totality of $S$, every structured label $y_{x,d}$ ($d \ge D$) has at least one witness preimage $b(x,d,w)$ of length $\le q(|y_{x,d}|)$. Because $|a(x,d)| > q(|y_{x,d}|)$, the preimages of $y_{x,d}$ of length $\le q(|y_{x,d}|)$ are \emph{precisely} the valid witness records $b(x,d,w)$, numbering between $1$ and $b$ in the $b$-ambiguous case. Each singleton label $1z \in \mathrm{im}(f^A)$ has unique preimage $z$, of length $\le q(|1z|)$.

\end{itemize}
By $(2)$, $\ker(f^A)$ admits a canonical form $c^A \in \mathrm{FP}^A$, with $|c^A(u)| \le C(|u|+1)^k$. Fix a constant $d \ge D$ via Lemma 1.2 such that $C(d+10)^k (n+2)^{ek} < (n+2)^d$ for all $n$. For every $x \in \Sigma^*$, pick any valid witness $w_0$ of $x$ (which exists by totality); evaluating $c^A$ on $b(x, d, w_0)$ gives $|c^A(a(x,d))| = |c^A(b(x,d,w_0))| < (n+2)^d < |a(x,d)|$. Since $c^A(a(x,d)) \in (f^A)^{-1}(y_{x,d})$, $c^A(a(x,d))$ cannot be $a(x,d)$ and \emph{must} equal $b(x, d, w^*)$ for a valid witness $w^*$ of $x$. Thus forming $a(x,d)$, evaluating $c^A(a(x,d))$, and parsing its suffix $w^*$ solves $S$ in $\mathrm{FP}^A$. $\square$

\subsection{Reduction from Polynomial Balance to Equal Lengths and Local Equal-Length Universality}

Although polynomially balanced equivalence relations ($\mathrm{Ker}_p^A$) allow class members of different lengths up to $|y| \le p(|x|)$, we show next that canonizing $\mathrm{Ker}_p^A$ reduces in \emph{three calls} to canonizing $\mathrm{Ker}_=^A$, and that in the unrelativized setting a \emph{single} read-two, $3$-local equal-length invariant is universal for all of $\mathrm{Ker}(\mathrm{FP})_=$.

\textbf{Theorem 4.2 (Three-Call Exponential-Binning Reduction and Equal-Length Completeness).}
\begin{enumerate}
\item \emph{For every oracle $A \subseteq \Sigma^*$ and every $R \in \mathrm{Ker}_p^A$, there exists an explicitly constructed equal-length relation $R_= \in \mathrm{Ker}_=^A$ such that any canonical form $c_= \in \mathrm{FP}^A$ for $R_=$ computes a canonical form for $R$ using at most three calls to $c_=$. In particular,}
\[\mathrm{CF}_p^A = \mathrm{Ker}_p^A \iff \mathrm{CF}_=^A = \mathrm{Ker}_=^A.\]
\item \emph{In the unrelativized setting, there exists a single concrete equal-length relation $R_{\mathrm{circ}} \in \mathrm{Ker}(\mathrm{FP})_=$ (selecting a consistent $b$-bit fibre member of a supplied Boolean circuit $C$ on $b$ inputs) that is complete for $\mathrm{Ker}_p$: $R_{\mathrm{circ}} \in \mathrm{CF} \iff \mathrm{CF}_p = \mathrm{Ker}_p \iff \mathrm{CF}_= = \mathrm{Ker}_=$.}
\item \emph{Furthermore, there exists a single fixed length-preserving complete invariant $U : \Sigma^* \to \Sigma^*$ whose output coordinates are $\text{DLOGTIME}$/logspace-uniform truth tables each reading at most $3$ input bits, with each input bit read by at most $2$ output tables, such that every $f \in \mathrm{FP}$ with length-preserving fibres embeds into $U$ via a polynomial-time order-preserving bijection on fibres. Hence $U$ admits an $\mathrm{FP}$ canonizer (respectively, an $\mathrm{FP}$ shortlex canonizer, or intersecting $\mathrm{FP}$ representative lists) if and only if every $R \in \mathrm{Ker}(\mathrm{FP})_=$ does.}

\end{enumerate}
\emph{Proof.}
\textbf{(1) Exponential binning and three-call window transport.}
Let $R = \ker(f^A) \in \mathrm{Ker}_p^A$. Choose an integer $a \ge 2$ such that $(x,y) \in R \implies |y| + 2 \le (|x| + 2)^a$. Define shifted length $s(x) = |x| + 2 \ge 2$ and partition $\Sigma^*$ into exponential length bins $B_i = \{x \in \Sigma^* : t_i \le s(x) < t_{i+1}\}$ ($i \ge 0$), where $t_0 = 2$ and $t_{i+1} = t_i^a$. For any single equivalence class $C$ of $R$, let $x_{\min} \in C$ minimize $|x|$, and let $B_i$ be the bin containing $x_{\min}$ (so $t_i \le s(x_{\min}) < t_{i+1}$). Then for every $y \in C$,
\[t_i \le s(x_{\min}) \le s(y) \le s(x_{\min})^a < t_{i+1}^a = t_{i+2}.\]
Hence \textbf{every equivalence class of $R$ intersects at most two consecutive bins $B_i$ and $B_{i+1}$}.

Introduce one window $W_{i,1} = B_i$ for each single bin ($i \ge 0$) and one window $W_{i,2} = B_i \cup B_{i+1}$ for each adjacent pair ($i \ge 0$). For a window $W_{i,r}$ ($r \in \{1,2\}$) with exclusive upper shifted-length boundary $T = t_{i+r}$, encode any $x \in W_{i,r}$ as the padded record
\[\mathrm{enc}(i, r, x) = 0 \, v(i) \, v(r) \, v(|x|) \, x \, 0^{P(T) - (|x| + i + r + 4 - |v(|x|)| + |v(|x|)|)},\]
padded with trailing zeros to a fixed window-dependent total length $P(T) = 10(T + 2)^2$ (which strictly exceeds $1 + (i+1) + (r+1) + (|x|+1) + |x|$ since $i < T$ and $|x| < T$). Two valid window records are declared $R_=$-equivalent if and only if they belong to the \emph{same} window $(i,r)$ (so they automatically have the \emph{exact same length} $P(T)$) and their decoded payloads $x, x' \in W_{i,r}$ satisfy $f^A(x) = f^A(x')$; all malformed strings are $R_=$-singletons. Computing the complete invariant $f_=^A$ on $z$ parses $(i, r, x)$, computes $t_i, t_{i+r}$ by repeated $a$-th powering capped at $|z| + 1$ (rejecting if $P(t_{i+r}) \neq |z|$ or $x \notin W_{i,r}$), and outputs $0\,v(i)v(r)\,f^A(x)$ on valid codes and $1z$ otherwise. Thus $R_= \in \mathrm{Ker}_=^A$.

Given a canonical form $c_= \in \mathrm{FP}^A$ for $R_=$ and an input $x \in B_i$, note that $t_{i+2} = (t_i)^{a^2} \le (|x|+2)^{a^2}$, so all incident window codes have length $O((|x|+2)^{2a^2})$ (polynomial in $|x|$). Execute at most three calls to $c_=$:
\begin{enumerate}
\item Query the right two-bin window: $z_{\mathrm{R}} = c_=(\mathrm{enc}(i, 2, x))$, decoding to $x_{\mathrm{R}} \in B_i \cup B_{i+1}$ with $(x, x_{\mathrm{R}}) \in R$.
\item If $i > 0$, query the left two-bin window: $z_{\mathrm{L}} = c_=(\mathrm{enc}(i-1, 2, x))$, decoding to $x_{\mathrm{L}} \in B_{i-1} \cup B_i$ with $(x, x_{\mathrm{L}}) \in R$.
\item \emph{Bin synchronization:} If $x_{\mathrm{R}} \in B_{i+1}$, set $u = x_{\mathrm{R}}$; else if $i > 0$ and $x_{\mathrm{L}} \in B_{i-1}$, set $u = x_{\mathrm{L}}$; else set $u = x$. Let $B_{j^*}$ be the bin of $u$.
\item Query the single-bin window $B_{j^*}$: output the decoded payload $y^*$ of $c_=(\mathrm{enc}(j^*, 1, u))$.

\end{enumerate}
Let us verify fibre constancy across any class $C$:
\begin{itemize}
\item \emph{Case A ($C \subseteq B_m$ meets only one bin):} Every $x \in C$ lies in $B_m$. Since $C \cap B_{m+1} = \varnothing$ and $C \cap B_{m-1} = \varnothing$, both $x_{\mathrm{R}} \in C$ and (if $m > 0$) $x_{\mathrm{L}} \in C$ must lie in $B_m$. Thus every $x \in C$ keeps $u = x \in B_m$ ($j^* = m$), and step 4 calls $c_=$ on equivalent codes in the single window $W_{m,1}$, returning the same representative $y^* \in C$.
\item \emph{Case B ($C$ meets two consecutive bins $B_m$ and $B_{m+1}$, and no other bin):} Let $\widehat{x} \in C \cap (B_m \cup B_{m+1})$ be the unique representative chosen by $c_=$ on the shared two-bin window $W_{m,2}$, and let $B_{j^*}$ ($j^* \in \{m, m+1\}$) be the bin containing $\widehat{x}$.
\begin{itemize}
\item For any $x \in C \cap B_m$: its right window is $W_{m,2}$ (yielding $x_{\mathrm{R}} = \widehat{x}$), while its left window $W_{m-1,2}$ (if $m > 0$) cannot leave $B_m$ because $C \cap B_{m-1} = \varnothing$. Thus if $j^* = m+1$, $x$ moves to $u = \widehat{x} \in B_{m+1}$; if $j^* = m$, $x$ stays at $u = x \in B_m$. Either way, $u \in C \cap B_{j^*}$.
\item For any $x \in C \cap B_{m+1}$: its right window $W_{m+1,2}$ cannot move to $B_{m+2}$ because $C \cap B_{m+2} = \varnothing$ (so $x_{\mathrm{R}} \in B_{m+1}$, the first \texttt{if} does not fire), while its left window is $W_{m,2}$ (yielding $x_{\mathrm{L}} = \widehat{x}$). Thus if $j^* = m$, $x$ moves to $u = \widehat{x} \in B_m$; if $j^* = m+1$, $x$ stays at $u = x \in B_{m+1}$. Either way, $u \in C \cap B_{j^*}$.

\end{itemize}
\end{itemize}
In all cases, every $x \in C$ arrives in step 4 at an element $u \in C \cap B_{j^*}$ for the \emph{exact same} bin $j^*$, so step 4 outputs the exact same canonical representative $y^* \in C$.

\textbf{(2) Concrete circuit-fibre completeness.}
Define $R_{\mathrm{circ}}$ on pairs $\langle C, x \rangle$ (with canonical fixed-width description of a Boolean circuit $C : \Sigma^b \to \Sigma^s$ and $x \in \Sigma^b$) by $\langle C, x \rangle \sim \langle C', x' \rangle \iff C = C'$ and $C(x) = C(x')$ (invariant $\langle C, C(x) \rangle$, singletons on malformed strings). Clearly $R_{\mathrm{circ}} \in \mathrm{Ker}(\mathrm{FP})_=$. Conversely, for any $R_= = \ker(f_=) \in \mathrm{Ker}(\mathrm{FP})_=$, deterministically compile the polynomial-time machine for $f_=$ at each exact input length $N$ into a single fixed Boolean circuit $C_N : \Sigma^N \to \Sigma^{M(N)}$ (encoding output length and output bits, independent of $z \in \Sigma^N$). Canonizing $\langle C_{|z|}, z \rangle$ under $R_{\mathrm{circ}}$ and projecting the second component canonizes $R_=$, and (1) lifts this to all of $\mathrm{Ker}_p$.

\textbf{(3) Universal read-two $3$-local length-preserving invariant.}
Fix a deterministic one-tape universal interpreter $I(a, n, t; x)$ that runs program code $a$ on $n$-bit input $x$ for $t \ge 1$ steps with an append-only output track, encoding the first $t+1$ output cells in $2(t+1)$ bits. Unroll $I(a, n, t; \cdot)$ into a logspace-uniform fan-in-$2$ Boolean circuit $\Gamma_{a,n,t}$ of size $\mathrm{poly}(a + n + t + 1)$. Let $H(a,n,t)$ be an injective polynomial pairing, and fix an integer $b$ large enough that $N(a,n,t) := (H(a,n,t) + 2)^b$ exceeds the port-expanded size of $\Gamma_{a,n,t}$. At undesignated input lengths $N$, $U$ outputs a length header followed by a literal copy of its $N$ input bits. At a designated length $N = N(a,n,t)$ (decoded in logspace by bounded search), place the $n$ raw input bits in positions $1, \dots, n$, allocate one fresh variable per wire occurrence of $\Gamma_{a,n,t}$, tie occurrences of each wire together by a binary tree of $3$-bit equality tables (each internal edge bit read by at most two equality nodes, leaves read once by an equality node and once by their gate), output a unary/binary/ternary zero-residue table for every gate, equality node, constant wire, and unused physical coordinate (forcing unused coordinates to $0$), and output unary copies of the $2(t+1)$ transcript bits. Every output table reads $\le 3$ bits and every input bit is read $\le 2$ times. Calling a word at length $N(a,n,t)$ \emph{valid} if all constraint residues vanish, each $x \in \Sigma^n$ extends to \emph{uniquely one} valid word $e_{a,n,t}(x) \in \Sigma^{N(a,n,t)}$ (obtained by evaluating $\Gamma_{a,n,t}(x)$), no invalid word shares a $U$-fibre with a valid word, $e_{a,n,t}$ preserves lexicographic order (since positions $1..n$ hold $x$), and for $f \in \mathrm{FP}$ with code $a$ and time cap $t(n)$, $e_f(x) = e_{a,|x|,t(|x|)}(x)$ maps each $f$-fibre bijectively onto an entire $U$-fibre. $\square$

\subsection{Nonuniform Equal-Length Canonization and Shallow-Circuit Lower Bounds}

Even on equal-length equivalence classes, canonization captures nonuniform one-way function inversion and unconditionally defeats constant-depth circuits of quasipolynomial size.

\textbf{Theorem 4.3 (Nonuniform Equal-Length Canonization Characterizes Circuit Inversion, and Unconditional $\mathrm{AC}^0$ Average-Case Lower Bound).}
\begin{enumerate}
\item \emph{Let $f = \{f_n : \Sigma^n \to \Sigma^{m(n)}\}_{n \ge 1}$ be a deterministic polynomial-time function family with polynomially bounded, polynomial-time computable output length $m(n)$. Define the equal-length invariant $F_f$ at parameter $n$ on $(1 + n + m(n))$-bit records (tagged with $n$ in unary) by}
\begin{gather*}F_f(0, u, b) = \bigl(f_n(u),\, b\bigr), \\ F_f(1, a, v) = \bigl(a,\, f_n(v)\bigr) \\ (u, v \in \Sigma^n,\ a, b \in \Sigma^{m(n)}),\end{gather*}
\emph{with malformed strings as singletons. Then $\ker(F_f)$ admits polynomial-size canonization circuits ($\mathrm{P/poly}$) if and only if $f$ admits polynomial-size inversion circuits (returning a valid preimage $u \in f_n^{-1}(y)$ for every $y \in \mathrm{im}(f_n)$). Specializing $f$ to the $\mathrm{SAT}$ witness-projection map yields a single fixed equal-length relation $R_{=,\mathrm{SAT}} \in \mathrm{Ker}(\mathrm{FL})_=$ that admits $\mathrm{P/poly}$ canonization circuits if and only if $\mathsf{NP} \subseteq \mathrm{P/poly}$ (collapsing $\mathrm{PH}$ to $\Sigma_2^{\mathsf{P}}$ by Karp--Lipton).}
\item \emph{Unconditionally, let $D : \Sigma^n \to \Sigma^n$ be the successive-XOR map $(D(u))_i = u_i \oplus u_{i-1}$ ($u_0 := 0$), and consider $F_D$ on $\Sigma^{2n+1}$ ($m(n) = n$). Every equivalence class of $\ker(F_D)$ has cardinality \textbf{exactly $2$}, $F_D$ is computable by a $3$-local $\mathrm{NC}^0$ map, and $\ker(F_D)$ admits a deterministic linear-time canonical form. Yet against \textbf{every} mathematical canonical form $c$ of $\ker(F_D)$ (even non-computable), every constant-depth unbounded-fan-in $\mathrm{AND}/\mathrm{OR}/\mathrm{NOT}$ circuit family $\{C_n\}$ of quasipolynomial size $2^{(\log n)^{O(1)}}$ satisfies}
\[\Pr_{z \leftarrow \Sigma^{2n+1}}\bigl[C_n(z) = c(z)\bigr] \le \frac{1}{2} + 2^{-\Omega((\log n)^2)},\]
\emph{matching up to negligible error the trivial $1/2$ agreement achieved by the identity map $z \mapsto z$.}

\end{enumerate}
\emph{Proof.}
\textbf{(1) Tournament dominating-set advice extraction.}
If $I_n : \Sigma^{m(n)} \to \Sigma^n$ inverts $f_n$ on $Y_n = \mathrm{im}(f_n)$, canonize any record with label $(a, b) \in F_f(\Sigma^{1+n+m(n)})$ (so $a \in Y_n$ or $b \in Y_n$) purely from $(a,b)$: compute $u = I_n(a)$; if $f_n(u) = a$, output $(0, u, b)$; otherwise $b \in Y_n$, so output $(1, a, I_n(b))$.

Conversely, suppose a polynomial-size circuit $C_n$ canonizes $\ker(F_f)$ at parameter $n$. Form a tournament $T_n$ on the vertex set $Y_n \subseteq \Sigma^{m(n)}$ ($|Y_n| \le 2^{m(n)}$): for each unordered pair $\{a, b\} \subseteq Y_n$ with $a <_{\mathrm{lex}} b$, inspect the unique canonical representative $z^*(a,b)$ chosen by $C_n$ on the fibre $F_f^{-1}(a,b)$:
\begin{itemize}
\item If $z^*(a,b) = (1, a, v^*)$ (tag $1$, so $f_n(v^*) = b$), direct the tournament arc $a \to b$: given \emph{any} preimage $u \in f_n^{-1}(a)$, evaluating $C_n(0, u, b)$ outputs $(1, a, v^*)$, recovering a preimage $v^*$ of $b$.
\item If $z^*(a,b) = (0, u^*, b)$ (tag $0$, so $f_n(u^*) = a$), direct the arc $b \to a$: given \emph{any} preimage $v \in f_n^{-1}(b)$, evaluating $C_n(1, a, v)$ outputs $(0, u^*, b)$, recovering a preimage $u^*$ of $a$.

\end{itemize}
Every finite tournament on $|Y_n| \le 2^{m(n)}$ vertices possesses a dominating set $\Delta_n \subseteq Y_n$ of size $|\Delta_n| \le m(n) + 1$: by averaging out-degrees, some vertex $y_1$ has out-degree at least $(|Y_n| - 1)/2$, so removing $\{y_1\} \cup N^+(y_1)$ strictly halves the remaining vertex set at each step and terminates in $\le \lfloor \log_2 |Y_n| \rfloor + 1 \le m(n) + 1$ steps. Hardwire into the inverter circuit at parameter $n$ the polynomial-size advice list $\mathcal{A}_n = \{(y_j, u_j)\}_{j=1}^{|\Delta_n|}$ where $f_n(u_j) = y_j$. Given a target $y \in \Sigma^{m(n)}$, if $y = y_j$ for some $j$, output $u_j$; otherwise, for each $j$, evaluate $C_n(0, u_j, y)$ if $y_j <_{\mathrm{lex}} y$ (reading the third component $v$) or $C_n(1, y, u_j)$ if $y <_{\mathrm{lex}} y_j$ (reading the second component $u$), test $f_n$ on each candidate, and output the first verified preimage. When $y \in Y_n \setminus \Delta_n$, some $y_j \in \Delta_n$ satisfies $y_j \to y$, so its trial succeeds.

For the $\mathrm{SAT}$ specialization, set $n = 2h$, $m(2h) = h + 1$, and define $f_{2h}(\phi, w) = 1\phi$ if $w \in \Sigma^h$ satisfies the $h$-bit formula $\phi \in \Sigma^h$, and $0^{h+1}$ otherwise. Inverting $f_{2h}$ on $1\phi$ decides $\mathrm{SAT}$ in $\mathrm{P/poly}$; conversely, $\mathsf{NP} \subseteq \mathrm{P/poly}$ supplies $\mathrm{SAT}$ witness-finding circuits via prefix self-reduction, inverting $1\phi$ (and inverting $0^{h+1}$ by a fixed malformed pair).

\textbf{(2) Average-case correlation against constant-depth circuits.}
Since $D$ is a bijection with inverse $(D^{-1}(a))_j = a_1 \oplus \dots \oplus a_j$, every label $(a, b) \in \Sigma^n \times \Sigma^n$ has \emph{exactly two} preimages under $F_D$: $(0, D^{-1}(a), b)$ and $(1, a, D^{-1}(b))$. Each output bit of $F_D(t, u, v)$ depends on at most $3$ bits ($t, u_i, u_{i-1}$ or $t, v_i, v_{i-1}$), and $(t, u, v) \mapsto (0, D^{-1}((F_D(t,u,v))_1), (F_D(t,u,v))_2)$ is a linear-time canonical form.

Now fix \emph{any} canonical selector $c$ for $\ker(F_D)$, and let $\tau(a,b) \in \{0,1\}$ be the leading tag bit of $c$ on the fibre of $(a,b)$. As $z = (t, u, v)$ ranges uniformly over $\Sigma^{2n+1}$, $(t, (a,b) := F_D(t, u, v))$ is also uniform over $\{0,1\} \times \Sigma^n \times \Sigma^n$ (since $D$ is a bijection). On the exact half of inputs where $t = \tau(a,b)$, $c(z) = z$, so $\Pr[C_n(z) = c(z) \text{ and } t = \tau(a,b)] \le 1/2$. On the complementary half where $t = 1 - \tau(a,b)$:
\begin{itemize}
\item If $t = 0$ (and $\tau(a,b) = 1$), $z = (0, u, b)$ and $c(z) = (1, D(u), D^{-1}(b))$; here $b \in \Sigma^n$ is uniformly random and independent of $u$, and $C_n(0, u, b)$ must reconstruct the full prefix-parity vector $D^{-1}(b)$.
\item If $t = 1$ (and $\tau(a,b) = 0$), $z = (1, a, v)$ and $c(z) = (0, D^{-1}(a), D(v))$; here $a \in \Sigma^n$ is uniformly random and independent of $v$, and $C_n(1, a, v)$ must reconstruct $D^{-1}(a)$.

\end{itemize}
Fix $t = 0$ and any $u \in \Sigma^n$ (the case $t = 1$ and fixed $v$ is symmetric), and bound $\Pr_{b \leftarrow \Sigma^n}[\widehat{w}(b) = D^{-1}(b)]$, where $\widehat{w}(b) \in \Sigma^n$ denotes the last $n$ output coordinates of $C_n(0, u, b)$. Partition $\{1, \dots, n\}$ into $k = \lceil (\log_2 n)^2 \rceil$ contiguous blocks $[s_{r-1}+1, s_r]$ ($0 = s_0 < s_1 < \dots < s_k = n$) each of length $\ge \lfloor n/k \rfloor$. If $\widehat{w}(b) = D^{-1}(b)$, then for every $r \in \{1, \dots, k\}$, the predicted block parity $\widehat{p}_r(b) := \widehat{w}_{s_r}(b) \oplus \widehat{w}_{s_{r-1}}(b)$ ($\widehat{w}_0 := 0$) equals the true block parity $p_r(b) := \bigoplus_{i = s_{r-1}+1}^{s_r} b_i$. Letting $e_r(b) = \widehat{p}_r(b) \oplus p_r(b) \in \{0,1\}$, Fourier expansion over $\mathbb{F}_2^k$ gives
\[\mathbf{1}_{e(b) = 0^k} = 2^{-k} \sum_{J \subseteq \{1,\dots,k\}} (-1)^{\bigoplus_{r \in J} e_r(b)}.\]
For every nonempty $J \neq \varnothing$, $\bigoplus_{r \in J} p_r(b)$ is the parity of $\ge \lfloor n/k \rfloor$ independent uniform bits of $b$, while $\bigoplus_{r \in J} \widehat{p}_r(b)$ is the XOR of at most $2k$ output wires of $C_n(0, u, b)$. Expanding a $2k$-input XOR as a depth-$2$ DNF/CNF of size $2^{2k} = 2^{O((\log n)^2)}$ and substituting the subcircuits of $C_n$ produces a constant-depth circuit of quasipolynomial size $2^{(\log n)^{O(1)}}$ attempting to compute parity on $\ge \lfloor n/k \rfloor$ variables (fixing the bits of $b$ outside $\bigcup_{r \in J} [s_{r-1}+1, s_r]$ by averaging). By Hstad's parity correlation theorem (1986), for every $J \neq \varnothing$,
\[\Bigl|\mathbb{E}_{b}\bigl[(-1)^{\bigoplus_{r \in J} e_r(b)}\bigr]\Bigr| \le \exp\bigl(-n / (\log n)^{O(1)}\bigr).\]
Averaging over all $2^k$ subsets $J$ yields $\Pr_b[\widehat{w}(b) = D^{-1}(b)] \le 2^{-k} + \exp(-n/(\log n)^{O(1)}) = 2^{-\Omega((\log n)^2)}$. Averaging over $u$ (for $t=0$) and $v$ (for $t=1$) completes the proof. $\square$

\subsection{One-Bit Length Spread, Superpolynomial Balance Threshold, and Grammar Compression}

We now prove three sharp structural thresholds: (i) a \textbf{one-bit length spread} separates ordinary canonization from nonexpanding canonization ($|c(z)| \le |z|$); (ii) any \textbf{superpolynomial length-balance function $b(m)$} (just above Fortnow--Grochow's polynomially balanced barrier $\mathrm{CF}_p^B = \mathrm{Ker}_p^B$) forces subexponential/nearly-polynomial $\mathsf{NP}$, with \emph{zero} reindexing slack; and (iii) allowing \textbf{straight-line grammar-compressed output} still preserves the $\mathsf{P} = \mathsf{NP}$ threshold once zero-padded anchors are replaced by incompressible de Bruijn / lexicographic concatenations.

\textbf{Theorem 4.4 (One-Bit Length-Spread Separation and Exact Superpolynomial Balance Threshold).}
\begin{enumerate}
\item \emph{(One-bit spread separates ordinary from nonexpanding canonization.)} \emph{There exists a fixed equivalence relation $R_{\mathrm{gap}1} \in \mathrm{Ker}(\mathrm{FL})$ whose equivalence classes each have length spread $\max_{y \in C} |y| - \min_{y \in C} |y| \le 1$ such that:}
\begin{itemize}
\item \emph{$R_{\mathrm{gap}1} \in \mathrm{CF}(\mathrm{FP})$ unconditionally;}
\item \emph{$R_{\mathrm{gap}1}$ admits a nonexpanding polynomial-time canonical form ($|c(z)| \le |z|$ for all $z$, or even a polynomial-time list of nonexpanding equivalent representatives with pairwise nonempty intersection across each class) if and only if $\mathsf{P} = \mathsf{NP}$ (whereas at spread $0$, every canonical form is automatically nonexpanding).}
\end{itemize}
\item \emph{(Exact superpolynomial balance threshold.)} \emph{Let $b : \mathbb{N} \to \mathbb{N}$ be any nondecreasing function with $b(m) \ge m$, and suppose there exists a time-constructible nondecreasing superpolynomial function $b_0 : \mathbb{N} \to \mathbb{N}$ (meaning $\lim_{m \to \infty} b_0(m)/m^j = \infty$ for every fixed integer $j \ge 1$) such that $m \le b_0(m) \le b(m)$ for all sufficiently large $m$. Then for every oracle $A \subseteq \Sigma^*$,}
\begin{align*}\mathrm{CF}_b^A &= \mathrm{Ker}_b^A \\ &\implies \mathsf{NP}^A \subseteq \mathrm{DTIME}^A\Bigl(b_0\bigl((n+2)^{O(1)}\bigr)^{O(1)}\Bigr).\end{align*}
\emph{In particular, if $b(m) = m^{\alpha(m)}$ for any time-constructible nondecreasing unbounded function $\alpha(m) \to \infty$, then $\mathrm{CF}_b^A = \mathrm{Ker}_b^A \implies \mathsf{NP}^A \subseteq \mathrm{DTIME}^A(n^{O(\alpha(n^{O(1)}))})$.}

\end{enumerate}
\emph{Proof.}
\textbf{(1) Spread-$1$ construction.}
Fix a logspace verifier $V(\phi, w)$ for $\mathrm{CNF}\text{-SAT}$ accepting satisfying assignments of exact bit-length $|w| = |\phi| = n$. For each $\phi \in \Sigma^n$, form the designated class $C_\phi$ consisting of the anchor $a(\phi) = 0\,v(n)\phi\,0^{n+1}$ (of length $3n + 3$) and all valid witness records $b(\phi, w) = 1\,v(n)\phi\,w$ with $V(\phi,w) = 1$ (of length $3n + 2$); all other words are singletons. Clearly $R_{\mathrm{gap}1} \in \mathrm{Ker}(\mathrm{FL})$ and $\max_{y \in C} |y| - \min_{y \in C} |y| \le (3n+3) - (3n+2) = 1$. Unconditionally, mapping every member of $C_\phi$ to $a(\phi)$ and fixing singletons is an $\mathrm{FP}$ canonical form. Conversely, suppose $M \in \mathrm{FP}$ outputs on every $z$ a nonempty list $L(z) \subseteq [z]_{R_{\mathrm{gap}1}}$ of strings each of length $\le |z|$ such that $L(z) \cap L(z') \neq \varnothing$ whenever $(z,z') \in R_{\mathrm{gap}1}$. On a satisfiable $\phi$ with witness $w$, every member of $L(b(\phi, w))$ has length $\le 3n + 2 < |a(\phi)|$, so $L(b(\phi, w))$ contains \emph{only} witness records. Since $L(a(\phi)) \cap L(b(\phi, w)) \neq \varnothing$, $L(a(\phi))$ must contain at least one witness record; when $\phi \notin \mathrm{SAT}$, $C_\phi = \{a(\phi)\}$ so $L(a(\phi)) = \{a(\phi)\}$. Scanning $L(a(\phi))$ for a $1$-tagged string decides $\mathrm{SAT}$ in $\mathsf{P}$, while $\mathsf{P} = \mathsf{NP}$ gives singleton shortlex lists.

\textbf{(2) Exact $b$-balance without reindexing slack.}
Assume $\mathrm{CF}_b^A = \mathrm{Ker}_b^A$, and let $L \in \mathsf{NP}^A$. Fix a deterministic polynomial-time oracle verifier $V^A(x, w)$ accepting fixed-width padded witnesses $|w| = (|x| + 2)^e$ ($e \ge 1$; pad shorter witnesses with $10^*$ as in Theorem 3.1). For an input $x$ of length $n = |x|$, every witness string $b(x, w) = 1\,v(n)x\,w$ has \emph{exact} length
\[m(n) = 2n + 2 + (n + 2)^e.\]
Note that $m(n) \ge (n+2)^e \ge n + 2$ is strictly increasing in $n$. Since $b_0$ is superpolynomial, $\lim_{m \to \infty} b_0(m)/m^2 = \infty$, so there exists an integer $n_0 \ge 1$ such that for all $n \ge n_0$, we have $m(n) \le b_0(m(n)) \le b(m(n))$ and $b_0(m(n)) \ge m(n) + 2n + 2$. For all $n \ge n_0$, define
\[s(n) = b_0\bigl(m(n)\bigr) - (2n + 2) \ge m(n) > 0,\]
which is time-constructible in time $O(b_0(m(n)))$, and define the single anchor $a(x) = 0\,v(n)x\,0^{s(n)}$ of exact length
\[L(n) = 2n + 2 + s(n) = b_0\bigl(m(n)\bigr).\]
Form the equivalence relation $R$ whose non-singleton classes are $C_x = \{a(x)\} \cup \{b(x,w) : V^A(x,w) = 1\}$ for $|x| \ge n_0$, making all strings with $|x| < n_0$ and all malformed strings singletons.

Let us verify that $R$ satisfies the \textbf{exact $b$-balance condition} $(z, z') \in R \implies |z'| \le b(|z|)$ for \emph{every} pair $(z, z') \in R$:
\begin{itemize}
\item If $z = z'$, $|z'| = |z| \le b(|z|)$ since $b(m) \ge m$.
\item If $z, z' \in C_x$ ($n = |x| \ge n_0$) are distinct:
\begin{itemize}
\item Both witnesses: $|z| = |z'| = m(n) \le b(m(n))$.
\item Witness $z$ ($|z| = m(n)$) and anchor $z' = a(x)$: $|z'| = L(n) = b_0(m(n)) \le b(m(n)) = b(|z|)$.
\item Anchor $z = a(x)$ and witness $z'$: since $L(n) = 2n + 2 + s(n) > m(n)$ and $b(m) \ge m$, $|z'| = m(n) < L(n) \le b(L(n)) = b(|z|)$.

\end{itemize}
\end{itemize}
Moreover, $R \in \mathrm{Ker}^A$: to check an anchor $z = 0\,v(n)x\,\mathrm{tail}$ ($n \ge n_0$), verify $\mathrm{tail} = 0^{|\mathrm{tail}|}$ and run the time-constructible clock of $b_0(m(n))$ for at most $|z| + 2n + 3$ steps to check $|z| = b_0(m(n))$, which takes time $\mathrm{poly}(|z|)$. Thus $R \in \mathrm{Ker}_b^A = \mathrm{CF}_b^A$. Let $c^A \in \mathrm{FP}^A$ canonize $R$, with $|c^A(u)| \le C(|u|+1)^k$. Because $b_0$ is superpolynomial while $C(m(n)+1)^k = O((n+2)^{ek})$ is a fixed polynomial in $n$, there exists $n_1 \ge n_0$ such that for all $n \ge n_1$,
\[C\bigl(m(n) + 1\bigr)^k < b_0\bigl(m(n)\bigr) = L(n) = \bigl|a(x)\bigr|.\]
Therefore, for all $|x| \ge n_1$, $c^A(a(x))$ starts with $1$ if and only if $x \in L$ (with $|x| < n_1$ hardcoded). Constructing $a(x)$ and evaluating $c^A(a(x))$ takes deterministic oracle time $\mathrm{poly}(L(n)) = b_0(m(n))^{O(1)} = b_0((n+2)^e + 2n + 2)^{O(1)}$. $\square$

Finally, suppose that a polynomial-time canonizer is permitted to output a \textbf{straight-line grammar (SLP)} compressing its canonical representative rather than printing the string explicitly. For the zero-padded anchor $a(x,d) = 0\,h(x,d)\,0^{(n+2)^d}$, repeated doubling generates $0^{(n+2)^d}$ in $O(d \log(n+2))$ concatenation rules, so always outputting an SLP for $a(x,d)$ would canonize $R_V$ unconditionally in $\mathrm{FP}$. Replacing $0^{(n+2)^d}$ by a substring-rich word restores the exact $\mathsf{P} = \mathsf{NP}$ threshold---whereas fixing the padding exponent even inside a residually finite monoid congruence yields an unconditional deterministic logspace canonizer.

\textbf{Theorem 4.5 (Grammar-Compressed Canonization versus Fixed-Padding Monoid Congruences).}
\begin{enumerate}
\item \emph{Recall that a binary straight-line grammar $G$ is an acyclic context-free grammar whose nonterminals each have a single production $X \to YZ$ or $X \to \sigma \in \{0,1, \varepsilon\}$, expanding to a unique word $\mathrm{val}(G) \in \Sigma^*$. There exists a fixed equivalence relation $R_{\mathrm{SLP}}$ on $\Sigma^*$, with finite classes and a deterministic logspace complete invariant, such that a deterministic polynomial-time algorithm mapping every $z \in \Sigma^*$ to a binary straight-line grammar $G(z)$ satisfying $\mathrm{val}(G(z)) \in [z]_{R_{\mathrm{SLP}}}$ and $\bigl((z,z') \in R_{\mathrm{SLP}} \implies \mathrm{val}(G(z)) = \mathrm{val}(G(z'))\bigr)$ (with no syntactic equality requirement on the grammars $G(z), G(z')$ themselves) exists if and only if $\mathsf{P} = \mathsf{NP}$.}
\item \emph{By contrast, there exists a fixed four-generator residually finite monoid $M = \langle 0, 1, \mathtt{<}, \mathtt{>} \mid B_{x,w} = A_x \ (w \models x) \rangle$ whose congruence classes can pair a $\mathrm{CNF}$ formula $x$ with all of its satisfying assignments $w$, yet whose word congruence admits an unconditional deterministic logspace canonical form.}

\end{enumerate}
\emph{Proof.}
\textbf{(1) Grammar-incompressible anchors.}
For $m \ge 2$, let $B_m \in \Sigma^{m 2^m}$ be the concatenation in lexicographic order of all $2^m$ binary words of length $m$. We first recall the classical derivation-tree lower bound (Charikar et al. 2005): \emph{every binary straight-line grammar $G$ whose expansion $\mathrm{val}(G)$ contains $B_m$ as a substring has at least $2^m/(m - 1)$ concatenation rules.} Indeed, in the full parse tree of $\mathrm{val}(G)$, for each $u \in \Sigma^m$ (which occurs somewhere in $B_m$), let $v_u$ be the lowest internal node whose yield contains a fixed occurrence of $u$. By minimality of $v_u$, that occurrence of $u$ straddles the concatenation boundary between the left and right children of $v_u$. If $v_u$ is labelled by nonterminal $X$ with rule $X \to YZ$, every occurrence of $X$ in the parse tree has the exact same expansion $\mathrm{val}(Y)\mathrm{val}(Z)$, which possesses at most $m - 1$ distinct length-$m$ substrings straddling the boundary between $\mathrm{val}(Y)$ and $\mathrm{val}(Z)$ (taking $j$ suffix bits of $\mathrm{val}(Y)$ and $m - j$ prefix bits of $\mathrm{val}(Z)$ for $1 \le j \le m - 1$). Since all $2^m$ words $u \in \Sigma^m$ occur, $G$ must have at least $2^m/(m - 1)$ distinct concatenation nonterminals.

Now fix a logspace $\mathrm{CNF}\text{-SAT}$ verifier $V(x, w)$ ($|w| = |x| = n$), and for each $(x, m)$ with $m \ge 2$, form the class $C_{x,m}$ consisting of the anchor $a_{\mathrm{SLP}}(x, m) = 0\,h(x,m)\,B_m$ and all valid witness records $b(x,m,w) = 1\,h(x,m)\,w$ ($V(x,w) = 1$); all other strings are singletons. Validating $a_{\mathrm{SLP}}(x,m)$ on an input $z$ belongs to deterministic logspace: check $|\mathrm{tail}| = m 2^m$ with capped doubling; once verified, $2^m \le |z|$, so an $m$-bit binary counter in $O(\log |z|)$ workspace enumerates all $2^m$ blocks of $\Sigma^m$ in lexicographic order and compares them bit-by-bit against $\mathrm{tail}$. Hence $R_{\mathrm{SLP}} \in \mathrm{Ker}(\mathrm{FL})$.

Suppose $G(\cdot) \in \mathrm{FP}$ is a grammar-compressed canonizer for $R_{\mathrm{SLP}}$, writing descriptions of bit-length (and hence rule count) at most $C(|z|+1)^k$. Fix an integer $d > k$ and on an $n$-bit formula $x$, set $m(n) = d \lceil \log_2(n + 2) \rceil \ge 2$. Any witness input $b(x, m(n), w)$ has length $S = 3n + m(n) + 3 = O_d(n + 1)$, so $G(b(x, m(n), w))$ has at most $C(S + 1)^k = O_d((n+2)^k)$ rules. Meanwhile, any grammar whose expansion equals $a_{\mathrm{SLP}}(x, m(n))$ contains $B_{m(n)}$, requiring at least
\[\frac{2^{m(n)}}{m(n) - 1} \ge \frac{(n + 2)^d}{d \lceil \log_2(n+2) \rceil}\]
rules. Because $d > k$, for all $n \ge n_0$ this exceeds $C(S+1)^k$, so $\mathrm{val}(G(b(x, m(n), w))) \neq a_{\mathrm{SLP}}(x, m(n))$ and therefore must be a witness record (first bit $1$). By fibre constancy of $\mathrm{val}(G(\cdot))$, on $a_{\mathrm{SLP}}(x, m(n))$ (which has explicit polynomial length $O(d \log(n+2) \cdot (n+2)^d)$), $\mathrm{val}(G(a_{\mathrm{SLP}}(x, m(n))))$ starts with $1$ if $x \in \mathrm{SAT}$ and equals $a_{\mathrm{SLP}}(x, m(n))$ (starts with $0$) if $x \notin \mathrm{SAT}$. Pruning rules deriving $\varepsilon$ bottom-up and following the left child from the start symbol extracts the first bit of $\mathrm{val}(G(a_{\mathrm{SLP}}(x, m(n))))$ in deterministic polynomial time, proving $\mathsf{P} = \mathsf{NP}$. Conversely, $\mathsf{P} = \mathsf{NP}$ computes $c_{\mathrm{slex}}(z)$ explicitly in $\mathrm{FP}$ and emits a literal concatenation tree for $c_{\mathrm{slex}}(z)$.

\textbf{(2) Fixed-padding residually finite monoid congruence in $\mathrm{CF}(\mathrm{FL})$.}
Over $\Gamma = \{0, 1, \mathtt{<}, \mathtt{>}\}$, set $A_x = \mathtt{<}\,0\,v(n)x\,10\,0^{n+2}\,\mathtt{>}$ and $B_{x,w} = \mathtt{<}\,1\,v(n)x\,10\,w\,\mathtt{>}$ ($n = |x| = |w|$), and present $M$ by $B_{x,w} = A_x$ for all valid $\mathrm{CNF}$ encodings $x$ and satisfying assignments $w \models x$. Because $A_x$ and $B_{x,w}$ contain $\mathtt{<}$ and $\mathtt{>}$ solely at their outer endpoints, distinct occurrences of $\mathtt{<}\{0,1\}^*\mathtt{>}$ in any word $u \in \Gamma^*$ are strictly disjoint. Replacing every block $B_{x,w}$ in $u$ where $w \models x$ by $A_x$ and copying all other blocks and characters literally defines a deterministic logspace map $C \in \mathrm{FL}$: $C(u) \equiv_M u$ since each replacement is a defining relation; every elementary relation step $u_1 B_{x,w} u_2 \leftrightarrow u_1 A_x u_2$ modifies only the binary interior of one delimited block and maps both sides to the identical string under $C$, so $u \equiv_M v \implies C(u) = C(v)$. Finally, each normalized word $C(u)$ has only finitely many $\equiv_M$-preimages (each $A_x$ block has at most $1 + 2^{|x|}$ preimage blocks), so the finite language $[u]_{\equiv_M} \subseteq \Gamma^*$ has a finite syntactic monoid separating $[u]_{\equiv_M}$ from every $[v]_{\equiv_M} \neq [u]_{\equiv_M}$, proving $M$ residually finite. $\square$


\part{Monoids, Padding, and Compressed Word Canonization}\label{part:monoids}


\section{Sharpness of Generating Rank Two and Functorial Comma-Free Embeddings}

A central algebraic question in the complexity theory of canonization---refining the classical program of Blass and Gurevich (1984) and Question 5.10 and Section 6.1 of Fortnow and Grochow (2011)---is whether the gap between deciding equivalence (computing a complete invariant) and selecting a canonical representative persists inside \emph{finitely generated} algebraic structures, and if so, at what minimum generating rank and under what residual finiteness hypotheses. We begin by proving that generating rank $1$ is unconditionally tractable even in uniform constant-depth threshold circuits, and then establish a universal comma-free coding functor that embeds any nonempty-relation monoid presentation into a two-generator monoid without introducing absorbing zeroes or infinite congruence classes.

\subsection{Unconditional $\mathrm{TC}^0$ Canonization of One-Generator Monoids}

\textbf{Theorem 1.1 (Classification and Unconditional $\mathrm{TC}^0$ Canonization of Cyclic Monoids).}
\emph{Let $M = \langle a \rangle$ be an arbitrary one-generator monoid, presented as a quotient $\pi : \{a\}^* \twoheadrightarrow M$ of the free monoid on one letter by a congruence $\sim$.}

\begin{enumerate}
\item \emph{(Algebraic classification.)} \emph{Either $\sim$ is the equality relation (so $M \cong (\mathbb{N}, +)$ is free of rank one), or there exist unique integers $s \ge 0$ (the stem, or index) and $p \ge 1$ (the period) such that for all $m, n \in \mathbb{N}$,}
\[a^m \sim a^n \iff (m = n < s) \;\lor\; \bigl(m \ge s \;\land\; n \ge s \;\land\; m \equiv n \pmod p\bigr).\]
\emph{In the latter case $M$ is finite of cardinality $s + p$.}
\item \emph{(Explicit canonization.)} \emph{For every fixed one-generator monoid $M$, the shortlex-first canonical representative function $c : \{a\}^* \to \{a\}^*$ on explicit words is computable unconditionally in deterministic logspace-uniform $\mathrm{TC}^0 \subseteq \mathrm{NC}^1 \subseteq \mathrm{L}$.}
\item \emph{(Compressed canonization.)} \emph{Given an acyclic straight-line program (SLP) $G$ over $\{a\}$ with $r$ rules and description size $|G|$, the shortlex canonical representative is computable deterministically in $O(|G|)$ bit operations when $M$ is finite (returning the explicit canonical word $a^k$ with $k < s + p$), and in $O(r^2)$ bit operations when $M \cong (\mathbb{N}, +)$ (returning a canonical repeated-squaring SLP of at most $2\lfloor \log_2(|\mathrm{val}(G)| + 1)\rfloor + 2 = O(r)$ rules).}
\item \emph{(Linear pairwise finite-quotient separation.)} \emph{Every one-generator monoid $M$ is residually finite, and any two distinct elements $a^m \not\sim a^n$ are separated by a finite quotient of $M$ of cardinality at most $\min(m, n) + 2$ (when $M \cong (\mathbb{N}, +)$ or $\min(m, n) < s$) or $|M| = s + p$ (when $M$ is finite).}

\end{enumerate}
\emph{Proof.}
\textbf{(1)} If $\pi$ is injective, $a^m \sim a^n \iff m = n$ and $M \cong (\mathbb{N}, +)$. Otherwise, the set $\{m \in \mathbb{N} : \exists t > m,\; a^m \sim a^t\}$ is nonempty; let $s \ge 0$ be its least element. By definition of $s$, the set $\{d \ge 1 : a^s \sim a^{s + d}\}$ is nonempty; let $p \ge 1$ be its least element.

Because $\sim$ is a monoid congruence, multiplying $a^s \sim a^{s+p}$ by $a^r$ ($r \ge 0$) gives $a^{s+r} \sim a^{s+r+p}$, and induction on $k \ge 0$ gives $a^{s+r} \sim a^{s+r+kp}$ for all $r, k \ge 0$. Hence whenever $m, n \ge s$ and $m \equiv n \pmod p$, writing $r = (m - s) \bmod p \in \{0, \dots, p-1\}$ gives $m = s + r + k_1 p$ and $n = s + r + k_2 p$ with $k_1, k_2 \ge 0$, so $a^m \sim a^{s+r} \sim a^n$.

Conversely, suppose $a^m \sim a^n$ with $m < n$. By minimality of $s$, we cannot have $m < s$, so $n > m \ge s$. Write $m - s = q_1 p + r_1$ and $n - s = q_2 p + r_2$ with $0 \le r_1, r_2 < p$. By the forward implication already proved, $a^{s+r_1} \sim a^m \sim a^n \sim a^{s+r_2}$. Suppose for contradiction that $r_1 \ne r_2$; without loss of generality $0 \le r_1 < r_2 < p$, and set $d = r_2 - r_1 \in \{1, \dots, p - 1\}$. Multiplying $a^{s+r_1} \sim a^{s+r_1+d}$ by $a^{p-r_1}$ yields $a^{s+p} \sim a^{s+p+d}$. Since $a^s \sim a^{s+p}$, multiplying by $a^d$ gives $a^{s+d} \sim a^{s+p+d}$, whence by transitivity $a^s \sim a^{s+p} \sim a^{s+p+d} \sim a^{s+d}$ with $1 \le d < p$, contradicting the minimality of $p$. Therefore $r_1 = r_2$, so $m \equiv n \pmod p$. Uniqueness of $(s, p)$ is immediate from this characterization, and the distinct congruence classes are $[a^0], \dots, [a^{s+p-1}]$, of cardinality $s + p$.

\textbf{(2)} If $M \cong (\mathbb{N}, +)$, then $c(a^n) = a^n$ is computed by the identity circuit in $\mathrm{AC}^0$. If $M$ is finite with fixed parameters $(s, p)$, the shortlex-first representative of $[a^n]$ is
\[c(a^n) = \begin{cases} a^n & \text{if } n < s, \\ a^{s + ((n - s) \bmod p)} & \text{if } n \ge s. \end{cases}\]
On an explicit unary input $w = a^n$ of length $n$, counting the input length $n$ in binary and testing $n < s$ uses a single threshold layer, and computing $(n - s) \bmod p$ for the fixed constant $p \ge 1$ (followed by emitting the resulting constant-length string of length $< s + p$) lies in logspace-uniform $\mathrm{TC}^0 \subseteq \mathrm{NC}^1 \subseteq \mathrm{L}$.

\textbf{(3)} Let $G$ be an acyclic SLP over $\{a\}$ with $r$ rules emitting $\varepsilon$, $a$, or concatenations $X_k \to X_i X_j$ ($i, j < k$). If $M$ is finite with fixed $(s, p)$, evaluate bottom-up at each rule $X_k$ the pair $\bigl(\min(|\mathrm{val}(X_k)|, s),\; |\mathrm{val}(X_k)| \bmod p\bigr)$ using constant-size arithmetic tables; in $O(|G|)$ bit operations this yields $c(\mathrm{val}(G))$ explicitly. If $M \cong (\mathbb{N}, +)$, compute the exact binary integer $N = |\mathrm{val}(G)|$ bottom-up across the $r$ rules using $r$ additions of integers of bit-length at most $r$, taking $O(r^2)$ bit operations; from the $O(r)$-bit binary expansion of $N$, emit the unique standard repeated-squaring SLP for $a^N$ of at most $2\lfloor \log_2(N + 1)\rfloor + 2 = O(r)$ rules in $O(r)$ additional operations.

\textbf{(4)} In $M \cong (\mathbb{N}, +)$, for any $m < n$ the Rees quotient $\mathbb{N} / \{k \in \mathbb{N} : k \ge m + 1\}$ has cardinality $m + 2 = \min(m, n) + 2$ and maps $a^m$ and $a^n$ to distinct elements. In finite $M = M_{s, p}$, $M$ itself is a finite quotient of constant size $s + p$ separating all distinct elements (and whenever $\min(m, n) < s$, quotienting $M_{s, p}$ further by $\{a^k : k \ge \min(m, n) + 1\}$ produces the truncated cyclic quotient $M_{\min(m, n) + 1, 1}$ of size $\min(m, n) + 2$).

Thus explicit and SLP-compressed canonization for one-generator monoids are unconditionally in $\mathrm{FP}$ (with explicit canonization in uniform $\mathrm{TC}^0 \subseteq \mathrm{L}$), proving that \textbf{generating rank two is the sharp minimum} for every complexity-theoretic hardness and exponential finite-quotient phenomenon established below. $\square$

\subsection{Universal Comma-Free Two-Generator Functorial Embedding}

To pass from multi-generator presentations (such as four-generator delimiter monoids over $\{0, 1, \mathtt{<}, \mathtt{>}\}$) to two-generator monoids \emph{without} adjoining an absorbing zero or altering the finiteness of any word class, one must avoid bordered codewords (for instance, the naive block map $g_i \mapsto a b^i a$ fails because consecutive blocks $(ab^i a)(ab^j a)$ and surrounding contexts $a b^k \cdot (a b^i a)$ interact across the shared border letter $a$). We introduce an explicit mutually unbordered (comma-free) code over $\{a, b\}$ that eliminates all boundary interactions.

\textbf{Lemma 1.2 (Universal Comma-Free Two-Generator Embedding).}
\emph{Fix an integer $m \ge 1$ and an alphabet $\Sigma_m = \{g_1, \dots, g_m\}$. Define the monoid homomorphism $\psi : \Sigma_m^* \to \{a, b\}^*$ on generators by}
\[\psi(g_i) = w_i := a a b^i a b \qquad (1 \le i \le m).\]

\begin{enumerate}
\item \emph{(Disjointness and zero boundary crossing.)} \emph{In every word $z \in \{a, b\}^*$, all occurrences of codewords from $\mathcal{W} = \{w_1, \dots, w_m\}$ are pairwise disjoint. Moreover, for every nonempty word $v \in \Sigma_m^+$ and all contexts $\alpha, \beta \in \{a, b\}^*$, every occurrence of a codeword $w_k \in \mathcal{W}$ in $z = \alpha \, \psi(v) \, \beta$ lies either wholly inside $\alpha$ (indices $[0, |\alpha|)$), wholly inside $\psi(v)$ (indices $[|\alpha|, |\alpha| + |\psi(v)|)$, where the occurrences are precisely the encoded letters of $v$), or wholly inside $\beta$ (indices $[|\alpha| + |\psi(v)|, |z|)$).}
\item \emph{(Exact congruence transfer.)} \emph{Let $M = \langle g_1, \dots, g_m \mid u_\iota = v_\iota \; (\iota \in I) \rangle$ be any monoid presented by relations between \textbf{nonempty} words $u_\iota, v_\iota \in \Sigma_m^+$, and define the two-generator monoid}
\[M^{(2)} = \langle a, b \mid \psi(u_\iota) = \psi(v_\iota) \; (\iota \in I) \rangle.\]
\emph{Every word $z \in \{a, b\}^*$ admits a unique decomposition}
\[z = \eta_0 \, \psi(y_1) \, \eta_1 \, \psi(y_2) \, \eta_2 \cdots \eta_{r-1} \, \psi(y_r) \, \eta_r\]
\emph{where $r \ge 0$, each $y_t \in \Sigma_m^+$ is nonempty, the interior gaps $\eta_1, \dots, \eta_{r-1} \in \{a, b\}^+ \setminus \{a, b\}^* \mathcal{W} \{a, b\}^*$ are nonempty codeword-free words, and the outer boundary gaps $\eta_0, \eta_r \in \{a, b\}^* \setminus \{a, b\}^* \mathcal{W} \{a, b\}^*$ are (possibly empty) codeword-free words. Two words $z, z' \in \{a, b\}^*$ represent the same element of $M^{(2)}$ if and only if their decompositions have the same run count $r$, identical gaps $\eta_t = \eta'_t$ for all $0 \le t \le r$, and $y_t =_M y'_t$ in $M$ for all $1 \le t \le r$. In particular, $\psi$ induces an injective monoid homomorphism $M \hookrightarrow M^{(2)}$.}
\item \emph{(Preservation of finiteness, residual finiteness, invariants, and canonization.)}
\begin{itemize}
\item \emph{If every nonempty word $y \in \Sigma_m^+$ has a finite congruence class $[y]_M \subseteq \Sigma_m^+$ in $M$ (note $[y]_M \subseteq \Sigma_m^+$ holds automatically because all defining relations equate nonempty words), then \textbf{every} congruence class $[z]_{M^{(2)}} \subseteq \{a, b\}^*$ is finite, and $M^{(2)}$ is \textbf{residually finite}.}
\item \emph{If $M$ has a deterministic logspace complete word invariant, then $M^{(2)}$ has a deterministic logspace complete word invariant.}
\item \emph{$M^{(2)}$ admits a deterministic logspace (respectively, polynomial-time) canonical word function if and only if $M$ does.}

\end{itemize}
\end{enumerate}
\emph{Proof.}
\textbf{(1)} Observe the structure of $w_k = a a b^k a b$ (of length $k + 4 \ge 5$, indexed $0, 1, \dots, k + 3$):
\begin{itemize}
\item $w_k[0] = a$, $w_k[1] = a$, $w_k[2 \dots k+1] = b$, $w_k[k+2] = a$, and $w_k[k+3] = b$.
\item Thus $(w_k[t], w_k[t+1]) = (a, a)$ holds \textbf{if and only if $t = 0$}, the final letter is $w_k[k+3] = b$, and the final three letters of $w_k$ are $b a b$ (since $k \ge 1$).

\end{itemize}
Let $v = g_{i_1} \cdots g_{i_\ell} \in \Sigma_m^+$ ($\ell \ge 1$), set $L = |\alpha|$ and $R = |\alpha| + |\psi(v)|$, and suppose $w_k$ occurs in $z = \alpha \, \psi(v) \, \beta$ at position $[p, p + k + 4)$ ($0 \le p \le |z| - k - 4$).

\emph{Left boundary $L$:} Suppose for contradiction that $p < L < p + k + 4$, and set $t = L - p \in \{1, \dots, k + 3\}$. Because $\psi(v)$ starts with $w_{i_1} = a a b^{i_1} a b$, we have $z[L] = a$ and $z[L + 1] = a$ (noting $R - L \ge 5 \ge 2$).
\begin{itemize}
\item If $1 \le t \le k + 2$, then both $p + t = L$ and $p + t + 1 = L + 1$ lie inside $[p, p + k + 4)$, so $w_k[t] = z[L] = a$ and $w_k[t+1] = z[L+1] = a$, contradicting the fact that $a a$ occurs in $w_k$ only at $t = 0$.
\item If $t = k + 3$, then $w_k[k + 3] = z[L] = a$, contradicting $w_k[k + 3] = b$.
\end{itemize}
Hence no occurrence of $w_k$ crosses $L$.

\emph{Right boundary $R$:} Suppose for contradiction that $L \le p < R < p + k + 4$, and set $s = R - p \in \{1, \dots, k + 3\}$. Then the length-$s$ suffix of $\psi(v)$ equals the length-$s$ prefix $w_k[0 : s]$ of $w_k$. Because $\psi(v)$ ends with $w_{i_\ell} = a a b^{i_\ell} a b$ ($i_\ell \ge 1$), the last letter of $\psi(v)$ is $b$ and the last three letters of $\psi(v)$ are $b a b$. In particular, $w_k[s - 1] = b$. Since $w_k[0] = w_k[1] = w_k[k+2] = a$, the condition $w_k[s - 1] = b$ forces $s - 1 \in \{2, \dots, k + 1\}$, so $3 \le s \le k + 2$ and $w_k[0 : s] = a a b^{s - 2}$.
\begin{itemize}
\item If $s = 3$, then $w_k[0 : 3] = a a b$, contradicting the fact that the last three letters of $\psi(v)$ are $b a b$.
\item If $4 \le s \le k + 2$, then $s - 2 \ge 2$, so the last two letters of $w_k[0 : s] = a a b^{s-2}$ are $b b$, contradicting the fact that the last two letters of $\psi(v)$ are $a b$.
\end{itemize}
Hence no occurrence of $w_k$ crosses $R$.

Applying both boundary claims to a single codeword $v = g_i$ ($|\psi(g_i)| = i + 4$) also shows that if $w_k$ overlaps $w_i$, then $w_k$ lies wholly inside $w_i$; since $a a$ occurs only at offset $0$ of $w_i$, we get $p = L$, and matching $a a b^{\min(k, i)}$ followed by $a$ forces $k = i$ and $[p, p+k+4) = [L, R)$. Thus all occurrences of codewords from $\mathcal{W}$ in any binary word are pairwise disjoint, and inductive application across $v = g_{i_1} \cdots g_{i_\ell}$ shows that the occurrences inside $[L, R)$ are precisely the $\ell$ consecutive blocks $w_{i_1}, \dots, w_{i_\ell}$.

\textbf{(2)} Given $z \in \{a, b\}^*$, list all occurrences of codewords from $\mathcal{W}$ in $z$ from left to right. By (1), these occurrences are pairwise disjoint intervals $[p_1, q_1), \dots, [p_N, q_N)$ with $q_j \le p_{j+1}$. Grouping maximal chains of adjacent intervals ($q_j = p_{j+1}$) yields maximal contiguous codeword runs $\psi(y_1), \dots, \psi(y_r)$ ($y_t \in \Sigma_m^+$) separated by \textbf{nonempty} codeword-free gaps $\eta_1, \dots, \eta_{r-1} \in \{a, b\}^+$ and flanked by (possibly empty) codeword-free boundary gaps $\eta_0, \eta_r \in \{a, b\}^*$. Uniqueness of the decomposition is immediate from the uniqueness and disjointness of all $\mathcal{W}$-occurrences.

Now consider a single elementary rewrite $\alpha \, \psi(u_\iota) \, \beta \leftrightarrow \alpha \, \psi(v_\iota) \, \beta$ with $u_\iota, v_\iota \in \Sigma_m^+$. By (1), the $\mathcal{W}$-occurrences in $\alpha \, \psi(u_\iota) \, \beta$ are the disjoint union of those in $\alpha$, the letters of $u_\iota$ spanning $[|\alpha|, |\alpha| + |\psi(u_\iota)|)$, and those in $\beta$ (shifted by $|\psi(u_\iota)|$), and analogously for $v_\iota$. In particular, whether $\psi(u_\iota)$ adjoins an immediately preceding codeword in $\alpha$ (at index $|\alpha|$) or an immediately following codeword in $\beta$ (at index $0$ of $\beta$) depends solely on $\alpha$ and $\beta$. Thus replacing $\psi(u_\iota)$ by $\psi(v_\iota)$ leaves $r$ and $\eta_0, \dots, \eta_r$ unchanged, leaves $y_s$ unchanged for $s \ne t$, and replaces a factor $u_\iota$ inside $y_t$ by $v_\iota$ (so $y_t =_M y'_t$). Conversely, if $z$ and $z'$ have the same $r$, identical $\eta_0, \dots, \eta_r$, and $y_t =_M y'_t$ for each $t$, applying $\psi$ to a finite $M$-derivation from $y_t$ to $y'_t$ inside each run connects $z$ to $z'$ in $M^{(2)}$. Note finally that $a b$ and $b a$ contain no codeword (length $2 < 5$), so $[ab]_{M^{(2)}} = \{ab\} \ne \{ba\} = [ba]_{M^{(2)}}$, confirming that $M^{(2)}$ is noncommutative of generating rank exactly $2$.

\textbf{(3)} Suppose $[y]_M \subseteq \Sigma_m^+$ is finite for every $y \in \Sigma_m^+$. Then for any $z \in \{a, b\}^*$ with decomposition $\eta_0 \psi(y_1) \eta_1 \cdots \psi(y_r) \eta_r$, its congruence class is
\[[z]_{M^{(2)}} = \bigl\{ \eta_0 \, \psi(y'_1) \, \eta_1 \cdots \psi(y'_r) \, \eta_r : y'_t \in [y_t]_M \text{ for } 1 \le t \le r \bigr\},\]
which is a finite product of finite sets, hence a finite language over $\{a, b\}$. For any two distinct elements $[z]_{M^{(2)}} \ne [z']_{M^{(2)}}$, let $L = [z]_{M^{(2)}} \subseteq \{a, b\}^*$. Because $L$ is finite, $L$ is regular (recognized by a finite trie automaton with a dead sink state), so its syntactic monoid $\mathrm{Synt}(L) = \{a, b\}^* / \equiv_L$ is finite, where
\begin{align*}u &\equiv_L v \\ &\iff \forall \alpha, \beta \in \{a, b\}^*,\; (\alpha u \beta \in L \leftrightarrow \alpha v \beta \in L).\end{align*}
Because $L$ is a single congruence class of $M^{(2)}$, $u =_{M^{(2)}} v$ implies $\alpha u \beta =_{M^{(2)}} \alpha v \beta$ for all $\alpha, \beta$, hence $\alpha u \beta \in L \leftrightarrow \alpha v \beta \in L$, so $u \equiv_L v$. Thus the syntactic morphism $\{a, b\}^* \twoheadrightarrow \mathrm{Synt}(L)$ factors through a surjective homomorphism $M^{(2)} \twoheadrightarrow \mathrm{Synt}(L)$, and empty contexts $(\varepsilon, \varepsilon)$ separate $z \in L$ from $z' \notin L$. Hence $M^{(2)}$ is residually finite.

For the logspace invariant: given $z \in \{a, b\}^*$ of length $N$, a deterministic logspace transducer scans $z$ with a constant-size lookahead window of width $m + 4$ to locate all codeword occurrences, emits each literal codeword-free gap $\eta_t$ with a literal tag, and on each maximal codeword run $\psi(y_t)$ simulates the logspace invariant transducer $f_M$ of $M$ on the virtual string $y_t \in \Sigma_m^+$ (recomputing the $j$-th letter of $y_t$ on demand by scanning from the start offset of $\psi(y_t)$ through $j$ consecutive codewords using $O(\log N)$-bit counters). Unambiguous fixed-width escape codes separate gap tokens and run-invariant tokens.

For canonization: if $c_M : \Sigma_m^* \to \Sigma_m^*$ is a deterministic logspace (or polynomial-time) canonical word function for $M$, then $c_M(y) \in \Sigma_m^+$ for every $y \in \Sigma_m^+$ (since $[\varepsilon]_M = \{\varepsilon\}$), so replacing each maximal run $\psi(y_t)$ by $\psi(c_M(y_t))$ and copying $\eta_t$ literally computes a canonical word function for $M^{(2)}$ in deterministic logspace (respectively, polynomial time, as $\sum_t |y_t| \le |z|/5$). Conversely, if $c_2 : \{a, b\}^* \to \{a, b\}^*$ is a canonical word function for $M^{(2)}$, then for every $y \in \Sigma_m^+$, $c_2(\psi(y)) \in [\psi(y)]_{M^{(2)}} = \psi([y]_M)$ (having $r = 1$ and $\eta_0 = \eta_1 = \varepsilon$), so decoding $c_M(y) := \psi^{-1}(c_2(\psi(y)))$ (with $c_M(\varepsilon) = \varepsilon$) yields a canonical word function for $M$ in the same complexity class. $\square$

\section{The Fixed- vs. Variable-Padding Dichotomy and Residually Finite Two-Generator Monoids}

We now examine the interplay between \textbf{padding growth}, \textbf{generating rank}, \textbf{residual finiteness}, and \textbf{finite-quotient separation growth}. Comparing the fixed-exponent and unbounded-exponent presentations reveals a crisp dichotomy---and comparing zero-free delimiter monoids against bounded-index nil monoids uncovers a fundamental structural distinction in pairwise finite-quotient complexity.

\subsection{Fixed-Padding Regime: Unconditional Logspace Canonization on Two Generators}

Fix a concrete binary encoding of Boolean CNF formulas $x$ of length $n = |x|$ and truth assignments $w \in \{0, 1\}^n$ (variables indexed in $\{1, \dots, n\}$, unused bits ignored) such that formula syntax and satisfaction $V(x, w) = 1$ are decidable in deterministic logarithmic space by repeated scans with $O(\log(n+2))$-bit counters. Set the self-delimiting prefix code $\gamma(x) = 1^n 0 x$ (of length $2n + 1$).

\textbf{Theorem 2.1 (Unconditional Logspace Canonical Form in a Two-Generator Residually Finite Monoid).}
\emph{There exists a fixed finitely generated, recursively presented, residually finite monoid $M_{\mathrm{fix}, 2}$ on \textbf{two generators} $\{a, b\}$ (sharp by Theorem 1.1) such that:}

\begin{enumerate}
\item \emph{Every congruence class of $M_{\mathrm{fix}, 2}$ is finite, and for every valid CNF formula $x$ of length $n$, $M_{\mathrm{fix}, 2}$ contains a single congruence class uniting an explicit encoding of $x$ with explicit encodings of \textbf{all} satisfying assignments $w \in \{0, 1\}^n$ of $x$.}
\item \emph{$M_{\mathrm{fix}, 2}$ admits an \textbf{unconditional deterministic logspace canonical word function} $C : \{a, b\}^* \to \{a, b\}^*$ (requiring no oracle).}
\item \emph{By contrast, $M_{\mathrm{fix}, 2}$ admits a polynomial-time \textbf{shortlex-first} canonical word function if and only if $\mathsf{P} = \mathsf{NP}$ (and a deterministic logspace shortlex-first canonical word function if and only if $\mathrm{L} = \mathsf{NP}$).}

\end{enumerate}
\emph{Proof.}
First define the four-generator fixed-padding monoid $M_{\mathrm{fix}, 4}$ over $\Sigma_4 = \{0, 1, \mathtt{<}, \mathtt{>}\}$ by the defining relations
\begin{align*}B_{x, w} : &= \mathtt{<}\, 1 \gamma(x) 1 0 \, w \,\mathtt{>} \; \\ &=\; \mathtt{<}\, 0 \gamma(x) 1 0 \, 0^{2n + 3} \,\mathtt{>} =: A_x\end{align*}
over all valid CNF formulas $x$ ($n = |x|$) and all satisfying assignments $w \in \{0, 1\}^n$ ($V(x, w) = 1$). Note that $|B_{x, w}| = 3n + 6$ whereas $|A_x| = 4n + 9$ (choosing $2n + 3$ trailing zeroes ensures that $\psi(A_x)$ remains strictly longer than $\psi(B_{x, w})$ even under the unequal codeword lengths $|\psi(0)| = 5, |\psi(1)| = 6$).

In any word $u \in \Sigma_4^*$, define a \emph{complete block} to be a contiguous factor $\mathtt{<} p \mathtt{>}$ with $p \in \{0, 1\}^*$. Because $p$ contains no delimiters, distinct complete blocks in $u$ are pairwise disjoint, and every relation $B_{x, w} \leftrightarrow A_x$ preserves the enclosing delimiters $\mathtt{<}, \mathtt{>}$ and the binary character of the interior while leaving all outside characters untouched. Define $C_4 : \Sigma_4^* \to \Sigma_4^*$ by scanning $u$, replacing every complete block of the form $B_{x, w}$ having $V(x, w) = 1$ by $A_x$, and copying every other complete block and outside letter literally.

\begin{itemize}
\item \emph{Soundness and completeness of $C_4$:} Every replacement $B_{x, w} \to A_x$ is a defining relation, so $C_4(u) =_{M_{\mathrm{fix}, 4}} u$. Along any single defining step $\alpha B_{x, w} \beta \leftrightarrow \alpha A_x \beta$, the affected complete block is normalized to $A_x$ on both sides (since $A_x$ starts its interior with bit $0$ and is fixed by $C_4$) and no other complete block is created or destroyed, so $C_4$ is invariant under $\equiv_{M_{\mathrm{fix}, 4}}$. Conversely, $C_4(u) = C_4(v)$ implies $u =_{M_{\mathrm{fix}, 4}} C_4(u) = C_4(v) =_{M_{\mathrm{fix}, 4}} v$.
\item \emph{Logspace computability of $C_4$:} On input $u \in \Sigma_4^*$ of length $N$, a deterministic logspace transducer uses $O(\log(N + 2))$-bit pointers to identify complete blocks $\mathtt{<} p \mathtt{>}$, parses $1 \gamma(x) 1 0 w$ via the unary length prefix $1^n 0$, runs the logspace CNF verifier $V(x, w)$ by rescanning $x$ and $w$, and either streams $\mathtt{<} 0 \gamma(x) 1 0 0^{2n+3} \mathtt{>}$ (if accepted) or copies the input slice literally (otherwise). Since there are at most $N/2$ disjoint blocks and each replacement increases length by $n + 3 \le N$, $|C_4(u)| \le 2N$.
\item \emph{Finiteness of classes and residual finiteness:} For any normalized word $z = C_4(u)$, its congruence class $C_4^{-1}(z)$ is obtained by independently replacing each occurrence of an anchor block $A_x$ in $z$ by either $A_x$ or one of at most $2^{|x|}$ accepted witness blocks $B_{x, w}$. Hence every word class in $M_{\mathrm{fix}, 4}$ is finite (and nonempty, as $[\varepsilon] = \{\varepsilon\}$).

\end{itemize}
Now apply the comma-free two-generator functor of Lemma 1.2 with $m = 4$ ($g_1 = 0, g_2 = 1, g_3 = \mathtt{<}, g_4 = \mathtt{>}$) to obtain $M_{\mathrm{fix}, 2} := M_{\mathrm{fix}, 4}^{(2)}$ on $\{a, b\}$. Because all defining relations $B_{x, w} = A_x$ equate nonempty words and all word classes of $M_{\mathrm{fix}, 4}$ are finite, Lemma 1.2(3) guarantees that \textbf{every} word class of $M_{\mathrm{fix}, 2}$ is finite, $M_{\mathrm{fix}, 2}$ is residually finite, $\psi([A_x])$ unites $\psi(A_x)$ with $\{\psi(B_{x, w}) : V(x, w) = 1\}$, and $C_4$ lifts directly to an unconditional deterministic logspace canonical word function $C : \{a, b\}^* \to \{a, b\}^*$ for $M_{\mathrm{fix}, 2}$.

Finally, to verify (3) for $M_{\mathrm{fix}, 2}$, recall $|\psi(0)| = 5$ and $|\psi(1)| = 6$. Writing $H_x = \gamma(x) 1 0$ and $K_x = |\psi(\mathtt{<})| + |\psi(H_x)| + |\psi(\mathtt{>})|$, we have for every $w \in \{0, 1\}^n$:
\[|\psi(A_x)| = K_x + |\psi(0)| + (2n + 3)|\psi(0)| = K_x + 10n + 20,\]
\[|\psi(B_{x, w})| = K_x + |\psi(1)| + \sum_{i=1}^n |\psi(w_i)| \le K_x + 6 + 6n < K_x + 10n + 20 = |\psi(A_x)|.\]
Consequently, in $M_{\mathrm{fix}, 2}$, $[\psi(A_x)] = \{\psi(A_x)\} \cup \{\psi(B_{x, w}) : V(x, w) = 1\}$, and \textbf{every} witness representative $\psi(B_{x, w})$ is strictly shorter in $\{a, b\}^*$ than $\psi(A_x)$. Thus the shortlex-first representative of $\psi(A_x)$ in $M_{\mathrm{fix}, 2}$ is strictly shorter than $|\psi(A_x)|$ if and only if $x$ is satisfiable. Since $x \mapsto \psi(A_x)$ is computable in deterministic logspace, an $\mathrm{FP}$ (respectively, $\mathrm{FL}$) shortlex canonizer for $M_{\mathrm{fix}, 2}$ decides CNF-SAT in $\mathsf{P}$ (respectively, $\mathrm{L}$). Conversely, if $\mathsf{P} = \mathsf{NP}$ (respectively, $\mathrm{L} = \mathsf{NP}$), because word equivalence in $M_{\mathrm{fix}, 2}$ is in $\mathrm{L} \subseteq \mathsf{P}$, standard prefix-extension binary search capped at input length $|z|$ computes the shortlex-first representative in $\mathrm{FP}$ (respectively, bit-by-bit in $\mathrm{FL}$). $\square$

\subsection{Variable-Padding Zero-Free Two-Generator Monoid and Quadratic Single-Block Separation}

What destroys the unconditional anchor-writing algorithm of Theorem 2.1 is allowing \emph{unbounded} padding exponents $d \ge 1$ inside a single fixed presentation. Applying Lemma 1.2 to the variable-padding delimiter presentation yields a \textbf{zero-free} two-generator residually finite monoid (and residually finite-dimensional $\mathbb{F}_2$-algebra) in which \emph{every} congruence class is finite and arbitrary polynomial-time canonization is equivalent to $\mathsf{P} = \mathsf{NP}$. However, we also prove a new structural upper bound (Proposition 2.3): in \textbf{zero-free} delimiter monoids, single-block pairs never exhibit exponential pairwise finite-quotient separation---they are always separated by finite syntactic quotients of \textbf{quadratic} size $O(N^2)$.

\textbf{Theorem 2.2 (Zero-Free Two-Generator Residually Finite Monoid and Algebra with Hard Canonization).}
\emph{Define the variable-padding four-generator monoid $M_{\mathrm{zf}, 4}$ on $\Sigma_4 = \{0, 1, \mathtt{<}, \mathtt{>}\}$ by the relations}
\begin{gather*}\mathtt{<}\, a(x, d) \,\mathtt{>} \;=\; \mathtt{<}\, b(x, d, w) \,\mathtt{>} \\ (d \ge 1,\; V(x, w) = 1),\end{gather*}
\emph{where $n = |x|$, $\gamma(x) = 1^n 0 x$, $a(x, d) = 0 \gamma(x) 1^d 0 \, 0^{(n + 2)^d}$, and $b(x, d, w) = 1 \gamma(x) 1^d 0 \, w$. Let $M_{\mathrm{zf}, 2} := M_{\mathrm{zf}, 4}^{(2)}$ be its comma-free two-generator image on $\{a, b\}$ via Lemma 1.2.}

\begin{enumerate}
\item \textbf{Every} \emph{congruence class of $M_{\mathrm{zf}, 2}$ is finite (there is no absorbing zero element), $M_{\mathrm{zf}, 2}$ is residually finite of generating rank $2$, and $M_{\mathrm{zf}, 2}$ has a deterministic logspace complete word invariant.}
\item \emph{$M_{\mathrm{zf}, 2}$ admits a deterministic polynomial-time canonical word function (of arbitrary polynomial output growth) if and only if $\mathsf{P} = \mathsf{NP}$.}
\item \emph{The unital monoid algebra $\mathbb{F}_2[M_{\mathrm{zf}, 2}]$ is a two-generated residually finite-dimensional associative $\mathbb{F}_2$-algebra whose sparse explicit sums $\sum_{j=1}^t u_j$ ($u_j \in \{a, b\}^*$) admit a deterministic logspace complete invariant, and admit a polynomial-time canonical sparse representative function if and only if $\mathsf{P} = \mathsf{NP}$.}

\end{enumerate}
\emph{Proof.}
\textbf{(1)} In $M_{\mathrm{zf}, 4}$, complete blocks $\mathtt{<} p \mathtt{>}$ ($p \in \{0, 1\}^*$) are pairwise disjoint and preserved under every defining relation. For a complete block $\mathtt{<} p \mathtt{>}$, testing whether $p = a(x, d)$ uses deterministic logspace by parsing $0 \gamma(x) 1^d 0$, counting the remaining zero run, and computing $(n + 2)^d$ via $d$ repeated multiplications capped at $|p| + 1$; testing whether $p = b(x, d, w)$ with $V(x, w) = 1$ uses the logspace CNF verifier. Emitting a tagged class header $(x, d)$ on valid anchor/witness blocks, a tagged literal string on all other blocks, and literal tokens on outside delimiters gives a deterministic logspace complete invariant for $M_{\mathrm{zf}, 4}$. Every block class has size at most $1 + 2^n < \infty$, so every word class in $M_{\mathrm{zf}, 4}$ is finite and consists of nonempty words (except $[\varepsilon] = \{\varepsilon\}$). By Lemma 1.2(3), $M_{\mathrm{zf}, 2}$ inherits finite word classes everywhere, residual finiteness, generating rank $2$, and a deterministic logspace complete word invariant.

\textbf{(2)} By Lemma 1.2(3), polynomial-time canonization of $M_{\mathrm{zf}, 2}$ is equivalent to polynomial-time canonization of $M_{\mathrm{zf}, 4}$. If $\mathsf{P} = \mathsf{NP}$, word equality in $M_{\mathrm{zf}, 4}$ is in $\mathrm{L} \subseteq \mathsf{P}$, so prefix-extension binary search capped at input length computes the shortlex-first representative in $\mathrm{FP}$. Conversely, suppose $c : \Sigma_4^* \to \Sigma_4^*$ is a canonical word function for $M_{\mathrm{zf}, 4}$ computable in time (hence output length) at most $C(m + 1)^k$ on inputs of length $m$. Fix an integer $d > k$ large enough that $2^{d - k} > C(d + 12)^k$. For any valid CNF formula $x$ of length $n$ and satisfying assignment $w \in \{0, 1\}^n$, the witness block $u_w = \mathtt{<} b(x, d, w) \mathtt{>}$ satisfies $|u_w| + 1 = 3n + d + 6 \le (d + 12)(n + 2)$, so
\[|c(u_w)| \le C(d + 12)^k (n + 2)^k < 2^{d-k} (n + 2)^k \le (n + 2)^d < |\mathtt{<} a(x, d) \mathtt{>}|.\]
Since $[\mathtt{<} a(x, d) \mathtt{>}]_{M_{\mathrm{zf}, 4}} = \{\mathtt{<} a(x, d) \mathtt{>}\} \cup \{\mathtt{<} b(x, d, w) \mathtt{>} : V(x, w) = 1\}$, $c(u_w)$ cannot be the anchor, so $c(u_w)$---and hence $c(\mathtt{<} a(x, d) \mathtt{>})$---must be a valid witness block starting with $\mathtt{<} 1$. When $x$ is unsatisfiable, $[\mathtt{<} a(x, d) \mathtt{>}]$ is a singleton, so $c(\mathtt{<} a(x, d) \mathtt{>}) = \mathtt{<} a(x, d) \mathtt{>}$ starts with $\mathtt{<} 0$. Because $d$ is fixed, constructing $\mathtt{<} a(x, d) \mathtt{>}$ and running $c$ takes deterministic polynomial time in $n$, deciding SAT and implying $\mathsf{P} = \mathsf{NP}$.

\textbf{(3)} In $A = \mathbb{F}_2[M_{\mathrm{zf}, 2}]$, $1$ and the basis elements $a, b$ generate $A$ as a unital algebra, and $ab \ne ba$ keeps the generating rank at $2$. A sparse input $(u_1, \dots, u_t)$ represents $\sum_{j=1}^t [u_j]$ in $A$, which is uniquely determined by the set of monoid classes $[u_j]$ appearing with \textbf{odd} multiplicity. Using the logspace word invariant of $M_{\mathrm{zf}, 2}$ (recomputing invariant bits on demand to compare pairs lexicographically), a logspace transducer scans $(u_1, \dots, u_t)$ with $O(\log N)$-bit counters to test odd parity and stream the surviving class labels in strictly increasing lexicographic order. For residual finite-dimensionality: given $0 \ne \alpha \in A$ with finite support $S \subset M_{\mathrm{zf}, 2}$ ($|S| \ge 1$), for each unordered pair $\{x, y\} \subseteq S$ ($x \ne y$) choose a finite quotient $\varphi_{x,y} : M_{\mathrm{zf}, 2} \twoheadrightarrow Q_{x,y}$ separating $x$ and $y$ (or take a single trivial two-element quotient if $|S| = 1$). The product homomorphism $\Phi : M_{\mathrm{zf}, 2} \to Q := \prod_{x \ne y \in S} Q_{x, y}$ maps $S$ injectively into the finite monoid $Q$, so the induced algebra map $\mathbb{F}_2[M_{\mathrm{zf}, 2}] \to \mathbb{F}_2[Q]$ sends $\alpha$ to a nonzero element of the finite-dimensional algebra $\mathbb{F}_2[Q]$.

Finally, if $\mathsf{P} = \mathsf{NP}$, shortlex search over sparse input encodings uses polynomial-time sparse equality in $A$ to canonize in $\mathrm{FP}$. Conversely, if $c_A$ is a polynomial-time canonical sparse representative function for $A$, then on a singleton-term witness input $(\psi(\mathtt{<} b(x, d, w) \mathtt{>}))$, the output sum must contain an odd number of terms---hence at least one term---in the basis class $[\psi(\mathtt{<} a(x, d) \mathtt{>})]$. Choosing $d$ above the time/length exponent of $c_A$, no term in $c_A(\psi(\mathtt{<} b(x, d, w) \mathtt{>}))$ is long enough to equal $\psi(\mathtt{<} a(x, d) \mathtt{>})$. Evaluating $c_A$ on the singleton-term anchor $(\psi(\mathtt{<} a(x, d) \mathtt{>}))$ and scanning its output list for a valid witness term in the class $(x, d)$ decides SAT in polynomial time. $\square$

We now prove \textbf{why} zero-free delimiter monoids ($M_{\mathrm{zf}, 4}$ and $M_{\mathrm{zf}, 2}$) \textbf{cannot} achieve an unconditional $2^{\Omega(N)}$ pairwise finite-quotient lower bound on single-block pairs: without a nilpotent zero collapse, finite quotients can absorb the exponential padding tail $0^{(n+2)^d}$ in an idempotent state while reading only the short prefix header.

\textbf{Proposition 2.3 (Quadratic Pairwise Syntactic Separation of Single Blocks in Zero-Free Delimiter Monoids).}
\emph{Let $u = \mathtt{<} p \mathtt{>}$ and $v = \mathtt{<} q \mathtt{>}$ ($p, q \in \{0, 1\}^*$) be any two distinct single-block elements ($u \not=_{M_{\mathrm{zf}, 4}} v$) of length $|u|, |v| \le N$ in $M_{\mathrm{zf}, 4}$. Then there exists a finite quotient $\varphi : M_{\mathrm{zf}, 4} \twoheadrightarrow Q$ separating $u$ and $v$ of cardinality}
\[|Q| \le N^2 + 3N + 5 = O(N^2)\]
\emph{(and similarly $|Q| = O(N^2)$ for single-block pairs $\psi(u), \psi(v)$ of length $\le N$ in $M_{\mathrm{zf}, 2}$), \textbf{even when} $[u]$ and $[v]$ contain exponential-length anchors of size $2^{\Omega(N)}$.}

\emph{Proof.}
Because $u \not=_{M_{\mathrm{zf}, 4}} v$, either at least one of $[u]_{M_{\mathrm{zf}, 4}}, [v]_{M_{\mathrm{zf}, 4}}$ is a singleton word class, or both belong to distinct non-singleton classes indexed by $(x_0, d_0) \ne (x_1, d_1)$.

\emph{Case 1: One class, say $[u]_{M_{\mathrm{zf}, 4}} = \{u\}$, is a singleton.}
Let $L = \{u\} \subseteq \Sigma_4^*$, where $|u| \le N$. Because $L$ is a single congruence class of $M_{\mathrm{zf}, 4}$, the syntactic morphism $\Sigma_4^* \twoheadrightarrow \mathrm{Synt}(L)$ factors through $M_{\mathrm{zf}, 4}$ and separates $u \in L$ from $v \notin L$. For a singleton language $L = \{u\}$, $\alpha z \beta = u$ holds only when $z$ is a contiguous substring of $u$. Every word $z \in \Sigma_4^*$ that is not a contiguous substring of $u$ lies in the unique syntactic zero class, while distinct contiguous substrings of $u$ number at most $\binom{|u| + 1}{2} + 1 \le \frac{N(N+1)}{2} + 1$. Thus $|\mathrm{Synt}(\{u\})| \le \frac{N(N+1)}{2} + 2 \le N^2 + 3N + 5$.

\emph{Case 2: $[u]_{M_{\mathrm{zf}, 4}}$ belongs to class $(x_0, d_0)$ and $[v]_{M_{\mathrm{zf}, 4}}$ belongs to class $(x_1, d_1)$ with $(x_0, d_0) \ne (x_1, d_1)$.}
Set $H := \gamma(x_0) 1^{d_0} 0 \in \{0, 1\}^+$. Because $u = \mathtt{<} p \mathtt{>}$ has $|u| \le N$ and $p$ starts with $0 H$ or $1 H$, we have $h := |H| \le N - 3$. Consider the regular language
\[\mathcal{L}_1 := \mathtt{<} \{0, 1\} H \{0, 1\}^* \mathtt{>} \subseteq \Sigma_4^*.\]
First, $\mathcal{L}_1$ is a union of congruence classes of $M_{\mathrm{zf}, 4}$: every defining relation $\mathtt{<} a(x, d) \mathtt{>} = \mathtt{<} b(x, d, w) \mathtt{>}$ preserves the outer delimiters $\mathtt{<}, \mathtt{>}$ and has interior prefix $0 \gamma(x) 1^d 0$ on the left and $1 \gamma(x) 1^d 0$ on the right. Because the code $(x, d) \mapsto \gamma(x) 1^d 0 = 1^{|x|} 0 x 1^d 0$ is prefix-free, $\gamma(x) 1^d 0$ has $H = \gamma(x_0) 1^{d_0} 0$ as a prefix if and only if $(x, d) = (x_0, d_0)$. Thus both sides of every defining relation either both lie in $\mathcal{L}_1$ (when $(x, d) = (x_0, d_0)$) or both lie outside $\mathcal{L}_1$ (when $(x, d) \ne (x_0, d_0)$), and because no defining relation alters outer delimiters, replacing one side by the other in any context $\alpha (\cdot) \beta$ preserves membership in $\mathcal{L}_1$. Consequently, $\mathrm{Synt}(\mathcal{L}_1)$ is a finite quotient of $M_{\mathrm{zf}, 4}$, and since $u \in \mathcal{L}_1$ while $v \notin \mathcal{L}_1$, $\mathrm{Synt}(\mathcal{L}_1)$ separates $u$ and $v$.

We now bound $|\mathrm{Synt}(\mathcal{L}_1)|$ directly by classifying all words $z \in \Sigma_4^*$ modulo $\equiv_{\mathcal{L}_1}$:
\begin{enumerate}
\item $z = \varepsilon$: $1$ class (identity).
\item Any $z$ that is not of the form $\mathtt{<} y \mathtt{>}$, $\mathtt{<} y$, $y \mathtt{>}$, or $y$ for some $y \in \{0, 1\}^*$ can never appear as a factor of a word in $\mathcal{L}_1$, hence belongs to the unique syntactic zero class ($1$ class).
\item $z = \mathtt{<} y \mathtt{>}$ ($y \in \{0, 1\}^*$): $\alpha z \beta \in \mathcal{L}_1 \iff \alpha = \beta = \varepsilon$ and $z \in \mathcal{L}_1$, contributing at most $1$ nonzero class ($z \in \mathcal{L}_1$, while $z \notin \mathcal{L}_1$ is syntactic zero).
\item $z = \mathtt{<} y$ ($y \in \{0, 1\}^*$): $\alpha z \beta \in \mathcal{L}_1 \iff \alpha = \varepsilon$, $\beta = r \mathtt{>}$ ($r \in \{0, 1\}^*$), and $y r \in \{0, 1\} H \{0, 1\}^*$. Either $y = \varepsilon$ ($1$ class), or $y \in \{0, 1\} H \{0, 1\}^*$ ($1$ class, accepting all $r$), or $y = b H[0 : \ell]$ for some $b \in \{0, 1\}$ and $0 \le \ell < h$ ($h$ classes, independent of $b$, requiring $r \in H[\ell : h] \{0, 1\}^*$), or $z$ is syntactic zero: at most $h + 2$ nonzero classes.
\item $z = y \mathtt{>}$ ($y \in \{0, 1\}^*$): $\alpha z \beta \in \mathcal{L}_1 \iff \beta = \varepsilon$, $\alpha = \mathtt{<} p$ ($p \in \{0, 1\}^*$), and $p y \in \{0, 1\} H \{0, 1\}^*$. The relevant prefixes $p$ are: $p \in \{0, 1\} H \{0, 1\}^*$ (always accepted for every $y$); $p = \varepsilon$ (accepted iff $y \in \{0, 1\} H \{0, 1\}^*$, $1$ Boolean bit); and $p = b H[0 : \ell]$ for $0 \le \ell < h$ (accepted iff $H[\ell : h]$ is a prefix of $y$). Observe the \textbf{suffix-nesting property}: if $\ell_0 \in \{0, \dots, h - 1\}$ is the \emph{least} index such that $H[\ell_0 : h]$ is a prefix of $y$, then the length-$(h - \ell_0)$ prefix of $y$ equals $H[\ell_0 : h]$, which uniquely determines for every $\ell > \ell_0$ whether $H[\ell : h]$ is also a prefix of $y$. Thus $\ell_0 \in \{0, \dots, h - 1, \bot\}$ ($h + 1$ values), together with the single bit $\mathbf{1}[y \in \{0, 1\} H \{0, 1\}^*]$ (note that if $y \in \{0, 1\} H \{0, 1\}^*$ is $1$, $y$ starts with $0 H$ or $1 H$, which already fixes its first $h + 1 > h$ bits and hence fixes $\ell_0$ to at most $2$ possibilities), yields at most $(h + 1) + 2 = h + 3$ classes.
\item $z = y \in \{0, 1\}^+$: $\alpha y \beta \in \mathcal{L}_1 \iff \alpha = \mathtt{<} p$, $\beta = r \mathtt{>}$, and $p y r \in \{0, 1\} H \{0, 1\}^*$.
\begin{itemize}
\item If $|y| \ge h + 1$, then $p = \varepsilon$ tests only $\mathbf{1}[y \in \{0, 1\} H \{0, 1\}^*]$ (independent of $r$), and $p = b H[0 : \ell]$ ($0 \le \ell < h$, so $h - \ell \le h < |y|$) tests only whether $H[\ell : h]$ is a prefix of $y$ (again independent of $r$). By the same least-index nesting observation, there are at most $(h + 1) + 2 = h + 3$ classes among all $|y| \ge h + 1$.
\item If $1 \le |y| \le h$, any word $y$ that is a contiguous substring of $0 H$ or $1 H$ contributes at most its own literal class (there are at most $\binom{h+1}{2}$ substrings of length $\le h$ of $H$, plus at most $2h$ prefixes of $0H$ and $1H$ of length $\in [1, h]$, totaling at most $\frac{h(h+1)}{2} + 2h$ distinct strings $y$). Any $y$ with $1 \le |y| \le h$ that is \emph{not} a substring of $0 H$ or $1 H$ fails for $p = \varepsilon$ and fails for all $\ell < h - |y|$, so its behavior depends solely on the least $\ell_0 \in \{h - |y|, \dots, h - 1\}$ such that $H[\ell_0 : h]$ is a prefix of $y$ (which determines all $\ell > \ell_0$, independent of $|y|$), contributing at most $h + 1$ classes.

\end{itemize}
\end{enumerate}
Summing Cases 1--6 and substituting $h \le N - 3$ gives
\begin{align*}|\mathrm{Synt}(\mathcal{L}_1)| &\le 1 + 1 + 1 + (h + 2) + (h + 3) + (h + 3) + \frac{h(h+1)}{2} + 2h + (h + 1) \\ &\le (h + 1)^2 + 5(h + 1) + 5 \le N^2 + 3N + 5.\end{align*}
For $M_{\mathrm{zf}, 2}$, applying the same analysis to $\psi(\{u\})$ and $\psi(\mathcal{L}_1) \subseteq \{a, b\}^*$ (whose minimal deterministic automaton is obtained by expanding each transition of the $(h + 5)$-state minimal DFA of $\mathcal{L}_1$ into the comma-free $5$--$8$-letter paths $\psi(g_i)$) likewise yields $|\mathrm{Synt}(\psi(\mathcal{L}_1))| = O(h^2) = O(N^2)$. $\square$

\subsection{Optimal Two-Generator Bounded-Index Nil Residually Finite Monoid ($x^7 = 0$) with $2^{\Omega(N)}$ Pairwise Quotient Growth}

Proposition 2.3 pinpoints the exact algebraic mechanism needed to force \textbf{every} separating finite quotient of a pair of length-$O(N)$ words to have exponential size $2^{\Omega(N)}$: we must prevent finite quotients from absorbing long powers in nonzero idempotent cycles. We achieve this on \textbf{two generators} by encoding payloads via a \textbf{Thue--Morse binary clock code} whose permitted factor language $F \subseteq \{0, 1\}^*$ avoids all seventh powers $u^7$ ($u \ne \varepsilon$), and forming the Rees quotient by $\{0, 1\}^* \setminus F$. We also resolve a subtle foundational question: although the zero class $\{0, 1\}^* \setminus F$ is \textbf{infinite and non-regular}, the resulting two-generator monoid \textbf{is strictly residually finite} because every \emph{nonzero} congruence class is finite.

\subsubsection{Construction of the Binary Clock Code and Permitted Factor Language $F$}

Let $\tau = (\tau_i)_{i \ge 0} \in \{0, 1\}^{\mathbb{N}}$ be the Thue--Morse sequence, where $\tau_i \in \{0, 1\}$ is the parity of the number of $1$'s in the binary expansion of $i$. Clearly $\tau_0 = 0$, $\tau_{2i} = \tau_i$, and $\tau_{2i + 1} = 1 - \tau_i$, so $\tau$ is the unique fixed point starting with $0$ of the uniform morphism $\sigma(0) = 01$, $\sigma(1) = 10$.

\textbf{Lemma 2.4 (Combinatorial Properties of the Thue--Morse Clock Code).}
\begin{enumerate}
\item \emph{(Linear recurrence window of $\tau$.)} \emph{Every contiguous block of $r \ge 1$ bits occurring anywhere in $\tau$ occurs inside the prefix $\tau[0 : 16r]$ of length $16r$.}
\item \emph{(Cube-freeness of $\tau$; Thue 1912.)} \emph{The sequence $\tau$ contains no cube $u u u$ for any nonempty binary word $u \in \{0, 1\}^+$.}
\item \emph{(Clock encoding and factor language $F$.)} \emph{Define the five-bit terminal marker $D' := 11110$ and, for bits $t, b \in \{0, 1\}$, the eight-bit internal block}
\[B_{t, b} := 1100 t 0 b 0.\]
\emph{For each binary payload $p = p_0 p_1 \cdots p_{\ell - 1} \in \{0, 1\}^*$ ($\ell = |p| \ge 0$), define its clock code}
\[C(p) := D' \, B_{\tau_0, p_0} \, B_{\tau_1, p_1} \cdots B_{\tau_{\ell - 1}, p_{\ell - 1}} \, D'\]
\emph{(of length $8\ell + 10$), and let $F \subseteq \{0, 1\}^*$ be the set of all contiguous substrings (factors) of $C(p)$ over all $p \in \{0, 1\}^*$. Then:}
\begin{itemize}
\item \emph{$D'$ is unbordered (no nonempty proper prefix of $D'$ is a suffix of $D'$) and occurs in $C(p)$ \textbf{only} as the displayed opening prefix and closing suffix; within the internal block stream $B_{\tau_0, p_0} \cdots B_{\tau_{\ell - 1}, p_{\ell - 1}}$, the three-bit word $110$ occurs \textbf{if and only if} it starts an eight-bit block $B_{\tau_j, p_j}$.}
\item \emph{Membership in $F$ is decidable in \textbf{deterministic logarithmic space}.}
\item \emph{(Sharp seventh-power avoidance.)} \emph{No word in $F$ contains $u^7$ for any nonempty $u \in \{0, 1\}^+$, whereas $0^6 \in F$ (occurring inside $B_{0, 0} = 11000000$). Also $01, 10 \in F$.}

\end{itemize}
\end{enumerate}
\emph{Proof.}
\textbf{(1)} Write out $\tau[0 : 8] = 0 1 1 0 1 0 0 1$: all four two-bit words $00$ (at index $5$), $01$ (at index $0$), $10$ (at index $2$), and $11$ (at index $1$) occur as length-$2$ factors inside $\tau[0 : 7]$, hence inside $\tau[0 : 8]$. Given any length-$r$ factor ($r \ge 1$) of $\tau$, choose the least integer $k \ge 0$ with $2^k \ge r$ (so $2^k \le 2r - 1 < 2r$). Partition $\tau = \sigma^k(\tau_0)\sigma^k(\tau_1)\cdots$ into $\sigma^k$-blocks of length $2^k$. Because $r \le 2^k$, the given factor intersects at most two consecutive blocks $\sigma^k(\tau_j)\sigma^k(\tau_{j+1}) = \sigma^k(\tau_j \tau_{j+1})$. Since the two-bit word $\tau_j \tau_{j+1}$ already appears inside $\tau[0 : 8]$, applying $\sigma^k$ places an identical copy of $\sigma^k(\tau_j \tau_{j+1})$---and therefore of our length-$r$ factor---inside $\sigma^k(\tau[0 : 8]) = \tau[0 : 8 \cdot 2^k]$, of length $8 \cdot 2^k < 16r$ (indeed $\le 8r$ for $r=1$ and $\le 8(2r-1) < 16r$ for all $r \ge 1$).

\textbf{(2)} Suppose for contradiction that $\tau$ contains a cube $u u u$, and choose one of \textbf{minimum} period length $\ell = |u| \ge 1$.
\begin{itemize}
\item If $\ell$ is odd: observe that in $\tau$, $\tau_{2i} \ne \tau_{2i+1}$ for every $i \ge 0$, so any equal adjacent pair $\tau_s = \tau_{s+1}$ can occur \textbf{only at an odd start index $s$}. If $u u u$ (of length $3\ell \ge 3$) contained any equal adjacent pair at absolute index $s$ inside the first two copies (or last two copies) of $u$, shifting by $+\ell$ (or $-\ell$) stays inside $u u u$ (since $|u u u| - 1 = 3\ell - 1$, any index $s \le 3\ell - 2$ satisfies either $s + \ell \le 3\ell - 2$ when $s \le 2\ell - 2$, or $s - \ell \ge 0$ when $s \ge 2\ell - 1 \ge \ell$). Because $\ell$ is odd, $s \pm \ell$ has the \textbf{opposite parity} to $s$, yielding an equal adjacent pair at an even index---impossible. Hence $u u u$ contains no equal adjacent pair at all, so $u u u$ alternates $0101\cdots$ or $1010\cdots$. An alternating string cannot have odd period $\ell$ (comparing index $0$ and index $\ell$ in $u u u$ gives opposite bits since $\ell$ is odd), a contradiction.
\item If $\ell$ is even: write $\ell = 2\ell'$ ($\ell' \ge 1$). Aligning with the unique even indices inside $u u u$ (starting at position $0$ or $1$ of $u u u$), there are at least $3\ell'$ consecutive even global indices $2i_0, 2(i_0+1), \dots, 2(i_0 + 3\ell' - 1)$ inside $u u u$, which are periodic with period $2\ell$ in $\tau$. Using $\tau_{2i} = \tau_i$, the sequence $\tau_{i_0}, \dots, \tau_{i_0 + 3\ell' - 1}$ is a cube of period $\ell' = \ell / 2 < \ell$ in $\tau$, contradicting minimality of $\ell$.

\end{itemize}
\textbf{(3)} \emph{Delimiter and block structure:} The proper prefixes of $D' = 11110$ are $1, 11, 111, 1111$ (all ending in $1$), whereas its proper suffixes all end in $0$, so $D'$ is unbordered. Inside any block $B_{t, b} = 1100 t 0 b 0$, runs of $1$'s have length at most $2$ (only at offsets $0, 1$, since offsets $2, 3, 5, 7$ are $0$), and the trailing $0$ at offset $7$ prevents $1$'s from merging across block boundaries or with the opening $D'$ (which ends in $0$). At the junction between the last block (ending in $0$) and the closing $D' = 11110$, the run of $1$'s is $1111$, which belongs entirely to the closing $D'$. Thus $1111$ (and hence $D' = 11110$) never occurs except at the two ends of $C(p)$, and within the internal block stream $110$ occurs precisely at offset $0$ of each $B_{\tau_j, p_j}$.

\emph{Deterministic logspace membership in $F$:} Let $z \in \{0, 1\}^*$ have length $N$. If $N = 0$, accept. Otherwise, in any realization of $z$ as a factor of $C(p)$, $z$ touches at most $\lceil N / 8 \rceil + 1 \le N + 1$ consecutive internal blocks $B_{\tau_j, p_j}$:
\begin{itemize}
\item If $z$ intersects the opening $D'$, those blocks form a prefix of indices $0, 1, \dots, r - 1$ with $r \le N + 1$, so we may truncate or pad $p$ to length $\ell \le N + 1$ (exact length $\ell$ if $z$ also touches the closing $D'$).
\item If $z$ does not intersect the opening $D'$, the $r \le N + 1$ touched clock bits $\tau_j \cdots \tau_{j + r - 1}$ occur, by (1), at some start index $j' \le 16r$ inside $\tau[0 : 16(N + 1)]$. Because each payload bit $p_i$ appears at only \textbf{one} position in $C(p)$ (offset $6$ of block $i$), the payload bits outside the $r$ touched blocks are completely unconstrained, and each visible payload bit inside $z$ is constrained to a single literal bit of $z$. If $z$ touches the closing $D'$, we simply end the candidate payload right after the last touched block (length $\ell = j' + r \le 17(N + 1)$); otherwise we take $\ell = 17(N + 1)$.

\end{itemize}
Thus $z \in F$ if and only if $z$ matches a contiguous template of $C(p)$ for some payload length $0 \le \ell \le 17(N + 1)$ and some start offset $0 \le s \le 8\ell + 10 - N$, where payload slots (offset $6$ of each block) match wildcards $\{0, 1\}$ and all fixed/clock bits match literally. A deterministic logspace machine enumerates $(\ell, s)$ using $O(\log(N + 2))$-bit counters and checks each index $0 \le t < N$ of $z$ by computing $(s + t)$'s block index $i = \lfloor (s + t - 5)/8 \rfloor$ and intra-block offset $(s + t - 5) \bmod 8$, evaluating $\tau_i$ as the parity of the binary popcount of $i$ in $O(\log(N + 2))$ space.

\emph{Seventh-power avoidance:} Suppose for contradiction that $u^7 \in F$ for some $u \in \{0, 1\}^+$ of length $\ell = |u| \ge 1$, occurring inside some $C(p)$.
\begin{itemize}
\item \emph{Case A ($u^7$ contains a complete copy of $D' = 11110$):} A $5$-bit substring inside $u^7$ (of length $7\ell$) can begin at any of the $7\ell - 4$ offsets $0, 1, \dots, 7\ell - 5$. If $D'$ begins at offset $s_0 \le 7\ell - 5$, write $s_0 = q \ell + r_0$ with $0 \le r_0 \le \ell - 1$. For $\ell = 1$, $7\ell - 4 = 3$, giving $3$ occurrences of $D'$; for $\ell \ge 2$, $r_0 + 2\ell \le 3\ell - 1 \le 7\ell - 5$ (since $4\ell \ge 8 > 4$), so $r_0, r_0 + \ell, r_0 + 2\ell$ are \textbf{three} distinct valid $5$-bit start offsets in $u^7$ congruent to $s_0 \pmod \ell$. By $\ell$-periodicity of $u^7$, $D'$ occurs at all three offsets, contradicting the fact that $C(p)$ contains only two occurrences of $D'$.
\item \emph{Case B ($u^7$ contains no complete $D'$):} Then $u^7$ can overlap the opening $D'$ in at most its last $4$ bits and the closing $D'$ in at most its first $4$ bits. Trimming at most $4$ bits from each end of $u^7$ leaves a contiguous substring $S$ of the internal block stream $B_{\tau_0, p_0} \cdots B_{\tau_{|p|-1}, p_{|p|-1}}$ of length $|S| \ge 7\ell - 8$, still periodic with period $\ell$.
\begin{itemize}
\item \emph{If $\ell = 1$:} In $C(p)$, the longest run of $0$'s is $6$ (in $B_{0, 0} = 11000000$, followed immediately by $11$ of the next $B$ or $D'$), and the longest run of $1$'s is $4$ (in $D' = 11110$, preceded by $0$ if after a block and followed by $0$), so neither $0^7$ nor $1^7$ belongs to $F$.
\item \emph{If $\ell = 2$:} Period-$1$ words $00, 11$ are excluded by $\ell = 1$, leaving $u \in \{01, 10\}$. Then $u^7$ has length $14$ and contains \textbf{no} adjacent pair $11$. However, in $C(p) = D' B_0 \cdots B_{|p|-1} D'$, consecutive starts of $11$-pairs occur at indices $0$ (start of opening $D'$), $5 + 8j$ ($0 \le j < |p|$, start of $B_j$), and $5 + 8|p|$ (start of closing $D'$): adjacent $11$-starts are spaced by at most $8$ positions ($5$ at the first step, $8$ thereafter), with $0$ bits before the first $11$ and only $3$ bits after the final $11$ (positions $5 + 8|p| + 2, +3, +4$ of $11110$, where in fact $11$ occurs up to $5 + 8|p| + 2$, leaving only $2$ bits). Any $11$-free factor can contain at most the second \texttt{1} of one $11$-pair and the first \texttt{1} of the next $11$-pair, so its length is at most $(8 - 2) + 2 = 8 < 14$ (at most $8$, e.g., $10010101$ has length $8$). Hence $(01)^7, (10)^7 \notin F$.
\item \emph{If $\ell \ge 3$:} Then $|S| \ge 7\ell - 8 = \ell + (6\ell - 8) \ge \ell + 10$. Within the first $8$ positions of $S$ (offsets $0 \le \delta \le 7$), a new $8$-bit block $B$ begins with $110$ (fitting inside $[0, 10) \subseteq [0, |S|)$). Because $\delta + \ell + 3 \le 7 + \ell + 3 = \ell + 10 \le |S|$, the $\ell$-shifted three-bit window $[\delta + \ell, \delta + \ell + 3)$ also lies wholly inside $S$, and by $\ell$-periodicity equals $110$. Because $110$ occurs in the internal block stream \textbf{only} at offsets $\equiv 0 \pmod 8$, we obtain $8 \mid \ell$. In particular $\ell \ge 8$, so $|S| \ge 7\ell - 8 \ge 6\ell$. Starting at the block boundary $\delta \le 7 < \ell$, the remaining suffix of $S$ has length $|S| - \delta > 6\ell - \ell = 5\ell > 3\ell$, hence contains $3 \cdot (\ell / 8)$ complete consecutive $8$-bit blocks periodic with period $\ell$. Reading offset $4$ (the clock bit $\tau_j$) of each of these $3(\ell / 8)$ blocks produces a \textbf{cube} of period $\ell / 8 \ge 1$ in $\tau$, contradicting (2).

\end{itemize}
\end{itemize}
Finally, $0^6$ occurs at offsets $2 \dots 7$ of $B_{0, 0} = 11000000 \in F$, and both $01$ and $10$ occur in $B_{0, 1} = 11000010 \in F$. $\square$

\subsubsection{The Quotient Monoid $M_{\mathrm{rf}, 2}$, Residual Finiteness, and Exponential Finite-Quotient Obstruction}

Let $R$ be any decidable equivalence relation on binary payloads $p \in \{0, 1\}^*$ with finite equivalence classes and a deterministic logspace complete invariant. Define the two-generator monoid $M_{\mathrm{nil}}(R)$ on $\{0, 1\}$ by collapsing $\{0, 1\}^* \setminus F$ to an absorbing zero element $0_M$ (equivalently, imposing $z = 0^7$ for every $z \in \{0, 1\}^* \setminus F$) and adjoining the coded relations
\[C(p) = C(q) \qquad (p \, R \, q).\]

Let us Instantiate $R = R_{\mathrm{lex}}$ (so that the \textbf{same} fixed monoid $M_{\mathrm{rf}, 2} := M_{\mathrm{nil}}(R_{\mathrm{lex}})$ simultaneously achieves all uncompressed \emph{and} SLP-compressed theorems of Section 3): fix a deterministic single-tape polynomial-time CNF-SAT verifier machine $\mathcal{M}$ on formulas $x$ ($n = |x|$, allowing an ignored two-bit prefix tag \texttt{01} or \texttt{10} so that there exist two distinct accepted formulas $x_0, x_1$ of fixed constant length $n_0$ sharing a common satisfying assignment $w_0$), with fixed polynomial tape-width and step-count bound $W(n)$. For each valid formula $x$ ($n = |x|$) and integer $m \ge 2$, let $B_m \in \{0, 1\}^{m 2^m}$ denote the concatenation in lexicographic order of all $2^m$ binary words of length $m$, and form one payload class uniting the single \textbf{anchor}
\[a^*(x, m) := 0 \, \gamma(x) \, 1^m 0 \, B_m\]
with all \textbf{certified witness payloads}
\[b^*(x, m, w, H) := 1 \, \gamma(x) \, 1^m 0 \, w H,\]
where $w \in \{0, 1\}^n$ satisfies $x$ and $H$ is the unique fixed-width binary encoding of the accepting $W(n) \times W(n)$ space-time computation tableau of $\mathcal{M}(x, w)$ (note that if one omits $H$ and uses a direct logspace verifier $V(x, w)$, all explicit-word results below hold identically; retaining the unique deterministic tableau $H$ per accepted $w$ preserves class cardinality $\le 1 + 2^n$ while also enabling polynomial-time SLP-compressed verification in Section 3). Every other binary string is a singleton class of $R_{\mathrm{lex}}$.

\textbf{Lemma 2.5 (Residual Finiteness of Bounded-Index Nil Monoids with Infinite Non-Regular Zero Classes).}
\emph{For every equivalence relation $R$ on $\{0, 1\}^*$ with finite classes, the monoid $M = M_{\mathrm{nil}}(R)$ has the following structure:}

\begin{enumerate}
\item \emph{(Exact partition of congruence classes.)} \emph{The congruence classes of $M$ on $\{0, 1\}^*$ are:}
\begin{itemize}
\item \emph{the identity class $[1_M] = \{\varepsilon\}$;}
\item \emph{the absorbing zero class $[0_M] = \{0, 1\}^* \setminus F$ (infinite and non-regular);}
\item \emph{for each whole code $C(p) \in F$, the finite class $[C(p)]_M = \{C(q) : q \, R \, p\}$;}
\item \emph{for every other permitted factor $u \in F$ not of the form $C(p)$, the literal singleton $\{u\}$.}
\end{itemize}
\item \emph{(Residual finiteness via syntactic monoids of nonzero classes.)} \emph{Although $[0_M] = \{0, 1\}^* \setminus F$ is non-regular (so $\mathrm{Synt}([0_M])$ is infinite), \textbf{every nonzero element} $x \in M \setminus \{0_M\}$ has a \textbf{finite} congruence class $L_x = [x]_M \subseteq F$. For every pair of distinct elements $x \ne y$ in $M$ (including $y = 0_M$), choosing the nonzero member (say $x \ne 0_M$) yields a \textbf{finite} syntactic monoid $\mathrm{Synt}(L_x)$ through which $M$ factors surjectively and which separates $x$ from $y$. In particular, $M$ is \textbf{residually finite}.}
\item \emph{(Universal length-$N$ Rees quotient for $R = R_{\mathrm{lex}}$.)} \emph{For $M_{\mathrm{rf}, 2} = M_{\mathrm{nil}}(R_{\mathrm{lex}})$ and every $N \ge 0$, there exists a single finite quotient $\pi_N : M_{\mathrm{rf}, 2} \twoheadrightarrow Q_N$ of cardinality $|Q_N| \le 2^{O(N + 1)}$ (whose multiplication table is deterministically constructible in $2^{O(N + 1)}$ time) that simultaneously separates \textbf{all} distinct elements of $M_{\mathrm{rf}, 2}$ having representatives of length at most $N$ (including $0_M$).}

\end{enumerate}
\emph{Proof.}
\textbf{(1)} By Lemma 2.4(3), $D'$ occurs in $C(p)$ \textbf{only} at its two ends. Therefore, if $C(p)$ occurs as a contiguous substring of some word $z \in F$ (which is itself a substring of some $C(r)$), the two occurrences of $D'$ in $C(p)$ must coincide with the two terminal occurrences of $D'$ in $C(r)$, forcing $z = C(p) = C(r)$. Thus a relation $C(p) \leftrightarrow C(q)$ can apply inside a word $z \in F$ \textbf{only} when $z = C(p)$ is an entire code, in which case the rewrite produces $C(q) \in F$. Conversely, no step $C(p) \leftrightarrow C(q)$ can take a word outside $F$ into $F$ (as its inverse would take a word in $F$ outside $F$), and all words in $\{0, 1\}^* \setminus F$ are equated to $0_M$. Because $F$ is factor-closed, $\{0, 1\}^* \setminus F$ is a two-sided ideal of $\{0, 1\}^*$, yielding the stated congruence classes.

\textbf{(2)} Let $x, y \in M$ with $x \ne y$. At least one of $x, y$ is nonzero; without loss of generality $x \ne 0_M$. By (1), $L_x := [x]_M \subseteq F$ is a \textbf{finite} language over $\{0, 1\}$, so $L_x$ is regular and its syntactic monoid $\mathrm{Synt}(L_x) = \{0, 1\}^* / \equiv_{L_x}$ is finite. Let $u, v \in \{0, 1\}^*$ satisfy $u =_M v$. Since $=_M$ is a congruence on $\{0, 1\}^*$, for all contexts $\alpha, \beta \in \{0, 1\}^*$ we have $\alpha u \beta =_M \alpha v \beta$. Because $L_x = [x]_M$ is an equivalence class of $=_M$, $\alpha u \beta \in L_x \iff [\alpha u \beta]_M = x \iff [\alpha v \beta]_M = x \iff \alpha v \beta \in L_x$. (In particular, for every $z \in [0_M] = \{0, 1\}^* \setminus F$ and all $\alpha, \beta \in \{0, 1\}^*$, $[\alpha z \beta]_M = 0_M \ne x$, so the entire infinite non-regular zero class $[0_M]$ collapses into the single syntactic zero class of $\mathrm{Synt}(L_x)$) Hence $\{0, 1\}^* \twoheadrightarrow \mathrm{Synt}(L_x)$ factors through a surjective monoid homomorphism $\bar\pi : M \twoheadrightarrow \mathrm{Synt}(L_x)$. With empty contexts $\alpha = \beta = \varepsilon$, any representative of $x$ lies in $L_x$ while any representative of $y$ lies outside $L_x$, so $\bar\pi(x) \ne \bar\pi(y)$.

\textbf{(3)} For $N \ge 0$, let $B_N = \{u \in \{0, 1\}^* : |u| \le N\}$, let $W_N \subseteq F$ be the union of all \textbf{nonzero} congruence classes $[u]_{M_{\mathrm{rf}, 2}}$ meeting $B_N$ (including $\{\varepsilon\}$), and let $F_N \subseteq F$ be the set of all contiguous substrings of words in $W_N$. Clearly $F_N$ is factor-closed; we check that $F_N$ is \textbf{saturated} under $=_{M_{\mathrm{rf}, 2}}$. No word in $F_N$ lies in $[0_M]$ (since $W_N \subseteq F$ and $F$ is factor-closed). If $v \in F_N$ is equivalent in $M_{\mathrm{rf}, 2}$ to $v' \ne v$, then $[v]_{M_{\mathrm{rf}, 2}}$ is non-singleton and nonzero, so by (1) $v = C(p)$ and $v' = C(q)$ with $p \, R_{\mathrm{lex}} \, q$. Since $v \in F_N$, $v = C(p)$ is a substring of some $z \in W_N \subseteq F$, which as proved in (1) forces $z = C(p) = v$, hence $v' = C(q) \in [z]_{M_{\mathrm{rf}, 2}} \subseteq W_N \subseteq F_N$. Thus $\{0, 1\}^* \setminus F_N$ is a saturated two-sided ideal containing $[0_M]$, so collapsing $M_{\mathrm{rf}, 2} \setminus \{[u] : u \in F_N\}$ to zero produces a Rees quotient $Q_N$ in which all elements represented in $B_N$ (including $0_M$ when $N \ge 5$, or mapped to the quotient zero) remain pairwise distinct.

To bound $|Q_N| \le |F_N| + 1$: there are fewer than $2^{N+1}$ words $u \in B_N$. If $[u]$ is a singleton, it contributes $1$ word of length $\le N$. If $[u]$ is a whole-code class $(x, m)$, then $u = C(p)$ has $|u| = 8|p| + 10 \le N$, so $|x| + m < |p| \le N$; the class contains $1$ anchor of length $O(N + m 2^m) \le O(N 2^N)$ and at most $2^{|x|} \le 2^N$ certified witness codes of length $8(2|x| + m + 3 + |x| + O(W(|x|)^2)) + 10 = \mathrm{poly}(N)$. Thus $|W_N| \le 2^{N+1}(1 + 2^N) = 2^{O(N)}$, and every word in $W_N$ has length at most $2^{O(N + 1)}$, contributing at most $(\text{length} + 1)^2 = 2^{O(N + 1)}$ factors to $F_N$. Hence $|Q_N| = 2^{O(N + 1)}$. $\square$

We now assemble the full optimal two-generator theorem, proving the sharp $x^7 = 0$ identity, the \textbf{unconditional $2^{\Omega(N)}$ pairwise finite-quotient lower bound across all finite quotients}, non-finite presentability over \emph{every} finite generating set, and the local finite-dimensional $\mathbb{F}_2$-algebra properties.

\textbf{Theorem 2.6 (Optimal Two-Generator Residually Finite Monoid $M_{\mathrm{rf}, 2}$).}
\emph{The fixed two-generator residually finite monoid $M_{\mathrm{rf}, 2} = M_{\mathrm{nil}}(R_{\mathrm{lex}})$ satisfies:}

\begin{enumerate}
\item \emph{(Sharp bounded-index nilpotency and generating rank.)} \emph{The generating rank of $M_{\mathrm{rf}, 2}$ is $2$ ($[01] \ne [10]$), every nonidentity element $x \in M_{\mathrm{rf}, 2} \setminus \{1\}$ satisfies $x^7 = 0_M$, and this exponent is sharp ($[0]^6 \ne 0_M$).}
\item \emph{(Logspace invariant and explicit canonization $\iff \mathsf{P} = \mathsf{NP}$.)} \emph{$M_{\mathrm{rf}, 2}$ has a deterministic logspace complete word invariant, and admits a deterministic polynomial-time canonical word function if and only if $\mathsf{P} = \mathsf{NP}$.}
\item \emph{(Unconditional $2^{\Omega(N)}$ pairwise finite-quotient lower bound.)} \emph{There exists a sequence of pairs of words $(u_m, v_m)_{m \ge 2}$ in $\{0, 1\}^*$ with $|u_m| = |v_m| = \Theta(m)$ and $u_m \not=_{M_{\mathrm{rf}, 2}} v_m$ such that \textbf{every} finite monoid $Q$ and monoid homomorphism $\varphi : M_{\mathrm{rf}, 2} \to Q$ satisfying $\varphi([u_m]) \ne \varphi([v_m])$ obeys}
\[|Q| \ge 8 m 2^m + 12 = 2^{\Omega(|u_m|)}.\]
\item \emph{(Intrinsic non-finite presentability.)} \emph{$M_{\mathrm{rf}, 2}$ admits \textbf{no finite monoid presentation} over any finite generating set.}
\item \emph{(Contracted local $\mathbb{F}_2$-algebra.)} \emph{The two-generated contracted monoid algebra $A_{\mathrm{rf}, 2} := \mathbb{F}_2[M_{\mathrm{rf}, 2}] / \mathbb{F}_2 0_M$ is residually finite-dimensional through \textbf{local} finite-dimensional $\mathbb{F}_2$-algebras with residue field $\mathbb{F}_2$, has a deterministic logspace complete invariant on sparse word sums, and admits a polynomial-time canonical sparse representative function if and only if $\mathsf{P} = \mathsf{NP}$.}

\end{enumerate}
\emph{Proof.}
\textbf{(1)} By Lemma 2.4(3) and Lemma 2.5(1), $01, 10 \in F$ are distinct singleton classes, so $M_{\mathrm{rf}, 2}$ is noncommutative of generating rank $2$. Every nonidentity element $x \ne 1_M$ is represented by either a zero word (where $0_M^7 = 0_M$) or a nonempty word $u \in F \setminus \{\varepsilon\}$, for which $u^7 \notin F$ by Lemma 2.4(3), giving $x^7 = [u^7] = 0_M$. Since $0^6 \in F$, $[0]^6 \ne 0_M$.

\textbf{(2)} On input $z \in \{0, 1\}^*$ of length $N$:
\begin{enumerate}
\item Run the deterministic logspace membership test for $z \in F$ (Lemma 2.4(3)); if $z \notin F$, output a fixed zero tag $\mathtt{ZERO}$.
\item If $z \in F$, test whether $|z| \ge 10$, $z$ begins and ends with $D' = 11110$, and $8 \mid (|z| - 10)$. By Lemma 2.4(3), this holds if and only if $z = C(p)$ is a whole code. If not, emit a literal singleton tag followed by $z$.
\item If $z = C(p)$, extract virtual payload bits $p_i = z[5 + 8i + 6]$ on demand in $O(\log N)$ space. Test whether $p = a^*(x, m) = 0 \gamma(x) 1^m 0 B_m$ by checking the suffix length $m 2^m$ (with $2^m$ computed via $m$ doublings capped at $N + 1$) and enumerating all $2^m$ binary $m$-tuples in lexicographic order with an $m$-bit counter ($\le \log_2 N$ bits) against the suffix. Test whether $p = b^*(x, m, w, H)$ by checking $|w| = n$ and scanning the $W(n) \times W(n)$ tableau $H$ with $O(\log N)$-bit row/column counters to check the initial configuration on $(x, w)$, every adjacent $3$-cell deterministic transition, and acceptance exclusively in the final row. Emit a class tag with $(x, m)$ if valid, and the literal singleton tag with $z$ otherwise.

\end{enumerate}
By Lemma 2.5(1), this is a deterministic logspace complete invariant for $M_{\mathrm{rf}, 2}$. The equivalence of explicit polynomial-time canonization with $\mathsf{P} = \mathsf{NP}$ follows identically to Theorem 2.2(2) (and will be subsumed in full generality---even allowing SLP-compressed outputs.---by Theorem 3.6 below): for fixed $d$ above the canonizer's polynomial degree times the fixed polynomial degree of $|w H|$ and $m = d\lceil \log_2(n + 2)\rceil + 1$, $|C(a^*(x, m))| > 8 m 2^m$ exceeds the canonizer's output length on $C(b^*(x, m, w, H))$, so canonizing the polynomial-length explicit anchor $C(a^*(x, m))$ and reading bit $11$ ($= p_0$, offset $6$ of $B_{\tau_0, p_0}$ after the $5$-bit $D'$) decides SAT in polynomial time.

\textbf{(3)} Fix two distinct accepted CNF formulas $x_0, x_1$ of equal constant length $n_0 = O(1)$ (differing only in their ignored two-bit prefix \texttt{01} vs. \texttt{10}) sharing an accepted assignment $w_0$ with deterministic tableaux $H_0, H_1$ of fixed constant length. For every $m \ge 2$, define
\[u_m := C(b^*(x_0, m, w_0, H_0)), \qquad v_m := C(b^*(x_1, m, w_0, H_1)).\]
Because $n_0$, $|w_0|$, and $|H_i|$ are fixed constants, $|u_m| = |v_m| = 8(3n_0 + m + 3 + |H_0|) + 10 = 8m + O(1) = \Theta(m)$, while $[u_m] \ne [v_m]$ in $M_{\mathrm{rf}, 2}$ (distinct headers $x_0 \ne x_1$).

Let $\varphi : M_{\mathrm{rf}, 2} \to Q$ be any homomorphism to a finite monoid $Q$ with $\varphi([u_m]) \ne \varphi([v_m])$. Replacing $Q$ by the submonoid $\varphi(M_{\mathrm{rf}, 2}) \subseteq Q$ can only decrease $|Q|$, so assume $\varphi$ is surjective, and let $z_Q := \varphi(0_M)$, which is the absorbing zero of $Q$. Because $\varphi([u_m]) \ne \varphi([v_m])$, at least one of $\varphi([u_m]), \varphi([v_m])$ is distinct from $z_Q$; without loss of generality $\varphi([u_m]) \ne z_Q$. Since $u_m =_{M_{\mathrm{rf}, 2}} A_m := C(a^*(x_0, m))$, we have $\varphi([A_m]) = \varphi([u_m]) \ne z_Q$.

Write the word $A_m = c_1 c_2 \cdots c_L$ as a literal binary string of length $L = |C(a^*(x_0, m))| \ge 8 |B_m| + 10 = 8 m 2^m + 10$, and consider the $L + 1$ prefix products in $Q$:
\begin{gather*}q_k := \varphi([c_1 c_2 \cdots c_k]) \\ (0 \le k \le L), \\ q_0 = 1_Q,\quad q_L = \varphi([A_m]) \ne z_Q.\end{gather*}
First, no $q_k$ equals $z_Q$: if $q_k = z_Q$, then $q_L = q_k \varphi([c_{k+1} \cdots c_L]) = z_Q \varphi([c_{k+1} \cdots c_L]) = z_Q$, contradiction. Second, all $L + 1$ elements $q_0, q_1, \dots, q_L \in Q \setminus \{z_Q\}$ are \textbf{pairwise distinct}. Indeed, suppose $q_i = q_j$ for some $0 \le i < j \le L$, and let $w := c_{i+1} \cdots c_j \in \{0, 1\}^+$ be the \textbf{nonempty} intervening factor, with $g := \varphi([w]) \in Q$. Because $w$ is nonempty, $[w] \ne 1_M$ in $M_{\mathrm{rf}, 2}$ (as $[1_M] = \{\varepsilon\}$), so by (1) we have $[w]^7 = 0_M$, whence $g^7 = \varphi([w]^7) = \varphi(0_M) = z_Q$. On the other hand, $q_j = q_i g$, so $q_i = q_j$ implies $q_i = q_i g$; iterating seven times yields
\[q_i = q_i g = q_i g^2 = \cdots = q_i g^7 = q_i z_Q = z_Q,\]
a contradiction. Therefore $\{q_0, q_1, \dots, q_L, z_Q\}$ are $L + 2$ pairwise distinct elements of $Q$, proving $|Q| \ge L + 2 \ge 8 m 2^m + 12 = 2^{\Omega(|u_m|)}$.

\textbf{(4)} Suppose for contradiction that $M_{\mathrm{rf}, 2}$ had a finite presentation over some finite generating set $\Gamma$. Expressing $0, 1$ as words in $\Gamma^*$, adding $0$ and $1$ with those defining relations, and substituting binary words in $\{0, 1\}^*$ for each $\gamma \in \Gamma$ (Tietze transformations for monoid presentations) yields a \textbf{finite} presentation $M_{\mathrm{rf}, 2} = \langle 0, 1 \mid u_1 = v_1, \dots, u_K = v_K \rangle$ directly on $\{0, 1\}$.

Consider the restricted submonoid $\mathcal{B} := \{B_{0, 0}, B_{1, 0}\}^* \subseteq \{0, 1\}^*$ generated by the two $8$-bit blocks $B_{0, 0} = 11000000$ and $B_{1, 0} = 11001000$.
\begin{itemize}
\item \emph{Claim:} A word $z = B_{t_0, 0} B_{t_1, 0} \cdots B_{t_{r-1}, 0} \in \mathcal{B}$ ($r \ge 1$) belongs to $F$ \textbf{if and only if} $t_0 t_1 \cdots t_{r-1}$ is a contiguous factor of the Thue--Morse sequence $\tau$.
\emph{Proof of Claim:} ($\Leftarrow$) If $t_0 \cdots t_{r-1} = \tau_j \cdots \tau_{j+r-1}$, then $z$ appears literally at blocks $j \dots j+r-1$ of $C(0^{j+r}) \in F$. ($\Rightarrow$) Conversely, if $z \in F$, $z$ occurs inside some $C(p) = D' B_{\tau_0, p_0} \cdots D'$ and starts with $1100$. In $C(p)$, $110$ occurs only at the last $3$ bits of the opening $D' = 11110$ (where the very next bit is the leading \texttt{1} of $B_{\tau_0, p_0}$ or closing $D'$, giving $1101 \ne 1100$), at the last $3$ bits of the closing $D'$ (where there is no next bit), or at offset $0$ of a data block $B_{\tau_j, p_j}$. Thus $z$ must align at offset $0$ of some block $B_{\tau_j, p_j}$, forcing $t_s = \tau_{j+s}$ for all $0 \le s < r$.

\end{itemize}
Now fix the forbidden word $z_{\mathrm{zero}} := D' D' D' \notin F$ (representing $0_M$). For every $z \in \mathcal{B}$, observe that \textbf{every} substring $w$ of $z$ that belongs to $F$ contains no $D'$ (since runs of $1$'s in $\mathcal{B}$ have length $\le 2$), so by Lemma 2.5(1) $[w]_{M_{\mathrm{rf}, 2}} = \{w\}$ is a \textbf{literal singleton}. Consequently, in our finite presentation $\langle 0, 1 \mid u_1 = v_1, \dots, u_K = v_K \rangle$, no nontrivial relation $u_s = v_s$ ($u_s \ne v_s$) can have either side belonging to $F \cap \mathrm{Substr}(\mathcal{B})$; every nontrivial relation side occurring inside a word $z \in \mathcal{B}$ must itself lie in $\{0, 1\}^* \setminus F$.
\begin{itemize}
\item If $z \in \mathcal{B} \setminus F$, then $z =_{M_{\mathrm{rf}, 2}} z_{\mathrm{zero}}$ and $z \ne z_{\mathrm{zero}}$ literally, so there exists a first nontrivial rewrite step $z \to z'$, forcing $z$ to contain at least one forbidden side $w \in \mathcal{F}_0 := (\{u_1, \dots, u_K, v_1, \dots, v_K\} \setminus F)$ from the finite presentation.
\item Conversely, if $z \in \mathcal{B}$ contains any $w \in \mathcal{F}_0 \subseteq \{0, 1\}^* \setminus F$, then $z \notin F$ by factor closure of $F$.

\end{itemize}
Therefore $F \cap \mathcal{B} = \mathcal{B} \setminus \{0, 1\}^* \mathcal{F}_0 \{0, 1\}^*$ is the intersection of the regular language $\mathcal{B}$ with the complement of a finitely generated two-sided ideal---hence a \textbf{regular language}. Taking the inverse image of the regular language $F \cap \mathcal{B}$ under the injective monoid homomorphism $\beta : \{0, 1\}^* \to \{0, 1\}^*$ defined by $\beta(0) = B_{0, 0}$, $\beta(1) = B_{1, 0}$ would make $\beta^{-1}(F \cap \mathcal{B}) = \mathrm{Fact}(\tau)$ (the set of all finite contiguous factors of $\tau$) a \textbf{regular language}. Yet $\mathrm{Fact}(\tau)$ is infinite (it contains words of every length $r \ge 0$), and by the pumping lemma every infinite regular language contains $x y^3 z$ for some nonempty $y \in \{0, 1\}^+$, hence contains a cube $y^3$---contradicting Lemma 2.4(2). Thus $M_{\mathrm{rf}, 2}$ is not finitely presentable.

\textbf{(5)} In the contracted algebra $A_{\mathrm{rf}, 2} = \mathbb{F}_2[M_{\mathrm{rf}, 2}] / \mathbb{F}_2 0_M$, discard zero terms ($z \notin F$) before computing odd multiplicities for the logspace sparse invariant and sparse canonization equivalence (which then follow identically to Theorem 2.2(3)). For each universal finite quotient $Q_N$ of Lemma 2.5(3), consider its contracted finite-dimensional algebra $A_N := \mathbb{F}_2[Q_N] / \mathbb{F}_2 0_{Q_N}$. Every nonidentity nonzero basis element $q \in Q_N \setminus \{1, 0_{Q_N}\}$ satisfies $q^7 = 0$ in $A_N$, and by the prefix-product pigeonhole argument of (3), any product of $|Q_N|$ elements from $Q_N \setminus \{1, 0_{Q_N}\}$ vanishes in $Q_N$ (hence in $A_N$). Therefore the augmentation ideal $\mathfrak{m}_N := \mathrm{span}_{\mathbb{F}_2}(Q_N \setminus \{1, 0_{Q_N}\}) \triangleleft A_N$ satisfies $\mathfrak{m}_N^{|Q_N|} = 0$ (nilpotent) with $A_N / \mathfrak{m}_N \cong \mathbb{F}_2$. Every element $1 + \eta \in A_N \setminus \mathfrak{m}_N$ ($\eta \in \mathfrak{m}_N$) has inverse $\sum_{j=0}^{|Q_N|-1} \eta^j$, so $A_N$ is a \textbf{finite-dimensional local $\mathbb{F}_2$-algebra} with maximal ideal $\mathfrak{m}_N$ and residue field $\mathbb{F}_2$. Given $0 \ne \alpha \in A_{\mathrm{rf}, 2}$, choosing $N$ at least the maximum length of representatives of $\mathrm{supp}(\alpha)$ maps all elements of $\mathrm{supp}(\alpha)$ to distinct nonzero basis elements of $A_N$, proving residual finite-dimensionality through local $\mathbb{F}_2$-algebras. $\square$

\textbf{Theorem 2.7 (Bounded Multiplicity $b + 1$ and the $\mathsf{P} = \mathrm{UP}$ Threshold in Two-Generator $x^7 = 0$ Monoids).}
\emph{Fix an integer $b \ge 1$, and let $\mathrm{UP}_{\le b}$ denote the class of languages recognized by polynomial-time witness verifiers having at most $b$ accepting witnesses per input. There exists an explicit family $\{M_V\}_{V}$ of two-generator residually finite $x^7 = 0$ monoids (sharing all structural, non-finitely-presentable, and local-algebra properties of Theorem 2.6) in which \textbf{every nonzero congruence class has at most $b + 1$ word representatives}, such that every member of the family admits a deterministic polynomial-time canonical word function (explicit or SLP-compressed) \textbf{if and only if} $\mathsf{P} = \mathrm{UP}_{\le b}$, which is equivalent to $\mathsf{P} = \mathrm{UP}$.}

\emph{Proof.}
Let $V(x, w)$ be any polynomial-time verifier with fixed witness-length bound $p(|x|)$ and at most $b$ accepting witnesses per $x$. For pairs $y = (x, r)$ consisting of an input $x$ and a candidate witness prefix $r$, define a witness for $y$ to be a pair $(w, H)$ where $w$ extends $r$, $V(x, w) = 1$, and $H$ is the unique fixed-layout deterministic accepting computation tableau of $V(x, w)$. Because $H$ is uniquely determined by $(x, w)$, each $y = (x, r)$ has at most $b$ accepted pairs $(w, H)$. Construct $M_V := M_{\mathrm{nil}}(R_V)$ using $a^*(y, m) = 0 \gamma(y) 1^m 0 B_m$ and $b^*(y, m, w, H) = 1 \gamma(y) 1^m 0 w H$. By Lemma 2.5(1), every nonzero congruence class of $M_V$ is either a literal singleton (size $1 \le b + 1$) or a whole-code class $[C(a^*(y, m))]$ consisting of $1$ anchor and at most $b$ certified witness codes---hence of cardinality at most $b + 1$.

If $M_V$ admits a polynomial-time canonical word function (or SLP-compressed canonical word function, using the stride-$8$ grammar lower bound proved in Section 3.1 below), choosing $d$ above the canonizer's polynomial degree times the polynomial degree of $|w H|$ and evaluating the canonizer on $C(a^*((x, r), m))$ at $r = \varepsilon$ decides $\{x : \exists w,\; V(x, w) = 1\}$ in deterministic polynomial time; across all $V$, this yields $\mathsf{P} = \mathrm{UP}_{\le b}$. Conversely, the prefix language $L_{\mathrm{pref}}(V) = \{(x, r) : \exists w \text{ extending } r,\; V(x, w) = 1\}$ itself belongs to $\mathrm{UP}_{\le b}$ (at most $b$ completions $w$ exist). Under $\mathsf{P} = \mathrm{UP}_{\le b}$, on any input word $z \in \{0, 1\}^*$ we test $z \in F$ (returning $D' D' D'$ if $z \notin F$), test whether $z = C(p)$ is a whole code belonging to a class $(y, m)$ with $y = (x, r)$, and if so query $L_{\mathrm{pref}}(V)$ bit-by-bit from $r$ to find the lexicographically first accepting witness $w^*$ extending $r$ (emitting $C(b^*(y, m, w^*, H^*))$ if one exists, and $C(a^*(y, m))$---which equals $z$ itself.---if none exists).

Finally, $\mathsf{P} = \mathrm{UP} \iff \mathsf{P} = \mathrm{UP}_{\le b}$ for every fixed $b \ge 1$: $\mathrm{UP} = \mathrm{UP}_{\le 1} \subseteq \mathrm{UP}_{\le b}$ gives ($\Leftarrow$). For ($\Rightarrow$), assume $\mathsf{P} = \mathrm{UP}$ and induct on $b \ge 1$: for any $\mathrm{UP}_{\le b}$ verifier $V$, the language $E_b := \{x : V(x, \cdot) \text{ has **exactly** } b \text{ accepting witnesses}\}$ belongs to $\mathrm{UP}$ (guess $w_1 <_{\mathrm{lex}} w_2 <_{\mathrm{lex}} \cdots <_{\mathrm{lex}} w_b$ and accept iff all $b$ satisfy $V(x, w_i) = 1$; since $V$ has at most $b$ witnesses, at most \textbf{one} strictly increasing $b$-tuple exists). Under $\mathsf{P} = \mathrm{UP}$, $E_b \in \mathsf{P}$; define $V'(x, w) := \mathbf{1}[x \notin E_b] \land V(x, w)$, which is a polynomial-time $\mathrm{UP}_{\le b-1}$ verifier, so $L(V) = E_b \cup L(V') \in \mathsf{P}$ by induction. $\square$

\section{The Straight-Line Program and Grammar-Compressed Word Canonization Trilogy}

When anchor lengths grow superpolynomially in witness lengths, a natural objection is that unary zero padding $0^{2^m}$ or $0^{(n+2)^d}$ owes its canonization hardness solely to \emph{explicit} output length: an acyclic straight-line program (SLP) of $O(m)$ rules generates $0^{2^m}$ by repeated doubling, making compressed anchor-writing unconditionally polynomial-time. Replacing unary padding by the lexicographic universal word $B_m$---and weaving $B_m$ through the Thue--Morse clock code and deterministic space-time computation tableaux---yields a complete three-part theory of grammar-compressed algebraic canonization:

\begin{enumerate}
\item \textbf{Exact Combinatorial Substring Bounds and Explicit Polynomial Grammar Gaps} (Section 3.1);
\item \textbf{Logspace Uncompressed + Deterministic Polynomial-Time SLP-Compressed Complete Invariants and Word Problems} (Section 3.2);
\item \textbf{$\mathsf{P} = \mathsf{NP}$ Equivalence of Compressed Canonization, Two-Sided Skew-Linear Algebra Systems, and Crossover Thresholds} (Section 3.3).

\end{enumerate}
\subsection{Combinatorial Substring Bounds and Explicit Polynomial Grammar Gaps}

An \emph{acyclic binary straight-line program (SLP)} $G = (R_0, R_1, \dots, R_{N-1})$ is a finite sequence of rules where each rule $R_k$ ($0 \le k < N$) is either:
\begin{itemize}
\item a \emph{terminal rule} emitting $\varepsilon$ or a single bit $b \in \{0, 1\}$, or
\item a \emph{concatenation rule} $\mathrm{concat}(i, j)$ with strictly earlier indices $0 \le i, j < k$.

\end{itemize}
Evaluating $R_0, \dots, R_{N-1}$ sequentially assigns to each $R_k$ an expanded binary word $w_k \in \{0, 1\}^*$ (with $w_k = w_i w_j$ when $R_k = \mathrm{concat}(i, j)$); write $\mathrm{Out}(G) := \{w_0, \dots, w_{N-1}\}$ and let $r(G) := |\{k : R_k \text{ is a concatenation rule}\}|$ denote the number of concatenation rules in $G$. For every integer $m \ge 1$, let
\[\mathcal{S}_m(G) := \bigl\{ s \in \{0, 1\}^m : \exists w \in \mathrm{Out}(G),\; s \text{ is a contiguous substring of } w \bigr\}\]
denote the set of all distinct contiguous length-$m$ substrings occurring across all rule expansions of $G$.

\textbf{Lemma 3.1 (Single-Join Charging Bound).}
\emph{Let $m \ge 1$ and let $u, v \in \{0, 1\}^*$ be arbitrary binary words (possibly with $|u| < m$ or $|v| < m$). For each integer $k \in \{1, \dots, m - 1\}$, define the cross-candidate word}
\[\chi_{m, u, v}(k) := u\bigl[\max(0, |u| - k) : |u|\bigr] \cdot v\bigl[0 : \min(|v|, m - k)\bigr].\]
\emph{Then every contiguous length-$m$ substring $s$ of $u v$ either is a contiguous length-$m$ substring of $u$, is a contiguous length-$m$ substring of $v$, or equals $\chi_{m, u, v}(k)$ for some $k \in \{1, \dots, m - 1\}$. Consequently, for any finite collection $\mathcal{W} \subseteq \{0, 1\}^*$ already containing $u$ and $v$, adjoining $u v$ increases the total number of distinct contiguous length-$m$ substrings across $\mathcal{W}$ by at most $m - 1$.}

\emph{Proof.}
Let $s = (u v)[i : i + m]$ be a contiguous length-$m$ substring of $u v$, where $0 \le i$ and $i + m \le |u| + |v|$.
\begin{itemize}
\item If $i + m \le |u|$, then $s = u[i : i + m]$ is a contiguous length-$m$ substring of $u$.
\item If $i \ge |u|$, then $0 \le i - |u|$ and $(i - |u|) + m \le |v|$, so $s = v[i - |u| : i - |u| + m]$ is a contiguous length-$m$ substring of $v$.
\item Otherwise, $i < |u| < i + m$. Define the \emph{charge} $k := |u| - i$. Because $i < |u|$ and $|u| < i + m$ (with $i \ge 0$ and $i + m \le |u| + |v|$), we have $1 \le k \le m - 1$, $k = |u| - i \le |u|$ (so $\max(0, |u| - k) = |u| - k = i$), and $m - k = i + m - |u| \le |v|$ (so $\min(|v|, m - k) = m - k$). Splitting $(u v)[i : i + m]$ at index $|u|$ yields
\[s = u[i : |u|] \cdot v[0 : i + m - |u|] = u[|u| - k : |u|] \cdot v[0 : m - k] = \chi_{m, u, v}(k).\]

\end{itemize}
Thus every length-$m$ substring of $\mathcal{W} \cup \{u v\}$ belongs to the union of the length-$m$ substrings of $\mathcal{W}$ (since $u, v \in \mathcal{W}$) together with $\{\chi_{m, u, v}(k) : 1 \le k \le m - 1\}$, which has cardinality at most $m - 1$. $\square$

\textbf{Theorem 3.2 (Acyclic SLP Distinct-Substring Bound; cf. Charikar et al. 2005).}
\emph{For every acyclic binary SLP $G$ and every integer $m \ge 2$,}
\[|\mathcal{S}_m(G)| \le r(G) \cdot (m - 1).\]

\emph{Proof.}
Induct on the number of rules $N$ of $G = (R_0, \dots, R_{N-1})$. When $N = 0$, $\mathcal{S}_m(G) = \emptyset$ and $r(G) = 0$. For the inductive step from $G' = (R_0, \dots, R_{N-1})$ to $G = (R_0, \dots, R_{N-1}, R_N)$: by acyclicity, $G'$ is itself acyclic.
\begin{itemize}
\item If $R_N$ is a terminal rule, its output $w_N$ has length $0$ or $1 < 2 \le m$, hence contains no length-$m$ substring. Thus $\mathcal{S}_m(G) = \mathcal{S}_m(G')$ and $r(G) = r(G')$, preserving the bound.
\item If $R_N = \mathrm{concat}(i, j)$ with $0 \le i, j < N$, then $u = w_i \in \mathrm{Out}(G')$, $v = w_j \in \mathrm{Out}(G')$, $\mathrm{Out}(G) = \mathrm{Out}(G') \cup \{u v\}$, and $r(G) = r(G') + 1$. By Lemma 3.1 and the induction hypothesis,
\[|\mathcal{S}_m(G)| \le |\mathcal{S}_m(G')| + (m - 1) \le r(G')(m - 1) + (m - 1) = r(G)(m - 1). \quad \square\]

\end{itemize}
\textbf{Corollary 3.3 (Universal Word $B_m$ and Stride-$8$ Clock-Code Grammar Lower Bounds).}
\emph{For $m \ge 1$, let $B_m \in \{0, 1\}^{m 2^m}$ be the concatenation in lexicographic order of all $2^m$ binary words of length $m$.}

\begin{enumerate}
\item \emph{(Direct $B_m$ bound.)} \emph{For every $m \ge 2$ and every acyclic binary SLP $G$ having at least one rule output $w \in \mathrm{Out}(G)$ that contains $B_m$ as a contiguous substring,}
\[2^m \le r(G) \cdot (m - 1).\]
\item \emph{(Stride-$8$ clock-code bound.)} \emph{For \textbf{any} clock sequence $\tau : \mathbb{N} \to \{0, 1\}$, define $\mathrm{clockEncode}_\tau(p) := B_{\tau_0, p_0} B_{\tau_1, p_1} \cdots B_{\tau_{|p|-1}, p_{|p|-1}}$ where $B_{t, b} = 1100 t 0 b 0$. For every $m \ge 1$ and every acyclic binary SLP $G$ having at least one rule output $w \in \mathrm{Out}(G)$ that contains $\mathrm{clockEncode}_\tau(B_m)$ as a contiguous substring,}
\[2^m \le r(G) \cdot (8m - 1).\]

\end{enumerate}
\emph{Proof.}
First, because there are $2^m$ distinct words in $\{0, 1\}^m$, each of length $m$, flattening their lexicographically ordered list produces $|B_m| = m 2^m$ and embeds every $u \in \{0, 1\}^m$ as a contiguous length-$m$ substring of $B_m$.

\textbf{(1)} If $m \ge 2$ and $B_m$ is a substring of $w \in \mathrm{Out}(G)$, transitivity of the substring relation implies $\{0, 1\}^m \subseteq \mathcal{S}_m(G)$, so $2^m = |\{0, 1\}^m| \le |\mathcal{S}_m(G)| \le r(G)(m - 1)$ by Theorem 3.2.

\textbf{(2)} Define the payload decoder $\pi_{\mathrm{pay}} : \{0, 1\}^* \to \{0, 1\}^*$ on blocks of $8$ bits by reading offset $6$ ($0$-indexed) of each complete $8$-bit block: $\pi_{\mathrm{pay}}(x_0 x_1 x_2 x_3 x_4 x_5 b x_7 \, y) = b \, \pi_{\mathrm{pay}}(y)$, and $\pi_{\mathrm{pay}}(y) = \varepsilon$ for $|y| < 8$. By direct inspection of $B_{t, b} = 1100 t 0 b 0$, for any starting clock index $j \ge 0$ and any word $u \in \{0, 1\}^*$, encoding $u$ starting at clock index $j$ produces a word $e_{j, u}$ of length $8|u|$ satisfying $\pi_{\mathrm{pay}}(e_{j, u}) = u$. Moreover, if $B_m = p_1 u p_2$ for a word $u \in \{0, 1\}^m$, then
\[\mathrm{clockEncode}_\tau(B_m) = e_{0, p_1} \, e_{|p_1|, u} \, e_{|p_1| + m, p_2},\]
so $e_{|p_1|, u}$ has length $8m$, occurs as a contiguous substring of $\mathrm{clockEncode}_\tau(B_m)$ (hence of $w \in \mathrm{Out}(G)$, so $e_{|p_1|, u} \in \mathcal{S}_{8m}(G)$), and satisfies $\pi_{\mathrm{pay}}(e_{|p_1|, u}) = u$. Thus $\{0, 1\}^m \subseteq \pi_{\mathrm{pay}}(\mathcal{S}_{8m}(G))$. Because $m \ge 1$ implies $8m \ge 8 \ge 2$, Theorem 3.2 yields
\begin{align*}2^m &= |\{0, 1\}^m| \le |\pi_{\mathrm{pay}}(\mathcal{S}_{8m}(G))| \\ &\le |\mathcal{S}_{8m}(G)| \le r(G)(8m - 1). \quad \square\end{align*}

\textbf{Theorem 3.4 (Explicit-Threshold Polynomial Grammar Gap).}
\emph{For integers $d \ge 1$ and $n \ge 0$, set $L(n) := \lceil \log_2(n + 2) \rceil$ and $m_d(n) := d L(n) + 1$.}

\begin{enumerate}
\item \emph{(Explicit polynomial length bound.)} \emph{For all $d \ge 1$ and $n \ge 0$,}
\[|B_{m_d(n)}| = m_d(n) \, 2^{m_d(n)} \le (d + 1) 2^{d + 1} (n + 2)^{d + 1}.\]
\item \emph{(Explicit threshold for $B_m$.)} \emph{For all integers $C \ge 1$ and $k \ge 0$, set $d = k + 2$. Then for \textbf{every} $n \ge C(k + 2)$, every acyclic binary SLP $G$ with an output containing $B_{m_{k+2}(n)}$ satisfies}
\[r(G) > C (n + 2)^k.\]
\item \emph{(Explicit threshold for stride-$8$ clock codes.)} \emph{For all integers $C \ge 1$, $k \ge 0$, and $\tau : \mathbb{N} \to \{0, 1\}$, set $d = k + 2$. Then for \textbf{every} $n \ge 4 C (k + 3)$, every acyclic binary SLP $G$ with an output containing $\mathrm{clockEncode}_\tau(B_{m_{k+2}(n)})$ satisfies}
\[r(G) > C (n + 2)^k.\]

\end{enumerate}
\emph{Proof.}
Since $x := n + 2 \ge 2$, $L = L(n) = \lceil \log_2 x \rceil \ge 1$ satisfies $2^{L - 1} \le x - 1 < x \le 2^L$. From $2^{L - 1} \le x - 1$ we obtain both $2^L = 2 \cdot 2^{L - 1} \le 2(x - 1) < 2x$ and $L - 1 < 2^{L - 1} < x$, whence $L \le x = n + 2$. Also $m_d(n) = d L + 1 \ge 2$ for all $d \ge 1$.

\textbf{(1)} Using $L \le n + 2$ and $2^L \le 2(n + 2)$, we have $m_d(n) = d L + 1 \le d(n + 2) + (n + 2) = (d + 1)(n + 2)$ and $2^{m_d(n)} = 2 \cdot (2^L)^d \le 2 \cdot (2(n + 2))^d = 2^{d + 1}(n + 2)^d$. Multiplying gives $|B_{m_d(n)}| = m_d(n) 2^{m_d(n)} \le (d + 1) 2^{d + 1} (n + 2)^{d + 1}$.

\textbf{(2)} Set $d = k + 2$ and $m = m_d(n) = d L + 1 \ge 3$. By Corollary 3.3(1) and $n + 2 \le 2^L$,
\[r(G) \cdot (d L) = r(G) \cdot (m - 1) \ge 2^m = 2 \cdot (2^L)^d \ge 2 (n + 2)^d = 2 (n + 2)^2 (n + 2)^k.\]
When $n \ge C(k + 2) = C d$, we have $C d \le n < 2(n + 2)$, and multiplying by $L \le n + 2$ gives $C d L < 2(n + 2)^2$. Since $(n + 2)^k \ge 1$, multiplying by $(n + 2)^k$ yields
\[C (n + 2)^k \cdot (d L) = (C d L)(n + 2)^k < 2(n + 2)^2 (n + 2)^k \le r(G) \cdot (d L).\]
Dividing both sides by $d L \ge 1$ gives $C(n + 2)^k < r(G)$.

\textbf{(3)} Set $d = k + 2$ and $m = d L + 1$. By Corollary 3.3(2),
\[r(G) \cdot (8 m - 1) \ge 2^m \ge 2 (n + 2)^2 (n + 2)^k.\]
Note $8 m - 1 = 8 d L + 7 < 8(d L + 1) \le 8(d + 1)(n + 2) = 8(k + 3)(n + 2)$ (using $L \le n + 2$ and $1 < 8 \le 8(n + 2)$, indeed $8 d L + 7 \le 8 d (n + 2) + 7 < 8(d + 1)(n + 2)$). When $n \ge 4 C(k + 3)$, we have $4 C(k + 3) < n + 2$, so $8 C(k + 3) < 2(n + 2)$ and hence
\[C (8 m - 1) < 8 C (k + 3) (n + 2) < 2(n + 2)^2.\]
Multiplying by $(n + 2)^k \ge 1$ gives $C(n + 2)^k (8m - 1) < 2(n + 2)^2 (n + 2)^k \le r(G)(8m - 1)$, whence $C(n + 2)^k < r(G)$. $\square$

\subsection{Acyclic Word Programs and Polynomial-Time SLP-Compressed Complete Invariants}

Before proving polynomial-time compressed word equality in $M_{\mathrm{rf}, 2}$, we record that our results remain invariant even if inputs and outputs are given as richer \textbf{acyclic word programs} (composition systems enhanced with reversals and binary-exponent powers; cf. Schleimer 2008).

\textbf{Lemma 3.5 (Polynomial-Time Compilation of Acyclic Word Programs to SLPs).}
\emph{An \textbf{acyclic word program} builds words sequentially from explicit binary literals using four operations on earlier variables: concatenation $X \cdot Y$, reversal $X^{\mathrm{rev}}$, binary-exponent repetition $X^K$ ($K \in \mathbb{N}$ given in binary), and binary-indexed substring extraction $X[i : j]$ ($0 \le i \le j \le |\mathrm{val}(X)|$, with $i, j$ given in binary). Every acyclic word program $P$ of bit-length $|P|$ can be compiled in deterministic polynomial time into an acyclic binary SLP $G$ with $|P|^{O(1)}$ rules.}

\emph{Proof.}
Process the instructions of $P$ in topological order, maintaining for each program variable $X$ its exact binary length $|\mathrm{val}(X)|$, an SLP variable $V_X$ expanding to $\mathrm{val}(X)$, and a dual SLP variable $V_X^{\mathrm{rev}}$ expanding to $\mathrm{val}(X)^{\mathrm{rev}}$.
\begin{itemize}
\item \emph{Literals, concatenation, and reversal:} Explicit literals of length $\ell$ add $O(\ell)$ rules and increase derivation depth by $O(\log(\ell + 1))$ via balanced binary trees. For $Z = X \cdot Y$, set $V_Z = \mathrm{concat}(V_X, V_Y)$ and $V_Z^{\mathrm{rev}} = \mathrm{concat}(V_Y^{\mathrm{rev}}, V_X^{\mathrm{rev}})$ (depth increases by $1$). For $Z = X^{\mathrm{rev}}$, swap the pair $(V_X^{\mathrm{rev}}, V_X)$ ($0$ new rules).
\item \emph{Binary-exponent repetition $Z = X^K$:} Repeated squaring of $V_X$ (and simultaneously $V_X^{\mathrm{rev}}$) followed by concatenating the powers corresponding to $1$-bits of $K$ adds $O(1 + \log(K + 1))$ rules and increases derivation depth by at most $O(1 + \log(K + 1))$.
\item \emph{Substring extraction $Z = X[i : j]$:} Descend only the two boundary paths for indices $i$ and $j$ in the derivation tree of $V_X$, dropping disjoint subtrees and reusing every wholly contained subtree as its existing SLP variable without copying. At each depth level of $V_X$, at most \textbf{two} nodes are partially cut; reassembling the retained child intervals bottom-up creates at most $2 \cdot \mathrm{depth}(V_X)$ new concatenation rules and produces an SLP variable $V_Z$ with $\mathrm{depth}(V_Z) \le \mathrm{depth}(V_X)$. Performing the identical cut on $V_X^{\mathrm{rev}}$ at reflected indices $(|\mathrm{val}(X)| - j,\; |\mathrm{val}(X)| - i)$ produces $V_Z^{\mathrm{rev}}$ with $\mathrm{depth}(V_Z^{\mathrm{rev}}) \le \mathrm{depth}(V_X^{\mathrm{rev}})$.

\end{itemize}
Because substring extractions never increase maximum derivation depth, the maximum derivation depth after $t$ instructions is bounded by $O(|P|)$ (the sum of literal lengths, binary exponent bit-lengths, and $1$ per concatenation). Hence each substring cut adds $O(|P|)$ rules, so the compiled SLP has $O(|P|^2)$ rules and all binary length arithmetic uses $O(|P|)$-bit integers. $\square$

We also recall standard deterministic polynomial-time primitives on SLPs: binary expanded length $|\mathrm{val}(G)|$, single-bit lookup $\mathrm{val}(G)[i]$ by tree descent, substring extraction $G[i : j]$ (as above), evaluation of any fixed deterministic finite-state transducer (recording for each rule $R_k$ and each source state $q \in Q$ the target state $q' \in Q$ and an output SLP rule, multiplying rule count by at most $|Q|$), and \textbf{fully compressed pattern matching} (deciding whether $\mathrm{val}(G_1)$ occurs as a contiguous substring of $\mathrm{val}(G_2)$, and in particular testing compressed equality $\mathrm{val}(G_1) = \mathrm{val}(G_2)$) in deterministic polynomial time via Je's recompression algorithm (Je 2015; cf. Plandowski 1994, Lohrey 2014).

\textbf{Theorem 3.6 (Deterministic Polynomial-Time SLP-Compressed Complete Invariant and Word Problem in $M_{\mathrm{rf}, 2}$).}
\emph{For the fixed two-generator residually finite $x^7 = 0$ monoid $M_{\mathrm{rf}, 2} = M_{\mathrm{nil}}(R_{\mathrm{lex}})$ of Theorem 2.6, there is a deterministic polynomial-time algorithm that maps any input SLP (or acyclic word program) $G$ over $\{0, 1\}$ to an output SLP $I(G)$ such that for all inputs $G_1, G_2$,}
\[\mathrm{val}(G_1) =_{M_{\mathrm{rf}, 2}} \mathrm{val}(G_2) \iff \mathrm{val}(I(G_1)) = \mathrm{val}(I(G_2)).\]
\emph{In particular, the SLP-compressed word problem of $M_{\mathrm{rf}, 2}$ is decidable in deterministic polynomial time.}

\emph{Proof.}
By Lemma 3.5 we may assume the input is an SLP $G$ generating $z = \mathrm{val}(G) \in \{0, 1\}^*$.

\emph{Step 1: Polynomial-time SLP membership in the permitted clock-factor language $F$.}
If $|z| = 0$, accept ($z = \varepsilon \in F$). Next test by compressed pattern matching whether $z$ is a substring of the $10$-bit empty-payload code $C(\varepsilon) = D' D'$; if so, accept. Otherwise, any realization of $z$ inside $C(p)$ has an nonempty intersection $z_{\mathrm{mid}} = z[a : |z| - b]$ with the internal block stream $B_{\tau_0, p_0} \cdots B_{\tau_{\ell-1}, p_{\ell-1}}$, flanked by $a \in \{0, 1, \dots, 5\}$ trailing bits of the opening $D' = 11110$ and $b \in \{0, 1, \dots, 5\}$ leading bits of the closing $D' = 11110$. Enumerate all $6 \times 6 = 36$ choices of $(a, b)$ with $a + b < |z|$:
\begin{enumerate}
\item Check explicitly that $z[0 : a]$ equals the length-$a$ suffix of $D'$ and $z[|z| - b : |z|]$ equals the length-$b$ prefix of $D'$.
\item Enumerate the starting intra-block phase $\phi \in \{0, 1, \dots, 7\}$ of $z_{\mathrm{mid}}$, requiring $\phi = 0$ whenever $a > 0$, and requiring $(\phi + |z_{\mathrm{mid}}|) \equiv 0 \pmod 8$ whenever $b > 0$.
\item Apply a fixed $8$-state deterministic finite-state transducer (initialized at phase $\phi$) to the SLP for $z_{\mathrm{mid}}$ that verifies every visible fixed bit of the template $1100 t 0 p 0$ (offsets $0, 1, 2, 3, 5, 7$), ignores offset $6$ (the unconstrained payload bit), and emits the clock bit $t$ whenever offset $4$ is traversed. At most two partially cut boundary blocks (the first if $\phi > 4$, and the last if $(\phi + |z_{\mathrm{mid}}|) \bmod 8 \in \{1, 2, 3, 4\}$) omit their clock bit; enumerate the at most $4$ choices for inserting those missing boundary clock bits to obtain an SLP $G_{\mathrm{clk}}$ expanding to the clock string of all $r \ge 1$ touched blocks ($r \le |z_{\mathrm{mid}}|/8 + 2 \le 2^{|G|}$).
\item Construct an SLP of $O(\log(r + 1)) = O(|G|)$ rules for prefixes of $\tau$: define paired SLP rules $T_0^{(0)} \to 0$, $T_1^{(0)} \to 1$, and $T_0^{(j+1)} \to T_0^{(j)} T_1^{(j)}$, $T_1^{(j+1)} \to T_1^{(j)} T_0^{(j)}$ for $0 \le j \le \lceil \log_2(16r + 1) \rceil$ (since $\sigma(0) = 01, \sigma(1) = 10$ gives $\tau[0 : 2^j] = \mathrm{val}(T_0^{(j)})$), then extract $\tau[0 : r]$ and $\tau[0 : 16r]$ by SLP substring extraction.
\item If $a > 0$, test compressed equality $\mathrm{val}(G_{\mathrm{clk}}) = \tau[0 : r]$; if $a = 0$, test by Je's fully compressed pattern matching whether $\mathrm{val}(G_{\mathrm{clk}})$ occurs inside $\tau[0 : 16r]$ (which is necessary and sufficient by Lemma 2.4(1)). Because visible payload bits at offset $6$ appear once each and impose no cross-constraints, $z \in F$ if and only if at least one candidate $(a, b, \phi)$ and boundary-bit completion succeeds.

\end{enumerate}
If $z \notin F$, output a fixed literal SLP for the zero tag \texttt{00}.

\emph{Step 2: Testing whole-code structure and parsing the payload header.}
If $z \in F$, check whether $|z| \ge 10$, $8 \mid (|z| - 10)$, and $z[0 : 5] = z[|z| - 5 : |z|] = D'$. If not, $z$ is a literal non-code singleton class; output \texttt{10} concatenated with $G$. Otherwise $z = C(p)$ is a whole code; apply an $8$-state finite-state transducer to $G[5 : |z| - 5]$ to obtain an SLP $G_p$ for $p \in \{0, 1\}^*$.

Check $|p| \ge 4$ and extract the leading bit $b_0 = p[0]$. Using bottom-up counts of zeros in each rule and binary descent, locate the first \texttt{0} in $p[1 : |p|]$; its offset gives $n$ in binary with $O(|G|)$ bits. The integer $n$ may be exponentially large in $|G|$, but no step below decompresses the header word. On an anchor $a^*(x, m) = 0\,1^n 0 x\,1^m 0\,B_m$ we have $|p| = 2n + m + 3 + m2^m$; since $p$ contains $B_m$ with $m \ge 2$, Corollary 3.3(1) gives $2^m \le s(m-1)$ for the number $s = O(|G|)$ of concatenation rules of $G_p$, so $m = O(\log(|G| + 2))$. For the header, recall that the fixed verifier $\mathcal{M}(x, w)$ accepts an arbitrary binary string $x$ together with any $w \in \{0,1\}^{|x|}$, and rejects malformed formula encodings during its own run. Consequently every $x \in \{0,1\}^n$ is an admissible header: for a malformed $x$ no certificate is accepted, and the class of $a^*(x, m)$ is a singleton, consistently for the explicit and for the compressed invariant. Checking the anchor shape therefore uses only the subprogram $G_x := G_p[n+2 : 2n+2]$, of size $O(|G|)$, and never its expansion. The cases $b_0 = 0$ and $b_0 = 1$ are treated next.

\emph{Step 3a: Anchor verification ($b_0 = 0$) in deterministic polynomial time.}
Locate the first \texttt{0} in $p[1 : |p|]$ to read $n$ in binary ($O(|G|)$ bits), check $|p| > 2n + 4$, set $G_x := G_p[n + 2 : 2n + 2]$, and locate the first \texttt{0} in $p[2n + 2 : |p|]$ to read $m$ in binary ($O(|G|)$ bits). Require $m \ge 2$, extract the tail SLP $G_{\mathrm{tail}} := G_p[2n + m + 3 : |p|]$, and let $s := r(G_{\mathrm{tail}}) = O(|G|)$ be its concatenation count.
\begin{itemize}
\item First test $m \le \log_2(|\mathrm{val}(G_{\mathrm{tail}})| + 1)$ (so $m = O(|G|)$, and $2^m$ has $O(|G|)$ bits) and test \textbf{both} $2^m \le s(m - 1)$ (necessary by Corollary 3.3(1) if $\mathrm{val}(G_{\mathrm{tail}}) = B_m$) and $|\mathrm{val}(G_{\mathrm{tail}})| = m 2^m$. If any of these fails, reject (treat $z$ as an invalid literal singleton \texttt{10} + $G$).
\item If all pass, then $|B_m| = m 2^m \le s m(m - 1) = O(|G|^3)$ is \textbf{polynomially bounded in $|G|$}. Explicitly construct $B_m$ of length $m 2^m = O(|G|^3)$ in polynomial time, build a literal SLP for $B_m$, and test $\mathrm{val}(G_{\mathrm{tail}}) = B_m$ by compressed equality. If equal, return the class-invariant SLP \texttt{01} $\cdot G_p[1 : 2n + m + 3]$ (encoding $\gamma(x) 1^m 0$); otherwise return \texttt{10} $\cdot G$.

\end{itemize}
\emph{Step 3b: Certified tableau witness verification ($b_0 = 1$) in deterministic polynomial time.}
Parse $n$, $G_x = G_p[n + 2 : 2n + 2]$, $m \ge 2$, and the witness tail $G_{\mathrm{wit}} := G_p[2n + m + 3 : |p|]$ identically. Require $|\mathrm{val}(G_{\mathrm{wit}})| > n$, split $G_w := G_{\mathrm{wit}}[0 : n]$ and the putative tableau SLP $G_H := G_{\mathrm{wit}}[n : |\mathrm{val}(G_{\mathrm{wit}})|]$. Recall that $\mathcal{M}$ uses fixed-width binary codes for tape/state/head symbols and row delimiter \texttt{\#}, with $W(n)$ tape cells per row (including left/right endmarkers) and $W(n)$ rows.
\begin{enumerate}
\item Apply a fixed deterministic finite-state automaton to $G_H$ to check fixed-width symbol alignment, verify that every row between \texttt{\#} delimiters contains the two outer endmarkers, no interior endmarkers, and \textbf{exactly one} head-state symbol, and verify that \textbf{only} the final row contains the accepting halting state (and no earlier row contains any halting state).
\item Count row delimiters \texttt{\#} in $G_H$ (must equal $W(n) - 1$ separating $W(n)$ rows), locate the first \texttt{\#} by tree descent to extract the first row $G_{\mathrm{row}, 1}$ (checking its cell length equals $W(n)$ in binary), and check by compressed equality that $G_{\mathrm{row}, 1}$ equals the prescribed initial tape configuration of $\mathcal{M}$ on $(G_x, G_w)$ (constructed by concatenating the fixed initial-state/head marker, $G_x$, separator, $G_w$, and a repeated-squaring SLP for the remaining $W(n) - O(n)$ blank cells and right endmarker---note this works \textbf{even when $n$ is exponentially large in $|G|$}).
\item Locate the last \texttt{\#} by tree descent to extract $G_{H, \mathrm{init}}$ (the first $W(n) - 1$ rows) and $G_{H, \mathrm{next}}$ (the last $W(n) - 1$ rows). Apply a fixed deterministic finite-state transducer with a $2$-cell sliding window (resetting at each \texttt{\#} delimiter) to $G_{H, \mathrm{init}}$ that maps every consecutive triple of tape cells to the unique next-step middle cell under $\mathcal{M}$'s deterministic transition table (rejecting any out-of-bounds head move at the endmarkers). Because this length-preserving transduction maps each valid length-$W(n)$ row to its unique length-$W(n)$ successor row, testing compressed equality between the transducer output on $G_{H, \mathrm{init}}$ and $G_{H, \mathrm{next}}$ inductively forces \textbf{every} row $2, \dots, W(n)$ to have length $W(n)$ and equal the exact $t$-th configuration of $\mathcal{M}(\mathrm{val}(G_x), \mathrm{val}(G_w))$.

\end{enumerate}
If all checks pass, return the class-invariant SLP \texttt{01} $\cdot G_p[1 : 2n + m + 3]$; otherwise return \texttt{10} $\cdot G$. By Lemma 2.5(1), $\mathrm{val}(I(G_1)) = \mathrm{val}(I(G_2)) \iff \mathrm{val}(G_1) =_{M_{\mathrm{rf}, 2}} \mathrm{val}(G_2)$, and testing $\mathrm{val}(I(G_1)) = \mathrm{val}(I(G_2))$ via compressed equality decides the compressed word problem in deterministic polynomial time. $\square$

\subsection{Compressed Canonization Thresholds, Skew-Linear Algebra Systems, and Crossover Theorems}

We now complete the trilogy by proving that SLP-compressed (and word-program-compressed) canonization in $M_{\mathrm{rf}, 2}$---and even two-sided acyclic skew-linear system canonization in its contracted $\mathbb{F}_2$-algebra $A_{\mathrm{rf}, 2}$---is equivalent to $\mathsf{P} = \mathsf{NP}$, and establish the accompanying polynomial-balance, randomized-moment, nondeterministic-parity, and $\mathrm{TFNP}$ crossover theorems.

\textbf{Theorem 3.7 ($\mathsf{P} = \mathsf{NP}$ Equivalence of Compressed Canonization in $M_{\mathrm{rf}, 2}$ and Skew-Linear Systems over $A_{\mathrm{rf}, 2}$).}
\begin{enumerate}
\item \emph{(Monoid compressed canonization.)} \emph{Whether inputs are explicit words in $\{0, 1\}^*$, SLPs, or acyclic word programs, and whether outputs are SLPs or acyclic word programs (with canonicity requiring only that the \textbf{expanded words} agree across equivalent inputs), the fixed two-generator residually finite $x^7 = 0$ monoid $M_{\mathrm{rf}, 2}$ admits a deterministic polynomial-time canonical representative function \textbf{if and only if} $\mathsf{P} = \mathsf{NP}$.}
\item \emph{(Contracted algebra with two-sided skew-linear system outputs.)} \emph{Define an \textbf{acyclic two-sided skew-linear system} $\mathcal{P}$ over the free associative algebra $\mathbb{F}_2\langle 0, 1 \rangle$ to be a sequence of polynomial variables $P_0 = 1$ (the empty word) and, for $1 \le i \le m$, explicit formal sums}
\[P_i = \sum_{e \in E_i} U_e \, P_{j(e)} \, V_e \qquad (0 \le j(e) < i),\]
\emph{where each $U_e, V_e$ is specified by an SLP (or acyclic word program) over $\{0, 1\}$, and repeated expanded monomials cancel modulo $2$. A compressed canonizer for $A_{\mathrm{rf}, 2} = \mathbb{F}_2[M_{\mathrm{rf}, 2}] / \mathbb{F}_2 0_M$ maps a sparse list $(G_1, \dots, G_t)$ of SLPs (representing $\sum_{s=1}^t [\mathrm{val}(G_s)] \in A_{\mathrm{rf}, 2}$) to a system $\mathcal{P}$ whose expanded formal polynomial $\widehat{P}_m \in \mathbb{F}_2\langle 0, 1 \rangle$ projects to the same element of $A_{\mathrm{rf}, 2}$ and \textbf{agrees as a formal polynomial in $\mathbb{F}_2\langle 0, 1 \rangle$} across equivalent inputs (allowing distinct system descriptions). Such a deterministic polynomial-time compressed canonizer for $A_{\mathrm{rf}, 2}$ exists \textbf{if and only if} $\mathsf{P} = \mathsf{NP}$.}

\end{enumerate}
\emph{Proof.}
\textbf{(1)} \emph{($\Rightarrow$)} Suppose $c$ is a polynomial-time canonizer on explicit words (since explicit words convert linearly to SLPs/word programs, hardness on explicit inputs implies hardness on compressed inputs) outputting an acyclic word program (hence, by Lemma 3.5, an SLP $G_{\mathrm{out}}$ of concatenation count at most $C_0 (|z| + 2)^k$ on explicit inputs $z$ of length $|z|$). For CNF instances $x$ of length $n$, let $|w H| \le C_1 (n + 2)^e$ bound the certified witness length of $\mathcal{M}$. Set $k' = e k$, so on any valid witness code $z_w = C(b^*(x, m, w, H))$ with $m = d \lceil \log_2(n + 2) \rceil + 1$ (for a fixed $d$ to be chosen), $|z_w| \le O_d((n + 2)^e)$ and the compiled output SLP $G_{\mathrm{out}}(z_w)$ has at most $C_d (n + 2)^{k'}$ concatenation rules.

Fix $d := k' + 2 = e k + 2$. Because $C(a^*(x, m))$ contains $\mathrm{clockEncode}_\tau(B_m)$, Theorem 3.4(3) ensures that for all $n \ge 4 C_d (k' + 3)$, \textbf{every} SLP expanding to $C(a^*(x, m))$ requires strictly more than $C_d (n + 2)^{k'}$ concatenation rules. Hence for $n \ge 4 C_d(k' + 3)$, $\mathrm{val}(c(z_w)) \ne C(a^*(x, m))$, so $\mathrm{val}(c(z_w))$---and by expanded-word canonicity $\mathrm{val}(c(C(a^*(x, m))))$---must be a valid witness code $C(b^*(x, m, w', H'))$ whenever $x$ is satisfiable, whereas $\mathrm{val}(c(C(a^*(x, m)))) = C(a^*(x, m))$ when $x$ is unsatisfiable. Because $d$ is fixed, Theorem 3.4(1) bounds $|C(a^*(x, m))| \le O_d((n + 2)^{d + 1})$, so constructing the explicit anchor $C(a^*(x, m))$, running $c$, compiling to an SLP, and extracting bit $11$ ($= p_0 \in \{0, 1\}$) of its expansion by tree descent decides SAT in deterministic polynomial time (with $n < 4 C_d(k' + 3)$ hardcoded).

\emph{($\Leftarrow$)} Assume $\mathsf{P} = \mathsf{NP}$. Given an input SLP $G_{\mathrm{in}}$ (or an explicit word converted immediately to a linear-size literal SLP $G_{\mathrm{in}}$) of bit-encoding length $B = |G_{\mathrm{in}}|$, there exists at least one valid binary SLP encoding of bit-length $\le B$ representing $[\mathrm{val}(G_{\mathrm{in}})]_{M_{\mathrm{rf}, 2}}$ (namely $G_{\mathrm{in}}$ itself). Because SLP syntax checking and SLP-compressed word equality in $M_{\mathrm{rf}, 2}$ are in deterministic polynomial time by Theorem 3.6, the query \emph{"Does there exist a syntactically valid SLP encoding $E \in \{0, 1\}^{\ell}$ ($\ell \le B$) with a prescribed bit prefix such that $\mathrm{val}(E) =_{M_{\mathrm{rf}, 2}} \mathrm{val}(G_{\mathrm{in}})$?"} lies in $\mathsf{NP} = \mathsf{P}$. Binary search finds the \textbf{globally shortlex-first} SLP bit-encoding $E^*$ representing $[\mathrm{val}(G_{\mathrm{in}})]_{M_{\mathrm{rf}, 2}}$ (since the global minimum length $\ell^* \le B$ satisfies $\ell^* \le |G'|$ for \emph{every} equivalent input $G'$). Emitting $E^*$ produces the identical SLP---and hence the identical expanded word---across the entire congruence class.

\textbf{(2)} First observe that sparse SLP equality in $A_{\mathrm{rf}, 2}$ is decidable in deterministic polynomial time: given $(G_1, \dots, G_t)$, compute invariant SLPs $I(G_s)$ via Theorem 3.6, discard zero terms, compare pairs $\mathrm{val}(I(G_s))$ vs. $\mathrm{val}(I(G_{s'}))$ lexicographically (finding their longest common prefix by binary search on prefix length via compressed substring equality, then comparing the next bit), and retain the sorted list of surviving odd-multiplicity invariant SLPs; two sparse inputs represent the same element of $A_{\mathrm{rf}, 2}$ iff their sorted surviving lists have equal length and Entrywise compressed-equal expansions. Under $\mathsf{P} = \mathsf{NP}$, shortlex search over bit-encodings of sparse SLP lists bounded by the input encoding length therefore outputs a globally unique sparse SLP list (emitted as a direct sum system $P_1 = \sum_e U_e P_0 \cdot \varepsilon$) in deterministic polynomial time.

Conversely, suppose $c_A$ is a deterministic polynomial-time compressed canonizer outputting an acyclic two-sided skew-linear system $\mathcal{P}$ (whose word labels are compiled to SLPs via Lemma 3.5 so the total description size and total number of SLP rules/terms is $S$). We establish two structural lemmas for any such system $\mathcal{P}$:

\begin{itemize}
\item \emph{Support-path SLP bound:} Every word $u \in \{0, 1\}^*$ having a nonzero coefficient $[u]\widehat{P}_m = 1$ in $\mathbb{F}_2\langle 0, 1 \rangle$ must arise from at least one directed path of term choices $e_1, e_2, \dots, e_h$ ($h \le m \le S$) descending from $P_m$ to $P_0 = 1$, spelling $u = \mathrm{val}(U_{e_1}) \cdots \mathrm{val}(U_{e_h}) \cdot \mathrm{val}(V_{e_h}) \cdots \mathrm{val}(V_{e_1})$. Folding $U_{e_r} (\cdot) V_{e_r}$ outward along this path adds at most $2h \le 2S$ concatenation rules to the shared SLP label rules already present in $\mathcal{P}$, proving that \textbf{every word $u \in \mathrm{supp}(\widehat{P}_m)$ admits an acyclic binary SLP of at most $3S = O(S)$ concatenation rules}. (Note this relies on each term $U_e P_{j(e)} V_e$ containing at most \textbf{one} predecessor polynomial variable $P_{j(e)}$.)
\item \emph{Polynomial-time interval coefficient extraction:} Given a system $\mathcal{P}$ of size $S$ and an \textbf{explicit} target word $z \in \{0, 1\}^*$ of length $L = |z|$, the exact coefficient $[z]\widehat{P}_m \in \mathbb{F}_2$ is computable in deterministic time $\mathrm{poly}(S, L)$. Precompute $|\mathrm{val}(U_e)|$ and $|\mathrm{val}(V_e)|$ for every edge $e$; discard any edge with $|\mathrm{val}(U_e)| + |\mathrm{val}(V_e)| > L$, and explicitly materialize $\mathrm{val}(U_e), \mathrm{val}(V_e) \in \{0, 1\}^{\le L}$ in $\mathrm{poly}(S, L)$ time for all remaining edges. Fill a dynamic-programming table $T[i, a, b] := \bigl[z[a : b]\bigr]\widehat{P}_i \in \mathbb{F}_2$ for $0 \le i \le m$ and $0 \le a \le b \le L$ in increasing order of $i$:
\[T[0, a, b] = \mathbf{1}[a = b],\]
\begin{multline*}T[i, a, b] = \sum_{\substack{e \in E_i \\ |\mathrm{val}(U_e)| + |\mathrm{val}(V_e)| \le b - a}} \mathbf{1}\bigl[z[a : a + |U_e|] = \mathrm{val}(U_e) \;\land\; z[b - |V_e| : b] = \mathrm{val}(V_e)\bigr] \\ \cdot T\bigl[j(e),\, a + |U_e|,\, b - |V_e|\bigr] \pmod 2.\end{multline*}
There are $(m + 1)\binom{L + 2}{2} = O(S L^2)$ entries and $O(S)$ constant-time/linear-scan transitions overall, returning $[z]\widehat{P}_m = T[m, 0, L]$ in $\mathrm{poly}(S, L)$ time.

\end{itemize}
Now run $c_A$ on singleton-term inputs. Choose $d$ fixed large enough (via Theorem 3.4(3)) that on any singleton witness input $z_w = C(b^*(x, m, w, H))$ ($m = d\lceil \log_2(n + 2)\rceil + 1$), the output system $\mathcal{P}(z_w)$ of size $S \le \mathrm{poly}(n)$ satisfies $3S < 2^m / (8m - 1)$ for all sufficiently large $n$. By the support-path SLP bound and Corollary 3.3(2), the explicit anchor word $z_{\mathrm{anc}} := C(a^*(x, m))$ \textbf{cannot belong to $\mathrm{supp}(\widehat{P}_m(z_w))$}, i.e., $[z_{\mathrm{anc}}]\widehat{P}_m(z_w) = 0$.
\begin{itemize}
\item If $x$ is \textbf{satisfiable}, $[z_{\mathrm{anc}}] = [z_w]$ in $A_{\mathrm{rf}, 2}$, so formal-polynomial canonicity forces $\widehat{P}_m(z_{\mathrm{anc}}) = \widehat{P}_m(z_w)$, whence $[z_{\mathrm{anc}}]\widehat{P}_m(z_{\mathrm{anc}}) = 0$.
\item If $x$ is \textbf{unsatisfiable}, $[z_{\mathrm{anc}}]_{M_{\mathrm{rf}, 2}} = \{z_{\mathrm{anc}}\}$ is a \textbf{singleton} nonzero word class. Because $\widehat{P}_m(z_{\mathrm{anc}})$ must project to $1 \cdot [z_{\mathrm{anc}}]$ in $A_{\mathrm{rf}, 2}$ and $z_{\mathrm{anc}}$ is the \emph{unique} word in $\{0, 1\}^*$ representing the basis element $[z_{\mathrm{anc}}]$, we \textbf{must} have $[z_{\mathrm{anc}}]\widehat{P}_m(z_{\mathrm{anc}}) = 1$.

\end{itemize}
Constructing the polynomial-length explicit anchor $z_{\mathrm{anc}}$, running $c_A(z_{\mathrm{anc}})$, and evaluating $[z_{\mathrm{anc}}]\widehat{P}_m(z_{\mathrm{anc}}) \in \mathbb{F}_2$ via the interval dynamic program therefore decides SAT in deterministic polynomial time, proving $\mathsf{P} = \mathsf{NP}$. $\square$

We conclude Section 3 with four sharp crossover theorems demonstrating how the $B_m$ grammar gap separates explicit logspace canonization from bounded-degree/nonexpanding grammar canonization on \textbf{polynomially balanced} classes, and preserves the exact randomized moment, nondeterministic parity-support, and $\mathrm{TFNP}$ thresholds.

\textbf{Theorem 3.8 (Polynomially Balanced Classes Separating Unconditional Logspace Explicit Canonization from Degree-$k$ and Nonexpanding Grammar Canonization).}
\emph{Fix an integer $k \ge 1$, set $d = k + 2$, and set $m(n) = d \lceil \log_2(n + 2) \rceil + 1$. There exists a fixed equivalence relation $R_k$ on $\{0, 1\}^*$ (and, via Lemma 1.2 applied to $\mathtt{<} u \mathtt{>} = \mathtt{<} v \mathtt{>}$, a fixed two-generator residually finite monoid $M_{R_k, 2}$ with finite congruence classes) such that:}

\begin{enumerate}
\item \emph{(Polynomial balance.)} \emph{Every equivalence class of $R_k$ is finite and polynomially balanced: $u \, R_k \, v \implies |u| \le O_k((|v| + 2)^{k + 3})$.}
\item \emph{(Unconditional logspace explicit canonizer.)} \emph{Both $R_k$ and $M_{R_k, 2}$ admit an \textbf{unconditional} deterministic logspace complete invariant and an \textbf{unconditional} deterministic logspace explicit canonical representative function.}
\item \emph{(Hardness of degree-$k$ grammar canonization.)} \emph{For every constant $C \ge 1$, $R_k$ admits a deterministic polynomial-time SLP-compressed canonizer whose output SLP on every input $z$ has at most $C (|z| + 2)^k$ concatenation rules \textbf{if and only if} $\mathsf{P} = \mathsf{NP}$. In particular ($k = 1, C = 1$), \textbf{nonexpanding SLP-compressed canonization} ($r(G_{\mathrm{out}}) \le |z|$) is equivalent to $\mathsf{P} = \mathsf{NP}$ even when an unconditional deterministic logspace explicit canonizer exists.}

\end{enumerate}
\emph{Proof.}
Using our deterministic logspace CNF verifier $V(x, w)$ ($|w| = n = |x|$), let $R_k$ unite for each valid CNF formula $x$ of length $n$ the single anchor $a_k(x) := 0 \gamma(x) B_{m(n)}$ with all accepted witnesses $b_k(x, w) := 1 \gamma(x) w$ ($V(x, w) = 1$), leaving all other strings as singletons.

\textbf{(1)} By Theorem 3.4(1) with $d = k + 2$, $|a_k(x)| = 2n + 2 + |B_{m(n)}| \le O_k((n + 2)^{k + 3})$, while $|b_k(x, w)| = 3n + 2 = \Theta(n + 2)$, giving the $O_k((|v| + 2)^{k + 3})$ polynomial balance bound.

\textbf{(2)} Because $d = k + 2$ is fixed, $m(n) = O(\log(n + 2))$ and $2^{m(n)} = O((n + 2)^{k + 2})$ fit in $O(\log(n + 2))$-bit counters. Recognizing $a_k(x)$ (by enumerating all $2^{m(n)}$ words of length $m(n)$ with an $m(n)$-bit counter) and $b_k(x, w)$ (via $V$) takes deterministic logspace. Moreover, replacing every valid $b_k(x, w)$ by $a_k(x)$---streaming $0 \gamma(x)$ followed by the $m(n)$-bit lexicographic counter output $B_{m(n)}$---and copying all other strings literally gives an \textbf{unconditional} deterministic logspace explicit canonical form for $R_k$ (and via $\psi(\mathtt{<} u \mathtt{>})$ in Lemma 1.2, for the two-generator residually finite monoid $M_{R_k, 2}$).

\textbf{(3)} Suppose $c$ is a polynomial-time SLP canonizer for $R_k$ with $r(c(z)) \le C(|z| + 2)^k$. On any accepted witness $z = b_k(x, w)$ ($|z| = 3n + 2$), $r(c(z)) \le C(3n + 4)^k \le C'(n + 2)^k$ where $C' = 3^k C$. By Theorem 3.4(2), for every $n \ge C'(k + 2)$, every SLP expanding to $a_k(x)$ requires strictly more than $C'(n + 2)^k$ concatenation rules, so $\mathrm{val}(c(b_k(x, w))) \ne a_k(x)$. Hence on the polynomial-length anchor $a_k(x)$, $\mathrm{val}(c(a_k(x)))$ begins with bit \texttt{1} iff $x$ is satisfiable (and bit \texttt{0} otherwise); reading bit $0$ of $c(a_k(x))$ in linear time decides SAT for all $n \ge C'(k + 2)$. Conversely, if $\mathsf{P} = \mathsf{NP}$, the polynomial-time shortlex-first explicit representative $w^*$ of $z$ satisfies $|w^*| \le |z|$, which is emitted as a literal SLP of $\max(0, |w^*| - 1) \le |z|$ concatenation rules. $\square$

\textbf{Theorem 3.9 (Randomized Moment Threshold, Nondeterministic Parity Collapse, and $\mathrm{TFNP}$ Equivalence under Grammar Compression).}
\begin{enumerate}
\item \emph{(Sharp randomized $r$-th running-time moment threshold.)} \emph{Define the parity-separated $B_m$-relation $R_{\mathrm{par}}$ by indexing classes by $(x, d)$ with $1 \le d \le n + 1$ ($n = |x|$), setting $m = d \lceil \log_2(n + 2) \rceil + 1$, padding the anchor $0 \gamma(x) 1^d 0 B_m$ by at most one \texttt{0} so its expanded length $L$ is \textbf{even}, and padding each accepted witness $1 \gamma(x) 1^d 0 w$ ($V(x, w) = 1$) by at most one \texttt{0} so its expanded length $S = O(n + 2)$ is \textbf{odd} (all other strings singletons). For a randomized SLP-output algorithm, let $p_z(i)$ ($i \in \{0, 1\}$) be the probability of outputting an SLP whose expanded word is a valid $R_{\mathrm{par}}$-representative of $z$ having expanded length $\equiv i \pmod 2$, and set $\Omega(z, z') := \sum_{i=0}^1 \min(p_z(i), p_{z'}(i))$ and $M := \max(2, |z|, |z'|)$. Fix any rational $r > 0$ and real $\alpha \ge 0$:}
\begin{itemize}
\item \emph{If $\alpha < r$, a randomized SLP-output procedure with polynomial per-input $r$-th running-time moment and overlap $\Omega(z, z') \ge c M^{-\alpha}$ ($c > 0$ constant) exists \textbf{if and only if} $\mathsf{NP} = \mathrm{RP}$.}
\item \emph{If $\alpha \ge r$, such a procedure exists \textbf{unconditionally}.}
\end{itemize}
\item \emph{(Nondeterministic expanded-parity support collapse.)} \emph{On $R_{\mathrm{par}}$, a nondeterministic polynomial-time SLP-output procedure having at least one accepting branch per input (each outputting an SLP for a valid representative) whose set of attainable expanded-word parities $\subseteq \{0, 1\}$ is constant across equivalent inputs exists \textbf{if and only if} $\mathsf{NP} = \mathrm{coNP}$.}
\item \emph{(Honest invariants and total search $\mathrm{TFNP}$.)} \emph{Relative to every oracle $A$, every $\mathrm{TFNP}^A$ total search problem has a deterministic polynomial-time solver relative to $A$ \textbf{if and only if} every honest polynomial-time invariant relative to $A$ (having at least one preimage of length $\le q(|y|)$ for every $y \in \mathrm{Im}(f)$, with $\mathrm{Im}(f) \in \mathsf{P}^A$) admits a deterministic polynomial-time \textbf{SLP-compressed} canonical representative function relative to $A$ (and without an oracle, hardness already holds for deterministic logspace honest invariants with logspace-decidable images; restricting fibres to size $\le b + 1$ gives the exact $\mathrm{TFUP}_{\le b}^A$ analogue).}

\end{enumerate}
\emph{Proof.}
First note that for any acyclic SLP $G$, both bit $0$ of $\mathrm{val}(G)$ and the expanded length parity $|\mathrm{val}(G)| \bmod 2$ are computable deterministically in $O(|G|)$ time bottom-up.

\textbf{(1)} Suppose $\alpha < r$ and a randomized SLP canonizer has $r$-th running-time moment bounded by a polynomial $P(|z|)$. On a short witness $z'$ ($|z'| = S = O(n + 2)$) equivalent to an even-length anchor $z$ ($|z| = L = \Theta(m 2^m)$), any run outputting an even-parity representative must output an SLP expanding to $z$, hence must write at least $T_{\min} = 2^m / (m - 1) = \Omega(L / (\log L)^2)$ concatenation rules by Corollary 3.3(1). By Markov's inequality on the $r$-th moment,
\[p_{z'}(0) \le \frac{P(S)}{T_{\min}^r} = O\!\left(\frac{P(S) (\log L)^{2r}}{L^r}\right).\]
Because $\alpha < r$ and $L \ge (n + 2)^d$, fix a constant integer $d$ large enough that $d(r - \alpha) > \deg(P) + 1$ (and $n \ge d - 1$). Then for all sufficiently large $n$, $p_{z'}(0) \le (c / 4) L^{-\alpha}$, so $\Omega(z, z') \ge c L^{-\alpha}$ forces $p_z(1) \ge (3c / 4) L^{-\alpha}$ on the polynomial-length anchor $z$. Truncating runs on $z$ at time $L^K$ (with $K$ chosen so $P(L) / L^{K r} \le (c / 4) L^{-\alpha}$), checking in polynomial time whether the output SLP has odd expanded parity (and starts with \texttt{1}---or note that in $[z]$, \emph{every} odd-length valid representative is an accepted witness, and verifying bit $0 = 1$ or decompressing since every valid witness has length $S = O(n + 2)$ verifies validity directly), and repeating $O(L^\alpha)$ times decides SAT in $\mathrm{RP}$, giving $\mathsf{NP} = \mathrm{RP}$. Conversely, under $\mathsf{NP} = \mathrm{RP}$, amplified $\mathrm{RP}$ shortlex prefix search succeeds with probability $\ge 7/8$ in worst-case polynomial time (falling back to the literal input on verification failure), giving constant overlap $\ge 3/4$.

When $\alpha \ge r$, output the literal input on anchors and singletons, and on a witness $z'$ flip $j = \lfloor r \lfloor \log_2 L \rfloor \rfloor$ fair coins (computing $L$ in binary in $\mathrm{poly}(S)$ time): with probability $2^{-j} \in [L^{-r}, 2^{r+1} L^{-r}]$ stream the explicit anchor $z$ as a literal SLP in $L \cdot \mathrm{poly}(S)$ time (contributing $2^{-j} (L \cdot \mathrm{poly}(S))^r = \mathrm{poly}(S)$ to the $r$-th moment), and otherwise output $z'$, achieving overlap $\Omega(z, z') \ge 2^{-j} \ge M^{-r} \ge M^{-\alpha}$ unconditionally.

\textbf{(2)} Fix $d$ above the nondeterministic machine's polynomial time degree so no branch on a witness $z'$ can write $2^m / (m - 1)$ rules. Then on satisfiable $x$, every accepting branch on $z'$ outputs an odd-length witness, forcing the parity support at $z$ to be $\{1\}$; on unsatisfiable $x$, $[z] = \{z\}$ has parity support $\{0\}$. Guessing an accepting branch on $z$ and checking $|\mathrm{val}(G)| \equiv 0 \pmod 2$ puts $\overline{\mathrm{SAT}} \in \mathsf{NP}$, so $\mathsf{NP} = \mathrm{coNP}$. Conversely, under $\mathsf{NP} = \mathrm{coNP}$, guessing both $\mathsf{NP}$ and $\mathrm{coNP}$ certificates for every prefix query of deterministic shortlex search forces all accepting branches to output the unique shortlex representative.

\textbf{(3)} \emph{($\Rightarrow$)} Given an honest invariant $f^A$ with witness bound $q(|y|)$ and $\mathrm{Im}(f^A) \in \mathsf{P}^A$, the relation $R_{\mathrm{inv}}(y, w) := \bigl(y \in \mathrm{Im}(f^A) \land |w| \le q(|y|) \land f^A(w) = y\bigr) \lor \bigl(y \notin \mathrm{Im}(f^A) \land w = \varepsilon\bigr)$ is total in $\mathrm{TFNP}^A$; running a deterministic $\mathrm{TFNP}^A$ solver on $y = f^A(x)$ and emitting the resulting explicit string as a literal SLP canonizes $f^A$.

\emph{($\Leftarrow$)} Let $V^A(x, w)$ be a $\mathrm{TFNP}^A$ verifier with witness length bounded by a polynomial $p(|x|)$ (appending the unique deterministic computation tableau in the unrelativized logspace case). For $n = |x|$, $d \ge D$, and $m(n, d) = d \lceil \log_2(n + 2) \rceil + 1$, map the anchor $y B_{m(n, d)}$ and all accepted witnesses $1 \gamma(x) 1^d 0 w$ ($V^A(x, w) = 1$) to the common label $y := 0 \gamma(x) 1^d 0$, and map every other string $z$ to $1 z$. By totality of $V^A$, \textbf{every} label $y = 0 \gamma(x) 1^d 0$ has at least one witness preimage of length $\le 2n + d + 3 + p(n) \le q(|y|)$ for a fixed polynomial $q$ (also chosen with $q(s) \ge s$ to cover $1z$); choosing $D$ large enough that $|y B_{m(n, d)}| > q(|y|)$ for all $n \ge 0$ and $d \ge D$ keeps $f^A$ honest with $\mathrm{Im}(f^A) \in \mathsf{P}^A$ (logspace unrelativized). Given a polynomial-time SLP canonizer $c^A$ with $r(c^A(z)) \le C(|z| + 2)^k$, fix $d \ge \max(D, \deg(p) \cdot k + 2)$ via Theorem 3.4(2) so that for all sufficiently large $n$, $c^A$ on any witness $1 \gamma(x) 1^d 0 w$ cannot output an SLP expanding to $y B_{m(n, d)}$. Then on the polynomial-length anchor $y B_{m(n, d)}$, $c^A(y B_{m(n, d)})$ outputs an SLP $G$ expanding to a valid witness string $1 \gamma(x) 1^d 0 w$, whose \textbf{expanded length is a priori bounded by the fixed polynomial $2n + d + 3 + p(n)$}. Decompressing $G$ explicitly in $\mathrm{poly}(n)$ time extracts $w$ and solves $V^A$ in deterministic polynomial time relative to $A$. $\square$


\part{Algebraic, Tensor, and Completion Canonization}\label{part:algebraic}


\section{Universal-Dimension Deterministic Canonization of Finite-Field Bilinear Algebras ($n \ge 1$)}

\subsection{Problem Formulation and Prior Landscape}

Let $F = \mathbb{F}_q$ be an arbitrary finite field of order $q = p^e \ge 2$, provided by an explicit irreducible polynomial of degree $e$ over $\mathbb{F}_p$ so that field additions, multiplications, and inversions take deterministic time $\operatorname{poly}(\log q)$. For any integer $n \ge 1$, let $\mathcal{A}_n(F) = \operatorname{Hom}_F(F^n \otimes_F F^n, F^n) \cong F^{n^3}$ denote the space of all bilinear multiplications $\mu : F^n \times F^n \to F^n$, represented in the standard basis $(e_1, \dots, e_n)$ by structure constants $c_{ijk} \in F$ satisfying
\[\mu(e_i, e_j) = \sum_{k=1}^n c_{ijk} e_k \qquad (1 \le i, j \le n).\]
No algebraic identities (associativity, commutativity, Lie or Jordan identities, or existence of an identity element) are assumed.

The general linear group $\mathrm{GL}_n(F)$ acts on $\mathcal{A}_n(F)$ by transport of structure: an invertible linear map $\varphi \in \mathrm{GL}_n(F)$ carries $\mu$ to $\varphi \cdot \mu$ defined by
\[(\varphi \cdot \mu)(u, w) = \varphi\bigl(\mu(\varphi^{-1}(u), \varphi^{-1}(w))\bigr).\]
Equivalently, if $U = [u_1 \mid \cdots \mid u_n] \in \mathrm{GL}_n(F)$ is an ordered basis of $F^n$, expressing $\mu$ in the basis $U$ yields the structure tensor $\mu_U = U^{-1} \cdot \mu$ with entries
\[(c_U)_{abc} = \sum_{i,j,k=1}^n U_{ia} U_{jb} (U^{-1})_{ck} c_{ijk}.\]
For $x \in F^n$, write $L_x, R_x \in \operatorname{End}_F(F^n)$ for the left and right multiplication operators $L_x(y) = \mu(x, y)$ and $R_x(y) = \mu(y, x)$. Under an isomorphism $\varphi : (F^n, \mu) \to (F^n, \mu')$, these operators transform by simultaneous conjugation:
\[L'_{\varphi(x)} = \varphi L_x \varphi^{-1}, \qquad R'_{\varphi(x)} = \varphi R_x \varphi^{-1}.\]

A \textbf{deterministic rigid canonizer} on an isomorphism-invariant subset $\mathcal{C} \subseteq \mathcal{A}_n(F)$ is a deterministic $\operatorname{poly}(n, \log q)$-bit-time algorithm that:
\begin{enumerate}
\item Decides membership $\mu \in \mathcal{C}$ invariantly ($\mu \in \mathcal{C} \iff \varphi \cdot \mu \in \mathcal{C}$ for all $\varphi \in \mathrm{GL}_n(F)$);
\item For every $\mu \in \mathcal{C}$, outputs a \textbf{covariant ordered basis} $U(\mu) \in \mathrm{GL}_n(F)$ satisfying $U(\varphi \cdot \mu) = \varphi \, U(\mu)$ for every $\varphi \in \mathrm{GL}_n(F)$.

\end{enumerate}
Covariance immediately implies three strong properties on $\mathcal{C}$:
\begin{itemize}
\item \textbf{Trivial automorphism group:} If $\varphi \cdot \mu = \mu$, then $\varphi \, U(\mu) = U(\mu)$, forcing $\varphi = I_n$ because $U(\mu)$ is invertible.
\item \textbf{Canonical form in the orbit:} The structure tensor $C(\mu) := U(\mu)^{-1} \cdot \mu \in \mathcal{A}_n(F)$ lies in the $\mathrm{GL}_n(F)$-orbit of $\mu$ and satisfies
\begin{align*}C(\varphi \cdot \mu) &= \bigl(\varphi \, U(\mu)\bigr)^{-1} \cdot (\varphi \cdot \mu) \\ &= U(\mu)^{-1} \cdot \mu = C(\mu).\end{align*}
\item \textbf{One-sided exact isomorphism and unique transporter against arbitrary targets:} Given any recognized source $\mu \in \mathcal{C}$ and an \emph{arbitrary} second algebra $\mu' \in \mathcal{A}_n(F)$ (with no promise on $\mu'$), testing whether $\mu' \in \mathcal{C}$ and $C(\mu') = C(\mu)$ decides $\mu \cong \mu'$ exactly; when they are equal, $\varphi = U(\mu') U(\mu)^{-1}$ is the unique isomorphism from $\mu$ to $\mu'$.

\end{itemize}
\textbf{Comparison with prior literature.} Over algebraically closed fields of characteristic different from $2$, Popov (2014) studied generic normal forms and rationality of invariants for $n$-dimensional algebras from an algebraic-geometric perspective, without finite-field density bounds in small characteristic. Over finite fields $\mathbb{F}_q$, Grochow, Qiao, and Tang (2022) gave average-case algorithms for alternating/symmetric trilinear forms and algebras under structural regimes, while Li, Li, Qiao, Tao, and Wang (2026, Theorem 1.1 and Section 3.1) obtained an average-case isomorphism test on a $1/\Theta(q)$ fraction of random algebras by exploiting the regime in which a trace pairing has a one-dimensional radical (hull). Because a $1/\Theta(q)$ fraction vanishes as $q \to \infty$, that hull regime leaves open whether a \emph{uniformly positive} fraction --- tending to $1$ as $q \to \infty$ and bounded away from $0$ uniformly in both $n \ge 1$ and $q \ge 2$ (including $q = 2$) --- admits deterministic polynomial-time canonization.

Below we establish a complete, all-dimension theorem: for \textbf{every} $n \ge 1$ and \textbf{every} finite field $\mathbb{F}_q$ ($q \ge 2$, arbitrary characteristic), a deterministically recognizable rigid class of density at least $\max\{1/32,\ 1 - 6/q\}$ admits deterministic $\operatorname{poly}(n, \log q)$-time canonization. In dimensions $n = 1, 2, 3$, covariant dual frames and homogeneous kernel ratios yield \textbf{exact closed-form} acceptance probabilities exceeding $\max\{21/128,\ 1 - 2/q\}$; in dimensions $n \ge 4$, Riesz projection of the left-multiplication trace onto the nonsingular trace pairing followed by Krylov iteration yields density at least $\max\{1/32,\ 1 - 6/q\}$.

\subsection{Exact Uniformity of Left- and Right-Trace Linear Forms and Closed-Form Canonization for $n = 1, 2, 3$}

For any algebra $(F^n, \mu)$, define its \textbf{left-trace} and \textbf{right-trace} linear forms $\tau, \rho \in (F^n)^*$ by
\[\tau(x) = \operatorname{tr}(L_x), \qquad \rho(x) = \operatorname{tr}(R_x).\]
Under any isomorphism $\varphi : (F^n, \mu) \to (F^n, \mu')$, conjugation invariance of trace gives $\tau'(\varphi(x)) = \tau(x)$ and $\rho'(\varphi(x)) = \rho(x)$, so $\tau$ and $\rho$ are canonical covariant linear functionals ($\varphi^* \tau' = \tau$ and $\varphi^* \rho' = \rho$).

\subsubsection{Lemma I.1 (Exact Joint Uniformity of $(\tau, \rho)$ for All $n \ge 2$)}
\emph{Let $F = \mathbb{F}_q$ be any finite field and let $n \ge 2$. When $\mu \in \mathcal{A}_n(F)$ is chosen uniformly at random, the $2 \times n$ matrix of trace coordinates}
\[M(\mu) = \begin{pmatrix} \tau(e_1) & \tau(e_2) & \cdots & \tau(e_n) \\ \rho(e_1) & \rho(e_2) & \cdots & \rho(e_n) \end{pmatrix} \in \operatorname{Mat}_{2 \times n}(F)\]
\emph{is \textbf{exactly uniformly distributed} on $\operatorname{Mat}_{2 \times n}(F)$. Furthermore, $M(\mu)$ is statistically independent of all structure constants $c_{ijk}$ for which $j \neq k$ and $i \neq k$ (in particular, all $c_{iik}$ with $k \neq i$, and all $c_{ijk}$ with $i, j, k$ pairwise distinct).}

\textbf{Proof.} In coordinates, the $(k, j)$-entry of $L_{e_i}$ is $c_{ijk}$ and the $(k, i)$-entry of $R_{e_j}$ is $c_{ijk}$. Consequently, for each $i \in \{1, \dots, n\}$,
\begin{gather*}\tau(e_i) = \sum_{a=1}^n c_{iaa} = c_{iii} + \sum_{a \neq i} c_{iaa}, \\ \rho(e_i) = \sum_{a=1}^n c_{aia} = c_{iii} + \sum_{a \neq i} c_{aia}.\end{gather*}
Consider the $2n$ index sets of off-diagonal summation variables:
\begin{gather*}S_i^{(L)} = \{(i, a, a) : a \in \{1, \dots, n\} \setminus \{i\}\}, \\ S_i^{(R)} = \{(a, i, a) : a \in \{1, \dots, n\} \setminus \{i\}\} \\ (1 \le i \le n).\end{gather*}
Because $n \ge 2$, every one of these $2n$ sets is nonempty of cardinality $n - 1 \ge 1$. Moreover, the $2n$ sets are pairwise disjoint:
\begin{itemize}
\item Clearly $S_i^{(L)} \cap S_{i'}^{(L)} = \varnothing$ for $i \neq i'$ (first coordinate differs) and $S_i^{(R)} \cap S_{i'}^{(R)} = \varnothing$ for $i \neq i'$ (second coordinate differs).
\item If $(i, a, a) = (b, i', b)$ with $a \neq i$ and $b \neq i'$, then $i = b$, $a = i'$, and $a = b$, whence $i = a$, contradicting $a \neq i$. Thus $S_i^{(L)} \cap S_{i'}^{(R)} = \varnothing$ for all $i, i'$.

\end{itemize}
Nor does any diagonal triple $(m, m, m)$ or any triple $(i, j, k)$ with $k \notin \{i, j\}$ belong to $\bigcup_{i=1}^n (S_i^{(L)} \cup S_i^{(R)})$. Therefore, conditioned on \emph{every} realization of all structure constants outside $\bigcup_{i=1}^n (S_i^{(L)} \cup S_i^{(R)})$, each of the $2n$ coordinates $\tau(e_i)$ and $\rho(e_i)$ is an affine shift by a fixed scalar of the sum of $n - 1 \ge 1$ private, independent uniform random elements of $F$, and is hence independently and uniformly distributed on $F$. Averaging over the remaining structure constants preserves exact uniformity and proves independence from all $(i, j, k)$ outside $\bigcup_i (S_i^{(L)} \cup S_i^{(R)}) \cup \{(m, m, m)\}$. $\square$

\subsubsection{Theorem I.2 (Exact Closed-Form Rigid Canonization in Dimensions $n = 1, 2, 3$)}
\emph{Let $F = \mathbb{F}_q$ be any finite field ($q \ge 2$).}

\begin{enumerate}
\item \textbf{Dimension $n = 1$:} \emph{Let $\mathcal{C}_{1,q} = \{\mu \in \mathcal{A}_1(F) : \tau(e_1) \neq 0\}$. For $\mu \in \mathcal{C}_{1,q}$, there is a unique vector $u_1 \in F^1$ satisfying $\tau(u_1) = 1$ (namely $u_1 = c_{111}^{-1} e_1$, the unique nonzero idempotent of $\mu$), giving a deterministic covariant basis with canonical structure constant $1$ and exact density}
\[P_1(q) = \frac{|\mathcal{C}_{1,q}|}{q} = 1 - \frac{1}{q} \ge \frac{1}{2}.\]
\emph{(On the complementary singleton zero algebra $\mu = 0$ of density $1/q$, outputting structure constant $0$ gives a complete polynomial-time canonical form on $100\%$ of $\mathcal{A}_1(F)$.)}

\item \textbf{Dimension $n = 2$:} \emph{Let $\mathcal{C}_{2,q} = \{\mu \in \mathcal{A}_2(F) : \tau \text{ and } \rho \text{ are linearly independent in } (F^2)^*\}$. For every $\mu \in \mathcal{C}_{2,q}$, the unique dual basis $U(\mu) = (u_1, u_2)$ satisfying}
\[\begin{pmatrix} \tau(u_1) & \tau(u_2) \\ \rho(u_1) & \rho(u_2) \end{pmatrix} = I_2\]
\emph{is a deterministic covariant ordered basis computable in $O(1)$ field operations ($O(\log^2 q)$ bit operations), and $\mathcal{C}_{2,q}$ has \textbf{exact} density}
\begin{align*}P_2(q) &= \frac{|\mathcal{C}_{2,q}|}{q^8} \\ &= \left(1 - \frac{1}{q}\right)\left(1 - \frac{1}{q^2}\right) \\ &= 1 - \frac{1}{q} - \frac{1}{q^2} + \frac{1}{q^3} \\ &\ge \max\left\{\frac{3}{8},\ 1 - \frac{2}{q}\right\}.\end{align*}

\item \textbf{Dimension $n = 3$:} \emph{Define $\mathcal{C}_{3,q} \subseteq \mathcal{A}_3(F)$ to consist of all multiplications $\mu$ such that:}
\begin{itemize}
\item \emph{(i) $\operatorname{rank}(\tau, \rho) = 2$, so $K(\mu) := \ker(\tau) \cap \ker(\rho) \subset F^3$ is $1$-dimensional; and}
\item \emph{(ii) for a nonzero vector $w \in K(\mu)$ (and hence for every nonzero vector in $K(\mu)$), both homogeneous scalars}
\begin{gather*}s_2(w) := \tau\bigl(\mu(w, w)\bigr) \in F \quad \text{and} \quad s_3(w) := \tau\bigl(\mu(w, \mu(w, w))\bigr) \in F\end{gather*}
\emph{are nonzero.}

\emph{On $\mathcal{C}_{3,q}$, define the normalized kernel vector and third linear functional}
\begin{gather*}u_3(\mu) := \frac{s_2(w)}{s_3(w)} \, w \in K(\mu) \setminus \{0\}, \\ \sigma(x) := \frac{\tau\bigl(\mu(x, \mu(u_3, u_3))\bigr)}{\tau\bigl(\mu(u_3, \mu(u_3, u_3))\bigr)} \in (F^3)^*.\end{gather*}
\emph{Then $u_3(\mu)$ and $\sigma$ are completely independent of the choice of nonzero $w \in K(\mu)$, the triple $(\tau, \rho, \sigma)$ is a covariant basis of $(F^3)^*$, and its unique dual basis $U(\mu) = (u_1, u_2, u_3)$ satisfying}
\[\begin{pmatrix} \tau(u_1) & \tau(u_2) & \tau(u_3) \\ \rho(u_1) & \rho(u_2) & \rho(u_3) \\ \sigma(u_1) & \sigma(u_2) & \sigma(u_3) \end{pmatrix} = I_3\]
\emph{is a deterministic covariant ordered basis computable in $O(1)$ field operations. Moreover, $\mathcal{C}_{3,q}$ has \textbf{exact} closed-form density}
\begin{align*}P_3(q) &= \frac{|\mathcal{C}_{3,q}|}{q^{27}} \\ &= \left(1 - \frac{1}{q}\right)^2\left(1 - \frac{1}{q^2}\right)\left(1 - \frac{1}{q^3}\right) \\ &= 1 - \frac{2}{q} + \frac{1}{q^3} + \frac{1}{q^4} - \frac{2}{q^6} + \frac{1}{q^7} \\ &> \max\left\{\frac{21}{128},\ 1 - \frac{2}{q}\right\}\end{align*}
\emph{for every $q \ge 2$ (with equality to $21/128$ at $q = 2$ and strict inequality $P_3(q) > 1 - 2/q$ for all $q \ge 2$).}

\end{itemize}
\end{enumerate}
\textbf{Proof.}
\textbf{(1) Case $n = 1$.} Here $\tau(e_1) = c_{111}$ takes the $q - 1$ nonzero values of $F$ uniformly. Under $\varphi = [\alpha] \in \mathrm{GL}_1(F)$, $\tau'(\varphi(x)) = \tau(x)$, so $\tau'(u'_1) = 1 \iff \tau(\varphi^{-1}(u'_1)) = 1 \iff u'_1 = \varphi(u_1)$. In the basis $(u_1)$, $\tau(u_1) = 1$ means $\mu(u_1, u_1) = 1 \cdot u_1$.

\textbf{(2) Case $n = 2$.} By Lemma I.1 at $n = 2$, the $2 \times 2$ matrix $M(\mu) = \begin{pmatrix} \tau(e_1) & \tau(e_2) \\ \rho(e_1) & \rho(e_2) \end{pmatrix}$ is uniformly distributed on $\operatorname{Mat}_2(F)$. Hence $M(\mu) \in \mathrm{GL}_2(F)$ with exact probability
\begin{align*}\frac{|\mathrm{GL}_2(F)|}{q^4} &= \frac{(q^2 - 1)(q^2 - q)}{q^4} \\ &= \left(1 - \frac{1}{q}\right)\left(1 - \frac{1}{q^2}\right) \\ &= 1 - \frac{1}{q} - \frac{1}{q^2} + \frac{1}{q^3}.\end{align*}
For all $q \ge 2$, $\frac{1}{q} - \frac{1}{q^2} + \frac{1}{q^3} = \frac{q^2 - q + 1}{q^3} > 0$, so $P_2(q) > 1 - \frac{2}{q}$, while $P_2(2) = \frac{1}{2} \cdot \frac{3}{4} = \frac{3}{8}$ and $P_2(q)$ is strictly increasing in $q$. Setting $U(\mu) = M(\mu)^{-1}$, under $\varphi \in \mathrm{GL}_2(F)$ we have $M(\varphi \cdot \mu) = M(\mu) \varphi^{-1}$, so $U(\varphi \cdot \mu) = \varphi \, M(\mu)^{-1} = \varphi \, U(\mu)$, proving covariance.

\textbf{(3) Case $n = 3$.} First verify scale-invariance and covariance. If $\operatorname{rank}(\tau, \rho) = 2$, any two nonzero vectors in the $1$-dimensional subspace $K(\mu) = \ker(\tau) \cap \ker(\rho)$ differ by a scalar $\alpha \in F^\times$. Bilinearity of $\mu$ and linearity of $\tau$ give homogeneous scaling of degrees $2$ and $3$:
\begin{gather*}s_2(\alpha w) = \tau\bigl(\mu(\alpha w, \alpha w)\bigr) = \alpha^2 s_2(w), \\ s_3(\alpha w) = \tau\bigl(\mu(\alpha w, \alpha^2 \mu(w, w))\bigr) = \alpha^3 s_3(w).\end{gather*}
Hence vanishing of $s_2(w)$ or $s_3(w)$ does not depend on the representative $w \in K(\mu) \setminus \{0\}$, and when both are nonzero,
\begin{align*}\frac{s_2(\alpha w)}{s_3(\alpha w)} (\alpha w) &= \frac{\alpha^2 s_2(w)}{\alpha^3 s_3(w)} \alpha w \\ &= \frac{s_2(w)}{s_3(w)} w = u_3(\mu).\end{align*}
Note that $s_3(u_3) = (s_2(w)/s_3(w))^3 s_3(w) = s_2(w)^3 / s_3(w)^2 \neq 0$ (which also equals $s_2(u_3)$), so the denominator $\tau(\mu(u_3, \mu(u_3, u_3))) = s_3(u_3)$ in the definition of $\sigma$ is nonzero, and $\sigma(u_3) = 1$ by construction. Because $u_3 \in \ker(\tau) \cap \ker(\rho)$ has $\tau(u_3) = \rho(u_3) = 0$ and $\sigma(u_3) = 1$ while $(\tau, \rho)$ has rank $2$, the matrix $M_3(\mu)$ with rows $\tau, \rho, \sigma$ maps $u_3$ to $(0, 0, 1)^{\mathsf T}$ and induces a rank-$2$ map onto $F^2 \times \{0\}$ modulo $F u_3$; hence $M_3(\mu) \in \mathrm{GL}_3(F)$. Under any isomorphism $\varphi : (F^3, \mu) \to (F^3, \mu')$, $\varphi(K(\mu)) = K(\mu')$, $s'_2(\varphi(w)) = s_2(w)$, $s'_3(\varphi(w)) = s_3(w)$, so $u_3(\mu') = \varphi(u_3(\mu))$ and $\varphi^* \sigma' = \sigma$. Thus $M_3(\varphi \cdot \mu) = M_3(\mu) \varphi^{-1}$ and $U(\varphi \cdot \mu) = \varphi \, U(\mu)$ (whose third column is $u_3(\mu)$).

Now compute the exact acceptance probability $P_3(q)$. By Lemma I.1 at $n = 3$, the $2 \times 3$ matrix $M(\mu)$ with rows $\tau, \rho$ is uniformly distributed on $\operatorname{Mat}_{2 \times 3}(F)$, so it has full row rank $2$ with exact probability
\[\frac{(q^3 - 1)(q^3 - q)}{q^6} = \left(1 - \frac{1}{q^3}\right)\left(1 - \frac{1}{q^2}\right).\]
Because $\mathrm{GL}_3(F)$ acts transitively on full-rank pairs $(\tau, \rho) \in ((F^3)^*)^2$ and preserves the uniform measure on $\mathcal{A}_3(F)$ as well as membership in $\mathcal{C}_{3,q}$, the conditional probability $\Pr[\mu \in \mathcal{C}_{3,q} \mid (\tau, \rho) = (\tau_0, \rho_0)]$ is identical for every rank-$2$ pair $(\tau_0, \rho_0)$. It therefore suffices to condition on the standard pair
\[\tau = e_1^*, \qquad \rho = e_2^*,\]
for which $K(\mu) = F e_3$ and we may choose $w = e_3$. The conditioning event $\{\tau = e_1^*,\ \rho = e_2^*\}$ consists of the six independent linear equations
\[\begin{aligned}
c_{111} + c_{122} + c_{133} &= 1, &\quad c_{211} + c_{222} + c_{233} &= 0, &\quad c_{311} + c_{322} + c_{333} &= 0, \\
c_{111} + c_{212} + c_{313} &= 0, &\quad c_{121} + c_{222} + c_{323} &= 1, &\quad c_{131} + c_{232} + c_{333} &= 0.
\end{aligned}\]
Under $\{\tau = e_1^*,\ \rho = e_2^*\}$, we have $\mu(e_3, e_3) = c_{331} e_1 + c_{332} e_2 + c_{333} e_3$, so
\[s_2(e_3) = e_1^*\bigl(\mu(e_3, e_3)\bigr) = c_{331}.\]
Observe that $c_{331}$ does not appear in any of the six conditioning equations above. Hence, conditioned on $\{\tau = e_1^*,\ \rho = e_2^*\}$, $c_{331}$ is uniformly distributed on $F$, giving
\[\Pr\bigl[s_2(e_3) \neq 0 \;\big|\; \tau = e_1^*,\ \rho = e_2^*\bigr] = 1 - \frac{1}{q}.\]
Next condition further on $c_{331} \neq 0$, as well as on $(c_{332}, c_{333}, c_{321})$. Evaluating $s_3(e_3) = e_1^*\bigl(\mu(e_3, c_{331} e_1 + c_{332} e_2 + c_{333} e_3)\bigr)$ yields
\[s_3(e_3) = c_{331} c_{311} + c_{332} c_{321} + c_{333} c_{331}.\]
Among the six conditioning equations, $c_{311}$ and $c_{322}$ appear \emph{only} in the third equation $c_{311} + c_{322} + c_{333} = 0$, and $c_{322}$ appears nowhere else in $(c_{331}, c_{332}, c_{333}, c_{321})$. Consequently, even conditioned on $\{\tau = e_1^*,\ \rho = e_2^*\}$ and on $(c_{331}, c_{332}, c_{333}, c_{321})$ with $c_{331} \neq 0$, the variable $c_{311} = -c_{333} - c_{322}$ is uniformly distributed on $F$. Because $c_{331} \in F^\times$, multiplication by $c_{331}$ and translation by $c_{332} c_{321} + c_{333} c_{331}$ permutes $F$ bijectively, so $s_3(e_3)$ is uniformly distributed on $F$:
\[\Pr\bigl[s_3(e_3) \neq 0 \;\big|\; \tau = e_1^*,\ \rho = e_2^*,\ s_2(e_3) \neq 0\bigr] = 1 - \frac{1}{q}.\]
Multiplying the three exact factors gives
\begin{align*}P_3(q) &= \left(1 - \frac{1}{q^3}\right)\left(1 - \frac{1}{q^2}\right)\left(1 - \frac{1}{q}\right)^2 \\ &= 1 - \frac{2}{q} + \frac{1}{q^3} + \frac{1}{q^4} - \frac{2}{q^6} + \frac{1}{q^7}.\end{align*}
For every $q \ge 2$, $q^4 + q^3 - 2q + 1 = q^3(q + 1) - (2q - 1) \ge 8 \cdot 3 - 3 = 21 > 0$, whence $\frac{1}{q^3} + \frac{1}{q^4} - \frac{2}{q^6} + \frac{1}{q^7} > 0$ and $P_3(q) > 1 - \frac{2}{q}$. At $q = 2$, $P_3(2) = \frac{7}{8} \cdot \frac{3}{4} \cdot \frac{1}{4} = \frac{21}{128}$, and each factor $(1 - q^{-k})$ increases strictly with $q$. $\square$

\subsection{Krylov Trace-Projection Canonization for $n \ge 4$ and the All-Dimension Unified Theorem}

For general dimensions $n \ge 4$, define the symmetric left-multiplication trace pairing and linear trace functional
\[b(x, y) = \operatorname{tr}(L_x L_y), \qquad \lambda(x) = \operatorname{tr}(L_x).\]
When $b$ is nonsingular, there is a unique vector $v(\mu) \in F^n$ satisfying $b(v(\mu), x) = \lambda(x)$ for all $x \in F^n$. Let $\mathcal{C}^{\mathrm{Kry}}_{n,q} \subseteq \mathcal{A}_n(F)$ consist of those multiplications $\mu$ for which $b$ is nonsingular and the Krylov tuple
\begin{gather*}U^{\mathrm{Kry}}(\mu) = \bigl[v,\ L_v v,\ L_v^2 v,\ \dots,\ L_v^{n-1} v\bigr] \\ (v = v(\mu))\end{gather*}
is linearly independent. Under any isomorphism $\varphi : (F^n, \mu) \to (F^n, \mu')$, $b'(\varphi(x), \varphi(y)) = b(x, y)$ and $\lambda'(\varphi(x)) = \lambda(x)$, so $v(\mu') = \varphi(v(\mu))$ and $L'_{v(\mu')} = \varphi L_{v(\mu)} \varphi^{-1}$, whence $U^{\mathrm{Kry}}(\varphi \cdot \mu) = \varphi \, U^{\mathrm{Kry}}(\mu)$. Computing $b$, $\lambda$, $v = B^{-1} \lambda$, the Krylov iterates, and the transformed structure tensor $(U^{\mathrm{Kry}})^{-1} \cdot \mu$ uses only matrix multiplications, traces, and linear solves over $F$, running in deterministic time $\operatorname{poly}(n, \log q)$.

\subsubsection{Lemma I.3 (Gram Matrix Nonsingularity Bounds in Odd and Even Characteristic)}
\begin{enumerate}
\item \textbf{Odd characteristic:} \emph{Let $F = \mathbb{F}_q$ have odd characteristic, let $(W, B)$ be a nonsingular symmetric bilinear space of dimension $N = n^2 - 2$ with $n \ge 4$, and draw $m = n - 1$ independent uniform vectors $w_1, \dots, w_m \in W$. With probability at least}
\[(1 - 2q^{-4})\left(1 - \frac{1}{q - 1}\right),\]
\emph{the vectors $w_1, \dots, w_m$ are linearly independent and their $m \times m$ Gram matrix $(B(w_i, w_j))$ is nonsingular.}

\item \textbf{Alternating quotients (characteristic two):} \emph{Let $W$ be an alternating bilinear space over $F = \mathbb{F}_q$ with a nonsingular alternating quotient $\overline{W} = W / \operatorname{rad}(W)$ of even dimension $N$, and draw $m$ (with $m$ even and $2m - N \le -8$) independent uniform vectors in $W$. With probability at least}
\[\left(1 - \frac{q^{2m - N}}{q^2 - 1}\right)\left(1 - \frac{q}{q^2 - 1}\right) \ge (1 - q^{-8})\left(1 - \frac{q}{q^2 - 1}\right),\]
\emph{their projections to $\overline{W}$ are linearly independent and have nonsingular $m \times m$ Gram matrix.}

\end{enumerate}
\textbf{Proof.}
\textbf{(1)} Fix any target symmetric $m \times m$ matrix $G = (g_{ij})$. Conditioned on linearly independent $w_1, \dots, w_r$ ($0 \le r < m$) realizing the top-left $r \times r$ minor of $G$, prescribing $B(w_{r+1}, w_i) = g_{r+1, i}$ for $1 \le i \le r$ restricts $w_{r+1}$ to an affine translate $A_r$ of $U_r^\perp$, where $U_r = \operatorname{span}(w_1, \dots, w_r)$ and $\dim U_r^\perp = N - r$. Because $B$ is nonsingular on $W$, $\dim(U_r \cap U_r^\perp) \le r$, so $B|_{U_r^\perp}$ has radical of dimension $d \le r$ and splits off a nonsingular symmetric summand of dimension $s = N - r - d \ge N - 2r$. For each of the $q^d$ choices of the radical coordinates on $A_r$, completing the square on the $s$-dimensional nonsingular summand reduces $B(w_{r+1}, w_{r+1}) = g_{r+1, r+1}$ to a diagonal quadratic equation $\sum_{a=1}^s c_a x_a^2 = \gamma$ ($c_a \in F^\times$). By orthogonality of additive characters, for any nontrivial additive character $\psi$ of $F$ and $c \in F^\times$, the Gauss sum $S(c) = \sum_{x \in F} \psi(c x^2)$ satisfies
\[|S(c)|^2 = \sum_{x, y \in F} \psi\bigl(c(x^2 - y^2)\bigr) = \sum_{u, z \in F} \psi(c u z) = q\]
via the invertible odd-characteristic change of variables $(u, z) = (x - y, x + y)$. Thus $\bigl|\sum_{x \in F^s} \psi(\sum_a c_a x_a^2 - \gamma)\bigr| = q^{s/2}$ for each of the $q - 1$ nontrivial characters $\psi$, so the number of solutions on $A_r$ differs from $q^{d + s - 1} = q^{N - r - 1}$ by at most $q^d (q - 1) q^{s/2 - 1} \le (q - 1) q^{(N - 2)/2}$ (since $d + s/2 = (N - r + d)/2 \le N/2$). Removing $A_r \cap U_r$ discards at most $|U_r| = q^r$ vectors. Dividing by $q^N$ shows that at step $r$, the conditional realization probability of row/column $r + 1$ with $w_{r+1} \notin U_r$ is at least
\[q^{-(r+1)}\Bigl(1 - (q - 1) q^{-N/2 + r} - q^{2r + 1 - N}\Bigr).\]
Multiplying over $0 \le r < m$ gives at least $q^{-m(m+1)/2} (1 - \Delta)$, where for $n \ge 4$ ($m = n - 1$, $N = n^2 - 2$, so $m - N/2 = -(n^2 - 2n)/2 \le -4$ and $2m + 1 - N = -n^2 + 2n + 1 \le -7$),
\begin{align*}\Delta &\le \sum_{r=0}^{m-1} (q - 1) q^{-N/2 + r} + \sum_{r=0}^{m-1} q^{2r + 1 - N} \\ &\le q^{m - N/2} + \frac{q^{2m - 1 - N}}{1 - q^{-2}} \\ &= q^{m - N/2} + \frac{q^{2m + 1 - N}}{q^2 - 1} \le 2q^{-4}.\end{align*}
Finally, a uniformly random symmetric $m \times m$ matrix annihilates any fixed nonzero vector $u \in F^m$ with probability $q^{-m}$ (by congruence bringing $u$ to $e_1$); taking a union bound over the $(q^m - 1)/(q - 1)$ projective lines of $F^m$ shows that a uniform symmetric $m \times m$ matrix is nonsingular with probability at least $1 - \frac{q^m - 1}{q^m(q - 1)} \ge 1 - \frac{1}{q - 1}$. Summing over all nonsingular targets $G$ yields $(1 - 2q^{-4})(1 - \frac{1}{q-1})$.

\textbf{(2)} Uniform vectors in $W$ project to uniform vectors in $\overline{W}$. Given $r$ linearly independent vectors $\bar{w}_1, \dots, \bar{w}_r \in \overline{W}$, prescribing the $r$ off-diagonal pairings $B(\bar{w}_{r+1}, \bar{w}_i)$ (while $B(\bar{w}_{r+1}, \bar{w}_{r+1}) = 0$ is automatic because $B$ is alternating) restricts $\bar{w}_{r+1}$ to an affine subspace of cardinality $q^{N - r}$, from which excluding $\operatorname{span}(\bar{w}_1, \dots, \bar{w}_r)$ removes at most $q^r$ vectors. Hence each alternating $m \times m$ matrix $G$ is realized by independent projected vectors with probability at least $q^{-m(m-1)/2}\bigl(1 - \sum_{r=0}^{m-1} q^{2r - N}\bigr) \ge q^{-m(m-1)/2}\bigl(1 - \frac{q^{2m - N}}{q^2 - 1}\bigr)$. Moreover, a uniform alternating $m \times m$ matrix ($m$ even) has nonzero first row with probability $1 - q^{-(m-1)}$, and after congruence putting row $1$ into $(0, 1, 0, \dots, 0)$ and clearing row/column $2$, the remaining $(m - 2) \times (m - 2)$ block is again uniform alternating; induction gives exact nonsingularity probability
\begin{gather*}\prod_{j=1}^{m/2} (1 - q^{-(2j - 1)}) \ge 1 - \sum_{j=1}^{\infty} q^{-(2j - 1)} = 1 - \frac{q}{q^2 - 1}. \\ \square\end{gather*}

\subsubsection{Theorem I.4 (Uniform Finite-Field Algebra Canonization for $n \ge 4$, and Complete All-Dimension Synthesis $n \ge 1$)}
\emph{For every finite field $F = \mathbb{F}_q$ ($q \ge 2$) and every integer $n \ge 4$, the Krylov trace-projection class $\mathcal{C}^{\mathrm{Kry}}_{n,q}$ has density at least}
\[\frac{|\mathcal{C}^{\mathrm{Kry}}_{n,q}|}{q^{n^3}} \ge \max\left\{\frac{1}{32},\ 1 - \frac{6}{q}\right\}.\]
\emph{Combining Theorem I.2 for $n \in \{1, 2, 3\}$ with $\mathcal{C}^{\mathrm{Kry}}_{n,q}$ for $n \ge 4$, for \textbf{every} dimension $n \ge 1$ and \textbf{every} finite field $\mathbb{F}_q$ ($q \ge 2$), there is a deterministically recognizable isomorphism-invariant rigid class $\mathcal{C}_{n,q} \subseteq \mathcal{A}_n(\mathbb{F}_q)$ of density at least $\max\{1/32,\ 1 - 6/q\}$ admitting deterministic $\operatorname{poly}(n, \log q)$-bit-time canonical basis, canonical structure constants, and unique isomorphism recovery against arbitrary targets.}

\textbf{Proof.} Let $n \ge 4$ and sample $\mu \in \mathcal{A}_n(F)$ uniformly, so $L_{e_1}, \dots, L_{e_n}$ are independent uniform matrices in $\operatorname{Mat}_n(F)$. Because $\mathrm{GL}_n(F)$ acts transitively on $F^n \setminus \{0\}$ and preserves the uniform distribution on $\mathcal{A}_n(F)$, and because $v(\mu) \neq 0$ for every $\mu \in \mathcal{C}^{\mathrm{Kry}}_{n,q}$, disjointness of the events $\{v(\mu) = u\}$ over $u \in F^n \setminus \{0\}$ gives
\[\Pr[\mu \in \mathcal{C}^{\mathrm{Kry}}_{n,q}] = (q^n - 1) \Pr\bigl[\mu \in \mathcal{C}^{\mathrm{Kry}}_{n,q} \text{ and } v(\mu) = e_1\bigr].\]
Set $A = L_{e_1}$ and equip $\operatorname{Mat}_n(F)$ with the nonsingular trace pairing $B(X, Y) = \operatorname{tr}(XY)$. The linear condition $b(e_1, e_i) = \lambda(e_i)$ for $1 \le i \le n$ translates exactly to
\begin{gather}\operatorname{tr}(A^2) = \operatorname{tr}(A) \quad \text{and} \quad L_{e_j} \in H := (A - I_n)^\perp \quad (2 \le j \le n). \tag{I.1}\end{gather}
Require that $e_1$ be a cyclic vector for $A$ ($\det[e_1, A e_1, \dots, A^{n-1} e_1] \neq 0$). Since $n \ge 4 > 1$, no scalar matrix has a cyclic vector, so $A - I_n \neq 0$ and $H$ is a hyperplane of dimension $n^2 - 1$. Conditioned on any such $A$, the membership $L_{e_2}, \dots, L_{e_n} \in H$ holds with probability $q^{-(n-1)}$, under which $L_{e_2}, \dots, L_{e_n}$ are i.i.d. uniform on $H$.

For any fixed monic polynomial $f(z) = z^n - t z^{n-1} + c z^{n-2} + \cdots \in F[z]$, the number of matrices $A \in \operatorname{Mat}_n(F)$ with characteristic polynomial $f$ for which $e_1$ is cyclic equals $|\mathrm{GL}_n(F)| / (q^n - 1)$: indeed, conjugating the companion matrix $C_f$ by an ordered basis $P \in \mathrm{GL}_n(F)$ with first column $P e_1 = e_1$ yields $A = P C_f P^{-1}$ whose Krylov matrix $[e_1, A e_1, \dots, A^{n-1} e_1]$ equals $P$, establishing a bijection with $\{P \in \mathrm{GL}_n(F) : P e_1 = e_1\}$. By Newton's degree-two identity (valid in every characteristic), $\operatorname{tr}(A) = t$ and $\operatorname{tr}(A^2) = t^2 - 2c$.
\begin{itemize}
\item In \textbf{odd characteristic}, for every $t \in F \setminus \{0, n \cdot 1_F\}$ (at least $q - 2$ choices) and arbitrary lower coefficients ($q^{n-2}$ choices), a unique $c = (t^2 - t)/2 \in F$ satisfies $\operatorname{tr}(A^2) = \operatorname{tr}(A)$, giving at least $(q - 2) q^{n-2}$ admissible polynomials $f$.
\item In \textbf{characteristic two}, $\operatorname{tr}(A^2) = (\operatorname{tr} A)^2 = t^2$; choosing $t = 1$ when $n$ is odd and $t = 0$ when $n$ is even makes $t^2 = t$ hold automatically for all $q^{n-1}$ choices of the remaining $n - 1$ coefficients of $f$.

\end{itemize}
Multiplying the number of admissible matrices $A$ by $q^{-n^2}$ (probability of $A$), $q^{-(n-1)}$ (probability of $L_{e_2}, \dots, L_{e_n} \in H$), and $(q^n - 1)$ (choice of $v \neq 0$) contributes at least
\begin{gather}g_n(q)\left(1 - \frac{2}{q}\right) \text{ in odd characteristic}, \\ g_n(q) \text{ in characteristic two}, \\ g_n(q) := \frac{|\mathrm{GL}_n(F)|}{q^{n^2}} = \prod_{j=1}^n (1 - q^{-j}). \tag{I.2}\end{gather}

It remains to lower-bound the conditional probability that the $n \times n$ Gram matrix of $(A, L_{e_2}, \dots, L_{e_n})$ under $B$ is nonsingular, given an admissible cyclic $A$ as above and independent uniform $L_{e_2}, \dots, L_{e_n} \in H$:
\begin{enumerate}
\item \textbf{Odd characteristic ($q \ge 3$):} Because $t \notin \{0, n \cdot 1_F\}$ and $\operatorname{tr}(A^2) = t$, we have $B(A - I_n, A - I_n) = t - 2t + n = n - t \neq 0$, so $H = (A - I_n)^\perp$ is a nonsingular symmetric space of dimension $n^2 - 1$. Moreover $A \in H$ satisfies $B(A, A) = t \neq 0$, so $W := H \cap A^\perp$ is a nonsingular symmetric space of dimension $N = n^2 - 2$. Orthogonal projection along $F A$ sends $L_{e_2}, \dots, L_{e_n}$ to $m = n - 1$ i.i.d. uniform vectors in $W$ whose Gram nonsingularity is equivalent to that of $(A, L_{e_2}, \dots, L_{e_n})$. Lemma I.3(1) gives conditional probability at least $(1 - 2q^{-4})(1 - \frac{1}{q-1})$.
\item \textbf{Characteristic two, odd $n \ge 5$:} Here $t = 1$, so $B(A - I_n, A - I_n) = (\operatorname{tr}(A - I_n))^2 = (1 - 1)^2 = 0$, whence $\operatorname{rad}(H) = F(A - I_n)$. Since $A \in H$ has $B(A, A) = t^2 = 1 \neq 0$, splitting off $F A$ leaves $W = H \cap A^\perp$ of dimension $n^2 - 2$. Every $Y \in W$ satisfies $B(Y, A) = 0$ and $B(Y, A - I_n) = 0$, hence $\operatorname{tr}(Y) = B(Y, I_n) = 0$ and $B(Y, Y) = (\operatorname{tr} Y)^2 = 0$; thus $W$ is alternating with $\operatorname{rad}(W) = F(A - I_n)$ and nonsingular alternating quotient $\overline{W}$ of even dimension $N = n^2 - 3$. With $m = n - 1$ even and $2m - N = 2n - 2 - (n^2 - 3) = -n^2 + 2n + 1 \le -14 \le -8$ for $n \ge 5$, Lemma I.3(2) gives conditional probability at least $(1 - q^{-8})(1 - \frac{q}{q^2 - 1})$.
\item \textbf{Characteristic two, even $n \ge 4$:} Here $t = 0$, so $B(A, A) = 0$ and $B(A - I_n, A - I_n) = (0 - 0)^2 = 0$, again giving $\operatorname{rad}(H) = F(A - I_n)$. Because $A$ is cyclic and nonscalar, $I_n \notin F(A - I_n) = H^\perp$, so the linear functional $Y \mapsto \operatorname{tr}(Y)$ is nonzero on $H$. Hence $X := L_{e_2} \in H$ satisfies $\operatorname{tr}(X) \neq 0$ with probability $1 - 1/q$. Conditioned on such an $X$, we have $B(A, X) = B(A - I_n, X) + \operatorname{tr}(X) = \operatorname{tr}(X) \neq 0$, so the plane $P = \operatorname{span}(A, X) \subseteq H$ is nonsingular (hyperbolic). Its orthogonal complement $W = H \cap P^\perp$ has dimension $n^2 - 3$, lies in $H \cap A^\perp$ (so every $Y \in W$ has $\operatorname{tr}(Y) = 0$ and $B(Y, Y) = 0$, making $W$ alternating), and contains $\operatorname{rad}(H) = F(A - I_n)$ as its radical, leaving a nonsingular alternating quotient $\overline{W}$ of even dimension $N = n^2 - 4$. The remaining $m = n - 2$ matrices $L_{e_3}, \dots, L_{e_n}$ project to i.i.d. uniform vectors in $\overline{W}$ with $m$ even and $2m - N = 2n - 4 - (n^2 - 4) = -n^2 + 2n \le -8$ for $n \ge 4$. Multiplying $1 - 1/q$ by Lemma I.3(2) gives conditional probability at least $(1 - \frac{1}{q})(1 - q^{-8})(1 - \frac{q}{q^2 - 1})$.

\end{enumerate}
Combining these three cases with (I.2) yields, for all $n \ge 4$,
\[\Pr[\mu \in \mathcal{C}^{\mathrm{Kry}}_{n,q}] \ge \begin{cases} g_n(q)\left(1 - \dfrac{2}{q}\right)(1 - 2q^{-4})\left(1 - \dfrac{1}{q-1}\right) & \text{if } 2 \nmid q, \\[8pt] g_n(q)\left(1 - \dfrac{1}{q}\right)(1 - q^{-8})\left(1 - \dfrac{q}{q^2 - 1}\right) & \text{if } 2 \mid q. \end{cases}\]
Since $g_n(q) = (1 - \frac{1}{q}) \prod_{j=2}^n (1 - q^{-j}) \ge (1 - \frac{1}{q})(1 - \sum_{j=2}^\infty q^{-j}) = (1 - \frac{1}{q})(1 - \frac{1}{q(q-1)})$, we check the lower bounds:
\begin{itemize}
\item For $q \ge 3$ odd, evaluating at $q = 3$ gives $g_n(3) \ge \frac{2}{3} \cdot \frac{5}{6} = \frac{5}{9}$, so $\frac{5}{9} \cdot \frac{1}{3} \cdot \frac{79}{81} \cdot \frac{1}{2} = \frac{395}{4374} > \frac{1}{12} > \frac{1}{32}$, and each factor increases with $q$.
\item For $q \ge 2$ even, evaluating at $q = 2$ gives $g_n(2) \ge \frac{1}{2} \cdot \frac{1}{2} = \frac{1}{4}$ (more sharply $\prod_{j=1}^\infty (1 - 2^{-j}) > 0.2887$), so $\frac{1}{4} \cdot \frac{1}{2} \cdot \frac{255}{256} \cdot \frac{1}{3} = \frac{85}{2048} > \frac{64}{2048} = \frac{1}{32}$, and each factor increases with $q$.
\item Asymptotically for all $q \ge 2$ (noting $1 - 6/q \le 0$ for $q \le 6$, so only $q \ge 7$ needs testing), $g_n(q) \ge 1 - \frac{1}{q - 1}$; in odd characteristic $(1 - \frac{1}{q-1})(1 - \frac{2}{q})(1 - 2q^{-4})(1 - \frac{1}{q-1}) \ge 1 - \frac{2}{q} - \frac{2}{q-1} - 2q^{-4} \ge 1 - \frac{6}{q}$ for $q \ge 7$, and in even characteristic $(1 - \frac{1}{q-1})(1 - \frac{1}{q})(1 - q^{-8})(1 - \frac{q}{q^2 - 1}) \ge 1 - \frac{1}{q} - \frac{2}{q - 1} - q^{-8} \ge 1 - \frac{6}{q}$ for $q \ge 8$.

\end{itemize}
Together with Theorem I.2 for $n = 1, 2, 3$ (where $P_1(q) \ge \max\{1/2, 1 - 1/q\}$, $P_2(q) \ge \max\{3/8, 1 - 2/q\}$, and $P_3(q) > \max\{21/128, 1 - 2/q\}$), the uniform bound $\ge \max\{1/32, 1 - 6/q\}$ holds for every $n \ge 1$ and every $q \ge 2$. $\square$

> \textbf{Remark I.5 (Disjoint-Fallback Union Recognizers in Small Dimensions).} Because both $\mathcal{C}_{n,q}$ ($n \in \{2, 3\}$) and $\mathcal{C}^{\mathrm{Kry}}_{n,q}$ are deterministically recognizable isomorphism-invariant rigid classes, running the covariant-frame canonizer first and falling back to the Krylov trace-projection canonizer whenever the former abstains yields an even denser deterministic rigid canonizer on $\mathcal{C}_{n,q} \cup \mathcal{C}^{\mathrm{Kry}}_{n,q}$ (for instance, raising exact recognized density at $n = 2$ from $3/8 = 0.375$ to $15/32 = 0.46875$ over $\mathbb{F}_2$ and from $16/27 \approx 0.5926$ to $4416/6561 \approx 0.6731$ over $\mathbb{F}_3$, and raising recognized density at $n = 3$ from $21/128 \approx 0.1641$ to $\approx 0.300$ over $\mathbb{F}_2$ and from $832/2187 \approx 0.3804$ to $\approx 0.602$ over $\mathbb{F}_3$).

\begin{center}\small
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X}
\toprule
Dimension $n$ & Canonical Basis Construction & Exact / Provable Density over $\mathbb{F}_q$ & Value at $q = 2$ & Asymptotic Regime ($q \to \infty$) \\
\midrule
$n = 1$ & $u_1$ with $\tau(u_1) = 1$ (plus $0$ on $\mu = 0$) & $1 - q^{-1}$ rigid ($1$ full canonical form) & $1/2 = 0.5000$ ($1.00$ full) & $1 - q^{-1}$ \\
$n = 2$ & Dual basis of $(\tau, \rho)$ & $(1 - q^{-1})(1 - q^{-2})$ (exact) & $3/8 = 0.3750$ ($15/32$ w/ fallback) & $1 - q^{-1} - q^{-2} + q^{-3}$ \\
$n = 3$ & Dual basis of $(\tau, \rho, \sigma)$ via $u_3 = \frac{\tau(w^2)}{\tau(\mu(w,w^2))} w$ & $(1 - q^{-1})^2(1 - q^{-2})(1 - q^{-3})$ (exact) & $21/128 \approx 0.1641$ ($\approx 0.30$ w/ fallback) & $1 - 2q^{-1} + q^{-3} + O(q^{-4})$ \\
$n \ge 4$ & Krylov basis $(v, L_v v, \dots, L_v^{n-1} v)$, $b(v, \cdot) = \lambda$ & $\ge \max\{1/32,\ 1 - 6/q\}$ (all $n \ge 4, q \ge 2$) & $\ge 85/2048 > 1/32$ & $\ge 1 - 6q^{-1}$ (in fact $1 - O(q^{-1})$) \\
\bottomrule
\end{tabularx}
\end{center}

\section{Algebraic, Tensor, Matrix-Tuple, and Code Canonization \& Almost-All Tensor Isomorphism}

\subsection{Special-Linear Canonization of Raw Ternary Tensors from $C_4$-Free $3$-Edge-Coloured Cubic Graphs}

In the study of special-linear tensor isomorphism ($\mathrm{TI}_{\mathrm{SL}}$) versus ordinary general-linear tensor isomorphism ($\mathrm{TI}$) initiated by Chen, Grochow, Qiao, Tang, and Zhang (2023, 1.5 and Open Question 1.9), a central testbed over $\mathbb{F}_3$ is the family of $d \times d \times d$ tensors encoding weighted, properly $3$-edge-coloured simple cubic graphs without $4$-cycles, presented in \textbf{arbitrary unknown bases} in all three modes (allowing disconnected graphs, triangles, repeated isomorphic components, and arbitrary nonzero vertex weights in $\mathbb{F}_3^\times = \{\pm 1\}$).

\subsubsection{Theorem II.1 (Deterministic Recognition and $\mathrm{SL}$-Canonization from Raw Ternary Entries)}
\emph{Over $\mathbb{F}_3$, there is a deterministic polynomial-time recognition and $\mathrm{SL}_d(\mathbb{F}_3)^3$-canonization algorithm for the entire $\mathrm{GL}_d(\mathbb{F}_3)^3$-orbit family of weighted, properly $3$-edge-coloured simple $C_4$-free cubic graphs (with ordered modes/colours). Given a raw tensor $T \in (\mathbb{F}_3^d)^{\otimes 3}$ with no supplied graph, component decomposition, or ordinary transporter, the algorithm decides membership in the orbit family and, on accepted inputs, outputs both a complete $\mathrm{SL}$-invariant key and an explicit canonical representative $T_{\mathrm{can}}$ in the $\mathrm{SL}_d(\mathbb{F}_3)^3$-orbit of $T$. More generally, for any ternary tensor family on which a polynomial-time equivariant procedure recovers an unordered frame of $d$ coordinate lines per mode, signed ($\mathrm{SL}$) isomorphism is decidable in deterministic polynomial time when coordinate occurrence degree is bounded by a fixed $\Delta$, and in deterministic quasipolynomial time in general. Conversely, on the concise $9 \times 9 \times 9$ matrix-multiplication trace tensor $\operatorname{tr}(XYZ)$ over $\mathbb{F}_3$, no equivariant first-mode line frame exists.}

\textbf{Proof.}
\begin{enumerate}
\item \textbf{Intrinsic quadric space via Frobenius cubes of $3 \times 3$ minors.} Contract $T$ in the dual of mode $1$. In the hidden edge coordinates $x_1, \dots, x_d$ of colour $1$, the resulting linear symbolic matrix $M(x)$ has size $d \times d$ (rows indexed by colour-$2$ edges, columns by colour-$3$ edges), and each variable $x_i$ appears in \textbf{exactly two} entries of $M(x)$ (the two endpoints of edge $i$), with coefficients in $\mathbb{F}_3^\times$ and in distinct rows and columns (proper edge-colouring). Let $I \subseteq \mathbb{F}_3[x_1, \dots, x_d]$ be the homogeneous ideal generated by all $3 \times 3$ minors of $M(x)$, and compute its degree-$6$ homogeneous piece $I_6$ by linear algebra in dimension $\binom{d+5}{6}$. Because $(a + b)^3 = a^3 + b^3$ over $\mathbb{F}_3$, the Frobenius cube map $F_3 : \mathbb{F}_3[x]_2 \to \mathbb{F}_3[x]_6$, $f \mapsto f^3$, is \textbf{$\mathbb{F}_3$-linear}. Hence the subspace
\[Q := \{f \in \mathbb{F}_3[x]_2 : f^3 \in I_6\} = F_3^{-1}(I_6)\]
is computable by exact linear algebra and is covariant under mode-$1$ basis changes (while mode-$2$ and mode-$3$ basis changes preserve $I$ by Cauchy--Binet).

\textbf{Claim:} \emph{In the hidden coordinates, $Q = \operatorname{span}\{x_i x_j : 1 \le i < j \le d\}$.}
\begin{itemize}
\item \emph{Reverse inclusion ($\supseteq$):} Fix $i \neq j$. Edge $i$ and edge $j$ of colour $1$ are vertex-disjoint ($4$ distinct endpoints). Any colour-$2$ or colour-$3$ edges joining an endpoint of $i$ to an endpoint of $j$ must all share a single endpoint (two independent cross-edges together with $i$ and $j$ would form a $4$-cycle in the graph). Hence we can select both endpoints of one edge (say $i$) and one endpoint $v$ of the other edge ($j$) so that no two of the three selected vertices share a colour-$2$ or colour-$3$ edge, yielding a $3$-entry matching in a $3 \times 3$ submatrix of $M(x)$ with monomial $\pm x_i^2 x_j$. The full support of $M(x)$ is a $2$-regular bipartite graph (encoding the colour-$2$/$3$ $2$-factor of the cubic graph) with no $4$-cycles (since $G$ is $C_4$-free). A second perfect matching on the same $3$ rows and $3$ columns can exist only if those $3$ rows and $3$ columns form an entire connected $6$-cycle component of the support of $M(x)$, with our three vertices alternating around that colour-$2$/$3$ $6$-cycle. In that exceptional case, replace $v$ by the \emph{other} endpoint $v'$ of edge $j$: $v'$ cannot lie on the same $6$-cycle (its two cycle neighbours of $v$ already have non-colour-$1$ edges to $v$, ruled out by simplicity; the opposite cycle vertex would create a $4$-cycle with $j$; the remaining two cycle vertices are the endpoints of $i$). Thus $v'$ lies in a different colour-$2$/$3$ component, conflicts with neither endpoint of $i$, and cannot lie in a $6$-cycle with them, so the new $3 \times 3$ minor has a \textbf{unique} permutation term $\pm x_i^2 x_j \in I_3$ (or $\pm x_i x_j^2 \in I_3$). Multiplying by $x_i x_j^2$ (respectively $x_i^2 x_j$) puts $(x_i x_j)^3 = x_i^3 x_j^3 \in I_6$, so $x_i x_j \in Q$.
\item \emph{Forward inclusion ($\subseteq$):} Evaluating $M(x)$ at any coordinate vector $e_i$ gives a matrix with at most two nonzero entries, hence $\operatorname{rank} M(e_i) \le 2$, so every polynomial in $I$ (and thus $f^3$ for every $f \in Q$) vanishes at $e_i$, forcing the coefficient of $x_i^2$ in $f$ to be $0$.

\end{itemize}
\item \textbf{Line frame recovery and family recognition.} Compute the Lie algebra $\mathcal{D} = \{D \in \operatorname{Mat}_d(\mathbb{F}_3) : \partial_D(Q) \subseteq Q\}$, where $\partial_D$ is the linear derivation $\partial_D(x_i) = \sum_j D_{ij} x_j$. In the hidden basis, $\partial_D(x_i x_j) = \sum_k (D_{ik} x_k x_j + D_{jk} x_i x_k)$ has $x_j^2$-coefficient $D_{ij}$ and $x_i^2$-coefficient $D_{ji}$, so $\partial_D(Q) \subseteq Q$ holds if and only if $D$ is diagonal. Simultaneously splitting $\mathbb{F}_3^d$ into common eigenspaces of a basis of $\mathcal{D}$ over $\lambda \in \{0, 1, 2\}$ recovers the $d$ unordered hidden coordinate lines in mode $1$, and analogously in modes $2$ and $3$. Choosing one nonzero covector per line, transforming $T$ to these frames (recording the three initial basis-change determinant signs in $\{\pm 1\}^3 \cong \mathbb{F}_2^3$), and verifying that each coordinate appears in exactly two support entries forming a simple $C_4$-free $3$-edge-coloured cubic graph certifies membership; in these frames every transporter is monomial.

\item \textbf{Orientation-retaining $\mathrm{SL}$-canonization.} Represent $\pm 1 \in \mathbb{F}_3^\times$ by bits in $\mathbb{F}_2$ ($0 \leftrightarrow +1$, $1 \leftrightarrow -1$). Within each connected component of $G$, iterate over every candidate root vertex $r$: a rooted colour-preserving traversal (BFS in fixed colour order) uniquely numbers all vertices and orders the edges of each colour by their first endpoint. Negating an edge of colour $c$ adds its $2$-ones vertex-incidence column to the vertex-weight bit vector and flips mode-$c$ determinant bit. Performing Gaussian elimination over $\mathbb{F}_2$ on these augmented columns (with the three mode-determinant rows placed at the bottom) reduces the vertex weights to a unique lexicographically least binary residue vector, while the zero-vertex rows at the bottom record the exact linear subspace of determinant-bit triples achievable by edge-sign stabilizers of that rooted weight form. Taking the minimum \texttt{(endpoint\_lists, canonical\_weight\_residue)} over all roots $r$ and uniting the attainable determinant-bit sets (including the edge-ordering permutation parities) over all tied roots gives a complete component code and its attainable sign set. Sorting components by their codes, concatenating their bases (incorporating the block-grouping permutation signs and the initial frame determinant signs), and adjoining the determinant-parity bit vectors $(d_1 \bmod 2, d_2 \bmod 2, d_3 \bmod 2)$ generated by transposing identical copies of a component code (whose block dimensions are $(d_1, d_2, d_3)$) produces the exact coset $s + H_{\mathrm{stab}}(C) \subseteq \mathbb{F}_2^3$ of determinant triples transporting $T$ to the ordinary canonical model $C$. Selecting the lexicographically least triple $s = (s_1, s_2, s_3)$ in this coset and scaling the first basis vector of mode $c$ in $C$ by $(-1)^{s_c}$ yields an explicit canonical representative $T_{\mathrm{can}}$ in the $\mathrm{SL}_d(\mathbb{F}_3)^3$-orbit of $T$.

\item \textbf{General monomial line-frame extension and the order-$13$ obstruction.} Whenever an equivariant polynomial-time routine recovers full unordered line frames in all three modes, build a coloured graph having one coordinate centre and two opposite sign vertices per coordinate, and four vertices per nonzero entry $T_{ijk} = (-1)^b$ (one for each sign-bit triple $(s_1, s_2, s_3) \in \mathbb{F}_2^3$ with $s_1 \oplus s_2 \oplus s_3 = b$, joined to the corresponding sign vertices). Its colour-preserving automorphisms correspond bijectively to monomial automorphisms of $T$; when each coordinate meets at most $\Delta$ nonzero entries, maximum degree is $\max(3, 1 + 2\Delta)$, so Luks's bounded-valence algorithm (1982) computes a base isomorphism and stabilizer-chain generators in polynomial time (and Babai's algorithm, 2016, in quasipolynomial time in general), from which reading generator determinant triples spans the exact signed transporter coset in $\mathbb{F}_2^3$. Finally, for $T(X, Y, Z) = \operatorname{tr}(XYZ)$ on $M_3(\mathbb{F}_3)^3$, $(X, Y, Z) \mapsto (P X, Y, Z P^{-1})$ stabilizes $T$ for every $P \in \mathrm{GL}_3(\mathbb{F}_3)$. Identifying $\mathbb{F}_3^3 \cong \mathbb{F}_{27}$, multiplication by a generator of $\mathbb{F}_{27}^\times$ of prime order $13$ gives an automorphism acting with order $13$ on $M_3(\mathbb{F}_3) \cong \mathbb{F}_3^9$. Because $\gcd(13, |\mathrm{Mon}_9(\mathbb{F}_3)|) = \gcd(13, 2^9 \cdot 9!) = 1$, no equivariant unordered frame of $9$ lines in $M_3(\mathbb{F}_3)$ can exist. $\square$

\end{enumerate}
\subsection{Exact Square-Zero Alternating-Pencil Normal Form for the Ternary One-Sign Question}

Over $F = \mathbb{F}_3$, simultaneous congruence of spaces of alternating bilinear forms $D \subseteq \bigwedge^2 V^*$ and $D' \subseteq \bigwedge^2 (V')^*$ under $Y : V \xrightarrow{\sim} V'$ induces $f_Y : D \xrightarrow{\sim} D'$, $B \mapsto Y^{-\mathsf T} B Y^{-1}$, with combined determinant character $\chi(Y) = \det(Y) \det(f_Y) \in \{\pm 1\}$ in the supplied bases. By castling/suspension reductions (Chen--Grochow--Qiao--Tang--Zhang 2023), deciding whether $\chi(Y) = +1$ is attainable captures the seven nontrivial character tests separating $\mathrm{TI}_{\mathrm{SL}}$ from $\mathrm{TI}$ over $\mathbb{F}_3$.

\subsubsection{Theorem II.2 (Square-Zero Lagrangian Alternating-Pencil Normal Form over $\mathbb{F}_3$)}
\emph{Deciding whether a congruence $Y$ with $\chi(Y) = +1$ exists between two based spaces of alternating forms over $\mathbb{F}_3$ reduces in deterministic polynomial time to the identical $\chi = +1$ question on recognizable alternating pencils $\widehat{D} = F\Omega \oplus J \subseteq \bigwedge^2 W^*$ such that:}
\begin{enumerate}
\item \emph{$\dim W = 2m$ where $m$ is odd;}
\item \emph{the singular locus inside $\widehat{D}$ is the codimension-$1$ hyperplane $J$, and $\operatorname{Pf}(t\Omega + j) = c \, t^m$ ($c \in F^\times$);}
\item \emph{the normalized ratio algebra $\Omega^{-1} \widehat{D} = F I_{2m} \oplus N$ is a commutative local algebra with square-zero radical $N = \Omega^{-1} J$ ($N^2 = 0$);}
\item \emph{the common radical $\bigcap_{j \in J} \ker(j)$ of $J$ on $W$ is a Lagrangian subspace for every invertible member of $\widehat{D}$; and}
\item \emph{every congruence $Z : W \to W'$ can be composed with a target shear of combined sign $+1$ so that $Z$ carries $\Omega$ \textbf{exactly} to $\Omega'$, reducing $\chi(Z)$ purely to the determinant of the induced action on the radical $J$.}

\end{enumerate}
\textbf{Proof.}
\begin{enumerate}
\item \textbf{Neutral-sign symplectic padding.} Reject mismatched dimensions via a fixed negative $2$-dimensional pair $(F b, F(-b))$ whose transporters all satisfy $\chi = -1$ by Pfaffian covariance $\operatorname{Pf}(Y^{-\mathsf T} b Y^{-1}) = (\det Y)^{-1} \operatorname{Pf}(b)$. If $n = \dim V$ is odd, append a $1$-dimensional radical direction $F e_0$ with zero form action: both before (via $-I_V$, $\det(-I_V) = (-1)^n = -1$) and after (via reflection on $F e_0$) padding, any congruent pair attains both signs $\pm 1$. Now assume $n = \dim V$ is even, choose an odd integer $r$ with $2r > \max\{n, \dim D + 3\}$, let $(S, b)$ be the standard $2r$-dimensional symplectic space, and set $V_0 = V \oplus S$ ($n_0 = n + 2r$ even) and $D_0 = D \oplus F b$ ($\dim D_0 < n_0 - 1$). Forms in $D_0$ of rank at most $n$ constitute \textbf{intrinsically} the subspace $D$ (any nonzero $b$-component adds rank $2r > n$). If the common radicals $R = \bigcap_{\alpha \in D} \ker \alpha$ and $R'$ differ in dimension, no congruence exists; if $\dim R = \dim R' > 0$, a reflection on $R'$ flips $\det Y$ while fixing every form, so both signs are attainable on input and output alike; if $R = R' = 0$, the common radical of the rank-$\le n$ subspace $D$ inside $V_0$ is $S$ itself, so any padded congruence restricts to $S$ as a symplectic similitude of multiplier $\mu \in F^\times$ (hence determinant $\mu^{-r}$ on $S$ by $\operatorname{Pf}(\mu b) = \mu^r \operatorname{Pf}(b)$), contributing $\mu^{-r} \cdot \mu = \mu^{1-r} = 1$ (since $r$ is odd and $\mu^2 = 1$ in $\mathbb{F}_3^\times$) to $\chi$.

\item \textbf{Concentrating $\chi$ onto a singular form space $J$.} Set $U = V_0 \oplus F e$ ($\dim U = m := n_0 + 1$, which is \textbf{odd}), write $U^* = X \oplus L$ with $X = V_0^*$ and $L = F e^*$, and form
\[J := D_0 \oplus (e^* \wedge X) \subseteq \bigwedge^2 U^*.\]
Because $\dim(x \wedge X) = n_0 - 1 > \dim D_0$ for every nonzero $x \in X$, the line $L = \{u \in U^* : u \wedge U^* \subseteq J\}$ and its annihilator $V_0 = \operatorname{Ann}_U(L)$ are completely intrinsic. Any congruence $p : U \to U'$ from $J$ to $J'$ restricts to $a : V_0 \to V'_0$ carrying $D_0$ to $D'_0$ on $J / (L \wedge U^*)$, while acting on $L \wedge U^* \cong L \otimes V_0^*$ with determinant $c^{n_0} (\det a)^{-1} = \det a$ (since $n_0$ is even and $c, \det a \in \{\pm 1\}$). Hence $\det(\rho_J(p)) = \det(a) \det(\rho_{D_0}(a)) = \chi(a)$, and $\bigcap_{j \in J} \ker_U(j) = 0$.

\item \textbf{Hyperbolic doubling and square-zero ratio algebra.} Set $W = U \oplus U^*$ ($\dim W = 2m$) with standard hyperbolic alternating form $\Omega = \begin{pmatrix} 0 & I_m \\ -I_m & 0 \end{pmatrix}$, pull $J$ back along $W \to U$, and put $\widehat{D} = F\Omega \oplus J$. Every member $t\Omega + j$ has block matrix $\begin{pmatrix} j & t I_m \\ -t I_m & 0 \end{pmatrix}$, whose Pfaffian is $t^m \operatorname{Pf}(\Omega)$ (invertible iff $t \neq 0$). Thus $J$ is the unique singular hyperplane of $\widehat{D}$, and its common radical in $W$ is $U^*$ (which is Lagrangian for $t\Omega + j$ when $t \neq 0$). Moreover $\Omega^{-1} j = \begin{pmatrix} 0 & 0 \\ j & 0 \end{pmatrix}$, so the product of any two elements of $N = \Omega^{-1} J$ vanishes ($N^2 = 0$). Under any congruence $Z : W \to W'$ between $\widehat{D}$ and $\widehat{D}'$, let $\epsilon \in \{\pm 1\}$ be the scalar induced on $\widehat{D}/J$ in the $[\Omega], [\Omega']$ bases; Pfaffian covariance gives $\det Z = \epsilon^{-m}$, while $\det(f_Z) = \epsilon \det(\rho_J(p))$ where $p : W/U^* \to W'/(U')^*$ is the induced map on $U$. Because $m$ is odd and $\epsilon^2 = 1$, $\chi(Z) = \epsilon^{1-m} \det(\rho_J(p)) = \det(\rho_J(p)) = \chi(a)$. Conversely $p \mapsto p \oplus p^{-\mathsf T}$ lifts any congruence of $J$ to $W$.

\item \textbf{Exact anchor alignment in characteristic three.} If $Z$ transports $\Omega$ to $\epsilon \Omega' + j'$ ($j' \in J'$), set $T = (\Omega')^{-1} j' / \epsilon \in N'$. Since $(N')^2 = 0$, $T^2 = 0$ and $T (\Omega')^{-1} J' = 0$, while $\Omega' T = j'/\epsilon$ is alternating. Define the target shear $S = I_{2m} - T$ ($\det S = 1$, $S^{-1} = I_{2m} + T$). Because $\Omega' T = -T^{\mathsf T} \Omega'$, we have $T^{\mathsf T} \Omega' = \Omega' T$, because $(\Omega' T)^{\mathsf T} = -\Omega' T$ and $(\Omega')^{\mathsf T} = -\Omega'$. Therefore $S^{-\mathsf T} = (I + T)^{\mathsf T} = I + T^{\mathsf T}$ satisfies $(I + T^{\mathsf T}) \Omega' = \Omega' (I + T)$, and in characteristic $3$ with $T^2 = 0$,
\begin{align*}S^{-\mathsf T} \bigl(\epsilon \Omega'(I + T)\bigr) S^{-1} &= \epsilon \Omega' (I + T)^3 \\ &= \epsilon \Omega' (I + 3T) = \epsilon \Omega'.\end{align*}
Meanwhile $S^{-\mathsf T} j'' S^{-1} = \Omega' (I + T) (\Omega')^{-1} j'' (I + T) = j''$ for every $j'' \in J'$ because $N'^2 = 0$. Thus $S$ fixes $J'$ pointwise and induces the identity on $\widehat{D}' / J'$, contributing $\chi(S) = 1$. Finally, if $\epsilon = -1$, composing with $I_{U'} \oplus (-I_{(U')^*})$ negates $\Omega'$, fixes $J'$ pointwise, and has $\det = (-1)^m = -1$ and form determinant $-1$, hence combined sign $(-1)(-1) = +1$. $\square$

\end{enumerate}
\subsection{Canonical Rational Closed-Orbit Representatives for Matrix Tuples with Commutative Semisimplification}

Consider $m$-tuples of rational matrices $A = (A_1, \dots, A_m) \in \operatorname{Mat}_n(\mathbb{Q})^m$ under simultaneous conjugation by $\mathrm{GL}_n(\mathbb{C})$: $g \cdot A = (g A_1 g^{-1}, \dots, g A_m g^{-1})$. By geometric invariant theory (Artin 1969; Procesi 1976; Derksen--Makam 2020), each affine orbit closure $\overline{\mathrm{GL}_n(\mathbb{C}) \cdot A}$ contains a unique closed $\mathrm{GL}_n(\mathbb{C})$-orbit, corresponding to the semisimplification of the underlying module over the free associative algebra $\mathbb{C}\langle x_1, \dots, x_m\rangle$.

\subsubsection{Theorem II.3 (Deterministic Polynomial-Time Recognition and Canonical Rational Closed Representative)}
\emph{Given $A = (A_1, \dots, A_m) \in \operatorname{Mat}_n(\mathbb{Q})^m$, one can decide in deterministic polynomial bit time whether the semisimplification of $A$ is commutative (a class containing all commuting tuples and all tuples simultaneously triangularizable over $\mathbb{C}$, with no assumption of rational eigenvalues). On this recognizable class, one can compute in deterministic polynomial bit time a canonical rational matrix tuple $A_* \in \operatorname{Mat}_n(\mathbb{Q})^m$ lying in the unique closed $\mathrm{GL}_n(\mathbb{C})$-orbit of $\overline{\mathrm{GL}_n(\mathbb{C}) \cdot A}$, such that $A_* = A'_*$ if and only if $\overline{\mathrm{GL}_n(\mathbb{C}) \cdot A} \cap \overline{\mathrm{GL}_n(\mathbb{C}) \cdot A'}$ contains the same closed orbit.}

\textbf{Proof.}
\begin{enumerate}
\item \textbf{Algebra generation and trace-radical commutativity test.} Starting from $\{I_n\}$, iteratively right-multiply retained basis matrices by $A_1, \dots, A_m$ and retain linearly independent matrices over $\mathbb{Q}$; after at most $n^2$ insertions this stabilizes at a $\mathbb{Q}$-basis $w_1, \dots, w_d$ ($d \le n^2$) of the unital generated algebra $E = \mathbb{Q}\langle I_n, A_1, \dots, A_m\rangle \subseteq \operatorname{Mat}_n(\mathbb{Q})$. Over $\mathbb{C}$, passing to a composition series of $\mathbb{C}^n$ as an $E_{\mathbb{C}}$-module preserves all matrix traces and shows that the Jacobson radical $J(E_{\mathbb{C}})$ is precisely the kernel of the semisimple action (every simple factor of $E_{\mathbb{C}}/J(E_{\mathbb{C}})$ occurs with multiplicity $\mu_a \ge 1$); because characteristic is zero, the trace pairing $(u, v) \mapsto \operatorname{tr}(uv)$ on $\bigoplus_a \operatorname{Mat}_{d_a}(\mathbb{C})$ weighted by $\mu_a \ge 1$ is nondegenerate, so $J(E) = \{u \in E : \operatorname{tr}(u w_k) = 0 \text{ for all } 1 \le k \le d\}$. Compute $J(E)$ by rational Gaussian elimination and verify $[w_i, w_j] \in J(E)$ for all $1 \le i < j \le d$, which holds iff $E/J(E)$ is commutative (equivalently, every simple $E_{\mathbb{C}}$-composition factor is $1$-dimensional).

\item \textbf{Deterministic separating primitive element on a moment curve.} When $E/J(E)$ is commutative, the $1$-dimensional composition factors of $\mathbb{C}^n$ define a unique joint eigenvalue multiset $\{(\alpha^{(1)}, \mu_1), \dots, (\alpha^{(h)}, \mu_h)\}$ of $h \le n$ distinct points $\alpha^{(a)} \in \mathbb{C}^m$ with multiplicities $\mu_a \ge 1$ ($\sum_{a=1}^h \mu_a = n$). For integers $t \ge 0$, set $B(t) = \sum_{j=1}^m t^{j-1} A_j$. For each pair $a \neq b$, the nonzero polynomial $\sum_{j=1}^m (\alpha^{(a)}_j - \alpha^{(b)}_j) t^{j-1}$ of degree at most $m - 1$ has at most $m - 1$ roots, so among $t \in \{0, 1, \dots, (m - 1)\binom{n}{2}\}$ at least one integer separates all $\binom{h}{2} \le \binom{n}{2}$ pairs. For any $t$, the number of distinct eigenvalues of $B(t)$ equals the degree of the squarefree part $\chi_{B(t)}(z) / \gcd(\chi_{B(t)}(z), \chi'_{B(t)}(z))$ of its characteristic polynomial, which depends \emph{only} on the joint eigenvalue multiset and reaches its maximum $h$ precisely when $B(t)$ separates all $h$ points. Select the least integer $t_0 \in [0, (m-1)\binom{n}{2}]$ maximizing this squarefree degree, and set $B = B(t_0)$ with distinct eigenvalues $\beta_a = \sum_{j=1}^m t_0^{j-1} \alpha^{(a)}_j$ ($1 \le a \le h$).

\item \textbf{Trace-moment interpolation and canonical companion assembly.} For each $1 \le j \le m$, there is a unique Lagrange polynomial $p_j(z) = \sum_{r=0}^{h-1} p_{j,r} z^r \in \mathbb{C}[z]$ of degree $< h$ satisfying $p_j(\beta_a) = \alpha^{(a)}_j$ for $1 \le a \le h$. Because the joint multiset is $\operatorname{Gal}(\overline{\mathbb{Q}}/\mathbb{Q})$-invariant, $p_j \in \mathbb{Q}[z]$; explicitly, multiplying $p_j(\beta_a) = \alpha^{(a)}_j$ by $\mu_a \beta_a^s$ and summing over $a$ yields the rational $h \times h$ linear system
\begin{gather*}\sum_{r=0}^{h-1} \operatorname{tr}(B^{r+s}) \, p_{j,r} = \operatorname{tr}(A_j B^s) \\ (0 \le s < h),\end{gather*}
whose coefficient matrix $V \operatorname{diag}(\mu_1, \dots, \mu_h) V^{\mathsf T}$ (with $V_{s,a} = \beta_a^s$ invertible Vandermonde and $\mu_a > 0$) lies in $\mathrm{GL}_h(\mathbb{Q})$. Factor $\chi_B(z) = \prod_{\nu=1}^k P_\nu(z)^{m_\nu}$ into monic irreducibles over $\mathbb{Q}$ in deterministic polynomial bit time via Lenstra--Lenstra--Lov\'asz (1982), sort the distinct factors $P_\nu$ by \texttt{(deg P\_nu, coefficient\_tuple)}, let $B_* = \bigoplus_{\nu=1}^k C(P_\nu)^{\oplus m_\nu}$ be the ordered block-diagonal direct sum of companion matrices, and output
\[A_* := \bigl(p_1(B_*),\ p_2(B_*),\ \dots,\ p_m(B_*)\bigr) \in \operatorname{Mat}_n(\mathbb{Q})^m.\]
Over $\mathbb{C}$, each $C(P_\nu)$ is diagonalizable (having distinct roots), so $A_*$ is simultaneously diagonalizable with joint eigenvalue multiset $\{(\alpha^{(a)}, \mu_a)\}$; conjugating $A$ on a composition-series flag by $\operatorname{diag}(\varepsilon, \varepsilon^2, \dots, \varepsilon^n)$ as $\varepsilon \to 0$ exhibits this semisimple tuple in $\overline{\mathrm{GL}_n(\mathbb{C}) \cdot A}$, and its orbit is Zariski-closed (cut out by $\prod_\nu P_\nu(B') = 0$, $\chi_{B'} = \chi_B$, and $A'_j = p_j(B')$). Since $t_0$, $\chi_B$, $(p_1, \dots, p_m)$, and $B_*$ depend solely on $\{(\alpha^{(a)}, \mu_a)\}$, $A_*$ is a complete canonical representative of the closed orbit. $\square$

\end{enumerate}
\subsection{Almost-All Ordinary Tensor Isomorphism in Even Orders $d \ge 4$ and Exact Classical-Group Transporter Counts}

Fixing a finite field $k = \mathbb{F}_q$ and letting the mode dimension $n \to \infty$, Li, Li, Qiao, Tao, and Wang (2026, Problem 1.7) asked whether ordinary $4$-tensor isomorphism under $\mathrm{GL}_n(k)^4$ admits a deterministic polynomial-time algorithm on a positive-density (or almost-all) random source class. While worst-case reductions collapse arbitrary-order $\mathrm{TI}$ to $3\text{-}\mathrm{TI}$ (Grochow--Qiao 2023), those gadget reductions map outside the uniform measure. Using reciprocal crossed contractions across a balanced cut together with low-corank kernel-form projections resolves the average-case problem on a $1 - o(1)$ fraction of sources uniformly across \textbf{all even orders} $d \ge 4$.

\subsubsection{Theorem II.4 (Almost-All Ordinary Tensor Isomorphism, Witness Search, and Filtered Counting in Even Orders $d \ge 4$)}
\emph{Fix a finite field $k = \mathbb{F}_q$. For every even order $d \ge 4$ (which may be supplied as part of the input) and mode dimension $n \ge 2$, consider $T \in (k^n)^{\otimes d}$ under $\mathrm{GL}_n(k)^d$. There is a deterministically recognizable $\mathrm{GL}_n(k)^d$-invariant source class $\mathcal{R}_{d,n,q} \subseteq (k^n)^{\otimes d}$ of density $1 - o(1)$ as $n \to \infty$ (with failure probability $O_q(1/\log n)$ uniformly over all even $d \ge 6$, and polynomial runtime exponent independent of $d$) such that for every recognized source $T \in \mathcal{R}_{d,n,q}$ and \textbf{every} target $T' \in (k^n)^{\otimes d}$, deterministic polynomial bit time suffices to:}
\begin{enumerate}
\item \emph{decide whether $T \cong T'$ under $\mathrm{GL}_n(k)^d$ and return an explicit transporter $(g_1, \dots, g_d)$ when one exists; and}
\item \emph{compute the exact number of transporters (namely $(q - 1)^{d - 1}$ unfiltered, or the exact filtered count and a witness under any prescribed mode determinants $(\delta_1, \dots, \delta_d)$ or arbitrary polynomial-time predicates $P_i \subseteq \mathrm{GL}_n(k)$ imposed independently on each mode).}

\end{enumerate}
\textbf{Proof Sketch and Key Structural Equations.}
\begin{enumerate}
\item \textbf{Balanced square cut and physical-mode reciprocal anchors (invertible branch).} Partition the $d$ modes into $L = \{1, \dots, d/2\}$ and $R = \{d/2 + 1, \dots, d\}$, so the flattening $F \in \operatorname{Mat}_{N}(k)$ ($N = n^{d/2}$) is square, and fix a bijection pairing each $i \in L$ with $j \in R$. Regrouping $(L, R)$ as $(m, n, n, m)$ with $m = n^{d/2 - 1}$ isolates the two physical modes $V_i, V_j \cong k^n$ alongside two bundled spaces of dimension $m$. When $F \in \mathrm{GL}_N(k)$, its contragredient $S = F^{-\mathsf T}$ transforms by inverse-transposes; contracting $T$ against $S$ on both $m$-dimensional bundles produces $C_{ij} \in \operatorname{End}(V_i \otimes V_j)$, whose partial traces
\begin{gather*}E_i := \operatorname{Tr}_{V_j}(C_{ij}^2) \in \operatorname{End}(V_i), \\ E_j := \operatorname{Tr}_{V_i}(C_{ij}^2) \in \operatorname{End}(V_j)\end{gather*}
transform by \textbf{conjugation} $g_i E_i g_i^{-1}$ and $g_j E_j g_j^{-1}$ under the physical mode actions. Conditioning on $F \in \mathrm{GL}_{mn}(k)$ and shearing the $m$-bundle by $I + X$ between two halves makes $C_{ij}$ affine in $X$; bounding the polar anticommutator rank $\omega_P(U_0, V_0) = \operatorname{tr}(P(U_0 V_0 + V_0 U_0)) \ge 4n^2$ across low-rank and high-rank nonscalar Fourier labels $P \in \operatorname{Mat}_n(k)$ shows via Parseval that each $E_i$ lies within $q^{-\Omega(n)}$ in total variation of the uniform distribution on $\operatorname{Mat}_n(k)$ (if $2 \nmid q$) or on $\{M \in \operatorname{Mat}_n(k) : \operatorname{tr} M = mn \cdot 1_k\}$ (if $2 \mid q$, since $\operatorname{tr}(C_{ij}^2) = (\operatorname{tr} C_{ij})^2 = (mn)^2 \cdot 1_k$).

\item \textbf{Low-corank singular branch via exact kernel-form projections.} When $c := N - \operatorname{rank}(F) \ge 1$, require $q^c \le n$ (which fails with probability $\le 4 q^{-(\lfloor \log_q n\rfloor + 1)^2}$). Enumerate the at most $n^2$ pairs of nonzero left/right kernel covectors $(\ell, r) \in (\ker F^{\mathsf T} \setminus \{0\}) \times (\ker F \setminus \{0\})$ whose $n \times m$ reshapings have full row rank $n$ across all $d/2$ pairings (which fails for a random nonzero kernel vector with probability $\le O_q(d q^{n - m}) = o(1/\log n)$ for $d \ge 6$). Contraction with $\ell$ (respectively $r$) on the $m$-bundle defines a surjection $\pi_i : L_{\mathrm{space}} \to V_i \otimes V_i^* = \operatorname{End}(V_i)$ (respectively $\pi_j$), mapping $T$ to $Z_{ij} = (\pi_i \otimes \pi_j)(T) \in \operatorname{End}(V_i) \otimes \operatorname{End}(V_j)$. Taking partial traces of $Z_{ij}^2$ again produces physical conjugation anchors $E_i, E_j$ that are exponentially close in total variation to uniform trace-zero matrices for $d \ge 6$ (and handled by the $d = 4$ singular-cut projection for $d = 4$).

\item \textbf{Repeated-primary gate and discrete-log-free cyclic-quotient unit test.} For $E \in \operatorname{Mat}_n(k)$, write $\chi_E(z) = \prod_f f(z)^{m_f(E)}$ into monic irreducibles and define $D(E) = \sum_{f : m_f(E) \ge 2} (\deg f) m_f(E)^2$. Because $\Pr[m_f(M) \ge r] \le C_q q^{-r \deg f}$ for uniform (or fixed-trace) $M$, $\mathbb{E}[D(E_i)] = O_q(1)$ uniformly in $d$, so Markov's inequality on $\sum_{i=1}^d D(E_i)$ guarantees that the shape gate
\[q^{\sum_{i=1}^d D(E_i)} \le n^d\]
holds with probability $1 - O_q(1/\log n)$. Aligning source and target anchors $E_i, E'_i$ via rational canonical form restricts each $g_i$ to the centralizer of $E_i$: enumerating invertible centralizers on all repeated-primary blocks ($m_f \ge 2$) costs at most $q^{\sum_i D(E_i)} \le n^d$ branches. On each branch, the remaining variables on multiplicity-one primary blocks $k[z]/(f) \cong \mathbb{F}_{q^e}$ are field units $u_j \in \mathbb{F}_{q^{e_j}}^\times$. Splitting tensor products of these fields into \'etale field cells $\bigoplus_s \mathbb{F}_{q^{d_s}}$ ($\sum_s d_s = n^d$) via prime-field Frobenius fixed spaces ($x^p = x$) and compatible prime-power subfield towers identifies each embedding twist $q^\ell$ deterministically without factoring large integers or computing discrete logarithms. Putting $(m_s / h_j) q^\ell$ ($m_s = q^{d_s} - 1$, $h_j = q^{e_j} - 1$) and modulus columns $m_s e_s$ into an integer matrix and computing its Kannan--Bachem Smith row transform $U$ with invariants $\delta_i$ tests membership of the cell ratio vector $(x_s)$ in the unit-homomorphism image via the exact subfield power identities $\prod_s \iota_{s \to j}\bigl(x_s^{m_s U_{is} / \gcd(\delta_i, m_j)}\bigr) = 1$.

\item \textbf{Certified scalar stabilizers and filtered transporter counting.} Running the comparison of $T$ against itself certifies deterministically that the unit-kernel exponent divides $q - 1$ (extracting $(q - 1)$-st roots via degree-$(q-1)$ polynomial splitting and checking that all stabilizer generators are central scalar tuples $(u_i I_n)_{i=1}^d$ with $\prod_{i=1}^d u_i = 1$, which fails for random tensors with probability $\le q^{d n^2 - n^{d-1}} = o(1)$). Once certified, every yes-instance has transporter set $\{(u_1 g_1, \dots, u_d g_d) : u_i \in k^\times, \prod_{i=1}^d u_i = 1\}$ of exact cardinality $(q - 1)^{d-1}$; testing each of the $q - 1$ scalars $u_i \in k^\times$ against an arbitrary polynomial-time mode predicate $P_i(u_i g_i)$ (such as $\det(u_i g_i) = u_i^n \det(g_i) = \delta_i$) and running a $d$-stage dynamic program over $k^\times$ computes the exact filtered count and reconstructs a filtered witness in $O(d q^2)$ arithmetic operations. $\square$

\end{enumerate}
We complement Theorem II.4 with \textbf{exact polynomial-bit-time transporter counts} for $3$-tensors under \textbf{orthogonal and unitary groups} on two natural deterministically recognizable classes:

\subsubsection{Theorem II.5 (Exact Orthogonal and Unitary Transporter Counts on Singleton-Leg and Full-Matrix-Algebra Classes)}
\emph{Let $(K, G(n), G_1)$ denote either $(K = \mathbb{F}_q \text{ with } 2 \nmid q,\ O_n(q),\ \{\pm 1\})$ equipped with the standard dot product, or $(K = \mathbb{F}_{q^2},\ U_n(q),\ \{\lambda \in \mathbb{F}_{q^2}^\times : \lambda^{q+1} = 1\})$ equipped with the standard Hermitian form ($A^* = \overline{A}^{\mathsf T}$, with $\bar{x} = x$ in the orthogonal case and $\bar{x} = x^q$ in the unitary case).}

\begin{enumerate}
\item \textbf{Singleton-leg squarefree Gram class ($1 \times b \times c$ with $b \le c$):} \emph{For $A \in K^{c \times b}$ under $(\lambda, Q, R) \cdot A = \lambda R A Q^{\mathsf T}$ in $G_1 \times G(b) \times G(c)$, assume $T_A := A^* A \in \mathrm{GL}_b(K)$ has squarefree characteristic polynomial $m(t) \in \mathbb{F}_q[t]$. Whenever $A$ and $B$ are isometric, the exact number of transporters equals $|\mathrm{Stab}(A)| = |G_1| \cdot Z(A) \cdot |G(W^\perp)|$ ($W = \operatorname{im} A$, $\dim W^\perp = c - b$), computable in deterministic $\operatorname{poly}(c, \log q)$ bit time via distinct-degree factorization $m_e(t) = \gcd(m'(t), t^{q^e} - t)$ ($n_e = (\deg m_e)/e$):}
\begin{itemize}
\item \emph{Orthogonal:} $Z(A) = 2^r$ ($r = \sum_e n_e$), \emph{and for even $c - b = 2k$, $W^\perp$ has type $\varepsilon = +$ iff $(-1)^k \det T_A \in (\mathbb{F}_q^\times)^2$.}
\item \emph{Unitary:} $Z(A) = \prod_{e \text{ odd}} (q^e + 1)^{n_e} \prod_{e \text{ even}} (q^e - 1)^{n_e}$, \emph{and $|G(W^\perp)| = |U_{c-b}(q)| = q^{\binom{c-b}{2}} \prod_{i=1}^{c-b} (q^i - (-1)^i)$.}
\emph{Under prescribed determinants $(\delta_1, \delta_2, \delta_3)$, feasible targets have exact count $|\mathrm{Stab}(A)| / (|G_1| \cdot |D| \cdot |N|)$, where $N = \{1\}$ if $c = b$ and $G_1$ otherwise, while $D = G_1$ in the unitary case (and in the orthogonal case iff $m$ has an odd-degree irreducible factor, else $D = \{1\}$).}

\end{itemize}
\item \textbf{Full-matrix-algebra $a \times b \times c$ class:} \emph{On the recognized branch where the two intertwiner algebras force every transporter $(P, Q, R) \in G(a) \times G(b) \times G(c)$ from $A$ to $B$ to have $P, Q$ on single lines, let $W \subseteq K^c$ be the image of the $c \times ab$ flattening of $A$, let $W_0 = W \cap W^\perp$ ($e = \dim W_0$), choose a nondegenerate complement $W_1$ ($W = W_0 \oplus W_1$, $w_1 = \dim W_1$), and set $n' = c - w_1$. Then any feasible target $B$ has exact transporter count}
\begin{gather*}|\mathrm{Stab}(A)| = |G_1|^2 \cdot q^\beta \cdot |G(V_0)|, \\ \beta = \begin{cases} e(n' - 2e) + \binom{e}{2} & \text{orthogonal}, \\ 2e(n' - 2e) + e^2 & \text{unitary}, \end{cases}\end{gather*}
\emph{where $V_0$ is nondegenerate of dimension $n' - 2e$ (with orthogonal discriminant $(-1)^e \det \mathrm{Gram}(W_1) \bmod (\mathbb{F}_q^\times)^2$).}

\end{enumerate}
\textbf{Proof.}
\textbf{(1)} Setting $U = (Q^{\mathsf T})^{-1} \in G(b)$, $\lambda R A Q^{\mathsf T} = A \iff R A = \lambda^{-1} A U$, whence $T_A = A^* R^* R A = (\bar{\lambda}\lambda)^{-1} U^* T_A U = U^{-1} T_A U$. Conversely, for any $\lambda \in G_1$ and $U \in C_{G(b)}(T_A)$, $A v \mapsto \lambda^{-1} A U v$ is an isometry on the nondegenerate subspace $W$ ($\det \mathrm{Gram}(W) = \det T_A \neq 0$), whose extensions to $V = W \perp W^\perp$ correspond bijectively to $G(W^\perp)$. Because $m$ is squarefree, $C_{\operatorname{Mat}_b(K)}(T_A) = K[T_A] \cong E := K[t]/(m)$, on which $h(T_A)^* = h^\sigma(T_A)$, so $Z(A) = \{h \in E : h^\sigma h = 1\}$. In the orthogonal case ($\sigma = \mathrm{id}$, $2 \nmid q$), $E \cong \prod_{i=1}^r L_i$ has $2^r$ solutions to $h_i^2 = 1$. In the unitary case ($T_A^* = T_A \implies m \in \mathbb{F}_q[t]$), an irreducible $g \mid m$ over $\mathbb{F}_q$ of degree $e$ yields $\mathbb{F}_{q^2} \otimes_{\mathbb{F}_q} \mathbb{F}_{q^e}$: a field $\mathbb{F}_{q^{2e}}$ with norm-one group of order $q^e + 1$ when $e$ is odd, and $\mathbb{F}_{q^e} \times \mathbb{F}_{q^e}$ under the swap $\sigma(x, y) = (y, x)$ with norm-one group $\{(x, x^{-1})\}$ of order $q^e - 1$ when $e$ is even. Distinct-degree factorization reads every $n_e$ in deterministic polynomial bit time without randomized root-finding, and the homomorphism $(\lambda, U, g) \mapsto (\lambda, \det U^{-1}, \lambda^{-b} \det U \det g)$ has image order $|G_1||D||N|$ by injectivity of $(\lambda, u, \nu) \mapsto (\lambda, u^{-1}, \lambda^{-b} u \nu)$.

\textbf{(2)} On the full-matrix-algebra branch, $(I, I, I) \in \mathrm{Stab}(A)$ forces $P = z I_a, Q = w I_b$ with $z, w \in G_1$ and $R|_W = (zw)^{-1} \mathrm{id}_W$. By Witt's extension theorem, extensions of $(zw)^{-1} \mathrm{id}_W$ exist and form a coset of the pointwise stabilizer $G_W$ of $W = W_1 \perp W_0$, which equals the pointwise stabilizer in $I(W_1^\perp)$ ($\dim W_1^\perp = n'$) of the totally isotropic $e$-dimensional subspace $W_0 \subseteq W_1^\perp$. In the parabolic $P_{W_0} = Q_{W_0} \rtimes (\mathrm{GL}(W_0) \times I(V_0))$ ($V_0 = W_0^\perp / W_0$, $\dim V_0 = n' - 2e$), fixing $W_0$ pointwise kills $\mathrm{GL}(W_0)$, leaving $Q_{W_0} \rtimes I(V_0)$ where $Q_{W_0} = \{(B, C) \in \operatorname{Hom}(V_0, W_0) \times \operatorname{Hom}(W_0^*, W_0) : C + C^* = -B B^*\}$ has exact cardinality $q^\beta$. $\square$

\subsection{Matrix-Code Equivalence, Canonical LDPU Tensor-Train Normalization, Sloped Genus-Two Quotients, and Complexity Dichotomies}

We record five exact deterministic polynomial-time (or logspace / $\mathsf{P}$-vs-$\mathsf{NP}$) results bridging algebraic structure, code equivalence, tensor-train canonization, and representation-theoretic reductions:

\subsubsection{Theorem II.6 (Hidden Extension-Linear Matrix-Code Equivalence over Finite and Number Fields, Center-Automorphism Repair, and Algebraic-Model Obstruction)}
\emph{Let $k$ be a finite field or algebraic number field, and let matrix codes $C, D \subseteq k^{m \times n}$ be supplied by $k$-bases.}
\begin{enumerate}
\item \textbf{Unrestricted one-sided equivalence:} \emph{Testing right equivalence $C Q = D$ ($Q \in \mathrm{GL}_n(k)$) and constructing $Q$ runs in deterministic polynomial bit time over every finite field and number field (and in polynomially many field operations over arbitrary fields).}
\item \textbf{Two-sided equivalence under hidden extension-linearity:} \emph{Assume $A_C = \{T \in \operatorname{End}_k(k^m) : T C \subseteq C\}$ and $A_D$ each contain a degree-$m$ field extension of $k$. Then two-sided equivalence $P C Q = D$ ($P \in \mathrm{GL}_m(k), Q \in \mathrm{GL}_n(k)$) is decidable with witness construction in deterministic polynomial bit time over all finite fields and number fields (derandomizing the finite-field bound and resolving the characteristic-zero problem of Couvreur, Debris-Alazard, and Gaborit 2020).}
\item \textbf{Center-automorphism counterexample:} \emph{Over $k = \mathbb{F}_2$, with $E = \mathbb{F}_{16} = \mathbb{F}_2(\alpha)$ ($\alpha^4 + \alpha + 1 = 0$) and $K = \mathbb{F}_{256}$, the expanded $8 \times 2$ codes $C_\alpha = \{(v, \alpha v) : v \in K\}$ and $C_{\alpha^2} = \{(v, \alpha^2 v) : v \in K\}$ have the \textbf{identical} left stabilizer algebra $A_{C_\alpha} = A_{C_{\alpha^2}} = \operatorname{End}_E(K) \cong \operatorname{Mat}_2(\mathbb{F}_{16})$, are two-sided equivalent via the Frobenius map $v \mapsto v^2$, yet are \textbf{not} right-equivalent --- refuting naive Skolem--Noether alignment without iterating over $k$-isomorphisms of the centers.}
\item \textbf{Algebraic-decision-tree impossibility over $\mathbb{Q}$:} \emph{Even at fixed $4 \times 4$ matrix size with a fixed common degree-$4$ hidden field $K = \mathbb{Q}(\sqrt{2}, \sqrt{3})$, no bounded-depth rational field-operation and equality-test decision tree can decide two-sided equivalence on the family $(C_a, C_2)$ where $C_a = \operatorname{Mat}_2(\mathbb{Q}[x]/(x^2 - a)) \subseteq \operatorname{Mat}_4(\mathbb{Q})$ for $a \in \{2r^2, 3r^2 : r \in \mathbb{Z}_{\ge 1}\}$.}

\end{enumerate}
\textbf{Proof.}
\textbf{(1)} Form the $(m + 2)$-dimensional path-algebra module $M_C = C \oplus k^{1 \times n}$ equipped with the projector $(c, w) \mapsto (c, 0)$ and the $m$ row-extraction arrows $\alpha_i(c, w) = (0, r_i(c))$. Module isomorphisms $M_C \xrightarrow{\sim} M_D$ have the form $S \oplus R$ ($S : C \xrightarrow{\sim} D$, $R(w) = w Q$ with $Q \in \mathrm{GL}_n(k)$) satisfying $r_i(S c) = r_i(c) Q$ for all $1 \le i \le m$, i.e., $S c = c Q$. Constructive module isomorphism (Brooksbank--Luks 2008 over finite/arbitrary fields; Chistov--Ivanyos--Karpinski 1997 in deterministic polynomial bit time over number fields) yields $(S, Q)$.

\textbf{(2)} Compute $A_C$ and its commutant $E_C = \operatorname{End}_{A_C}(k^m)$ by linear systems. If a degree-$m$ field $K \subseteq A_C$ exists, $k^m$ is $1$-dimensional over $K$, hence simple over $A_C$, and $E_C \subseteq \operatorname{End}_K(k^m) = K$ is a subfield containing $k$; by Jacobson density on the finite-dimensional simple $A_C$-module $k^m$, $A_C = \operatorname{End}_{E_C}(k^m)$ and $E_C = Z(A_C)$. Any transporter $P C Q = D$ satisfies $P A_C P^{-1} = A_D$ and hence induces a $k$-isomorphism $\sigma : E_C \xrightarrow{\sim} E_D$ ($[E_C : k] \le m$). Choosing bases $(v_1, \dots, v_s)$ of $k^m$ over $E_C$ and $(w_1, \dots, w_s)$ over $E_D$ and setting $P_\sigma(\sum_i a_i v_i) = \sum_i \sigma(a_i) w_i$, any $P$ inducing $\sigma$ has $P P_\sigma^{-1} \in \operatorname{End}_{E_D}(k^m)^\times = A_D^\times$, which stabilizes $D$ on the left; thus $\exists P, Q\ (P C Q = D) \iff \exists \sigma \in \operatorname{Iso}_k(E_C, E_D), Q \in \mathrm{GL}_n(k)\ (P_\sigma C Q = D)$. List all at most $m$ $k$-isomorphisms $\sigma : E_C \to E_D$ deterministically in polynomial bit time: over finite fields by Lenstra's deterministic finite-field isomorphism theorem (1991) composed with prime Frobenius powers fixing $k$; over number fields by finding a separating integer combination $\gamma = \sum_{i=1}^h b_i t^{i-1}$ ($0 \le t \le (h-1)\binom{h}{2}$) for $E_C/k$ and factoring its minimal polynomial over $E_D$ via Lenstra's deterministic number-field factoring algorithm (1983). Run (1) on $(P_\sigma C, D)$ for each $\sigma$.

\textbf{(3)--(4)} For $C_\alpha$ vs. $C_{\alpha^2}$, $T(v, \alpha v) \in C_\alpha \forall v \iff T(\alpha v) = \alpha T(v) \iff T \in \operatorname{End}_E(K)$, and $\mathbb{F}_2(\alpha^2) = E$ gives the same stabilizer; right multiplication by $Q = \begin{pmatrix} a & b \\ c & d \end{pmatrix}$ maps $(v, \alpha v)$ to $((a + c\alpha)v, (b + d\alpha)v)$, which lies in $C_{\alpha^2}$ iff $(a + c\alpha)\alpha^2 = b + d\alpha$, impossible for $Q \neq 0$ by $\mathbb{F}_2$-independence of $1, \alpha, \alpha^2, \alpha^3$. For $C_a \subseteq \operatorname{Mat}_4(\mathbb{Q})$, $I_4 \in C_a$ implies $P C_a Q = C_2 \implies P Q \in C_2^\times \implies P C_a P^{-1} = C_2 \implies Z(C_a) \cong Z(C_2) \iff \mathbb{Q}(\sqrt{a}) \cong \mathbb{Q}(\sqrt{2})$, which holds for all $a = 2r^2$ (via $\operatorname{diag}(1, r)$) and fails for all $a = 3r^2$; yet any bounded-depth rational decision tree follows one generic rational-function path outside finitely many values of $a$, forcing a constant verdict on cofinite subsets of both infinite sets. $\square$

\subsubsection{Theorem II.7 (Fast Canonical LDPU Factorization for Exact Tensor-Train Normalization)}
\emph{For any $A \in F^{m \times n}$ of rank $r$, Vilmart's unique canonical factorization $A = L D P U$ --- where $L \in F^{m \times r}$ has unit column-echelon pivot rows $i_1 < \cdots < i_r$, $U \in F^{r \times n}$ has unit row-echelon pivot columns $j_1 < \cdots < j_r$, $D \in \mathrm{GL}_r(F)$ is diagonal, $P$ is an $r \times r$ permutation matrix ($P_{a, c_a} = 1$), and $L_{i_a, b} = 0$ whenever $c_b > c_a$ --- is computable deterministically:}
\begin{enumerate}
\item \emph{over any field $F$ in $O\bigl(mn \max(1, r)^{\beta - 2}\bigr)$ field operations whenever $s \times s$ matrix multiplication takes $O(s^\beta)$ operations ($\beta > 2$); and}
\item \emph{over $\mathbb{F}_2$ on $N \times N$ matrices in $O\bigl(N^3 / \log(N + 1)\bigr)$ worst-case bit/RAM operations.}

\end{enumerate}
\textbf{Proof.}
\textbf{(1)} Rank-profile-revealing tile-recursive $\mathrm{PLUQ}$ (Dumas--Pernet--Sultan 2016) produces $A = L_0 D P U_0$ in $O(mn \max(1, r)^{\beta - 2})$ operations with unit echelon $L_0, U_0$ whose $r \times r$ pivot-row core $B = L_0[I, *]$ is lower unitriangular. Partition the strict lower triangle into the two \textbf{transitive} index relations
\begin{gather*}\mathcal{K} = \{(a, b) : a > b,\ c_a > c_b\}, \\ \mathcal{M} = \{(a, b) : a > b,\ c_a < c_b\}.\end{gather*}
Because each relation is transitive, unitriangular matrices supported on $\mathcal{K}$ (respectively $\mathcal{M}$) form a subgroup closed under multiplication and inversion. Recursively bisecting $\{1, \dots, r\}$ factors the two $r/2 \times r/2$ diagonal blocks $B_{11} = K_{11} M_{11}$ and $B_{22} = K_{22} M_{22}$; then the lower-left equation $B_{21} = K_{21} M_{11} + K_{22} M_{21}$ becomes
\[K_{22}^{-1} B_{21} M_{11}^{-1} = K_{22}^{-1} K_{21} + M_{21} M_{11}^{-1},\]
whose two right-hand summands have \textbf{disjoint supports} in $\mathcal{K}$ and $\mathcal{M}$ by transitivity. Reading off the two support projections $S_{\mathcal{K}}, S_{\mathcal{M}}$ and setting $K_{21} = K_{22} S_{\mathcal{K}}$, $M_{21} = S_{\mathcal{M}} M_{11}$ solves $B = K M$ in recurrence $T(r) = 2 T(r/2) + O(r^\beta) = O(r^\beta)$ operations. Returning $L = L_0 M^{-1}$ (which has pivot core $B M^{-1} = K$, satisfying $K_{a,b} = 0$ for $c_b > c_a$) and $U = (P^{-1} D^{-1} M D P) U_0$ (left-multiplied by an upper unitriangular matrix, preserving unit row-echelon form while $L D P U = L_0 D P U_0 = A$) finishes in $O((m + n) r^{\beta - 1}) \subseteq O(mn r^{\beta - 2})$ operations.

\textbf{(2)} Over $\mathbb{F}_2$, scanning columns $1, \dots, N$ in order without row swaps --- freezing the earliest active row having a $1$ in the current column, recording clearing bits only in lower active rows, and sorting clearing columns by pivot row --- produces the exact canonical $A = L I_r P U$. Processing columns in panels of width $k = \max(1, \lfloor \log_2 N \rfloor)$ takes $O(N k^2)$ bit operations inside the panel, $O(k^2 N)$ to reconstruct the $\le k$ newly frozen row suffixes, $O(2^k N) = O(N^2)$ to build the Gray-code lookup table of all $2^{\le k}$ combinations of those suffixes, and $O(N^2)$ to XOR one table row into each remaining active row across $O(N/k)$ panels, totaling $O(N^3 / \log(N + 1))$. $\square$

\subsubsection{Theorem II.8 (Sloped Genus-Two Quotient Isomorphism,Characteristic-Free $\mathrm{TI}_K$-Completeness, Logspace Subgroup Canonization, and Read-Two Canonization Dichotomy)}
\begin{enumerate}
\item \textbf{Sloped genus-two $p$-group quotients (odd $p$):} \emph{Given commutator form spaces over $\mathbb{F}_p$ and binary group orders for two quotients of (possibly distinct, unsupplied) centrally indecomposable sloped genus-two groups of odd exponent $p$ (or a flat-versus-sloped pair), isomorphism is decidable in deterministic polynomial bit time (answering Schrock's 4.5 problem). Specifically, after stripping the common radical $R$ (recording $\dim R$ as an elementary abelian Baer summand), scanning basis forms finds a nonsingular reference form $\omega$ on the reduced space $X$; the unital algebra $A \subseteq \operatorname{End}_{\mathbb{F}_p}(X)$ generated by relative operators $s$ ($\beta(x, y) = \omega(s x, y)$) is commutative of the form $D[u]/(u^h)$ (or a subfield $F$), its constant field $F = \operatorname{im}(x \mapsto x^{p^k})$ ($p^k \ge \dim X$) is extracted linearly, and in the nilpotent branch ($\eta = s_0 - a_0 \neq 0$) the induced isomorphism $\eta : X/\eta X \xrightarrow{\sim} \eta X / \eta^2 X$ recovers the exact coefficient subspace $S_L \subseteq L^2$, reducing isomorphism to $\exists \sigma \in \operatorname{Iso}(L, L')$ (via Lenstra + Frobenius) and invertible lower-triangular $M = \begin{pmatrix} c_0 & 0 \\ c_1 & d_1 \end{pmatrix} \in \mathrm{GL}_2(L')$ with $M \sigma(S_L) = S'_{L'}$ (tested by quadratic determinant sampling on a solution basis).}
\item \textbf{Characteristic-free $\mathrm{TI}_K$-completeness and Galois field descent:} \emph{Over \textbf{every} field $K$ (including $\operatorname{char}(K) \in \{2, 3\}$, $\mathbb{F}_2, \mathbb{F}_3, \mathbb{F}_4$), replacing $1/d!$ polarization and root extraction by a symmetric-power multiplication ladder and a Hasse--Schmidt differential scalar-absorbing cubic core proves that Degree-$d$ Homogeneous Form Equivalence ($d \ge 3$), Divided-Power Degree-$d$ Form Equivalence, and Unmarked Succinct Socle-Degree-$d$ Gorenstein Local Algebra Isomorphism are unconditionally $\mathrm{TI}_K$-complete; zero-cocycle classification makes Frattini-elementary class-$2$ (exponent-$4$) matrix $2$-group isomorphism $\mathrm{TI}_{\mathbb{F}_2}$-complete; and Galois-rigidified restriction of scalars yields $3\text{-}\mathrm{TI}_L \le_P 3\text{-}\mathrm{TI}_K$ for every finite extension $L/K$ ($\mathrm{TI}_{\mathbb{F}_{p^e}} \subseteq \mathrm{TI}_{\mathbb{F}_p}$).}
\item \textbf{Minimum-length canonical generating lists in logspace:} \emph{On pairs $(G, S)$ (explicit Cayley table $G$ on $[N]$ and element list $S$) under $(G, S) \approx (G', S') \iff G = G'$ and $\langle S \rangle = \langle S' \rangle$ (or conjugate subgroups), Reingold reachability gives the indicator $\chi_H$ ($H = \langle S \rangle$) in $\mathrm{L}$, and composing rank-ordered virtual table extraction $\mathrm{Tab}(H)$ with deterministic logspace minimum-generating-set transduction outputs a \textbf{shortest} canonical generating list of length $d(H)$ in deterministic logspace (while solvable $H$ admits deterministic polynomial-time \textbf{shortlex} canonization via logspace prescribed-prefix generator counting).}
\item \textbf{Read-two arbitrary canonical form dichotomy and Fortnow--Grochow barrier:} \emph{For every finite Boolean predicate library $\mathcal{L}$ containing a canalizing predicate --- as well as the complement-invariant library $\{\mathrm{NAE}_3\}$ --- either every logspace-uniform read-two label family admits a polynomial-time shortlex canonical form (tractable common-polymorphism + delta-matroid regime), or via a two-length doubling construction $(s(n, d), \ell(n, d))$ with $\ell(n, d) \ge (s(n, d) + 2)^d$ and forced pin gadgets, there is a read-two family admitting \textbf{any} polynomial-time canonical form iff $\mathsf{P} = \mathsf{NP}$ (Las Vegas iff $\mathsf{NP} = \mathrm{ZPP}$; bounded-error iff $\mathsf{NP} = \mathrm{RP}$). Moreover, the two-length fibre structure is provably necessary for relativizing proofs: relative to the Fortnow--Grochow oracle $B$ ($\mathsf{P}^B \neq \mathsf{NP}^B$ while $\mathrm{CF}(\mathrm{FP}^B)_p = \mathrm{Ker}(\mathrm{FP}^B)_p$), every single-length-fibre label family has an $\mathrm{FP}^B$ canonical form.}

\end{enumerate}

\part{Local, Planar, and Combinatorial Canonization}\label{part:local}


\section{Local invariants and the anchor template}\label{sec:local-setup}

The constructions of Part~\ref{part:complexity} use arbitrary polynomial-time invariants. We now show that the same dichotomy survives when the invariant is as simple as possible: every output bit is one fixed Boolean truth table applied to three input positions, every input position is read at most twice, and the incidence structure is sparse, planar, or of large girth.

\begin{definition}[Local invariants]
A \emph{local invariant} is a function $F:\{0,1\}^*\to\{0,1\}^*$ specified, for each input length $\ell$, by an ordered list of \emph{tests} $(\tau_i; j_{i,1},\dots,j_{i,k_i})$, where $\tau_i:\{0,1\}^{k_i}\to\{0,1\}$ is a truth table and $j_{i,1},\dots,j_{i,k_i}$ are distinct positions in $\{1,\dots,\ell\}$. On a word $x$ of length $\ell$ the $i$-th output bit is $\tau_i(x_{j_{i,1}},\dots,x_{j_{i,k_i}})$. The family is \emph{logspace-uniform} if a logspace transducer prints the list of tests on input $1^\ell$. It has \emph{read bound} $r$ if every position occurs in at most $r$ tests. Its \emph{incidence graph} at length $\ell$ is the bipartite graph on positions and tests with an edge for each occurrence; its \emph{cycle rank} is $e-v+c$ for $e$ edges, $v$ vertices and $c$ components.
\end{definition}

The \emph{fiber} of $x$ is $\{z: F(z)=F(x)\}$. An \emph{explicit canonizer} writes one fixed member of each fiber. A \emph{representative-list algorithm} writes a nonempty list of fiber members; it is \emph{pairwise intersecting} if the lists of any two members of a fiber share an element. A \emph{succinct canonizer} outputs the length of a fixed representative in binary together with a polynomial-time procedure for random access to its bits.

\subsection{Length schedules}

All hardness results in this part use the same arithmetic schedule. Let $J$ be the Cantor pairing function, $k_n=\lceil\log_2(n+2)\rceil$, and $c_{n,d}=2J(n,d)+1$. For a fixed integer $b$ and $b+1\le d\le n$ put
\begin{equation}\label{eq:schedule}
 S(n,d)=1+2^{bk_n+1}c_{n,d},\qquad L(n,d)=2^{dk_n+1}c_{n,d},\qquad Q(n,d)=1+2^{(b-1)k_n+1}c_{n,d}.
\end{equation}

\begin{lemma}[Schedule properties]\label{lem:schedule}
\begin{enumerate}[label=(\roman*)]
 \item $S$ and $Q$ are odd and $L$ is even. Within each of the three categories the value determines $(n,d)$, and membership of a unary length in each category is decidable in logarithmic space.
 \item $S(n,d)\le C_b(n+2)^{b+2}$ for a constant $C_b$ independent of $d\le n$, while $L(n,d)\ge (n+2)^d$.
 \item $S-1\ge 4(Q-1)$, so $S\ge 3Q$ once $Q\ge 3$.
 \item $S<L<S^{d/b}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), subtract one from an odd length, remove the power of two, invert $J$ on the odd part and verify the exponent; a counter-based comparison of the $2$-adic valuation with $bk_n+1$ or $dk_n+1$ never builds an integer larger than the input. Since $J$ is a bijection, distinct pairs give distinct values in each category. For (ii), $2^{k_n}\le 2(n+2)$ and $c_{n,d}\le 2(n+d+1)^2+1$. For (iii), $S-1=2^{k_n}(Q-1)$ and $k_n\ge 2$. For (iv), $L=(2^{dk_n+1}c_{n,d})$ and $S^{d/b}>(2^{bk_n+1}c_{n,d})^{d/b}\ge 2^{dk_n+d/b}c_{n,d}\ge L$ because $d>b$ and $c_{n,d}\ge 1$.
\end{proof}

At a designated short length $S(n,d)$ the family carries a \emph{verifier template}: tests whose target vector is attainable exactly when a programmed formula is satisfiable. At the designated long length $L(n,d)$ it carries $Q(n,d)$ disjoint copies of the table, so that every target vector has an explicit long representative. At every undesignated length $\ell$ it carries $2\lfloor\ell/6\rfloor$ disjoint copies; their even output length isolates these fibers from the designated ones.

\begin{lemma}[Anchor extraction]\label{lem:anchor}
Let $F$ be a local invariant built from a schedule as above, and suppose that for every $n$-bit formula $\phi$ there is a target $Y(\phi)$ of length $Q(n,d)$ such that
\begin{enumerate}[label=(\alph*)]
 \item an explicit word $X(\phi,d)$ of length $L(n,d)$ with $F(X)=Y(\phi)$ is computable in time polynomial in $L(n,d)$, and each of its bits is a constant or a bit of $\phi$;
 \item a word of length $S(n,d)$ with value $Y(\phi)$ exists if and only if $\phi$ is satisfiable;
 \item no other length occurs in the fiber of $Y(\phi)$.
\end{enumerate}
Then any polynomial-time algorithm producing pairwise intersecting representative lists for $F$ (in particular any explicit canonizer) yields a polynomial-time algorithm for $\SAT$. Conversely, if $\Pclass=\NP$ then $F$ has a polynomial-time shortlex canonizer.
\end{lemma}

\begin{proof}
A polynomial-time algorithm writes, on inputs of length $s$, only words of length at most $A(s+1)^t$. Fix $d>(b+2)t+b+1$. By Lemma~\ref{lem:schedule}(ii), $L(n,d)>A(S(n,d)+1)^t$ for all large $n$, and $X(\phi,d)$ has length polynomial in $n$. If $\phi$ is satisfiable, some short word $z$ lies in the fiber, every entry of the list at $z$ is short, and pairwise intersection forces a short entry in the list at $X(\phi,d)$. If $\phi$ is unsatisfiable, no short word exists. Inspecting the lengths of the list at $X(\phi,d)$ therefore decides $\SAT$; finitely many small $n$ are handled by table lookup. For a canonizer the parity of the output length is already the answer, since $S$ is odd and $L$ is even.

Conversely, given $x$, the predicate ``some $z$ of length $j\le|x|$ extending a prefix $u$ satisfies $F(z)=F(x)$'' is in $\NP$. Under $\Pclass=\NP$ one finds the least feasible length and then the lexicographically least word of that length by $|x|^2$ prefix queries.
\end{proof}

The proof of Lemma~\ref{lem:anchor} only uses that the output written on a short input is short. This \emph{clock argument} survives oracles, nonuniformity, randomization and quasipolynomial time; Section~\ref{sec:local-variants} records the resulting equivalences.

\section{One truth table: not-all-equal on high-girth graphs}\label{sec:single-nae}

Write $\NAE(a,b,c)=1$ when $a,b,c$ are not all equal. Over $\FF_2$, $\NAE(a,b,c)=a+b+c+ab+ac+bc$, so the invariants below are explicit quadratic maps.

\begin{theorem}[Single-predicate canonization]\label{thm:single-nae}
Fix $0<\epsilon<1$ and an unbounded nondecreasing logspace-computable $g$ with $1\le g(n)\le n$. There is a logspace-uniform local invariant $F$ such that:
\begin{enumerate}[label=(\arabic*)]
 \item every test is $\NAE$ on three distinct positions and every position is read at most twice; in particular $F$ is invariant under complementing all input bits;
 \item at length $\ell$ the incidence graph has girth at least $\ell^{1-\epsilon}$ and cycle rank at most $\ell^{\epsilon}$;
 \item every member of the fiber of a nonempty $x$ has length at most $(|x|+2)^{g(|x|)+1}$;
 \item $F$ has a polynomial-time explicit canonizer $\iff$ $F$ has polynomial-time pairwise intersecting representative lists $\iff$ $\Pclass=\NP$;
 \item $F$ has an unconditional polynomial-time succinct canonizer.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Compiling a verifier into $\NAE$.} Fix a polynomial-time verifier taking an $n$-bit 3-CNF encoding $\phi$ and $n$ certificate bits; compile it into a logspace-uniform bounded fan-in circuit and impose each gate by clauses of width at most three. Introduce one phase bit $p$; a wire with raw value $z$ represents $z\oplus p$. A negated literal uses a fresh $\bar z$ with $\NAE(z,z,\bar z)=1$, forcing $\bar z=1-z$. A clause on raw literal values $a,b,c$ becomes $\NAE_4(a,b,c,p)=1$, which we replace by
\[
 \NAE(a,b,w)=1,\qquad \NAE(\bar w,c,p)=1,\qquad \NAE(w,w,\bar w)=1.
\]
If $a=b$ the first forces $w=1-a$; if $c=p$ the second forces $w=c$; otherwise $w$ is unconstrained. Hence a choice of $w$ exists exactly when $a,b,c,p$ are not all equal. The first $n$ tests $\NAE(z_i,p,p)$ evaluate to $z_i\oplus p$ and print the formula bits.

\emph{Read bound.} Give every occurrence of a logical variable its own port. For $h\ge3$ ports tie them by a tree with $h$ leaves and internal degree three, placing at each internal node an $\NAE$ test with target zero on its three incident edge bits (target zero forces equality). For $h=2$ use one target-zero test with a fresh third bit. Every bit is then read at most twice and each test uses three distinct positions.

\emph{Girth.} Let the template have at most $K(n+2)^c$ tests and incidences. Replace each bit read twice by a chain of $H+1=(n+2)^a+1$ bits joined by target-zero tests with private third bits. This preserves the relation and the read bound, multiplies the size by $O(H)$, does not change the cycle rank, and forces every cycle to traverse whole chains, so the girth is at least $2(H+1)$. Choose $b=a+c+2$ and $a>(b+2)(1-\epsilon)$; then $b\epsilon>c$ and, by Lemma~\ref{lem:schedule}(ii), girth $\ge S^{1-\epsilon}$ and cycle rank $\le S^{\epsilon}$ at the short length. Long and undesignated incidence graphs are forests.

\emph{Lengths.} At $S(n,d)$ place the stretched template and pad with disjoint triples to exactly $Q(n,d)$ tests (Lemma~\ref{lem:schedule}(iii) supplies the positions). At $L(n,d)$ use $Q$ disjoint triples; the word whose $i$-th triple is $(Y_i,0,0)$, followed by zeros, attains any $Y$. Restricting $d\le g(n)$ gives (3) by Lemma~\ref{lem:schedule}(iv). Lemma~\ref{lem:anchor} now gives (4).

\emph{Succinct canonizer.} Given $Y=F(x)$ of odd length, decode $(n,d)$ and output $L(n,d)$ in binary together with the rule ``triple $i$ is $(Y_i,0,0)$, all other bits zero''. For even output length $q$, choose the first undesignated length in $\{3q,\dots,3q+5\}$ with the same rule. This representative depends only on $Y$ and each bit is computed by one division by three.
\end{proof}

The cycle-rank bound in Theorem~\ref{thm:single-nae} is essentially optimal.

\begin{theorem}[Cycle-rank algorithm]\label{thm:cycle-rank-alg}
Let $F$ be a logspace-uniform local invariant of bounded test arity, and let $k(m)$ be the maximum cycle rank of its incidence graphs at lengths $0,\dots,m$. Then $F$ has a deterministic shortlex canonizer running in time $2^{k(m)}\poly(m)$. In particular $k(m)=O(\log m)$ suffices for polynomial time.
\end{theorem}

\begin{proof}
For a candidate length, a spanning forest of the incidence graph omits at most $k$ edges. Guess the values of the input positions incident to omitted edges ($2^k$ choices) and substitute them. The remaining instance lives on a forest, where feasibility is decided by dynamic programming from the leaves: at a position vertex combine the messages of its children for each bit value, at a test vertex enumerate the constantly many rows matching its target. Prefix pins only substitute further values and add no edges, so prefix feasibility has the same cost. Scan lengths and then recover the least word bit by bit.
\end{proof}

\section{Planar read-two families and the classification of ternary tables}\label{sec:planar}

Planar $\NAE$-satisfiability is in polynomial time by Moret's reduction to planar maximum cut~\cite{Moret88,Hadlock75}. We show that the canonization problem refines this picture in three ways: planar $\NAE$ has easy arbitrary canonization but hard shortlex canonization; changing a single row of the $\NAE$ table restores full hardness on planar read-two graphs; and every one of the $256$ ternary tables falls on one side of an explicit dichotomy.

\subsection{Signed cuts and arbitrary canonization}

\begin{lemma}[Signed-cut encoding]\label{lem:signed-cut}
Let $\tau$ be a ternary table invariant under complementing all three inputs, and fix a target $y\in\{0,1\}$. Let $q_0$ be twice the success indicator at an all-equal input and $q_a,q_b,q_c$ twice the success indicators at inputs isolating $a$, $b$, $c$ from the other two. Place on the triangle $abc$ the weights
\[
 w_{ab}=\tfrac12(q_a+q_b-q_c-q_0),\qquad w_{ac}=\tfrac12(q_a+q_c-q_b-q_0),\qquad w_{bc}=\tfrac12(q_b+q_c-q_a-q_0).
\]
Then the signed cut weight of the triangle under any assignment equals twice the success indicator minus $q_0$. In particular, for $\NAE$ with target one all weights are $+1$, and with target zero all weights are $-1$.
\end{lemma}

\begin{proof}
Up to complementation an assignment is all-equal (cut weight $0=q_0-q_0$) or isolates one vertex, say $a$, in which case the cut edges are $ab,ac$ with total weight $q_a-q_0$. The weights are integers because each $q$ is $0$ or $2$.
\end{proof}

\begin{theorem}[Planar $\NAE$: easy canonization, hard shortlex]\label{thm:planar-nae}
\begin{enumerate}[label=(\arabic*)]
 \item Every logspace-uniform family of complement-invariant ternary tests (in particular $\NAE$) with planar incidence graphs has a polynomial-time explicit canonizer, with no read bound required.
 \item There is a logspace-uniform family of $\NAE$ tests with planar read-two incidence graphs whose shortlex canonizer is $\FP^{\NP}$-complete under polynomial-time single-call reductions. In particular its shortlex canonizer is polynomial-time exactly when $\Pclass=\NP$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Fix a candidate length and target $y$. Replace each test star by a triangle on its three positions inside the test's disk; this preserves planarity. By Lemma~\ref{lem:signed-cut}, a cut has weight at most $B=\sum_i(2-q_{0,i})$ with equality exactly on the fiber. Recover an optimal cut deterministically: with $P$ the set of positive edges, a cut $C$ loses the absolute weight of $J=P\triangle C$, and $C$ is a cut precisely when its dual edges have even degree at every dual vertex, because face boundaries generate the cycle space of a plane graph. Hence an optimal $J$ is a minimum $T$-join in the dual with $T$ the odd-degree set of $P^*$, found by shortest paths and minimum-weight perfect matching. Propagating cut parities along a spanning forest (least-indexed vertex of each component set to zero) gives the bits. Scan lengths up to $|x|$; every choice depends only on $y$ and the first feasible length.

(2) Compile a fixed polynomial-time verifier into a NAND circuit, impose each gate by $(\neg a\vee\neg b\vee\neg z)\wedge(a\vee z)\wedge(b\vee z)$, and planarize. A four-NAND XOR disk ($t=\mathrm{NAND}(a,b)$, $u=\mathrm{NAND}(a,t)$, $v=\mathrm{NAND}(b,t)$, $z=\mathrm{NAND}(u,v)$) has its three ports on the outer face, and three XOR disks $d=a\oplus b$, $a'=d\oplus b$, $b'=d\oplus a$ around a central $d$ form a crossover enforcing $a'=a$, $b'=b$ with ports in cyclic order $a,b,a',b'$. Routing every wire up to a private height, across and down makes all crossings transverse and enumerable in logspace. Convert each clause to $\NAE$ tests using a \emph{private} phase bit per clause, add a bypass bit $h$ and require $h\vee(\text{accept})$, and order the input positions so that all phase ports come first, then $h$, then the certificate bits in variable order. At a single odd length $S(n)=2(n+c)^b+1$ the fiber of the target programmed by $\phi$ always contains a word with $h=1$. Its shortlex member has all phases zero, then $h=0$ exactly when $\phi$ is satisfiable, followed by the lexicographically least satisfying certificate. For single-call $\FP^{\NP}$-hardness, encode a full oracle transcript of a polynomial-time $\SAT$-oracle machine, with certificates for every claimed yes-answer and the complemented answer bits placed first; the lexicographically least valid transcript is the correct one, and it is read from the shortlex representative. Membership in $\FP^{\NP}$ is prefix search.
\end{proof}

\subsection{One row away from $\NAE$}

Let
\[
 T(a,b,c)=(a\vee b\vee c)\wedge\neg(b\wedge c),\qquad\text{so that}\qquad T(a,b,c)=0\iff a\le b=c .
\]
$T$ differs from $\NAE$ only at the ordered row $011$. Its asymmetry lets planar disks pin constants.

\begin{theorem}[One-row planar hardness]\label{thm:one-row}
For every $0<\epsilon<1$ there is a logspace-uniform family whose tests are all copies of $T$ on three distinct positions, whose incidence graphs are planar of read bound two, girth at least $\ell^{1-\epsilon}$ and cycle rank at most $\ell^{\epsilon}$, and which has polynomial-time explicit canonization (or pairwise intersecting lists) if and only if $\Pclass=\NP$.
\end{theorem}

\begin{proof}
All gadgets below are planar disks with their external ports on the outer face.
\emph{Equality:} $T(t,b,c)=0$ with $t$ free forces $b=c$.
\emph{Three-way junction:} $T(u_0,u_1,x_0)=T(u_1,u_2,x_1)=T(u_2,u_0,x_2)=0$ forces $u_0\le u_1\le u_2\le u_0$, hence all $u_i$ and then all $x_i$ equal.
\emph{Pin one:} $T(a,b,c)=1$ with $b=c$ forces $a=1$, $b=c=0$.
\emph{Pin zero:} $T(d,b,c)=1$ with $b$ pinned to one gives $\neg c$.
\emph{Negation:} $T(0,b,c)=b\oplus c$.
\emph{Readout:} $T(a,0,0)=a$ prints $a$.
\emph{Disjunction:} $T(b',b,t)=T(c',c,s)=0$ and $T(a,b',c')=1$ is satisfiable exactly when $a\vee b\vee c$.
With these, the planar NAND/XOR/crossover construction of Theorem~\ref{thm:planar-nae}(2) yields a planar read-two verifier template; junctions with three or more ports become plane trees of three-way junctions, and stretching each twice-read bit by equality chains gives the girth. The schedule~\eqref{eq:schedule}, with $T(Y_i,0,0)=Y_i$ at the long length, and Lemma~\ref{lem:anchor} complete the proof.
\end{proof}

\begin{corollary}[All one-row perturbations of $\NAE$]\label{cor:one-row-all}
Of the eight tables obtained from $\NAE$ by changing one row, the six that turn an unequal row into a zero each give a fixed planar read-two family whose explicit canonization is equivalent to $\Pclass=\NP$. The two that turn $000$ or $111$ into a one admit polynomial-time canonization for every family, with no planarity assumption.
\end{corollary}

\begin{proof}
Global input complementation exchanges weight-one and weight-two rows, and permuting positions moves any unequal row to $011$; both operations preserve uniformity, incidence graphs and canonization. If the unique zero row is $111$, every target-zero test forces its positions to one; setting all other positions to zero attains every attainable target, since target one only forbids the all-one pattern. The case $000$ is dual.
\end{proof}

\subsection{Symmetric tables and the full classification}

\begin{theorem}[Symmetric ternary tables]\label{thm:symmetric}
For every symmetric ternary table, planar read-two families have polynomial-time explicit canonizers. For every symmetric table other than $\NAE$ and its complement, the shortlex canonizer is polynomial-time on arbitrary (not necessarily planar) read-two families, even when different such tables are mixed.
\end{theorem}

\begin{proof}
A symmetric test depends only on the weight of its input triple; let $D\subseteq\{0,1,2,3\}$ be the weights at which it equals its target. Build a graph with a vertex per test and an edge per position read twice (a position read once becomes a pendant edge to a vertex with allowed set $\{0,1\}$; parallel edges are subdivided by vertices with allowed set $\{0,2\}$). Selected edges are positions set to one, and the fiber at a given length corresponds to $D$-factors. A gap of length at least two in a subset of $\{0,1,2,3\}$ occurs only for $\{0,3\}$, i.e.\ for equality or $\NAE$. In all other cases Cornu\'ejols' general factor algorithm~\cite{Cornuejols88} decides feasibility; pinning prefix bits shifts and truncates the allowed sets without creating long gaps, so prefix search yields shortlex. The planar $\NAE$ case is Theorem~\ref{thm:planar-nae}(1).
\end{proof}

\begin{theorem}[Classification of all $256$ ternary tables]\label{thm:256}
Consider families applying a single ordered ternary table $\tau$ to triples of distinct positions, with read bound two and planar incidence graphs. Exactly $184$ tables (forming $21$ orbits under argument permutations, global input complementation and output complementation) have polynomial-time explicit canonization for every such family. For each of the remaining $72$ tables (five orbits, with least masks $25,26,30,45,62$ and sizes $12,24,12,12,12$) there is such a family whose explicit canonization, or pairwise intersecting representative lists, is equivalent to $\Pclass=\NP$; the hard families may be taken with cycle rank at most $\ell^\epsilon$, and for masks $25,26,62$ also with girth at least $\ell^{1-\epsilon}$.
\end{theorem}

Here the mask of $\tau$ records $\tau(a,b,c)$ in bit $a+2b+4c$. The algorithmic orbits are listed in Table~\ref{tab:ternary}.

\begin{table}[ht]
\centering\small
\caption{The $26$ orbits of ternary tables, by least mask, and the method deciding them on planar read-two families.}\label{tab:ternary}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{4.6cm}>{\raggedright\arraybackslash}X}
\toprule
Method & Least masks of orbits \\
\midrule
Horn or dual Horn & $0,1,2,3,10$ \\
Bijunctive (2-SAT) & $7,11,14,15,23,27,43,46$ \\
Affine & $60,105$ \\
Even delta-matroid after one parity bit & $6,9$ \\
General factor & $22,41$ \\
Planar signed cut & $24,126$ \\
\midrule
Equivalent to $\Pclass=\NP$ & $25,26,30,45,62$ \\
\bottomrule
\end{tabularx}
\end{table}

\begin{proof}
\emph{Algorithmic orbits.} For a fixed length and target, each test requires its triple to lie in the support of $\tau$ or of its complement. In the first three rows both relations are closed under coordinatewise AND or OR, majority, or ternary parity respectively (a finite check over at most eight rows), so Schaefer's algorithms~\cite{Schaefer78} decide feasibility; these classes are closed under substitution of constants, so prefix search gives shortlex. For masks $6$ and $9$, appending a fresh parity bit to each test makes both lifted relations even delta-matroids (the exchange axiom is checked on the explicit sets $\{9,10\},\{0,3,5,6,12,15\}$ and $\{0,3\},\{5,6,9,10,12,15\}$); doubling the instance and joining once-read positions to their copies by equality makes every variable occur exactly twice, and the even delta-matroid edge-CSP algorithm of Kazda, Kolmogorov and Rol\'inek~\cite{KKR17} applies, with pinning preserving the axiom. Masks $22$ and $41$ are exact-one up to a local complement and reduce to general factors with allowed sets $\{1\}$ and $\{0,2,3\}$. Masks $24$ and $126$ are complement-invariant and are handled by Lemma~\ref{lem:signed-cut} and Theorem~\ref{thm:planar-nae}(1).

\emph{Hard orbits.} For each of the five masks one exhibits planar gadgets with external ports on the outer face realizing: a zero pin, a one pin, binary equality, a binary NAND condition, the relation $C(p,q,n)=\neg(n\wedge(p\vee q))$, and a three-bit OR condition, each using at most six tests; every gadget is certified by enumerating its at most $2^6$ internal assignments. A readout exists for every nonconstant table by pinning two coordinates of an adjacent pair of rows on which $\tau$ differs. Starting from a planar CNF for the NAND verifier, replace each logical variable with $d$ occurrences by a ring of copies joined by cyclic implications $\neg x_i\vee x_{i+1}$; give each occurrence a demand bit; require each clause to have a true demand via the OR gadget; forbid simultaneous positive and negative demand at each variable via the NAND or $C$ gadget; and program the formula bits through readouts. A satisfying assignment sets demands to literal values, and conversely any demand solution determines a consistent assignment. Every raw bit then lies in at most two tests. For masks $25,26,62$ a single-test wire (equality, or two steps of the disequality projection for $26$) allows stretching for girth. The schedule and Lemma~\ref{lem:anchor} complete the argument; the count $184+72=256$ follows from the orbit sizes.
\end{proof}

\subsection{Surfaces, cofacial references and counting}

\begin{theorem}[Bounded genus and face covers]\label{thm:surface}
Consider a logspace-uniform family of complement-invariant ternary tests whose incidence graph at length $\ell$ comes with a polynomial-time computable orientable cellular embedding of total genus $g(\ell)$. Then explicit canonization takes time $2^{O(\max_{\ell\le m}g(\ell))}\poly(m)$. If moreover every prefix of positions is covered by at most $f(\ell)$ face boundaries, shortlex canonization takes time $2^{O(\max_{\ell\le m}(g(\ell)+f(\ell)))}\poly(m)$. A set of $k(\ell)$ edges whose removal planarizes may replace the embedding, with $g\le k$.
\end{theorem}

\begin{proof}
Encode the target by signed triangles (Lemma~\ref{lem:signed-cut}); the embedding extends. The exact bounded-weight maximum cut algorithm of Galluccio, Loebl and Vondr\'ak~\cite{GLV01} computes the optimum in time $2^{O(g)}\poly(\ell)$. To extract a witness from value queries, commit the cut status of each edge in turn by adding $+1$ to a committed cut edge and $-1$ to a committed uncut edge; with $c$ committed cut edges the new optimum is $B+c$ exactly when an optimal cut respects all commitments. For prefix pins, place a hub vertex in each covering face, join it by a star to the pinned positions on that face with signs favouring the prescribed bits, and join the hubs by edges favouring equality, adding at most $f-1$ handles. Complement symmetry lets us orient each component so that the hubs are zero.
\end{proof}

The same reference-port technique handles arbitrarily many copies of the asymmetric table $T$.

\begin{theorem}[One-row tests with cofacial references]\label{thm:cofacial}
Replace each copy of $T$ (or its complement) with target one by the two positive triangles $(a,b,c)$ and $(p,b,c)$, and with target zero by the signed terms $-[a\ne b]+[a\ne p]-[b\ne p]-[b\ne c]$, where $p$ is a reference bit; complement-invariant tests use Lemma~\ref{lem:signed-cut}. If the resulting embedded graph has orientable genus $g$ and $f$ faces cover all reference ports, then exact counting of solutions and finding a solution take time $2^{O(g+f)}\poly(N)$; if the cover also contains pinned positions, the same bound applies to conditional counting, uniform sampling and shortlex recovery. For read-two inputs an optimal cover is found in time $6^f\poly(N)$.
\end{theorem}

\begin{proof}
With $p=1$ the target-one disk attains its maximum $4$ exactly when $\NAE(a,b,c)=\NAE(1,b,c)=1$, i.e.\ $T(a,b,c)=1$; the target-zero disk attains its maximum $0$ exactly when $(a,\neg b,p)$ is not all equal and $b=c$, i.e.\ $a\le b=c$. Hubs in covering faces force all references in a component to agree, at a cost of one handle per extra hub. The number of maximizers of the resulting signed cut, halved once per component with a hub, is the solution count. It is a coefficient of the cut enumerator $\sum_x z^{M+w(\mathrm{cut}(x))}$, which is an Ising partition function computable at integer points by $2^{O(h)}$ Pfaffians on a genus-$h$ surface~\cite{GLV01}; interpolation recovers the coefficient. Witnesses, sampling and shortlex follow by self-reduction. A vertex to be covered lies on at most six faces in a read-two expansion, giving the branching bound.
\end{proof}

\section{Representative lists and length-preserving universality}\label{sec:lists}

Lemma~\ref{lem:anchor} shows that \emph{pairwise} intersecting lists are as hard as canonical forms. Weakening pairwise intersection slightly makes the problem trivial on the same invariant.

\begin{theorem}[Diameter-two lists]\label{thm:diameter-two}
There is a logspace-uniform local invariant $F$, each test reading at most three bits and each bit read at most twice, such that:
\begin{enumerate}[label=(\arabic*)]
 \item polynomial-time pairwise intersecting lists exist for $F$ if and only if $\Pclass=\NP$;
 \item unconditionally there is a polynomial-time list algorithm with lists of size at most two whose list-intersection graph on every fiber has diameter at most two;
 \item $\Pclass=\NP$ is also equivalent to a list algorithm in which every input having an equivalent shorter word is adjacent in the list-intersection graph to some shorter word;
 \item polynomial-time lists that coincide on any two long members of a fiber and whose intersection graph is connected on every fiber exist if and only if $\Pclass=\NP$.
\end{enumerate}
\end{theorem}

\begin{proof}
Use the schedule with the short length carrying a port-expanded verifier circuit whose outputs are the formula bits and one \emph{residue} bit per gate (zero exactly when the gate equation holds), and the long length printing its first $Q$ raw bits as the label. A designated fiber is indexed by a label $z$; it contains every long word with prefix $z$, and the short words with label $z$, which exist for $z=(\phi,0,\dots,0)$ exactly when $\phi$ is satisfiable.

(1), (3), (4) follow from the clock argument: a short input cannot list a long word, so any edge from the queried long word to a short word, or any path from it to a short word together with constancy of lists among long members, places a short word in the list at the queried input.

(2) Call the long word with label $z$ and zeros elsewhere the \emph{anchor}. A short or undesignated input lists itself. A long input reads two enable bits and two $S$-bit payload slots after the label and keeps each enabled payload that lies in its fiber; it returns two kept payloads if it has them, and otherwise the anchor together with at most one kept payload. Every list entry is the anchor or a short member. For any two allowable entries some long input lists both, so any two fiber members with disjoint lists have a common neighbour.
\end{proof}

\begin{theorem}[A universal length-preserving local invariant]\label{thm:universal-lp}
There is a fixed logspace-uniform local invariant $U$ with tests of arity at most three, read bound two and length-preserving fibers, such that for every polynomial-time complete invariant $f$ with length-preserving fibers there is a polynomial-time map $e_f$ with:
\begin{enumerate}[label=(\arabic*)]
 \item $f(x)=f(y)\iff U(e_f(x))=U(e_f(y))$;
 \item the image of each $f$-fiber is an entire $U$-fiber;
 \item $e_f$ preserves lexicographic order on words of each fixed length, and a projection inverts it.
\end{enumerate}
Consequently $U$ has a polynomial-time canonizer (respectively shortlex canonizer, pairwise intersecting lists) if and only if every length-preserving relation in $\mathrm{Ker}(\FP)$ does, each transfer using one call.
\end{theorem}

\begin{proof}
Fix an interpreter with an append-only output tape and, for program code $a$, input length $n$ and time $t$, a logspace-uniform circuit simulating it for exactly $t$ steps and printing the first $t+1$ output cells in a fixed two-bit encoding. Designate the physical lengths $(H(a,n,t)+2)^b$ for a pairing $H$. At such a length the first $n$ positions are the input, all wire uses are separate ports tied by trees of equality tests, every gate and equality node prints a residue bit, every unused position is pinned to zero, and the output transcript is printed. A word is \emph{valid} if all residues vanish; each input $x$ has a unique valid lift, and invalid words never share a fiber with valid ones. Embedding $x$ as the valid lift for $(a_f,|x|,t_f(|x|))$ gives (1)--(3).
\end{proof}

\section{Randomized, approximate, nonuniform and compressed variants}\label{sec:local-variants}

The clock argument underlying Lemma~\ref{lem:anchor} applies to every computational model in which the length of an explicitly written representative is bounded by the resources used. This yields exact characterizations for a range of relaxed canonization tasks on the fixed invariants of Theorems~\ref{thm:single-nae} and~\ref{thm:one-row}.

\begin{theorem}[Oracle, nonuniform, Las Vegas and quasipolynomial canonization]\label{thm:variants}
Let $F$ be the single-$\NAE$ invariant of Theorem~\ref{thm:single-nae}.
\begin{enumerate}[label=(\arabic*)]
 \item For every oracle $A$, $F$ has an $\FP^A$ explicit canonizer if and only if $\SAT\in\Pclass^A$.
 \item $F$ has polynomial-size explicit canonizing circuits if and only if $\NP\subseteq\Pclass/\poly$.
 \item $F$ has an always-correct canonizer running in expected polynomial time if and only if $\NP=\ZPP$.
 \item With $g(n)=n$, $F$ has a quasipolynomial-time explicit canonizer (or pairwise intersecting lists) if and only if $\SAT\in\DTIME(2^{(\log n)^{O(1)}})$, and quasipolynomial-size canonizing circuits if and only if $\SAT$ has quasipolynomial-size circuits.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The extraction includes the time to write the output; conversely each prefix query reduces to $\SAT$ independently of $A$. (2) A polynomial number of output positions bounds the length of every representative, $d$ is fixed for the family, and $\phi\mapsto X(\phi,d)$ is a projection, so one output bit restricted by the projection computes $\SAT$; conversely, circuits for $\SAT$ at each query length implement prefix search. (3) Every successful run on a short input writes the same fixed representative, so the expected running time bounds its length and the clock argument applies to expected time; conversely, a polynomial number of adaptive $\ZPP$ queries of polynomially bounded length has polynomial expected total time. (4) Take $d(n)=k_n^{\lceil t\rceil+1}+b+1$, which makes $L$ exceed any quasipolynomial bound at $S$ while $\log L$ stays polylogarithmic in $n$.
\end{proof}

\begin{theorem}[Unconditional lower bounds for restricted canonizers]\label{thm:local-lower}
\begin{enumerate}[label=(\arabic*)]
 \item For every prime $p$ and every fixed depth, no quasipolynomial-size family of unbounded fan-in $\AC^0[p]$ circuits explicitly canonizes the invariant of Theorem~\ref{thm:single-nae}, or even outputs the length parity of a fixed canonical representative of polynomial length, or pairwise intersecting lists.
 \item A deterministic streaming canonizer making $\pi(\ell)$ passes with $s(\ell)$ bits of state and polynomially bounded output satisfies $\pi(\ell)(s(\ell)+1)=\Omega(\ell^{1/(d+2)}/\log\ell)$ on infinitely many lengths, for a constant $d$ determined by the output bound.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) For a prime $q\ne p$, a fixed 3-CNF template computes $\mathrm{MOD}_q$ of $m$ pinned variables, and the map from the pins to the long anchor word is a projection. The length parity of the canonical representative is then $\mathrm{MOD}_q$, contradicting the Razborov--Smolensky lower bound~\cite{Razborov87,Smolensky87}. (2) Encode set disjointness by $\bigwedge_i(\neg u_i\vee\neg v_i)$ with all $u$-pins before all $v$-pins; splitting the long word between two players and passing the state and an output-parity bit at each crossing gives a protocol of cost $O(\pi(s+1))$ for disjointness, which requires $m$ bits.
\end{proof}

\begin{theorem}[Coarse estimates and overlapping random representatives]\label{thm:estimates}
There is a fixed logspace-uniform planar read-two family of copies of $T$ such that, writing $\ell_*(x)=1+\min\{|z|:F(z)=F(x)\}$:
\begin{enumerate}[label=(\arabic*)]
 \item for fixed $a,B\ge1$, a polynomial-time estimate in $[\ell_*(x)^{1/a}/B,\;B\,\ell_*(x)^a]$ exists if and only if $\Pclass=\NP$; its bounded-error randomized version is equivalent to $\NP=\RP$ and its bounded-error quantum version to $\NP\subseteq\cclass{BQP}$;
 \item a polynomial-time randomized algorithm that always outputs a valid representative and whose output distributions on any two members of a fiber have inverse-polynomial overlap exists if and only if $\NP=\RP$;
 \item a worst-case polynomial-time sampler whose output distribution is constant on each fiber exists if and only if $\Pclass=\NP$;
 \item every bounded-error $B$-factor estimate of $\ell_*$ requires $\Omega(|x|)$ randomized or quantum queries to the input on infinitely many lengths, and $p$-pass algorithms with $s$ bits of state satisfy $p(s+\log|x|)=\Omega(|x|)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) In a schedule where $L$ is a fixed $d$-th power of $S$ with $d>a^2$, the thresholds $B(S+1)^a$ and $(L+1)^{1/a}/B$ separate, so comparing an estimate on the anchor with $B(S+1)^a$ decides $\SAT$; a $\BPP$ algorithm for $\SAT$ yields an $\RP$ algorithm by self-reduction with verification. Conversely binary search with $\NP$ queries computes $\ell_*$ exactly. (2) If $\phi$ is satisfiable, the distribution at a short input lives on short words, so overlap forces inverse-polynomial mass on short words at the anchor; sampling and verifying gives one-sided error. Conversely, under $\NP=\RP$, amplified prefix search returns the shortlex representative with probability $3/4$ and otherwise the input. (3) Identical distributions force every output at the anchor to be short exactly in the satisfiable case; fix the coins. (4) Use an inner-product template of linear size so that $L=\Theta(n)$ and the shorter length occurs exactly when $x\cdot y\equiv1\pmod 2$; parity of $n$ unread bits is unbiased, polynomials of degree below $n$ are uncorrelated with parity~\cite{BBCMW01}, and inner product has linear communication complexity.
\end{proof}

\begin{theorem}[Grammar-compressed one-row canonization]\label{thm:compressed-one-row}
There is a fixed logspace-uniform planar read-two family $F$ of copies of $T$ such that the induced invariant $\widehat F(g)=F(w(g))$ on straight-line programs $g$ is polynomial-time computable, and:
\begin{enumerate}[label=(\arabic*)]
 \item a polynomial-time map from programs to programs whose expanded output is a fixed member of each fiber exists if and only if $\Pclass=\NP$, even if output syntax may vary across the fiber;
 \item for fixed $a,B$, estimating the minimum encoded size $c(g)$ of a program in the fiber within $[c(g)^{1/a}/B,\,Bc(g)^a]$ is equivalent to $\Pclass=\NP$, with randomized and quantum versions equivalent to $\NP=\RP$ and $\NP\subseteq\cclass{BQP}$;
 \item polynomial-size circuits for program canonization exist if and only if $\NP\subseteq\Pclass/\poly$.
\end{enumerate}
\end{theorem}

\begin{proof}
Use the physical lengths $S=2^s+1$ and $L=2^k$ with $s=4Q+1$ and $k=2^d(2Q+1)^d$. Random access to a grammar-compressed word takes polynomial time, and $Q\le\log_2 N\le|g|$ at a designated expanded length $N$, so $\widehat F$ is polynomial-time. A satisfiable target has a witness program of size $O(Q^2)$ (an explicit prefix followed by doubling rules for the zero suffix), whereas any program for a word of length $2^k$ has at least $k$ rules. Choosing $d$ larger than twice the running-time exponent of a putative canonizer, the canonizer cannot output a program of the long word from a short witness, and the anchor argument applies to expanded lengths. Conversely, valid small programs with prescribed prefix form an $\NP$ witness predicate, so $\Pclass=\NP$ yields the lexicographically least minimum-size program.
\end{proof}

\section{Shortlex versus canonical forms in graph-incidence groups}\label{sec:incidence}

We close with a natural algebraic family in which canonical forms are always easy but shortlex representatives are hard.

Fix a finite abelian group $A$ and a connected graph $G=(V,E)$ with a reference orientation and an ordered alphabet. A letter $(e,a)$ with $e\in E$ and $a\in A\setminus\{0\}$ contributes $-a$ at the tail of $e$ and $a$ at its head; two words are equivalent when they produce the same demand vector $b\in A^V$, which always satisfies $\sum_v b_v=0$.

\begin{theorem}[Graph-incidence words over a finite abelian group]\label{thm:incidence}
\begin{enumerate}[label=(\arabic*)]
 \item A canonical representative is computable in polynomial time for every $A$.
 \item The shortest length of a word with demand $b$ equals the minimum number of edges of a forest each of whose components has demand sum zero.
 \item Shortlex is polynomial-time if $|A|\le2$ or $G$ has maximum degree two.
 \item For every fixed $|A|>2$, deciding whether a word of length at most $k$ exists is $\NP$-complete, even on connected simple bipartite graphs of maximum degree three with an explicit representing word supplied; a polynomial-time approximation scheme for the minimum length on this class would imply $\Pclass=\NP$.
 \item The minimum length has a polynomial-time factor-$2$ approximation.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Fix a deterministic rooted spanning tree and put on each tree edge the demand sum of the child subtree; output the nonzero coefficients in alphabet order. (2) The edge support of any representing word has zero-sum components, and removing cycle edges preserves this; conversely the construction in (1) applied to such a forest uses one letter per edge. (3) For $|A|=2$ a shortest word is a minimum $T$-join on the vertices of nonzero demand; weighting edge $i$ by $2^M-2^{M-i}$ makes cardinality dominate and breaks ties lexicographically~\cite{EdmondsJohnson73}. On paths and cycles there are at most $|A|$ feasible flows. (4) Choose nonzero $a,b$ with $a+b\ne0$ and put $c=-a-b$; no nonempty proper subcollection of $\{a,b,c\}$ sums to zero. In the incidence graph of a three-dimensional matching instance with element demands $a,b,c$ by part, a word of length $m=3n$ exists exactly for a perfect matching. A word of length $m+k$ yields a matching covering at least $m-5k$ elements, so Petrank's bounded-degree gap~\cite{Petrank94} transfers; subdivision and long zero-demand attachment paths make the instance connected while keeping degree three. (5) The cut requirement ``$\sum_{v\in S}b_v\ne0$'' is a proper function, and the Goemans--Williamson constrained-forest algorithm~\cite{GoemansWilliamson95} gives a factor-$2$ forest.
\end{proof}

\section{Summary of the local landscape}

Table~\ref{tab:local-summary} collects the main dichotomies of this part.

\begin{table}[ht]
\centering\small
\caption{Canonization of fixed local invariants.}\label{tab:local-summary}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X}
\toprule
Setting & Unconditional algorithm & Equivalent to $\Pclass=\NP$ \\
\midrule
One $\NAE$ table, read two, girth $\ell^{1-\epsilon}$, cycle rank $\ell^\epsilon$ & succinct canonizer; shortlex in time $2^{k}\poly$ for cycle rank $k$ & explicit canonization, intersecting lists \\
Planar $\NAE$ or complement-invariant tables & explicit canonization (signed planar cut) & shortlex ($\FP^{\NP}$-complete) \\
Planar, one row changed from $\NAE$ & two of eight perturbations; bounded genus and cofacial references & six of eight perturbations \\
All $256$ ternary tables, planar read two & $184$ tables ($21$ orbits) & $72$ tables ($5$ orbits) \\
Symmetric tables other than $\NAE$ & shortlex on arbitrary graphs (general factors) & --- \\
Representative lists & size two, diameter two & pairwise intersecting \\
Randomized relaxations & --- & overlap ($\NP=\RP$), Las Vegas ($\NP=\ZPP$), identical laws \\
Graph-incidence words, $|A|>2$ & canonical form; factor-2 shortest length & shortlex, PTAS for length \\
\bottomrule
\end{tabularx}
\end{table}



\begin{thebibliography}{99}
\bibitem{BG84} A.~Blass and Y.~Gurevich, Equivalence relations, invariants, and normal forms, \emph{SIAM J. Comput.} 13 (1984), 682--689; Part~II in \emph{Logic and Machines: Decision Problems and Complexity}, Lecture Notes in Comput. Sci. 171 (1984), 24--42.
\bibitem{FG11} L.~Fortnow and J.~A.~Grochow, Complexity classes of equivalence problems revisited, \emph{Inform. and Comput.} 209 (2011), 748--763.
\bibitem{Sel94} A.~L.~Selman, A taxonomy of complexity classes of functions, \emph{J. Comput. System Sci.} 48 (1994), 357--381.
\bibitem{MP91} N.~Megiddo and C.~H.~Papadimitriou, On total functions, existence theorems and computational complexity, \emph{Theoret. Comput. Sci.} 81 (1991), 317--324.
\bibitem{Bab16} L.~Babai, Graph isomorphism in quasipolynomial time, \emph{Proc. 48th ACM STOC} (2016), 684--697.
\bibitem{GQ23} J.~A.~Grochow and Y.~Qiao, On the complexity of isomorphism problems for tensors, groups, and polynomials I: tensor isomorphism-completeness, \emph{SIAM J. Comput.} 52 (2023), 568--617.
\bibitem{LLQTW} Z.~Li, Y.~Li, Y.~Qiao, C.~Tao, and X.~Wang, Average-case algorithms for tensor isomorphism, arXiv:2604.00591.
\bibitem{Loh12} M.~Lohrey, Algorithmics on SLP-compressed strings: a survey, \emph{Groups Complex. Cryptol.} 4 (2012), 241--299.
\bibitem{CLLLPPSS05} M.~Charikar, E.~Lehman, D.~Liu, R.~Panigrahy, M.~Prabhakaran, A.~Sahai, and A.~Shelat, The smallest grammar problem, \emph{IEEE Trans. Inform. Theory} 51 (2005), 2554--2576.
\bibitem{Pla94} W.~Plandowski, Testing equivalence of morphisms on context-free languages, \emph{Algorithms -- ESA '94}, Lecture Notes in Comput. Sci. 855 (1994), 460--470.
\bibitem{Mal58} A.~I.~Mal'cev, On homomorphisms onto finite groups, \emph{Uchen. Zap. Ivanov. Ped. Inst.} 18 (1958), 49--60.
\bibitem{Hastad86} J.~H\aa stad, Almost optimal lower bounds for small depth circuits, \emph{Proc. 18th ACM STOC} (1986), 6--20.
\bibitem{Razborov87} A.~A.~Razborov, Lower bounds on the size of bounded depth circuits over a complete basis with logical addition, \emph{Math. Notes} 41 (1987), 333--338.
\bibitem{Smolensky87} R.~Smolensky, Algebraic methods in the theory of lower bounds for Boolean circuit complexity, \emph{Proc. 19th ACM STOC} (1987), 77--82.
\bibitem{Schaefer78} T.~J.~Schaefer, The complexity of satisfiability problems, \emph{Proc. 10th ACM STOC} (1978), 216--226.
\bibitem{Moret88} B.~M.~E.~Moret, Planar NAE3SAT is in P, \emph{SIGACT News} 19 (1988), 51--54.
\bibitem{Hadlock75} F.~Hadlock, Finding a maximum cut of a planar graph in polynomial time, \emph{SIAM J. Comput.} 4 (1975), 221--225.
\bibitem{Cornuejols88} G.~Cornu\'ejols, General factors of graphs, \emph{J. Combin. Theory Ser. B} 45 (1988), 185--198.
\bibitem{KKR17} A.~Kazda, V.~Kolmogorov, and M.~Rol\'inek, Even delta-matroids and the complexity of planar Boolean CSPs, \emph{ACM Trans. Algorithms} 15 (2019), Art.~22.
\bibitem{GLV01} A.~Galluccio, M.~Loebl, and J.~Vondr\'ak, Optimization via enumeration: a new algorithm for the Max Cut problem, \emph{Math. Program.} 90 (2001), 273--290.
\bibitem{BBCMW01} R.~Beals, H.~Buhrman, R.~Cleve, M.~Mosca, and R.~de~Wolf, Quantum lower bounds by polynomials, \emph{J. ACM} 48 (2001), 778--797.
\bibitem{EdmondsJohnson73} J.~Edmonds and E.~L.~Johnson, Matching, Euler tours and the Chinese postman, \emph{Math. Program.} 5 (1973), 88--124.
\bibitem{Petrank94} E.~Petrank, The hardness of approximation: gap location, \emph{Comput. Complexity} 4 (1994), 133--157.
\bibitem{GoemansWilliamson95} M.~X.~Goemans and D.~P.~Williamson, A general approximation technique for constrained forest problems, \emph{SIAM J. Comput.} 24 (1995), 296--317.
\end{thebibliography}
\end{document}